%% file: roughening.tex
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[left=29mm,right=29mm,top=27mm,bottom=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{bm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{titletoc}
\usepackage{microtype}
\usepackage{etoolbox}
\usepackage[hyphens]{url}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  bookmarksnumbered=true]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}

\definecolor{linkblue}{RGB}{31,73,125}

\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}

\titleformat{\part}[block]{\normalfont\Large\bfseries}{Part \thepart.}{0.6em}{}
\titlespacing*{\part}{0pt}{3.2ex plus 1ex minus .3ex}{1.8ex plus .3ex}
\titleformat{\section}{\normalfont\Large\bfseries}{\thesection}{0.9em}{}
\titleformat{\subsection}{\normalfont\large\bfseries}{\thesubsection}{0.8em}{}
\titlespacing*{\section}{0pt}{3.2ex plus 1ex minus .3ex}{1.6ex plus .2ex}
\titlespacing*{\subsection}{0pt}{2.6ex plus .8ex minus .2ex}{1.1ex plus .2ex}
\titleformat{\paragraph}[runin]{\normalfont\bfseries}{}{0pt}{}[.]
\titlespacing*{\paragraph}{0pt}{1.9ex plus .6ex minus .2ex}{0.8em}

\titlecontents{part}[0em]{\addvspace{1.1ex}\bfseries}{Part \thecontentslabel.\enspace}{Part }{\hfill\mdseries\contentspage}
\titlecontents{section}[2.3em]{\addvspace{0.1ex}}{\contentslabel{2.3em}}{\hspace*{-2.3em}}{\titlerule*[0.8em]{.}\contentspage}

\setlist{topsep=0.4ex plus .2ex,itemsep=0.25ex plus .1ex,parsep=0pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AtBeginEnvironment{proposition}{\crefalias{theorem}{proposition}}
\AtBeginEnvironment{lemma}{\crefalias{theorem}{lemma}}
\AtBeginEnvironment{corollary}{\crefalias{theorem}{corollary}}
\AtBeginEnvironment{definition}{\crefalias{theorem}{definition}}
\AtBeginEnvironment{remark}{\crefalias{theorem}{remark}}
\crefname{equation}{}{}
\crefname{enumi}{}{}
\crefname{part}{Part}{Parts}

\newcounter{pfstep}
\newcounter{pfstepanchor}

\AtBeginEnvironment{proof}{\setcounter{pfstep}{0}}
\newcommand{\step}[1]{\par\smallskip\stepcounter{pfstepanchor}\refstepcounter{pfstep}%
  \noindent\textit{Step \thepfstep. #1.}\ }
\crefname{pfstep}{Step}{Steps}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\diam}{diam}

\DeclareMathOperator{\arctanh}{arctanh}

\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\indic}[1]{\mathbf{1}_{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\coloneqq}{\mathrel{\mathop:}=}

\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\sr}[1]{\sigma|_{#1}}
\newcommand{\hcol}{\mathsf h^{\mathrm{col}}}
\newcommand{\hsh}{h^{\mathrm{sh}}}

\newcommand{\pip}{\pi^{+}}
\newcommand{\pim}{\pi^{-}}
\newcommand{\free}{0}
\newcommand{\wired}{1}
\newcommand{\conn}{\leftrightarrow}
\newcommand{\nconn}{\nleftrightarrow}
\newcommand{\lB}{\mathrm{B}}
\newcommand{\lT}{\mathrm{T}}
\newcommand{\Bh}{\mathrm{B}_{\mathrm{h}}}
\newcommand{\Bs}{\mathrm{B}_{\mathrm{s}}}
\newcommand{\Th}{\mathrm{T}_{\mathrm{h}}}
\newcommand{\Ts}{\mathrm{T}_{\mathrm{s}}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}

\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}

\newcommand{\cY}{\mathcal{Y}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\eps}{\varepsilon}

\hypersetup{
  pdftitle={Roughening transition for the three-dimensional Ising model},
  pdfauthor={Zhenhao Cai},
  pdfsubject={Probability, Ising model, random interfaces},
}

\begin{document}

\input{sections/00-title}
\input{sections/01-introduction}
\input{sections/02-ideas}
\input{sections/03-tools}

\part{The geometry of the interface}
\label{part:geometry}
\input{sections/04-labels}
\input{sections/05-tension}
\input{sections/06-neutral}
\input{sections/07-cone}

\part{The lower bound}
\label{part:lower}
\input{sections/08-shell}
\input{sections/09-blocks}
\input{sections/10-heights}

\part{The upper bound and the main results}
\label{part:upper}
\input{sections/11-upper}
\input{sections/12-proofs}

\input{sections/99-references}
\end{document}

%% file: sections/00-title.tex
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries Roughening transition for the\\[0.25em] three-dimensional Ising model\par}
  \vspace{1.4em}
  \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
  {\large Zhenhao Cai\footnote{Weizmann Institute of Science}\par}
\end{center}
\vspace{0.8em}

\begin{center}
\begin{minipage}{0.87\textwidth}
\small
\begin{center}\textbf{Abstract}\end{center}
\vspace{0.1em}
\noindent
In three dimensions, the interface between the plus phase and the minus phase of the Ising model is expected to be flat at low temperatures and rough at temperatures slightly below the critical one. Such a roughening transition was predicted by Burton, Cabrera and Frank in 1951 for the surfaces of crystals. In 1972 Dobrushin considered a box with plus spins on the lower and minus spins on the upper half of the boundary, and proved that the interface is flat at low temperatures. The existence of a rough phase has remained open. We prove it under Dobrushin's boundary conditions: if the temperature is slightly below the critical one, then in the box $[-N,N]^3$ the height of the interface above the centre has a variance of order $\log N$, and the Gibbs measures converge locally to the symmetric mixture of the plus state and the minus state. It follows that the three-dimensional Ising model has a roughening transition. Analogous results hold for the random-cluster model with cluster weight two, conditioned on the event that the two halves of the boundary are not connected.
\par\vspace{0.6em}
\par\vspace{0.3em}
\end{minipage}
\end{center}
\vspace{0.4em}

{\small\setcounter{tocdepth}{2}\tableofcontents}
\bigskip

%% file: sections/01-introduction.tex
\section{Introduction}
\label{sec:introduction}

\subsection{Flat and rough interfaces}
\label{sec:flatrough}

Consider the Ising model on the cubic lattice below its critical temperature. Fix the spins on the boundary of a large box, such that they are plus on the lower half and minus on the upper half. These are called Dobrushin boundary conditions \cite{Dobrushin}. Then the plus phase fills the lower part of the box and the minus phase the upper part, and there is an interface between them. How does this interface look above the centre of the box, if the box is large?

The expected picture is the following. At low temperatures the interface is \emph{flat}, or \emph{rigid}: its height above a given point stays bounded in probability when the box becomes larger. At temperatures below the critical temperature, but close to it, the interface is \emph{rough}: its height is not localised, and its variance is of the order of the logarithm of the side length of the box. The change from the first to the second behaviour is called the \emph{roughening transition}. It was predicted by Burton, Cabrera and Frank \cite{BCF} in 1951 for the surfaces of crystals. For the Ising model Weeks, Gilmer and Leamy \cite{WGL} found evidence from
series expansions that the transition takes place at a temperature strictly below the critical one. According to simulations the critical inverse temperature of the three-dimensional Ising model is $\beta_c\approx0.2217$ \cite{FXL}, and the roughening transition takes place at $\beta_R\approx0.4075$ \cite{HMP}.

\paragraph{Flat interfaces}
There are two ways to make the word ``flat'' precise. The first one is the one given above: the height of the interface above a given point is bounded in probability, uniformly in the size of the box. The second one refers to the spins: the Gibbs measures in the boxes do not have translation-invariant limits, so the position of the interface can still be seen in the limit. This is usually shown by proving that the magnetisation next to the middle plane of the box does not tend to zero. At low temperatures the second property is a consequence of the first one. We do not know a general argument for the converse, so we distinguish between the two properties.

The low-temperature part of the picture was proved by Dobrushin \cite{Dobrushin} in 1972: the interface of the three-dimensional Ising model is flat at low temperatures in the first sense, and consequently there are Gibbs states which are not invariant under translations. Van Beijeren \cite{vanBeijeren} found a short proof of the second property; it covers all temperatures below the critical temperature of the two-dimensional model. Holick\'y, Koteck\'y and Zahradn\'{\i}k \cite{HKZ} proved the existence of rigid interfaces at low temperatures for a general class of lattice models, and Shlosman and Vignaud \cite{ShlosmanVignaud} gave a
proof that uses reflection positivity. For random-cluster models rigidity was proved by Gielis and Grimmett \cite{GielisGrimmett}. The maximum and the shape of flat interfaces have been studied in detail by Gheissari and Lubetzky \cite{GL1,GL2}. In dimension four and higher Jiang and Lang \cite{JiangLang} recently proved that the interface of the Ising model is flat in the second sense at all temperatures below the critical one.

\paragraph{Rough interfaces}
The other half of the picture has so far been established mainly for models in which the interface is from the beginning the graph of a function on $\Z^2$. Van Beijeren \cite{vanBeijeren2} found the roughening transition of the body-centred solid-on-solid model with the help of an exact solution. For the discrete Gaussian and the solid-on-solid model Fr\"ohlich and Spencer \cite{FrohlichSpencer} proved that the height is delocalised at high temperatures. Recently new methods have been found, which apply to many models of this kind; see for instance \cite{AHPS,BPR1,BPR2,CPST,DHLRR,GlazmanManolescu,Lammers,LammersOtt} and the general theory of Sheffield
\cite{Sheffield}. In all these models the law of the heights is given by an explicit interaction. In the Ising model with a tilted interface, on a torus with positive slopes in both directions, Laslier and Lubetzky \cite{LaslierLubetzky} proved that the scaling limit at low temperatures is a Gaussian free field. Inequalities between the surface tension and quantities related to roughening were found by Bricmont, Fontaine and Lebowitz \cite{BFL}; see also \cite{BEF}. For the horizontal interface of the three-dimensional Ising model the existence of a rough phase has been an open problem; see \cite[Appendix~F]{AizenmanIII} for a recent discussion.

For Bernoulli bond percolation on $\Z^3$ the corresponding question was asked by Aizenman, Chayes, Chayes, Fr\"ohlich and Russo \cite{ACCFR}. Here one conditions on the event that the two halves of the boundary of the box are not connected, and the interface is a surface of closed edges that separates them. In \cite{PercolationPaper} it is shown that this interface is rough if $p$ is slightly larger than the critical probability.

In the present paper we prove that the interface of the three-dimensional Ising model is rough if the temperature is slightly below the critical temperature. We treat the spins and the clusters of the random-cluster representation at the same time. The estimates for the model near the critical point on which the proof relies are the subject of the companion paper \cite{NearCritical}.

\subsection{The model and the results}
\label{sec:results}

Points of $\Z^3$ are written $(x,z)$ with $x\in\Z^2$ and a height $z\in\Z$. For $N\ge1$ let
\begin{equation}\label{eq:boxesLD}
  \Lambda_N=[-N,N]^3\cap\Z^3,\qquad D_N=\bigl([-N,N]^2\times[1-N,N]\bigr)\cap\Z^3 .
\end{equation}
Let $V$ be one of these boxes, and let $\partial V$ be the set of all points of $V$ that have a neighbour outside $V$. We divide this boundary into a lower and an upper half:
\begin{equation}\label{eq:halves}
  \partial_{\mathrm{low}}V=\{(x,z)\in\partial V:z\le0\},\qquad\partial_{\mathrm{up}}V=\{(x,z)\in\partial V:z\ge1\}.
\end{equation}

\paragraph{The Ising model}
Let $\beta>0$. We consider the probability measure on $\{-1,1\}^V$ which assigns to $\sigma$ a probability proportional to
\begin{equation}\label{eq:dobrushinlaw}
  \exp\Bigl(\beta\sum_{\{v,w\}}\sigma_v\sigma_w\Bigr)\,\ind{\sigma=1\text{ on }\partial_{\mathrm{low}}V,\ \sigma=-1\text{ on }\partial_{\mathrm{up}}V},
\end{equation}
where the sum extends over all pairs of neighbours in $V$. For $V=\Lambda_N$ we denote it by $\nu_N$ and for $V=D_N$ by $Q_N$. The box $D_N$ is invariant under the reflection $z\mapsto1-z$, and $Q_N$ is invariant under this reflection followed by a change of all signs. We also use boxes of the first kind because they are more common; the difference is not important.

Let $\pip$ and $\pim$ be the limits of the Ising models in the boxes $\Lambda_N$ with plus and with minus spins on the whole boundary, and let $M=M(\beta)=\E_{\pip}\sigma_0$ be the spontaneous magnetisation. The critical inverse temperature is $\beta_c=\inf\{\beta:M(\beta)>0\}$. We always assume $\beta>\beta_c$. So $\pip$ and $\pim$ are different. A sequence of probability measures on configurations in boxes that exhaust $\Z^3$ is said to converge \emph{locally} if for each finite set of vertices, of edges, or of both, the laws of the restrictions to this set converge.

\paragraph{Clusters}
To describe the position of the interface we use the random-cluster representation of Fortuin and Kasteleyn in the coupling of Edwards and Sokal \cite{ES}. Given $\sigma$, let every edge whose endpoints have equal spins be open with probability
\begin{equation}\label{eq:pbeta}
  p=1-e^{-2\beta},
\end{equation}
independently of all other edges, and let all other edges be closed. Let $\omega$ be the resulting configuration of edges. We write $\PP$ for the joint law and $\mu_N$ for the law of $\omega$ if $\sigma$ has the law $\nu_N$. Since open edges join equal spins, no open path in $\Lambda_N$ joins the two halves of the boundary. The law $\mu_N$ has the following description. Let $\phi_N$ be the random-cluster model on $\Lambda_N$ with parameters $p$ and $q=2$ and wired boundary condition. So
\begin{equation}\label{eq:fkN}
  \phi_N(\omega)=\frac1Z\,p^{\,\#\{\text{open edges}\}}(1-p)^{\#\{\text{closed edges}\}}\,2^{k(\omega)},
\end{equation}
where $k(\omega)$ is the number of clusters that do not meet the boundary. Then
\begin{equation}\label{eq:fkconditioned}
  \mu_N=\phi_N\bigl(\,\cdot\mid\text{no open path in }\Lambda_N\text{ joins }\partial_{\mathrm{low}}\Lambda_N\text{ to }\partial_{\mathrm{up}}\Lambda_N\bigr).
\end{equation}
Indeed, for an $\omega$ in this event there are $2^{k(\omega)}$ spin configurations that are constant on its clusters and have the prescribed values on the boundary. This also shows that, given $\omega$, the signs of the clusters that do not meet the boundary are independent and fair.

Let $X$ be the set of all points of $\Lambda_N$ that are joined to $\partial_{\mathrm{low}}\Lambda_N$ by open paths in $\Lambda_N$, and let $Y$ be the corresponding set for $\partial_{\mathrm{up}}\Lambda_N$. We call $X$ and $Y$ the \emph{lower} and the \emph{upper cluster}. For $x\in[-N,N]^2\cap\Z^2$ let
\begin{equation}\label{eq:bt}
  b(x)=\max\{z:(x,z)\in X\},\qquad t(x)=\min\{z:(x,z)\in Y\};
\end{equation}
see \cref{fig:simulation}. A perfectly flat interface corresponds to $b(x)=0$ and $t(x)=1$ for all $x$. In general $b(x)$ may be larger or smaller than $t(x)$, since the interface may have overhangs, and there may be points between the two clusters that belong to neither of them.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-simulation}
\caption{Vertical sections $\{x_2=0\}$ through two simulated configurations with $N=30$. Every small square is a point of $\Lambda_N$. The lower cluster $X$ is blue, the upper cluster $Y$ is orange, and points that belong to neither of them are white. The marked squares are the highest point of $X$ and the lowest point of $Y$ on the vertical line through the origin. The spins were obtained by $20000$ sweeps of a heat-bath dynamics, which was started from a flat interface, and then the edges were sampled. So these are not exact samples, and the pictures are only an illustration. For $\beta=0.5$ the magnetisation at the origin is bounded from below uniformly in $N$, by \cref{thm:rigid}\ref{ri:spins}. According to numerical work $\beta=0.24$ lies in the rough phase; our theorems do not say how close to $\beta_c$ the parameter $\beta$ has to be.}
\label{fig:simulation}
\end{figure}

\paragraph{Results}
Our main result says that the height of the interface is not localised if $\beta$ is larger than $\beta_c$, but close to $\beta_c$, and it gives the order of magnitude of the fluctuations. Here the height is described by the numbers $b(0)$ and $t(0)$ from \eqref{eq:bt}. They are functions of the open edges. One can also define a height in terms of the spins on the vertical line through the origin alone. Such a height is used in the proof of the upper bound (\cref{sec:phases}), but the theorem does not refer to it.

\begin{theorem}[Fluctuations]\label{thm:fluctuations}
There is a number $\beta_1>\beta_c$ with the following property. For $\beta_c<\beta<\beta_1$ there are constants $c_\beta,C_\beta\in(0,\infty)$ such that for all $N\ge2$
\begin{align}
  &c_\beta\log N\le\Var_{\mu_N}b(0)\le C_\beta\log N,\label{eq:mainvariance}\\
  &\mu_N\bigl(\max(\abs{b(0)},\abs{t(0)})\ge u\sqrt{\log N}\bigr)\le C_\beta\,e^{-c_\beta u}\qquad(u\ge0),\label{eq:maintail}\\
  &\frac{c_\beta}{\sqrt{\log N}}\le\sup_{j\in\Z}\mu_N\bigl(b(0)=j\bigr)\le\frac{C_\beta}{\sqrt{\log N}} .\label{eq:mainatoms}
\end{align}
The estimates \eqref{eq:mainvariance} and \eqref{eq:mainatoms} are also true for $t(0)$.
\end{theorem}

So $\sqrt{\log N}$ is the right scale for the fluctuations of the interface. The upper bound in \eqref{eq:mainatoms} is stronger than the lower bound for the variance. It excludes, for example, that the height is equal to zero with a probability that stays away from zero and is very large otherwise.

The second theorem describes the spins that an observer sees in a fixed region around the origin. Let $B(m)$ be the cube of all points of $\Z^3$ whose coordinates have modulus at most $m$.

\begin{theorem}[Local limit of the spins]\label{thm:spins}
Let $\beta_1$ be as in \cref{thm:fluctuations}, and let $\beta_c<\beta<\beta_1$. Then $\nu_N$ and $Q_N$ converge locally to $\frac12(\pip+\pim)$ as $N\to\infty$. More precisely, there is a constant $C_\beta$ such that for $1\le m<N$ the total variation distance of the laws of $(\sigma_v)_{v\in B(m)}$ under $\nu_N$ and under $\frac12(\pip+\pim)$ is at most
\begin{equation}\label{eq:mainrate}
  C_\beta\,\frac{1+m+\log\log(3+N)}{\sqrt{\log N}} ,
\end{equation}
and the same is true for $Q_N$ in place of $\nu_N$.
\end{theorem}

So in the limit the observer sees one of the two pure phases, and each of them with probability one half. In particular the limit is invariant under translations. This is in contrast to Dobrushin's theorem. Moreover, for $\beta_c<\beta<\beta_1$ the probability that both $X$ and $Y$ meet a given bounded region tends to zero as $N\to\infty$; see the proof of \cref{prop:locallimit}.

For the random-cluster model let $p_c(2)=1-e^{-2\beta_c}$. For $p_c(2)<p<1$ and $\beta=-\frac12\log(1-p)$ let $\PP_\beta^\pm$ be the Edwards--Sokal couplings in infinite volume in which the spins have the law $\pi^\pm$. The law of the edges is the same in both cases. It is the random-cluster model $\phi_{p,2}$ on $\Z^3$, which is the limit of the models \eqref{eq:fkN}, and it does not depend on the boundary condition; see \cite{Raoufi} and \cref{lem:fkinfinite}.

\begin{theorem}[Local limit of the clusters]\label{thm:edges}
Let $p_c(2)<p<1-e^{-2\beta_1}$ and $\beta=-\frac12\log(1-p)$. Then $\mu_N$ converges locally to $\phi_{p,2}$ as $N\to\infty$. The joint law $\PP$ of the spins and the edges converges locally to $\frac12(\PP_\beta^++\PP_\beta^-)$. The same is true for the boxes $D_N$.
\end{theorem}

So for these values of $p$ nothing is left of the conditioning in \eqref{eq:fkconditioned} as $N\to\infty$, if we look at the edges in a fixed region. The estimate of \cref{thm:spins} carries over: for $1\le m<N$ and for both kinds of boxes the joint law of the spins in $B(m)$ and the edges with both endpoints in $B(m)$ has a total variation distance of at most \eqref{eq:mainrate} from the corresponding law under $\frac12(\PP_\beta^++\PP_\beta^-)$, because given the spins these edges have the same conditional law in the boxes and in infinite volume. So this bound also holds for the law of these edges alone.

\paragraph{The rigid phase}
For large $\beta$ the interface behaves in a completely different way. Let $\beta_c(\Z^2)$ and $M_{\Z^2}(\beta)$ be the critical inverse temperature and the spontaneous magnetisation of the Ising model on the square lattice. It is known that $\beta_c(\Z^2)=\frac12\log(1+\sqrt2)\approx0.4407$.

\begin{theorem}[Rigid phase]\label{thm:rigid}
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{ri:spins} \textup{(van Beijeren \cite{vanBeijeren})} Let $\beta>\beta_c(\Z^2)$. Then $\E_{\nu_N}\sigma_{(0,0)}\ge M_{\Z^2}(\beta)>0$ for all $N$. Consequently $\E_{Q_N}\sigma_{(0,0)}=-\E_{Q_N}\sigma_{(0,1)}\ge M_{\Z^2}(\beta)$, and no subsequence of $(Q_N)$ converges locally to a translation-invariant limit.
\item\label{ri:edges} \textup{(Dobrushin \cite{Dobrushin}, Gielis and Grimmett \cite{GielisGrimmett})} For $N\ge2$ let $\mu_{N,\infty}$ be the limit, as $K\to\infty$, of the laws that are defined as in \eqref{eq:fkconditioned} with the box $([-N,N]^2\times[-K,K])\cap\Z^3$ in place of $\Lambda_N$, and let $b(x)$ and $t(x)$ be defined as in \eqref{eq:bt} for the infinite cylinder $([-N,N]^2\times\R)\cap\Z^3$. There is $\beta_2<\infty$, and for $\beta>\beta_2$ there is $c_\beta>0$, such that for all $N\ge2$, all $x\in[-N,N]^2\cap\Z^2$ and all $h\ge1$
\[
  \mu_{N,\infty}\bigl(\abs{b(x)}\ge h\text{ or }\abs{t(x)-1}\ge h\bigr)\le e^{-c_\beta h}.
\]
\end{enumerate}
\end{theorem}

The idea of \ref{ri:spins} is simple. The middle layer $\{z=0\}$ of $\Lambda_N$ has plus spins on its boundary. Let $v'$ be the mirror image of $v$ with respect to this layer, and let $S$ be the random set of all points $v$ below the layer with $\sigma_v=\sigma_{v'}$. Given $S$, the spins in the layer together with the common values $\sigma_v=\sigma_{v'}$ for $v\in S$ form a ferromagnetic Ising model with plus spins on the boundary of the layer. Now reduce the coupling between the layer and the rest of the box. Then $S$ becomes stochastically smaller, and the magnetisation in the layer does not
increase; this can be shown as in \cref{lem:typeorder}. If the coupling is zero, the layer is the two-dimensional model in $[-N,N]^2$ with plus boundary condition, and its magnetisation at the origin is at least $M_{\Z^2}(\beta)$. This proves the statement for $\nu_N$. The model $Q_N$ arises from $\nu_N$ by conditioning on plus spins at the height $1-N$. So it dominates $\nu_N$, and the second statement follows by symmetry. We shall use a similar argument for the upper bound in \cref{thm:fluctuations}.

Part \ref{ri:edges} is the theorem of Dobrushin in the language of clusters. Gielis and Grimmett \cite[Theorem~3]{GielisGrimmett} proved it for all random-cluster models whose cluster weight is at least one. They consider the infinite cylinder $[-N,N]^2\times\Z$, and we quote the theorem in this form. Their estimate concerns the \emph{displacement} of the interface above $x$: assign to every edge the unit square that is perpendicular to the edge and bisects it, and consider the surface that consists of squares of closed edges and is connected through common sides with the squares at the height $\frac12$ outside the cylinder. The
displacement is the largest distance from the height $\frac12$ at which the vertical line above $x$ meets this surface. Moreover the boundary conditions are described in a slightly different way in \cite{GielisGrimmett}. In \cref{sec:rigidproof} we show that the limit $\mu_{N,\infty}$ exists, that $b(x)$ and $t(x)$ are well defined in the infinite cylinder, and that the displacement is at least $\max(\abs{b(x)},\abs{t(x)-1})$. So \ref{ri:edges} follows from their theorem.

We do not discuss the corresponding statement for the cubes $\Lambda_N$, because part \ref{ri:edges} is not used in the proofs of the other results.

\paragraph{The roughening transition}
For the boxes $D_N$ \cref{thm:spins} and \cref{thm:rigid}\ref{ri:spins} show that there is a roughening transition in the following sense: for $\beta_c<\beta<\beta_1$ the measures $Q_N$ converge to a translation-invariant limit, and for $\beta>\beta_c(\Z^2)$ no subsequence has such a limit. In particular $\beta_1\le\beta_c(\Z^2)$. There is a similar contrast for the heights: if $\beta_c<\beta<\beta_1$, then the variance of $b(0)$ in the cube $\Lambda_N$ tends to infinity by \cref{thm:fluctuations}, whereas for large $\beta$ the heights in the infinite cylinder are tight, uniformly in $N$, by \cref{thm:rigid}\ref{ri:edges}. The transition can also be described by an order parameter. For integers $0\le j<N$ consider half the
difference of the magnetisations at two points that are mirror images of each other,
\begin{equation}\label{eq:orderparameter}
  \mathsf m_{N,j}(\beta)=\tfrac12\,\E_{Q_N}\bigl[\sigma_{(0,-j)}-\sigma_{(0,1+j)}\bigr].
\end{equation}

\begin{corollary}[Order parameter]\label{cor:order}
Let $j\ge0$. If $\beta_c<\beta<\beta_1$, then $\mathsf m_{N,j}(\beta)\to0$ as $N\to\infty$. If $\beta>\beta_c(\Z^2)$, then $\mathsf m_{N,j}(\beta)\ge M_{\Z^2}(\beta)>0$ for all $N>j$.
\end{corollary}

\begin{proof}
The first statement follows from \cref{thm:spins}. For the second one we note that $\mathsf m_{N,j}=\E_{Q_N}\sigma_{(0,-j)}$ by symmetry. Shift the model $Q_N$ and its box downwards by one. In the common part of the two boxes the original model dominates the shifted one. Indeed, on the boundary of the common part the spins of the original model are at least as large as the shifted ones: at the height $1-N$ the original spins are plus, at the height $N-1$ the shifted spins are minus, and on the lateral sides this is clear. So $\E_{Q_N}\sigma_{(0,-j)}\ge\E_{Q_N}\sigma_{(0,1-j)}$ for $1\le j<N$. Hence $\mathsf m_{N,j}\ge\mathsf m_{N,0}$, and we can use \cref{thm:rigid}\ref{ri:spins}.
\end{proof}

The corollary says nothing about the values of $\beta$ between $\beta_1$ and $\beta_c(\Z^2)$. We do not know whether there is a single value $\beta_R$ such that the interface is rough for $\beta_c<\beta<\beta_R$ and flat for $\beta>\beta_R$.

\paragraph{Two points}
\Cref{thm:fluctuations} concerns the height above a single point. By the following theorem the interface does not only fluctuate as a whole: the difference of the heights above two points has a large variance, too, if the distance of the points is large.

\begin{theorem}[Differences of heights]\label{thm:differences}
Let $\beta_1$ be as in \cref{thm:fluctuations}, and let $\beta_c<\beta<\beta_1$. There is a constant $c_\beta>0$ such that for all $N$ and all $x\in\Z^2$ with $1\le\abs x\le N/3$
\begin{equation}\label{eq:maindifferences}
  \Var_{\mu_N}\bigl(b(0)-b(x)\bigr)\ge c_\beta\log(1+\abs x).
\end{equation}
The same is true for $t$ in place of $b$.
\end{theorem}

We do not prove an upper bound of this order for the cubes. For boxes that are infinitely wide there is such a bound for the coarse heights that will be defined in \cref{sec:phases}; see \cref{cor:increments}.

\paragraph{Why the temperature has to be close to the critical one}
By \cref{thm:rigid}\ref{ri:spins} the statement of \cref{thm:spins} is false for $\beta>\beta_c(\Z^2)$. So every proof has to use in an essential way that $\beta$ is not too large. In our proof the decisive place is the following. We define a length $R(\beta)$ which tends to infinity as $\beta\downarrow\beta_c$. Up to this scale the configuration looks like a critical one, and on much larger scales the two phases can be distinguished with high probability. We divide the interface into pieces whose side length is a large multiple of $R(\beta)$, and we reveal a part of the configuration. We show that, outside a sparse set of places, a single piece can with high probability be moved up or down by a suitable number $t$ of lattice spacings, while the neighbouring pieces stay where they are, and that this costs almost nothing: the conditional probability, given the revealed part, changes only by a factor close to one. Here $t$ is at most a number $t_0$ that does not depend on $\beta$, and we need that $R(\beta)$ is much larger than $t_0$. At low temperatures the property is false, because every additional unit of area costs a factor of order $e^{-2\beta}$.

\paragraph{Difficulties}
The interface is not the graph of a function, and there is no local energy for its height. Close to the critical temperature the two phases have holes of all sizes up to the scale $R(\beta)$, and at a given point it is not clear to which side of the interface it belongs. Moreover the model is not a product measure. If we condition on a part of the configuration, for example on the spins near the interface, then the conditional law of the rest depends on what has been revealed. Most of the work is devoted to the control of these dependencies, and three kinds of statements have to be distinguished. The local comparisons (\cref{cor:K1,thm:mixing}) and the tests by which we study the geometry of the interface are uniform in the revealed configuration, even if it is extremely
unlikely. If the revealed part is admissible in the sense of \cref{def:record}, then the conditional law of the heights of the pieces is a product of local factors (\cref{prop:recordlaw}). The estimate for the shift of a single piece holds on average over the revealed part; it is not true for every possible revealed part. Moreover it concerns only the places outside the sparse set mentioned above, and this set is controlled separately (\cref{prop:hypotheses}\ref{hy:shift} and \cref{prop:sparse}).

\paragraph{Comparison with percolation}
The strategy of the lower bound is the one of \cite{PercolationPaper}: we control the geometry of the interface on the scale $R$, find variables that play the role of heights, show that their conditional law is a product of local factors, and use a theorem about random variables on the circle; compare Theorem~5.10, Proposition~7.11, Theorem~7.3 and Theorem~8.4 in \cite{PercolationPaper}. The last theorem does not refer to a particular model, and we quote it from there (\cref{thm:reconstruction}). The other steps are different in many places. In percolation disjoint sets of edges are independent. Here this is replaced by the mixing estimates of \cite{NearCritical} and by two further properties of the Ising model. The first one is the inequality of Ding, Song and Sun \cite{DSS}. It says that the covariance of two spins in the presence of an arbitrary magnetic field is at most their correlation
without field. So every upper bound for the correlations of the model without field is also an upper bound for the covariances under all boundary conditions. The second one is the fact that correlations decay exponentially in graphs that are contained in the neighbourhoods of a few coordinate planes, if these neighbourhoods are thin compared with $R$ (\cref{prop:thin}). In order to use it, we change the law of the spins in such a way that, except at a sparse set of places, the interface lies between large blocks in which all spins are equal. This is done by a procedure which we call \emph{trials} (\cref{sec:blocks}). Finally, the upper bound in \cref{thm:fluctuations} uses reflection positivity and has no counterpart in \cite{PercolationPaper}.

\paragraph{The near-critical model}
The proof requires estimates for the Ising model and for the random-cluster model that are uniform as $\beta\downarrow\beta_c$. They are proved in \cite{NearCritical}, and we collect them in \cref{sec:nearcritical}. Up to the length $R(\beta)$ the spins in two sets whose distance is comparable with the diameter of one of them are independent up to constant factors, for all configurations and in the presence of arbitrary fields. For larger scales let a box of side length $LR(\beta)$ with $L\ge1$ be given, and consider the random-cluster model in a slightly larger box with an arbitrary boundary condition. With probability at least $1-Ce^{-cL}$ there is an open path in the given box whose diameter is comparable with $LR(\beta)$, and any two such paths are joined by an open path in the larger box (\cref{prop:longpaths}). There is also an estimate for the laws themselves: for every event that depends only on the edges in the given box, two boundary conditions lead to probabilities that differ at most by a factor $\exp(Ce^{-cL})$ (\cref{thm:mixing}). The constants $c,C>0$ depend neither on $\beta$ nor on the boundary conditions. So, up to a constant factor, the length on which critical behaviour ends is also the length on which the random-cluster model becomes well connected. The correlation length is of the same order, and the surface tension is of order $R(\beta)^{-2}$; see \cite[Corollaries~1.5 and~1.7]{NearCritical}. Related estimates, in which the unit of length is defined in another way, are contained in the preprints \cite{GoelMag,GoelScaling,GoelQFT,XuLength,XuWeak}; the relation is discussed in \cite[Section~1.2]{NearCritical}. In the present paper we need more precise information about surfaces that separate the two phases in boxes of a given height. We derive it in \cref{sec:tension}.

\paragraph{Results that we build on}
The main inputs are the estimates of \cite{NearCritical}, the reconstruction theorem \cite[Theorem~8.4 and Remark~8.5]{PercolationPaper}, correlation inequalities, and the theorem of Raoufi \cite{Raoufi}. The inequalities are the classical ones of Griffiths, Kelly and Sherman, of Fortuin, Kasteleyn and Ginibre, and of Griffiths, Hurst and Sherman, and the inequality of Ding, Song and Sun \cite{DSS}. The theorem of Raoufi says that every translation-invariant Gibbs state is a mixture of $\pip$ and $\pim$. It implies that the random-cluster model on $\Z^3$ in \cref{thm:edges} does not depend on the boundary condition, and it also enters in \cite{NearCritical}. Two other theorems about the phase transition enter in \cite{NearCritical}: the magnetisation vanishes at the critical point \cite{ADCS}, and truncated correlations decay exponentially for every $\beta>\beta_c$ \cite{DGR}. The second one is also used in the definition of $R(\beta)$ in \cref{sec:nearcritical}. Further standard tools, for example the four functions theorem \cite{AhlswedeDaykin}, Holley's inequality \cite{Holley}, the inequality of Loomis and Whitney \cite{LoomisWhitney} and the theorem of Strassen \cite{Strassen}, are quoted where they are used, and so are the results on low temperatures on which \cref{thm:rigid} relies. Apart from the quoted results the proofs are complete.

\paragraph{Organisation}
\Cref{sec:ideas} explains the ideas of the proof. \Cref{sec:tools} contains the notation, the general tools and the estimates for the near-critical model. The rest of the paper has three parts. In \cref{part:geometry} we study the geometry of the interface; the main result is the cone condition in \cref{thm:cone}. \Cref{part:lower} contains the main steps of the proof of the lower bound; the reconstruction theorem is stated in \cref{sec:charges}. In \cref{part:upper} we prove the upper bound and deduce \cref{thm:fluctuations,thm:spins,thm:edges,thm:differences}. \Cref{sec:rigidproof} contains the proof of \cref{thm:rigid}\ref{ri:edges} from the theorem of \cite{GielisGrimmett}. A flow chart is given in \cref{fig:structure}.

%% file: sections/02-ideas.tex
\section{Ideas of the proof}
\label{sec:ideas}

In this section we explain the proof without technical details. The later sections do not depend on it. References show where the precise statements can be found.

\subsection{Energy, entropy and the geometry of the interface}
\label{sec:toymodel}

\paragraph{A toy model}
Suppose for a moment that the interface were the graph of a function $h:[-N,N]^2\cap\Z^2\to\Z$ that vanishes on the boundary, and that the probability of $h$ were proportional to
\begin{equation}\label{eq:toymodel}
  \prod_{x\sim y}w(h_x-h_y)
\end{equation}
with a weight function $w>0$ that is symmetric and summable over $\Z$; the product extends over all pairs of neighbours. If $w(j)$ decreases very quickly in $\abs j$, then the interface is flat. To raise a region one has to pay a small factor for every edge of its boundary, and there are not enough regions to compensate for this. This is the argument of Peierls. The Ising model at low temperatures corresponds to this case.

Now suppose that $w$ changes only little from one integer to the next. Let us first replace the integers by real numbers and consider the density proportional to $\exp(-\frac12\sum_{x\sim y}(h_x-h_y)^2)$. Let $f$ be a function with $f(0)=1$ that vanishes on the boundary of the square. If $h$ is replaced by $h+sf$ with $s\in\R$, then the boundary values do not change, and the relative entropy of the new law with respect to the old one is
\begin{equation}\label{eq:toyenergy}
  \frac{s^2}2\sum_{x\sim y}\bigl(f(x)-f(y)\bigr)^2 .
\end{equation}
In two dimensions this can be made small. Let $\abs x$ be the maximum norm of $x$. For $f(x)=1-\log(1+\abs x)/\log(1+N)$ and $r\ge1$ there are of order $r$ pairs of neighbours that join a point at distance $r$ from the origin to a point at distance $r+1$, and each of them contributes of order $(r\log N)^{-2}$; the four pairs that contain the origin contribute of order $(\log N)^{-2}$, and the pairs at equal distance from the origin contribute nothing. So the sum is of order $1/\log N$. Hence the laws of $h_0$ and $h_0+s$ are close to each other as long as $s$ is small compared with $\sqrt{\log N}$, and the height $h_0$ must be spread over an interval whose length is at least of order $\sqrt{\log N}$. For integer heights the argument breaks down, because $h+sf$ is not integer-valued. An integer-valued function that is one at the origin and zero far away
has a jump along a closed curve, and its energy is not small; see \cref{fig:toy}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-toy}
\caption{Raising the height at the origin by one. \textup{(a)} If the heights are real numbers, the change can be distributed over the whole square, and the relative entropy \eqref{eq:toyenergy} is only of order $1/\log N$. \textup{(b)} If the heights are integers, there must be a jump along a closed curve.}
\label{fig:toy}
\end{figure}

\paragraph{Three tasks}
So for the Ising model we have to solve the following problems.
\begin{itemize}
\item \emph{Local weights.} We have to find integer variables that describe the vertical position of pieces of the interface. We reveal a part of the configuration and show that, given this part, the law of these variables is a product of local weights, apart from unlikely cases. We also have to find a fixed number $t$ such that these weights change only little if one of the variables is changed by $t$. This will be true at most places and with high probability; the precise meaning is explained in \cref{sec:ideasstep}. All this is done in \cref{part:geometry,part:lower}.
\item \emph{Integers.} We have to replace the comparison of $h$ and $h+sf$ by an argument that makes sense for integer-valued fields. This is done with the help of a theorem from \cite{PercolationPaper}, the reconstruction theorem; see \cref{thm:reconstruction}.
\item \emph{Upper bound.} We have to show that the fluctuations are at most of order $\sqrt{\log N}$. Here we use reflection positivity (\cref{part:upper}).
\end{itemize}

\paragraph{The length $R(\beta)$}
Let $\beta$ be slightly larger than $\beta_c$. In the plus state $\pip$ the two-point function $G(x)=\E_{\pip}[\sigma_0\sigma_x]$ decays to $M^2>0$. For integers $s\ge1$ let $a_s=s^{-3}\sum_{\abs x\le s}G(x)$. Up to a constant factor this is the average of $G$ over the cube of radius $s$. For small $s$ the number $a_s$ is much larger than $M^2$, and the configuration looks like a critical one. Let $R=R(\beta)$ be the first scale $s$ with $a_s\le1000M^2$. Then $R(\beta)\to\infty$ as $\beta\downarrow\beta_c$. This length has two properties; see \cref{fig:length}. They are proved in \cite{NearCritical}, and the precise statements can be found in \cref{sec:nearcritical}.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-length}
\caption{The length $R$. \textup{(a)} Up to the scale $R$ the joint law of the spins in two separated sets $P$ and $Q$ differs from the product of the two marginal laws at most by constant factors, for arbitrary spin configurations on $P$ and $Q$. \textup{(b)} On scales much larger than $R$ it is true with high probability that any two long open paths in a box are joined by an open path in a slightly larger box, whatever the boundary conditions are.}
\label{fig:length}
\end{figure}

\paragraph{Below the scale $R$}
Let $P$ and $Q$ be two sets whose distance is at least of order $R$, and let the diameter of $P$ be at most of order $R$. Let $\sr P$ and $\sr Q$ be the restrictions of a spin configuration $\sigma$ to these sets, and let $\pi$ be the Ising model on $\Z^3$, for example $\pip$, or on a subgraph of $\Z^3$. Then for all spin configurations $\eta$ on $P$ and $\zeta$ on $Q$
\begin{equation}\label{eq:ideaK1}
  c\,\pi(\sr{P}=\eta)\,\pi(\sr{Q}=\zeta)\le\pi(\sr{P}=\eta,\sr{Q}=\zeta)\le C\,\pi(\sr{P}=\eta)\,\pi(\sr{Q}=\zeta)
\end{equation}
with constants that do not depend on $\beta$ (\cref{cor:K1}). This remains true if there are magnetic fields, if other spins are fixed, or if $R$ is replaced by a smaller length in the conditions on $P$ and $Q$ \cite[Theorem~1.1]{NearCritical}. It is remarkable that there is no exception for configurations with a very small probability. The consequence for interfaces is an upper bound for the \emph{surface tension}, that is, for the cost per unit area of a surface which separates the two phases, in the limit of large boxes: such a surface pays at most a constant factor for each square of side length $R$ of its area. In a finite box the boundary of the surface has a cost of its own.

A second consequence is the exponential decay of correlations in graphs that are thin: if a graph is contained in the neighbourhoods of a few planes that are parallel to the coordinate planes, with a width $1\le w\le\delta_0R$ for a small constant $\delta_0$, then the correlations decay at least like $e^{-c\,\dist/w}$ (\cref{prop:thin}). The reason is simple if the graph is a layer or a union of parallel layers. Then many disjoint translates of it can be placed next to each other, and by \eqref{eq:ideaK1} their joint influence is bounded; so the influence of one of them is small. If planes of different directions meet, the argument is first used away from the places where they meet. The remaining part of the graph has many disjoint translates in the direction $(1,1,1)$, and the argument can be used for it, too; see \cite[Section~5.3]{NearCritical}.

\paragraph{Above the scale $R$}
On scales $LR$ with large $L$ the phase can be recognised. In the random-cluster model, with probability at least $1-Ce^{-cL}$, a given box of side length $LR$ contains long open paths, whose diameter is of order $LR$, and any two of them are joined by an open path in a slightly larger box. This is true for all boundary conditions of the larger box, and connections through the boundary condition do not count. Moreover the influence of the boundary conditions decays exponentially on the scale $R$, even for the relative error (\cref{thm:mixing,prop:longpaths}). So $R$ also plays the role of the correlation length. The consequence for interfaces is a lower bound for the surface tension: in a large box a surface which separates the two phases costs at least a constant factor for each square of side length $LR$ of its area, if $L$ is a large constant.

\paragraph{The geometry of the interface}
By the two properties of $R$ the surface tension per square of side length $R$ is bounded from above and from below by positive constants that do not depend on $\beta$ (\cref{sec:tension}). This rough information is enough to control the interface on the scale $R$. In a finite box we also have to keep track of the cost of the boundary of a surface; see \eqref{eq:fill}. Let $B_u$ be the height of the highest point of $X$ and $T_u$ the height of the lowest point of $Y$ above the square with index $u\in\Z^2$ and a side length of order $R$, measured in units of order $R$. We only consider squares that are not close to the lateral boundary of the box. By \cref{thm:cone} there are random numbers $\ell_u\ge1$ such that
\begin{equation}\label{eq:ideacone}
  \abs{B_u-B_v},\ \abs{T_u-T_v},\ \abs{B_u-T_v}\le4\ell_u+10\abs{u-v} .
\end{equation}
So, seen from far away, $X$ and $Y$ are the two sides of a surface with bounded slope. The probability that $\ell_u\ge d$ is exponentially small in $d$, up to small additional terms that come from the top, the bottom and the lateral boundary of the box; the precise statements are \eqref{eq:envelopetail} and \eqref{eq:envelopefixed}. There is also an estimate for several places that are separated from each other and from the lateral boundary: the probability that each of them is responsible for a large value of $\ell$, and that the interface is not close to the top or the bottom of the box there, is bounded by a product (\cref{thm:cone}\ref{co:list}).

The main case in the proof is that a part of $X$ lies at a distance $d$ above a part of $Y$. Again $d$ is measured in units of order $R$, and we divide the space into \emph{cells} whose side lengths are of order $R$. A thin arm of one of the clusters may cover this distance. We treat thin arms separately, using the exponential upper bound in \cref{lem:thinarms}. If there are no thin arms, then each of the two parts meets a positive proportion of the cells in a box whose side length is of order $d$. Here a cell is counted as soon as it contains one vertex of the cluster. Typically few of these cells meet both clusters. So a separating surface has to be folded, and its cost exceeds the cost of a flat surface at least by a multiple of $d^2$; see \cref{fig:wrongorder}.

To compare probabilities we cut out a hole around this place, as in \cref{fig:hole}. Inside the hole we gain the factor $e^{-cd^2}$. The price for closing the hole again must be smaller. What happens on the columns around the hole, which we call its wall, is described by \emph{labels}: some cells of the wall are marked as ``bottom'' and others as ``top''. In these columns and in the columns of the hole all cells at heights below the hole have the label bottom, and all cells at heights above the hole have the label top. It is only required that no open path outside the hole leads from a bottom label to a top label, where the lower half of the boundary of the box counts as bottom and the upper half as top. So a cell with the label bottom need not meet $X$, and a cell with the label top need not meet $Y$. The price contains a sum over all possible labels of the wall. By inequalities for partition functions the requirement does not become less likely if the labels in each column of the wall are sorted. So it is enough to consider labels that are bottom below some gap and top above it (\cref{sec:labels,sec:holes}). For the random-cluster model an additional argument is needed, because deleting vertices changes the law everywhere. We take thick walls, and if the distance of this place from the top and the bottom of the box is large compared with $d$, we use holes whose height is of order $d$ and which move with the interface.

There may also be \emph{neutral} clusters, which belong neither to $X$ nor to $Y$. For percolation there is a short entropy argument \cite[Lemmas~3.13 and~5.12]{PercolationPaper} which shows that large neutral clusters near the interface are unlikely. It does not apply here, and we use a local argument instead: where a large neutral cluster ends, it has a positive chance to be joined to $X$, to $Y$ or to the boundary, except at rare places with an irregular configuration, and such a chance is lost at many places (\cref{sec:neutral}).

\subsection{The lower bound}
\label{sec:ideaspieces}

We now look for variables that play the role of the heights in the toy model. The idea is to reveal a part $\mathfrak S$ of the configuration, called the \emph{record}, and to compute the conditional law of the heights of large pieces of the interface, given the record. The other spins are summed out. Divide the base into squares $\mathsf C_i$, $i\in\Z^2$, whose side length $\mathsf B=KR$ is a large multiple of $R$. We proceed in three steps; see \cref{fig:overview}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-overview}
\caption{From the interface to heights. \textup{(a)} The shell (grey) is explored from the boundary of a large region; the picture does not distinguish it from the set $\cS$. \textup{(b)} Above and below the shell we place solid blocks: all their spins are minus above the shell and plus below it. \textup{(c)} The spins inside the columns are recorded relative to the height $h_i$. Between the solid blocks only the spins in the thin white gaps remain free. \textup{(d)} If $h_i$ is replaced by $h_i+t$, one of the pieces is shifted (the dotted frame shows its former position), together with the faces of the solid blocks above and below it, and only the gaps next to it (green) are affected.}
\label{fig:overview}
\end{figure}

\begin{itemize}
\item \emph{Shell} (\cref{sec:shell}). We divide the large columns $\mathsf C_i\times\Z$ into cells, now of side length $\mathsf B$. The cells of different columns have independent random offsets. A cell is called \emph{bad} if the configuration near it does not show clearly to which of the two phases it belongs. Starting from all cells on the outer ring of a large region, we add one after the other all bad cells that are adjacent to a cell which has already been found. In this way we obtain a set $\cS$ of cells, which follows the interface. Let $h_i$ be the height of the lowest cell of $\cS$ in the column $i$; we call it the height of the shell. The \emph{shell} consists of the cells of $\cS$ and of all cells that can be reached from $\cS$ by at most two steps to adjacent cells. We record the spins and the edges in the inner parts of its cells. Only the heights $h_i$ with $\abs i\le n$ are variable, where $n$ is a small power of $N$, and in these columns we use coordinates relative to $h_i$.
\item \emph{Solid blocks} (\crefrange{sec:trialsdef}{sec:unsealed}). The conditional law of the heights still contains the partition functions of the large regions above and below the shell, with a complicated boundary condition. We change the law of the spins in such a way that most blocks next to the shell are constant: above the shell they consist of minus spins only, and below the shell of plus spins only. What lies behind these blocks is screened. We make \emph{trials} for the blocks next to the shell, one after the other. If a trial fails, the neighbouring blocks that have not been treated yet are skipped, and we go on with the blocks around them; see \cref{fig:trials}. A trial succeeds with probability $u(s)/d$. Here $u(s)$ is the probability that all spins of the block have the prescribed sign, given the current spins $s$ on the boundary of a larger box, and $d$ is the same probability if all spins on this boundary also have the prescribed sign; in both cases the blocks that are already solid are kept fixed, see \eqref{eq:trial}. The
ratio is usually close to one. The joint law of the new spins and the results of the trials has an explicit density with respect to the Ising model, and the law of the shell is not changed.
\item \emph{Templates} (\cref{sec:weights,sec:influence}). Now we also record the spins inside each column, except near its lateral faces and near the solid blocks; the set where they are recorded is called the \emph{template} of the column. The regions that are surrounded by solid blocks still contain random spins. But each of these regions has only one kind of fixed spins at its boundary. So by symmetry it contributes the same factor as in a model in which all fixed spins are plus, and if we compare with this model, these factors cancel (\cref{lem:plusweight}). What remains is a sum over the spins in a graph that is thin compared with $R$. By the inequality of Ding, Song and Sun \cite{DSS} the influence of distant spins in the presence of arbitrary fixed spins is bounded by the correlation without fixed spins, and this decays exponentially in a thin graph. So this sum is a product of factors, and each factor depends only on the configuration in a window, that is, in the columns near a given one, up to an error that decreases exponentially in the radius of the window.
\end{itemize}

There is one further problem. We have many local factors with small errors, and the errors add up. So we write each factor as a sum of positive terms with increasing range, and we choose one of them at random. The chosen range belongs to the record. If it is not the smallest one, which is rare, we also record the differences of the heights in the corresponding window. We do the same around the \emph{exceptional} places; these are the places near which a trial has failed or the shell is very thick. The windows in which the differences are recorded are called \emph{frozen}: given the record, the heights in a frozen window can only be changed by a common shift. With probability at most $N^{-c}$ the record is not \emph{admissible}, for instance because the largest range has been chosen somewhere. For an admissible record we get an \emph{exact} formula for the conditional law of the heights (\cref{prop:recordlaw}):
\begin{equation}\label{eq:idearecord}
  \PP(h\mid\mathfrak S)=\frac1{Z_{\mathfrak S}}\,\ind{h\text{ is possible for }\mathfrak S}\prod_{i\in\mathbb O}P_{i,0}(h) .
\end{equation}
Here $\mathbb O$ is the set of all places that are not exceptional and at which the smallest range has been chosen, and $P_{i,0}$ is the corresponding factor, up to a constant that depends only on the record. It depends only on the differences of the heights in a window of bounded size. We say that $h$ is possible for $\mathfrak S$ if it satisfies all restrictions in \eqref{eq:recordlaw}: the heights far away from the origin are fixed, the differences of neighbouring heights are compatible with the shell, and the recorded differences have their recorded values.

\paragraph{A step that changes almost nothing}
\label{sec:ideasstep}What happens to the factors in \eqref{eq:idearecord} if a height $h_i$ is changed by $t$? For $t=1$ we have no good argument that the change is small; for instance we cannot exclude that a factor depends on the parity of a height. But there is a soft argument that a certain bounded number $t$ works at the same time for all templates that occur in these factors (\cref{lem:commonstep}). Let $\cA$ be the event that the spins on a template have the recorded values, and $\cB$ the same event for everything else near it. Put two sections between them, that is, two surfaces that separate the template from the rest, at distances of order $R$ from both and from each other. By \eqref{eq:ideaK1} the dependence $\mathsf k(\cA,\cB)=\pi(\cA\cap\cB)/(\pi(\cA)\pi(\cB))$ is given by a
Hilbert--Schmidt operator whose norm is bounded uniformly in $\beta$. So the functions $\cA\mapsto\mathsf k(\cA,\cB)$ that belong to the different events $\cB$ can be approximated, up to a given error, by a bounded number of them, and the bound does not depend on $\beta$. By the pigeonhole principle there is a $t\in\{1,\dots,t_0\}$ such that, for all $\cA$ and $\cB$, a shift of $\cA$ by $\pm t$ changes $\mathsf k(\cA,\cB)$ only a little. Here $t$ may depend on $\beta$, but $t_0$ does not. The faces of the solid blocks also move with $h_i$. Here we use that they were placed at random heights in an interval whose length is of order $R$. The total influence of the position of a face is bounded, again by \eqref{eq:ideaK1}. So, averaged over the random position of the faces, the influence of a shift by at most $t_0$ is at most of order $t_0/R$ (\cref{lem:faces}).

Finally, the new heights have to be possible for $\mathfrak S$. A height in a frozen window cannot be changed alone, because its differences to the neighbouring heights in this window are recorded. For a given place $i$ the probability that $i$ lies in a frozen window is small if $K$ is large, but for fixed $K$ it does not tend to zero as $\beta\downarrow\beta_c$. Let $\mathsf E$ be the set of all places whose distance from a frozen window is at most one; in \cref{sec:sparse} we only consider the places $i$ with $\abs i\le n/2$. This set is determined by the record, and it is sparse (\cref{prop:sparse}). If $i\notin\mathsf E$, then a shift of $h_i$ can only violate the conditions that come from the shell. Since the offsets of the columns are random, the probability that $i\notin\mathsf E$ and that a shift of $h_i$ by $\pm t$ violates one of these conditions is at most of order $t/\mathsf B$.

In summary, the product form \eqref{eq:idearecord} is true for every admissible record. The estimates for the faces and for the offsets are true on average, that is, under the joint law of the record and the heights, but not for every single record; it can even happen that the record determines all heights. And the estimate for a shift of $h_i$ is restricted to the case $i\notin\mathsf E$ (\cref{prop:hypotheses}\ref{hy:shift}). Neither the average nor this restriction can be omitted; see the end of \cref{sec:sparse}.

In the estimates for a shift we use that $\beta$ is close to $\beta_c$: we need that $R(\beta)$ is much larger than $t_0$. \Cref{tab:phases} compares the two regimes.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}@{}}
\toprule
 & $\beta$ large & $\beta$ slightly larger than $\beta_c$\\
\midrule
length $R(\beta)$ & of order one & very large\\ \addlinespace[0.7ex]
surface tension (cost per area in large boxes) & about $2\beta$ for each unit square & of order one for each square of side length $R$\\ \addlinespace[0.7ex]
moving a large piece by $t$ lattice units & costs a factor $e^{-c\beta t}$ for each unit of length of its boundary & changes a local factor only a little, at typical places and for a suitable bounded $t$\\ \addlinespace[0.7ex]
toy model \eqref{eq:toymodel} & $w(j)$ decreases quickly & $w(j)$ changes slowly\\ \addlinespace[0.7ex]
interface & flat & rough\\
\bottomrule
\end{tabular}
\caption{The two regimes. The third line compares local quantities, and not the total cost of moving the piece: this also depends on the length of its boundary or on the number of the local factors that are affected.}
\label{tab:phases}
\end{table}

\paragraph{From heights to charges}
It remains to conclude from \eqref{eq:idearecord} and from the estimates for a shift that the height $h_0$ is not localised. We fix an admissible record. Let $\psi(h)$ be the square root of the conditional probability, and let $\hat\psi$ be its Fourier transform. The function $\abs{\hat\psi}^2$ is a probability density on a torus. So it defines random variables $\theta_i\in\R/\Z$, and we consider the \emph{charges} $Q_i=t\theta_i$. Finally we average over the record. For this we use a law that is close to the original law of the record and gives no mass to records that are not admissible (\cref{prop:hypotheses}). The charges have two properties; see the proof of \cref{prop:spectral}.
\begin{itemize}
\item Under the joint law of the record and the heights it is unlikely that a given place $i$ lies outside $\mathsf E$ and that a shift of $h_i$ by $\pm t$ changes $\psi$ by a factor far from one. Since $\mathsf E$ is sparse, it follows that the charges $Q_i$ are close to zero, except at rare places.
\item For every admissible record $\psi^2$ is a product of local factors that depend only on differences. So the charges in regions that are far away from each other can change their signs independently, and their joint law remains the same. If the charges in one region change their signs, the sum of the charges in a larger region around it can be kept fixed. This says nothing about the charges that lie between such regions.
\end{itemize}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-charges}
\caption{The prediction of the charge at the origin; a sketch for real-valued charges. The function $f$ is one on a square around the origin and decreases to zero on a logarithmic scale. By the symmetry of the charges $\sum_if(i)Q_i$ is small in mean square. So the charge $Q_0$ is determined by the charges outside the origin, up to an error whose mean square is at most of order $1/\log n$. For charges on the circle only $2Q_0$ can be predicted in this way.}
\label{fig:charges}
\end{figure}

Suppose for a moment that the charges were real-valued, that they were defined on the whole lattice $\Z^2$, and that their second moments were bounded. Then these properties would imply that $\sum_if(i)Q_i$ is small if $f$ is a function as in \cref{sec:toymodel}, with $n$ in place of $N$. Indeed, if $Q_i$ changes its sign and the sum of the charges in a larger region is kept fixed, we see that $\sum_j\E[Q_iQ_j]=0$ for every $i$; only points $j$ near $i$ contribute to this sum. So the second moment of $\sum_if(i)Q_i$ is bounded by a multiple of $\sum_{i\sim j}(f(i)-f(j))^2$, which is of order $1/\log n$, and $Q_0$ could be predicted from the other charges; see \cref{fig:charges} and \cite[Section~9]{PercolationPaper}. Since the charges belong to a circle, we have to represent them by real numbers, and there is the danger that many small charges add up to a number that is not small. This is avoided by corrections with elements of $\frac12\Z$ at rare places. The proof in \cite{PercolationPaper} is an induction over the scales, and the result (\cref{thm:reconstruction}) is that $2Q_0$ can be predicted from the charges
$Q_i$, $0<\abs i\le n$, with an error whose mean square is at most a multiple of $1/\log n$. By Parseval's identity this implies that
\begin{equation}\label{eq:ideaspread}
  \sum_l\bigl(\sqrt{\PP(h_0=l\mid\mathfrak S)}-\sqrt{\PP(h_0=l-2t\mid\mathfrak S)}\,\bigr)^2
\end{equation}
is at most a multiple of $1/\log n$, if we average over the record as above (\cref{prop:spectral}). So under the averaged law no value of $h_0$ has a probability larger than a multiple of $1/\sqrt{\log n}$ (\cref{prop:spread}). This is a version of the uncertainty principle. Since $n$ is a small power of $N$, the bound is of order $1/\sqrt{\log N}$.

\paragraph{Back to the interface}
For fixed $\beta$ the height $b(0)$ of the lower cluster is close to $h_0$: the probability that $\abs{h_0-b(0)}>v$ is at most $C_\beta e^{-c_\beta v}+N^{-c}$. We use this for a number $v$ of order $(\log N)^{1/4}$, and then the probability is small enough (\cref{sec:atoms}). Since the distribution function of $b(0)$ is log-concave (\cref{lem:heightlaw}), the estimate for $h_0$ can be transferred to $b(0)$, and we lose only a constant factor (\cref{prop:atoms}).

The local limit in \cref{thm:spins} follows. To describe the spins in $B(m)$ we choose $u$ as a large multiple of $1+m+\log\log N$, and we consider two events. The first one is determined by $Y$: it says that the tip of the cone in \cref{fig:barrier} for $x=0$, at the height $t'_0-\mathsf d_Y(0)$, lies above the height $u$. Here $t'_0$ is a coarse version of the height $t(0)$, and $\mathsf d_Y(0)$ is the smallest integer $d\ge1$ for which the open cone (of a fixed slope) below the point $(0,t'_0-d)$ does not meet $Y$; see \eqref{eq:coarse} and \eqref{eq:barriers}. The second one is determined by $X$: it says that the corresponding tip for $X$, at the height $b'_0+\mathsf d_X(0)$, lies below the height $-u$. The probability that $\abs{b(0)}>4u$ and that both or neither of the two events occur is at most $C_\beta e^{-c_\beta u}+N^{-c}$. By the bound for the single values of $b(0)$ the case $\abs{b(0)}\le4u$ has a probability of at most order $u/\sqrt{\log N}$, and the other errors are smaller. On the first event the conditional law of the spins in $B(m)$, given $Y$, is close to the plus state, and on the second one the conditional law, given $X$, is close to the minus state, in both cases up to an error $C_\beta e^{-c_\beta u}$. So the law of these spins is close to a mixture of the plus state and the minus state, and by reflection and monotonicity the two weights are almost equal. The bound for $Q_N$ follows by a comparison with $\nu_N$.

For \cref{thm:differences} we add the heights $h_i$ outside a square with side length of order $\ell$ around the origin to the record. The argument remains valid, with $\ell$ in place of $n$. So even if these heights are known, no value of $h_0$ has a probability larger than a multiple of $1/\sqrt{\log\ell}$, on average over the record. The height above a point $x$ outside this square can be read off from the record, up to an error that is bounded in probability (\cref{sec:fluctuations}).

\subsection{The upper bound}
\label{sec:ideasupper}

Consider a box that is infinitely wide and has the height $2H$, and let $\hcol_x$ be a function of the spins above $x$ that is close to the height of the interface. (It is not the height of the shell in \cref{sec:ideaspieces}.) The law of $(\hcol_x)$ is stationary and reflection positive with respect to many lines in $\Z^2$, and by \eqref{eq:ideacone} and the bounds for $\ell_u$ the increments between neighbours are bounded in mean square, uniformly in $H$. We show that for every field with these properties $\E(\hcol_x-\hcol_y)^2\le C\log(2+\abs{x-y})$, where $C$ depends only on the bound for these increments (\cref{lem:logfield}). The idea is that by reflection positivity the spectral measure of the field gives a bounded mass to every set $\{k:a/2<\abs k\le a\}$ of small frequencies $k$, as for the Gaussian free
field. An atom at $k=0$ is possible, but it does not contribute to the increments.

This controls the differences but not the height itself. To treat the interface in the cube $\Lambda_N$, which is pinned at the boundary, we compare it with the infinitely wide box. For this we use a folding argument, which goes back to van Beijeren \cite{vanBeijeren}. We fold the configuration along the plane $\{z=\frac12\}$ and consider $\mathsf t_v=\frac12(\sigma_v-\sigma_{v'})$ and $\mathsf s_v=\frac12(\sigma_v+\sigma_{v'})$ for the points $v$ below this plane, where $v'$ is the mirror image of $v$. (Here we ignore that the cube is not exactly symmetric with respect to this plane.) Given which of them vanishes at each $v$, these are two independent Ising models, and the boundary condition for $\mathsf t$ in the cube is plus. Therefore the
mean of $\mathsf t_v$ in the cube is at least as large as in every larger box with a boundary condition of the same kind that is folded along the same plane. In the larger box the interface above the origin may have any height. So we sum over all folding planes with weights that are determined far away and are concentrated near the height of the interface there; see \cref{fig:folding}. Since the difference of two heights at distance $3N$ is in mean square at most of order $\log N$, the first absolute moment of the height in the cube is at most of order $\sqrt{\log N}$ (\cref{sec:foldingweights,sec:deficit}; the bound itself is \eqref{eq:firstmoment}). The bound for the tails follows by log-concavity and by the cone condition.

\paragraph{Structure of the proof}
\Cref{fig:structure} shows how the main results depend on each other. The properties of the near-critical model in the first line are taken from \cite{NearCritical}, and the reconstruction theorem from \cite{PercolationPaper}. All other parts are proved in this paper.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-structure}
\caption{The structure of the proof. An arrow means that results of the first box are used for the second one; only the most important dependencies are shown. The dashed boxes contain results that are quoted from \cite{NearCritical} and \cite{PercolationPaper}.}
\label{fig:structure}
\end{figure}

%% file: sections/03-tools.tex
\section{Notation and tools}
\label{sec:tools}

This section fixes the notation and collects the tools. The first ones are the correlation inequalities for the Ising model and the random-cluster representation. Apart from the inequality of Ding, Song and Sun \cite{DSS} they are standard. The estimates for the model near the critical point follow in \cref{sec:nearcritical}.

\subsection{The Ising model and the random-cluster model}
\label{sec:geometry}

\paragraph{Geometry}
Points of $\Z^3$ are written $v=(x,z)$ with horizontal position $x\in\Z^2$ and height $z\in\Z$,
or simply $x=(x_1,x_2,x_3)$ if the vertical direction plays no special role. The unit vectors
are $e_1,e_2,e_3$. We write $\abs{\cdot}$ for the maximum norm on $\Z^d$ and $\R^d$, and
$\norm{\cdot}_1,\norm{\cdot}_2$ for the other usual norms. Distances $\dist$ and diameters
$\diam$ are taken in the maximum norm. For $v\in\Z^3$ and a real number $r\ge 0$ let
\[
  B(v,r)=\{w\in\Z^3:\abs{w-v}\le r\},\quad
  \partial B(v,r)=\{w\in\Z^3:\abs{w-v}=\floor{r}\},\quad B(r)=B(0,r).
\]
We call $r$ the radius of the box $B(v,r)$. For $r<0$ we put $B(v,r)=\emptyset$. Two vertices of $\Z^d$ are \emph{neighbours} if
their Euclidean distance is one, and \emph{$\star$-neighbours} if they are different and their
maximum-norm distance is one. Unless another graph is mentioned, connectedness of a set of
vertices refers to the nearest-neighbour graph; a set is \emph{$\star$-connected} if it is
connected with respect to $\star$-neighbours. A \emph{coordinate plane} is a set of the form
$\{x\in\Z^3:x_i=a\}$ with $i\in\{1,2,3\}$ and $a\in\Z$.

\paragraph{Graphs}
All finite graphs $D$ come with couplings $J_e\ge 0$ on their edges $e$. We write $V(D)$ and
$E(D)$ for the sets of vertices and edges. Parallel edges are allowed, and an edge with
coupling zero may be added or removed. If $S$ is a set of vertices, $D-S$ is the graph that
remains when the vertices of $S$ and all edges with an endpoint in $S$ are deleted. We use two
further operations. \emph{Identifying} a set $S$ means to replace it by a single vertex; edges
inside $S$ disappear, and edges with the same endpoints are kept as parallel edges.
\emph{Restricting} $D$ to a set $V'$ of vertices means to delete $V(D)\setminus V'$. For
$V\subseteq\Z^3$ the letter $V$ also denotes the graph with vertex set $V$ whose edges are all
pairs of neighbours in $V$, each with coupling $\beta$. In particular $B(v,r)$ denotes a box and
the corresponding graph.

\begin{definition}[Homogeneous boxes]\label{def:homogeneous}
A finite graph $D$ is \emph{homogeneous in the box} $B(v,r)$, where $r\ge 1$ is an integer, if
$B(v,r)\subseteq V(D)$, and if the edges of $D$ that have at least one endpoint in $B(v,r-1)$
are precisely the nearest-neighbour edges of $\Z^3$ with this property, each of them with
coupling $\beta$. For a real number $r\ge1$ the graph is homogeneous in $B(v,r)$ if it is homogeneous in
$B(v,\floor r)$, and for $0\le r<1$ we only require that $v$ is a vertex of $D$.
\end{definition}

So a homogeneous box looks like a box of the lattice. What happens outside is arbitrary: there
may be other vertices, other couplings, or identifications of vertices outside $B(v,r-1)$. We also
use the definition for subgraphs of periodic lattices. If all periods are larger than $2r+1$, we
identify a box of radius $r$ in the periodic lattice with a box in $\Z^3$.

\paragraph{Constants}
The letters $c,C$ denote positive finite constants, small and large respectively, which may
change from line to line. We write $a\asymp b$ if $ca\le b\le Ca$ for such constants. Unless we say otherwise, the
inverse temperature $\beta$ satisfies $\beta_c<\beta\le\beta_0$, and \emph{constants do not depend on $\beta$}. Here $\beta_0$ is a
number larger than the critical value $\beta_c$ which will be decreased finitely many times.
In \cref{sec:rigidproof} all $\beta>0$ are allowed. A constant that is needed
later carries an index. A statement ``for $s$ large'' means for all $s$ larger than such a
constant.

\paragraph{The Ising model}
Let $D$ be a finite graph with couplings $J=(J_e)$, and let $h\in\R^{V(D)}$. The Ising model on
$D$ with external field $h$ is the probability measure on $\{-1,1\}^{V(D)}$ with
\begin{equation}\label{eq:gibbs}
  \pi_{D,h}(\sigma)=\frac1{Z_{D}(h)}\,2^{-\abs{V(D)}}
  \exp\Bigl(\sum_{e=\{x,y\}\in E(D)}J_e\sigma_x\sigma_y+\sum_{x\in V(D)}h_x\sigma_x\Bigr).
\end{equation}
The factor $2^{-\abs{V(D)}}$ means that the partition function $Z_D(h)$ is an expectation with
respect to independent fair signs. We write $\av{\cdot}_{D,h}$ for the expectation and
$\Cov_{D,h}$ for the covariance, and we omit $h$ if it is zero. For a set $A$ of vertices $\sigma_A=\prod_{x\in
A}\sigma_x$ is the product of the spins in $A$, and $\sr A=(\sigma_x)_{x\in A}$ is the restriction of $\sigma$ to $A$. So a conditional probability given $\sr A$ is a conditional probability given all spins in $A$, and not only given their product. In zero field we write
\[
  G_D(x,y)=\av{\sigma_x\sigma_y}_D .
\]

\paragraph{Pins and identified vertices}
For a set $P$ of vertices let
\[
  P^+=\{\sigma_x=1\text{ for all }x\in P\},\qquad P^-=\{\sigma_x=-1\text{ for all }x\in P\}.
\]
Conditioning on $P^+$ is called \emph{pinning} $P$ plus. It is the limit of the models in which
the field on $P$ tends to $+\infty$; so inequalities for all fields also hold for pinned
spins. Likewise, identifying a set $P$ has the same effect on the other spins as conditioning on
the event that $\sigma$ is constant on $P$, and it is the limit of models in which the couplings
between the vertices of $P$ tend to $+\infty$. By the symmetry $\sigma\mapsto-\sigma$, if $D$
has no field and $D'$ arises from $D$ by identifying $P$ to one vertex $p$, then
\begin{equation}\label{eq:pinident}
  G_{D'}(p,x)=\av{\sigma_x\mid P^+}_D ,\qquad x\notin P .
\end{equation}
Finally, given the spins in a set $S$ of vertices, the spins outside $S$ form an Ising model on
$D-S$ whose field at $x$ is $h_x+\sum_{e=\{x,y\},y\in S}J_e\sigma_y$. This is the \emph{Markov
property}.

\paragraph{Inequalities}
We shall use the following inequalities. In \ref{I-GKS} and \ref{I-GHS} all fields are
nonnegative, and some of them may be equal to $+\infty$.
\begin{enumerate}[label=(I\arabic*),ref=(I\arabic*),leftmargin=3.2em]
\item\label{I-GKS} \emph{Griffiths \cite{Griffiths,KellySherman}.} If $h\ge 0$, then
  $\av{\sigma_A}_{D,h}\ge 0$, and $\av{\sigma_A}_{D,h}$ is a nondecreasing function of all
  couplings and fields.
\item\label{I-FKG} \emph{FKG \cite{FKG}.} For every real field, $\pi=\pi_{D,h}$ satisfies the
  lattice condition $\pi(\sigma)\pi(\sigma')\le\pi(\sigma\wedge\sigma')\pi(\sigma\vee\sigma')$,
  and the marginal law on every set of vertices satisfies it, too. So increasing functions are
  positively correlated, and $\pi_{D,h}$ is stochastically increasing in $h$.
\item\label{I-GHS} \emph{Griffiths, Hurst and Sherman \cite{GHS}.} If $h\ge 0$, then
  $\Cov_{D,h}(\sigma_x,\sigma_y)$ is a nonincreasing function of $h$.
\item\label{I-DSS} \emph{Ding, Song and Sun \cite[Corollary~1.3]{DSS}.} We have $\Cov_{D,h}(\sigma_x,\sigma_y)\le G_D(x,y)$ for
  every real field $h$.
\end{enumerate}
By \ref{I-GHS} the function $h\mapsto\av{\sigma_x}_{D,h}$ is concave along every line in $[0,\infty)^{V(D)}$ with a nonnegative direction, and its increments do not increase if a nonnegative field is added. Since the mean vanishes without field, it follows that it is subadditive:
\begin{equation}\label{eq:subadd}
  \av{\sigma_x}_{D,h'+h''}\le\av{\sigma_x}_{D,h'}+\av{\sigma_x}_{D,h''}\qquad(h',h''\ge 0).
\end{equation}
This remains true if some of the fields $h',h''$ are infinite, by monotone limits.

The next lemma concerns the dependence between two events that some spins are plus. For $h\ge 0$ and sets
$U,V$ of vertices put
\begin{equation}\label{eq:interaction}
  I_{D,h}(U,V)=\log\frac{\pi_{D,h}(U^+\cap V^+)}{\pi_{D,h}(U^+)\,\pi_{D,h}(V^+)} .
\end{equation}

\begin{lemma}[Interaction of positive pins {\cite[Lemma~3.2]{NearCritical}}]\label{lem:pins}
Let $h\ge 0$; some of the fields may be infinite. Then
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{pins:mon} $0\le I_{D,h}(U,V)\le I_{D,h}(U',V')$ if $U\subseteq U'$ and $V\subseteq V'$;
\item\label{pins:field} $I_{D,h+h'}(U,V)\le I_{D,h}(U,V)$ for $h'\ge 0$; in particular, $I_{D,h}$ does not increase if
  further vertices are pinned plus;
\item\label{pins:sub} $I_{D,h}(U_1\cup U_2,V)\le I_{D,h}(U_1,V)+I_{D,h}(U_2,V)$.
\end{enumerate}
\end{lemma}

The first statement follows from \ref{I-FKG}. For the second one $I_{D,h}(U,V)$ is written as an integral over covariances in models with larger fields, and \ref{I-GHS} is used. The third one is a consequence of the second one.

For a set $A$ of vertices of $D$ let $D[A]$ be the graph $D$ restricted to $A$.

\begin{lemma}[Partition functions of induced graphs {\cite[Lemma~3.3]{NearCritical}}]\label{lem:inducedZ}
Let $h\ge0$. The function $A\mapsto Z_{D[A]}(h)$ on the sets of vertices satisfies
\[
  Z_{D[A]}(h)\,Z_{D[B]}(h)\le Z_{D[A\cup B]}(h)\,Z_{D[A\cap B]}(h).
\]
\end{lemma}

By \ref{I-GKS} the quotient $Z_{D[A\cup\{v\}]}(h)/Z_{D[A]}(h)$ is a nondecreasing function of $A\not\ni v$, and this implies the lemma.

\paragraph{The random-cluster model}
Let $D$ be a finite graph, and let $p_e=1-e^{-2J_e}$. A configuration $\omega\in\{0,1\}^{E(D)}$
is identified with the set of its \emph{open} edges $\{e:\omega_e=1\}$; the other edges are closed.
Let $\xi$ be a partition of a set of vertices of $D$. The random-cluster model with boundary
condition $\xi$ is
\begin{equation}\label{eq:fk}
  \phi_D^\xi(\omega)\;\propto\;\prod_{e\in E(D)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\;
  2^{k^\xi(\omega)} ,
\end{equation}
where $k^\xi(\omega)$ is the number of connected components of the graph with edge set $\omega$,
including isolated vertices, after the vertices in each class of $\xi$ have been identified. We
say that the vertices in a class of $\xi$ are \emph{wired}. If all classes are singletons, we
write $\phi_D$ or $\phi^{\free}_D$ (free boundary conditions). If $D\subset\Z^3$ is a finite set
of vertices, its \emph{inner boundary} is $\partial D=\{v\in D:v\text{ has a neighbour in
}\Z^3\setminus D\}$, and $\phi_D^{\wired}$ denotes the model in which $\partial D$ is one class (wired
boundary conditions). When we speak of boundary conditions on $D\subset\Z^3$, we mean partitions
of $\partial D$.

A \emph{path} is a sequence of vertices in which successive vertices are joined by an edge of
the graph. An \emph{open path} uses open edges only; a single vertex is an open path of length
zero. We write $U\conn V$ if an open path joins a vertex of $U$ to a vertex of $V$, and
``$U\conn V$ in $W$'' if there is such a path all of whose vertices lie in $W$. It is important
that \emph{wired vertices do not count as joined}: a path cannot jump between two vertices of the
same class of $\xi$. The \emph{cluster} of a vertex is the set of all
vertices that are joined to it by open paths.

We use the following standard facts; see \cite{GrimmettRC}.
\begin{enumerate}[label=(F\arabic*),ref=(F\arabic*),leftmargin=3.2em]
\item\label{F-FKG} Increasing functions of $\omega$ are positively correlated under $\phi_D^\xi$.
\item\label{F-mon} If $\xi'$ is coarser than $\xi$, or if some of the couplings are increased, then
  $\phi_D^\xi$ becomes stochastically larger.
\item\label{F-markov} Given the states of the edges outside a set $E'$ of edges, the edges in
  $E'$ have the law of the random-cluster model on the graph $(V(D),E')$, in which two vertices
  are wired if they are connected by open edges outside $E'$ and by $\xi$. In
  particular, the conditional probability that $e=\{x,y\}$ is open, given all other edges, is
  $p_e$ if $x$ and $y$ are connected in this sense by the other edges, and $p_e/(2-p_e)$ otherwise.
\item\label{F-ES} \emph{Edwards--Sokal coupling \cite{ES}.} Let $\sigma$ have the law $\pi_D$, and given
  $\sigma$ let every edge $e=\{x,y\}$ with $\sigma_x=\sigma_y$ be open with probability $p_e$,
  independently, and let all other edges be closed. Then $\omega$ has the law $\phi_D$.
  Conversely, given $\omega$, the spins are constant on clusters, and the signs of different
  clusters are independent and fair. The same is true for $\phi_D^\xi$ if the classes of $\xi$
  are identified. Hence
  \begin{equation}\label{eq:ES}
    G_D(x,y)=\phi_D(x\conn y),\qquad \av{\sigma_x\mid(\partial D)^+}_D=\phi_D^{\wired}(x\conn\partial D).
  \end{equation}
\end{enumerate}

\paragraph{Cuts}
We often use that the boundary of a connected set with connected complement is connected in a suitable sense. A \emph{cycle} in a graph is a closed walk; we count the number of times that it uses an edge only modulo two, and add cycles modulo two.

\begin{lemma}[Cuts {\cite[Lemma~10.6]{NearCritical}}]\label{lem:cuts}
Let $\mathbb G$ be a connected graph, and let $\mathfrak S$ be a family of cycles such that every cycle in $\mathbb G$ is a finite sum modulo two of members of $\mathfrak S$. Let $\cD$ be a set of vertices such that $\cD$ and its complement are connected and nonempty, and let $\partial\cD$ be the set of edges with exactly one endpoint in $\cD$. Then $\partial\cD$ cannot be divided into two nonempty sets $\partial_1,\partial_2$ such that no member of $\mathfrak S$ uses edges of both sets.
\end{lemma}

Otherwise every cycle would use edges of $\partial_1$ an even number of times. But an edge of $\partial_1$ and an edge of $\partial_2$ can be joined to a cycle with the help of a path in $\cD$ and a path in the complement.

In $\Z^d$ and in boxes of $\Z^d$ we can take for $\mathfrak S$ the unit squares. Then the lemma says that $\partial\cD$ is connected if two edges are called adjacent when they lie in a common unit square. The endpoints in $\cD$ of two adjacent edges of $\partial\cD$ are equal or neighbours in the maximum norm, and the same is true for the endpoints outside $\cD$.

\paragraph{A moment problem}
The following fact will be used to translate reflection positivity into information on Fourier transforms.

\begin{lemma}[{\cite[Lemma~3.12]{NearCritical}}]\label{lem:hankel}
Let $(u_n)_{n\ge 0}$ be a bounded sequence of real numbers such that
$\sum_{i,j}\zeta_i\bar\zeta_ju_{i+j}\ge 0$ and $\sum_{i,j}\zeta_i\bar\zeta_ju_{i+j+1}\ge 0$ for every complex sequence $(\zeta_i)_{i\ge 0}$ with finitely many nonzero terms. Then there is a finite
measure $\nu$ on $[0,1]$ with $u_n=\int\lambda^n\,\nu(d\lambda)$ for all $n\ge 0$.
\end{lemma}

The two conditions are those of the moment problem of Stieltjes. Since the sequence is bounded, the measure is supported in $[0,1]$.

\subsection{The model near the critical point}
\label{sec:nearcritical}

This subsection contains the estimates for the model near the critical point that we take from the companion paper \cite{NearCritical}. The proofs are given there; the numbers in brackets refer to that paper. We quote the results from the body of \cite{NearCritical} and not the theorems in its introduction, because some of these results are more general than the theorems: they also concern graphs that are homogeneous only in a box, periodic lattices, models in which some vertices are wired, and boxes with a thin margin in which a half-space is identified to one vertex. We state the results as far as they are needed, and we explain at the same time in which form they will be used. The first results concern the scales up to a length $R=R(\beta)$, the other ones larger scales. The constants in this subsection do not depend on $\beta$, as long as $\beta_c<\beta\le\beta_0$. Here $\beta_0>\beta_c$ is a fixed number that is smaller than finitely many numbers which occur in \cite{NearCritical}.

\paragraph{The length $R(\beta)$}
For $x\in\Z^3$ let
\begin{equation}\label{eq:GT}
  G(x)=\pip(\sigma_0\sigma_x),\qquad T(x)=G(x)-M^2 ,
\end{equation}
where $\pip$ is the plus state and $M=\pip(\sigma_0)$ the magnetisation, and let $G(x,y)=G(y-x)$. By \ref{I-FKG} we have $T\ge0$. For real $s\ge1$ let
\begin{equation}\label{eq:chia}
  a_s=\floor s^{-3}\sum_{\abs x\le s}G(x),
\end{equation}
and let $a_s=1$ for $0\le s<1$. Up to a constant factor this is the average of the two-point function over the box $B(s)$. For $\beta>\beta_c$ the sum of $T(x)$ over $\Z^3$ is finite \cite{DGR}. So $a_s\ge8M^2$ for all $s\ge1$, and $a_s\to8M^2$ as $s\to\infty$. Let
\begin{equation}\label{eq:R}
  R=R(\beta)=\min\{s\in\N:\ s\ge1,\ a_s\le1000\,M^2\}.
\end{equation}
This length is the basic unit of length in the rest of the paper.

\begin{proposition}[Two-point function {\cite[Proposition~4.1]{NearCritical}}]\label{prop:twopoint}
There is a constant $\eps\in(0,\frac12)$ such that
\begin{equation}\label{eq:apower}
  \frac{a_s}{a_t}\le C\Bigl(\frac ts\Bigr)^{3/2-\eps}\quad(1\le s\le t),\qquad G(x)\asymp a_{\abs x}\quad(x\in\Z^3),\qquad a_R\asymp M^2 .
\end{equation}
Moreover $R(\beta)\to\infty$ as $\beta\downarrow\beta_c$.
\end{proposition}

We shall use the upper bound for the exponent in the following form: for $1\le u\le R$ the sum of $s^2a_s$ over $1\le s\le u$ is at most $Cu^3a_u$.

\paragraph{Local comparison}
The next statement concerns graphs that look like the lattice in a box, whereas outside this box they are arbitrary.

\begin{proposition}[Local comparison {\cite[Proposition~5.2]{NearCritical}}]\label{prop:local}
There are constants $C_*\ge 1$ and $c_*\in(0,1)$ with the following properties. Let $1\le u\le c_*R$, let $D$ be a finite graph without field that is homogeneous in $B(x,C_*u)$, and let $g$ be a vertex of $D$ outside $B(x,C_*u-1)$. Then for all $w,z\in B(x,u)$
\begin{align}
  &G_D(w,z)\asymp a_{\abs{w-z}}, \label{eq:localG}\\
  &G_D(g,w)\le C\,G_D(g,z), \label{eq:harnack}\\
  &\phi_D(g\conn B(x,u))\le C\,\frac{G_D(g,z)}{\sqrt{a_u}} . \label{eq:hitbox}
\end{align}
\end{proposition}

Inequality \eqref{eq:harnack} is a Harnack inequality: seen from $g$, all points of the box are equivalent, up to constants. Inequality \eqref{eq:hitbox} has the following meaning. If the cluster of $g$ meets the box $B(x,u)$, then it contains a given point of this box with a conditional probability of order at least $\sqrt{a_u}$.

\begin{lemma}[Three points {\cite[Lemma~6.5]{NearCritical}}]\label{lem:threepoint}
For every $\varrho\in(0,1]$ there is $C_\varrho$ such that the following holds. Let $D$ be a finite graph without field that is homogeneous in $B(z,\varrho R)$, and let $a,b$ be vertices of $D$ outside $B(z,\varrho R-1)$. Then
\begin{equation}\label{eq:threepoint}
  G_D(a,z)\,G_D(z,b)\le C_\varrho\,M^2\,G_D(a,b).
\end{equation}
\end{lemma}

\paragraph{Separated sets}
The next result is one of the two most important ones for this paper. It says that the spins in two sets are independent up to constant factors, whatever the fields and the other spins are, if the distance of the two sets is at least of order $R$ and the diameter of one of them is at most of order $R$. For positive integers $N_1,N_2,N_3$ let $\Z^3/\!\!\sim$ be the periodic lattice in which $x$ and $x+N_ie_i$ are identified for some of the directions $i$; the number $N_i$ is called the period in this direction.

\begin{proposition}[Comparison at distance of order $R$ {\cite[Corollary~5.4]{NearCritical}}]\label{cor:K1}
Let $A\ge 1$ and $\rho\in(0,1]$. There is $C_{A,\rho}<\infty$ with the following property. Let $D$ be a subgraph of $\Z^3$, or of a periodic lattice whose periods are at least $\rho R$, with couplings in $[0,\beta]$, with an arbitrary real field, and possibly with some of the spins fixed, and let $\pi$ be the corresponding law. Let $P$ and $Q$ be disjoint sets of vertices with $\diam P\le AR$ and $\dist(P,Q)\ge\rho R$. Then
\begin{equation}\label{eq:K1}
  e^{-C_{A,\rho}}\,\pi(\cE)\,\pi(\cF)\le\pi(\cE\cap\cF)\le e^{C_{A,\rho}}\,\pi(\cE)\,\pi(\cF)
\end{equation}
for all events $\cE$ that depend only on the spins in $P$ and all events $\cF$ that depend only on the spins in $Q$.
\end{proposition}

Here $D$ may be infinite; then $\pi$ is a Gibbs measure.

\begin{lemma}[Counting crossings {\cite[Lemma~9.3]{NearCritical}}]\label{lem:countcrossings}
For every $A\ge1$ and $\rho\in(0,1]$ there is $\kappa>0$ such that the following holds. Let $D$ be a finite subgraph of $\Z^3$ with couplings in $[0,\beta]$, and let $P,Q$ be disjoint sets of vertices of $D$ with $\diam P\le As$ and $\dist(P,Q)\ge\rho s$, where $1\le s\le AR$. Let $\xi$ be a partition of a subset of $P\cup Q$. Then
\begin{equation}\label{eq:countcrossings}
  \phi_D^\xi(P\nconn Q)\ge\kappa\qquad\text{and}\qquad\phi_D^\xi\bigl(\text{at least }j\text{ clusters meet }P\text{ and }Q\bigr)\le(1-\kappa)^j .
\end{equation}
\end{lemma}

As always, open paths and clusters use real open edges only: a path cannot jump inside a class of $\xi$. So the first estimate is meaningful also if all vertices of $P\cup Q$ are wired, and by \ref{F-mon} this is the worst case.

\paragraph{Thin graphs}
The second important result says that correlations decay exponentially in a graph that is thin compared with $R$. For disjoint sets $P,Q$ of vertices of a finite graph $D$ without field let $G_D[P,Q]$ be the correlation of the two vertices that arise when $P$ and $Q$ are identified to one vertex each; if one of the sets is empty,
we put $G_D[P,Q]=0$. Equivalently, by the symmetry $\sigma\mapsto-\sigma$,
\begin{equation}\label{eq:twoend}
  \frac14\log\frac{\pi_D(P^+\cap Q^+)\,\pi_D(P^-\cap Q^-)}{\pi_D(P^+\cap Q^-)\,\pi_D(P^-\cap Q^+)}=\arctanh G_D[P,Q].
\end{equation}

\begin{proposition}[Thin graphs {\cite[Proposition~5.5]{NearCritical}}]\label{prop:thin}
For every integer $b\ge 1$ there are constants $c_0,\delta_0\in(0,1)$ and $c,C>0$ with the following property. Let $1\le w\le\delta_0R$. Let $D$ be a finite subgraph of $\Z^3$, or of a periodic lattice with periods at least $4c_0R$, with couplings in $[0,\beta]$ and without field, and suppose that for every vertex $v$ of $D$ the
vertices of $D$ in $B(v,c_0R)$ have distance at most $w$ from the union of $b$ coordinate planes, which may depend on $v$. Then for all disjoint sets $P,Q$ of vertices of $D$
\begin{equation}\label{eq:thin}
  G_D[P,Q]\le C\,n_w(P)\,\exp\Bigl(-c\,\frac{\dist(P,Q)}w\Bigr),
\end{equation}
where $n_w(P)$ is the smallest number of sets of diameter at most $w$ whose union is $P$.
\end{proposition}

\paragraph{Infinite volume}
The other results concern the random-cluster model on larger scales. We begin with the whole lattice, with $p=1-e^{-2\beta}$.

\begin{lemma}[Infinite volume {\cite[Lemma~8.7]{NearCritical}}]\label{lem:fkinfinite}
Let $\beta>\beta_c$.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{fki:limit} The measures $\phi^{\free}_{B(n)}$ and $\phi^{\wired}_{B(n)}$ converge to the same measure $\phi=\phi_\beta$ on the configurations of open edges of $\Z^3$. It is invariant and ergodic under translations. For every box $B$ and every increasing event $\cE$ that depends only on the edges in $B$ we have $\phi_B^{\free}(\cE)\le\phi(\cE)\le\phi^{\wired}_B(\cE)$.
\item\label{fki:unique} Almost surely under $\phi$ there is exactly one infinite cluster, and $\phi(0\conn\infty)=M$.
\item\label{fki:spins} Let $\omega$ have the law $\phi$. Give all vertices of the infinite cluster the spin $+1$, and give the finite clusters independent fair signs. Then the spins have the law $\pip$. Moreover, given the spins, the edges whose endpoints have equal spins are open independently of each other with probability $p$, and all other edges are closed.
\end{enumerate}
\end{lemma}

This lemma relies on the theorem of Raoufi \cite{Raoufi} that every translation-invariant Gibbs state is a mixture of $\pip$ and $\pim$.

\paragraph{Mixing and long paths}
For real $s\ge1$ we write $B(s)$ for $B(\floor s)$. For a set $Q$ of vertices $E(Q)$ is the set of edges with both endpoints in $Q$.

\begin{theorem}[Mixing {\cite[Theorem~10.1]{NearCritical}}]\label{thm:mixing}
Let $L\ge1$, $D=B(6LR)$ and $Q=B(2LR)$. For every nonempty event $\cF$ that depends only on the edges in $E(Q)$ and all partitions $\xi,\xi'$ of $\partial D$
\begin{equation}\label{eq:mixing}
  \Bigl|\log\frac{\phi_D^\xi(\cF)}{\phi_D^{\xi'}(\cF)}\Bigr|\le C\,e^{-cL}.
\end{equation}
The same is true if the radii $6LR$ and $2LR$ are replaced by $b_1LR$ and $b_2LR$ with fixed $b_1>b_2>0$; then $c$ and $C$ depend on $b_1$ and $b_2$.
\end{theorem}

\begin{proposition}[Long paths {\cite[Proposition~10.2]{NearCritical}}]\label{prop:longpaths}
Let $0<a<b\le1$ and $\alpha,\eta\in(0,1)$. There are $c,C>0$ such that for $L\ge1$ and $z\in\Z^3$, with $s=LR$, the following two events have probability at least $1-Ce^{-cL}$ under $\phi^\xi_{B(z,(1+\eta)s)}$ for every partition $\xi$:
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{lp:cross} there is an open path in $B(z,bs)$ from $B(z,as)$ to $\partial B(z,bs)$;
\item\label{lp:unique} any two open paths in $B(z,s)$ with diameter at least $\alpha s$ are joined by an open path in $B(z,(1+\eta)s)$.
\end{enumerate}
\end{proposition}

Both statements concern real open paths; connections through the wiring $\xi$ do not count.

\paragraph{Other graphs}
We also use the two results for the infinite-volume measure $\phi$ and for finite graphs that are homogeneous in the larger one of the two boxes, whatever happens outside. \Cref{def:homogeneous} does not say anything about the edges with both endpoints on the boundary of the homogeneous box. Therefore we use the results with a slightly smaller outer radius: with $5LR$ in place of $6LR$ in \cref{thm:mixing}, with $\frac12(b_1+b_2)LR$ in place of $b_1LR$ for other radii, and with $\frac\eta2$ in place of $\eta$ in \cref{prop:longpaths}. If the new radius is smaller than the old one after rounding, then all edges in the smaller box are nearest-neighbour edges with coupling $\beta$. By \ref{F-markov} the conditional law of these edges, given all other edges, is the random-cluster model on this box with some partition of its boundary. So the results can be applied, and the probabilities of $\cF$ for different graphs, or for different configurations outside the smaller box, are compared by \eqref{eq:mixing}. If the two radii agree after rounding, the box cannot be made smaller in this way, and $LR$ is smaller than a number that depends only on $b_1$ and $b_2$, or on $\eta$. On these small scales \cref{prop:longpaths} is trivial if $C$ is large, and we do not use \eqref{eq:mixing} for different graphs. This is explained in more detail at the beginning of \cite[Section~10]{NearCritical}. In the same way we use the other results about boxes with arbitrary boundary conditions.

\paragraph{Thin margins}
In \cref{thm:mixing} the distance between $Q$ and $\partial D$ is proportional to the size of $Q$. In \cref{part:geometry} we also need boxes that are much larger than their margin. Then the bound for the logarithm in \eqref{eq:mixing} contains an additional factor, which is of the order of the surface area of $D$, measured in units of the square of the margin. The side lengths of a box are the numbers of its points in the three directions.

\begin{proposition}[Thin margins {\cite[Proposition~10.5]{NearCritical}}]\label{prop:thinmargin}
Let $s\ge1$ and $m=\ceil{sR}$. Let $Q\subset\Z^3$ be a box with side lengths $l_1,l_2,l_3$, and let $D$ be the box of all points with distance at most $m$ from $Q$. For every nonempty event $\cF$ that depends only on the edges in $E(Q)$ and all partitions $\xi,\xi'$ of $\partial D$
\begin{equation}\label{eq:thinmargin}
  \Bigl|\log\frac{\phi_D^\xi(\cF)}{\phi_D^{\xi'}(\cF)}\Bigr|\le C\,e^{-cs}\,\sum_{i<j}\Bigl(1+\frac{l_i}m\Bigr)\Bigl(1+\frac{l_j}m\Bigr).
\end{equation}
Let $\cW$ be one of the half-spaces $\{x_3\le h\}$ and $\{x_3\ge h'\}$, or the union of both with $h<h'$, and suppose that each of them meets $Q$. The same bound holds if all vertices in $D\cap\cW$ are identified to one vertex $\mathsf w$, and $\xi,\xi'$ are partitions of $(\partial D\setminus\cW)\cup\{\mathsf w\}$; here $\cF$ depends only on the edges in $E(Q)$ that have at least one endpoint outside $\cW$.
\end{proposition}

If the vertices in $D\cap\cW$ are identified, the edges between them disappear. If these vertices are not identified but only wired, the edges between them are still there, they are independent of all other edges, and each of them is open with probability $p$. So in this case the bound also holds for events $\cF$ that depend on all edges in $E(Q)$: we condition on the edges between vertices of $\cW$.

\paragraph{Exponential decay}
The last results concern the plus phase.

\begin{proposition}[Exponential decay {\cite[Propositions~10.3 and~10.4]{NearCritical}}]\label{prop:expdecay}
The following is true for $\beta_c<\beta\le\beta_0$.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{ed:T} $0\le T(x)\le CM^2e^{-c\abs x/R}$ for $\abs x\ge R$.
\item\label{ed:pins} Let $A_0\ge1$, and let $P,Q\subset\Z^3$ be finite sets with $P\subset B(z,A_0R)$ and $\dist(P,Q)\ge LR$, $L\ge1$. Then
  \begin{equation}\label{eq:pinsdecay}
    0\le\log\frac{\pip(P^+\cap Q^+)}{\pip(P^+)\,\pip(Q^+)}\le C_{A_0}e^{-cL}.
  \end{equation}
  The bound remains true if nonnegative fields are added or if further vertices are pinned plus.
\item\label{ed:avoid} Let $S\subset\Z^3$ be a finite set such that the projection of $S$ to one of the coordinate axes contains $l+1$ successive integers. Then
  \begin{equation}\label{eq:avoidinf}
    \phi(S\nconn\infty)\le e^{-cl/R}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{lemma}[Separated layers {\cite[Lemma~10.18]{NearCritical}}]\label{lem:bands}
For all $K_2\ge1$ and $m_0>0$ there is $c>0$ with the following property. Let $\mathbb V\subset\Z^2$ be a finite square, and consider the Ising model on $\mathbb V\times\Z$, where all spins outside are fixed to be plus. Let $f_1,\dots,f_q$ be random variables such that $f_j$ is a function of the spins in the layers $\mathbb V\times\{z\}$ with $s_j\le z\le s_j'$ and of random variables that are independent of everything else and are used only for $f_j$. Suppose that $s_{j+1}-s_j'\ge2R$, that $\abs{f_j}\le K_2$ and that the mean of $f_j$ is at least $m_0$. Then $f_1+\dots+f_q\le0$ with probability at most $e^{-cq}$.
\end{lemma}

%% file: sections/04-labels.tex
\section{Labels and partition functions}
\label{sec:labels}

We now turn to the Ising model whose boundary condition forces an interface. In the random-cluster representation this means that the lower and the upper half of the boundary must not be joined by an open path. \Cref{part:geometry} describes the geometry of the two clusters $X$ and $Y$ that contain the two halves of the boundary. Its main result, \cref{thm:cone}, says that the highest point of $X$ and the lowest point of $Y$ over squares of side length of order $R$ behave like the two sides of a surface with bounded slope, and that large deviations from this picture are exponentially unlikely, up to additional terms that come from the boundary of the box. There is also an estimate for several distant places, under the conditions that are stated in \cref{thm:cone}\ref{co:list}. The part is organised as follows. In this section we introduce labels, which describe boundary conditions and additional requirements on the clusters, and prove a lattice inequality for the corresponding partition functions. \Cref{sec:tension} contains estimates for the probability that large sets are separated. \Cref{sec:neutral} shows that it is unlikely that a given place belongs to a large cluster that is joined to neither half of the boundary. In \cref{sec:cone} we study what happens if a part of the interface is cut out, and then we combine these results.

\subsection{Labels and the lattice inequality}
\label{sec:hardsoft}

\begin{definition}[Labels]\label{def:labels}
Let $G$ be a finite graph with edge probabilities $p_e=1-e^{-2J_e}\in[0,1)$. A \emph{label} on $G$ is a map
\[
  f:V(G)\to\{\Th,\Ts,\ast,\Bs,\Bh\},\qquad \Th<\Ts<\ast<\Bs<\Bh .
\]
A vertex $v$ \emph{has the label} $\lB$ if $f(v)\in\{\Bs,\Bh\}$, and it has the label $\lT$ if $f(v)\in\{\Ts,\Th\}$. The symbol $\ast$ means ``no label''. The labels $\Bh,\Th$ are called \emph{hard} and the labels $\Bs,\Ts$ \emph{soft}. Labels are ordered pointwise; $f\wedge g$ and $f\vee g$ are the pointwise minimum and maximum. A label $f$ is \emph{compatible} with a configuration $\omega\in\{0,1\}^{E(G)}$ if no open path joins a vertex with label $\lB$ to a vertex with label $\lT$. Let $k_0(\omega,f)$ be the number
of clusters of $\omega$ that contain no hard label, and put
\begin{equation}\label{eq:Zf}
  Z(f)=Z_G(f)=\sum_{\omega}\ \prod_{e\in E(G)}p_e^{\omega_e}(1-p_e)^{1-\omega_e}\;2^{k_0(\omega,f)}\;\ind{f\text{ is compatible with }\omega}.
\end{equation}
The corresponding probability measure on configurations is denoted by $\PP_f$.
\end{definition}

The configuration without open edges is compatible with every label. So $Z(f)>0$. The letters $\lB$ and $\lT$ stand for bottom and top. On the event that $f$ is compatible let $X_f$ and $Y_f$ be the sets of vertices that are joined by open paths to some vertex with label $\lB$ and with label $\lT$, respectively, and let $X^{\mathrm h}_f\subseteq X_f$ and $Y_f^{\mathrm h}\subseteq Y_f$ be the sets of vertices that are joined to a vertex with a hard label. A vertex, or its cluster, is \emph{neutral} for $f$ if it belongs neither to $X_f$ nor to $Y_f$.

\paragraph{The meaning of the two kinds of labels}
Hard labels are boundary conditions. Consider the Ising model on $G$ conditioned on the event that $\sigma_v=1$ if $f(v)=\Bh$ and $\sigma_v=-1$ if $f(v)=\Th$. By \ref{F-ES} its Edwards--Sokal configuration has the law $\PP_{f^{\mathrm h}}$, where $f^{\mathrm h}$ is the label that arises if all soft labels of $f$ are replaced by $\ast$. Given $\omega$, the spins are $1$ on $X_{f^{\mathrm h}}$ and $-1$ on $Y_{f^{\mathrm h}}$, and the neutral clusters have independent fair signs. This explains the factor $2^{k_0}$: a cluster has to pay for a hard
label. Soft labels only ask a question. A cluster that contains soft labels but no hard label keeps its factor $2$, and the soft labels merely exclude some configurations. Therefore
\begin{equation}\label{eq:softcond}
  \PP_f=\PP_{f^{\mathrm h}}(\,\cdot\mid f\text{ is compatible}),\qquad \frac{Z(f)}{Z(f^{\mathrm h})}=\PP_{f^{\mathrm h}}(f\text{ is compatible}).
\end{equation}

\paragraph{The prior}
Let $V_{\mathrm h}$ be the set of all vertices with a hard label, and let $\phi_G^{\mathrm h}$ be the random-cluster model in which the set $V_{\mathrm h}$ is wired. We call it the \emph{prior}. Here the two kinds of hard labels are not distinguished. If $V_{\mathrm h}\ne\emptyset$, the number of components in \eqref{eq:fk} is $k_0(\omega,f)+1$. Hence, with $\cQ_G=\sum_\omega\prod_ep_e^{\omega_e}(1-p_e)^{1-\omega_e}2^{k_0(\omega,f)}$,
\begin{equation}\label{eq:prior}
  Z_G(f)=\cQ_G\;\phi_G^{\mathrm h}(f\text{ is compatible}).
\end{equation}
This is also true if $V_{\mathrm h}=\emptyset$. Compatibility always refers to real open paths, and not to connections through the wiring. Since it is a decreasing event, $\PP_f$ is the prior conditioned on a decreasing event.

\begin{lemma}[Exploring one side]\label{lem:oneside}
Let $A$ be a set of vertices that contains all vertices with label $\lB$ and no vertex with label $\lT$, and suppose that $\PP_f(X_f=A)>0$. Under $\PP_f$ and given $X_f=A$, all edges between $A$ and its complement are closed. The edges in $G-A$ are independent of the edges in $A$, and they have the law of the random-cluster model on $G-A$ in which the vertices with label $\Th$ are wired. In particular $Y_f$ is the set of vertices that are joined in $G-A$ to a vertex with label $\lT$, and no condition is left. The same is true with $\lB$ and
$\lT$ exchanged. Given $X_f=A$ and $Y_f=A'$, the edges in $G-(A\cup A')$ have the law $\phi_{G-(A\cup A')}^{\free}$.
\end{lemma}

\begin{proof}
Whether $X_f=A$ is decided by the edges with at least one endpoint in $A$: the edges that leave $A$ are closed, and every vertex of $A$ is joined inside $A$ to a label $\lB$. If this is the case, then $f$ is compatible, because $A$ contains no label $\lT$, and $k_0(\omega,f)$ is the sum of the numbers of clusters without hard label in $A$ and in $G-A$. So the weight in \eqref{eq:Zf} is a product, and the factor that belongs to $G-A$ is the weight of the random-cluster model in the statement. The last assertion follows by applying this twice.
\end{proof}

\paragraph{The lattice inequality}
We need an inequality between the partition functions of different labels. In \cref{sec:holes} we shall delete a piece of the graph whose position varies with the label. For this purpose we allow some vertices to be absent. On a first reading one can assume that there are no such vertices; then $\widehat Z$ below is a constant multiple of $Z$.

\paragraph{Optional vertices}
Let $V_{\mathrm{opt}}\subseteq V(G)$ be a set of vertices, which we call \emph{optional}. For a label $f$ let $G_f$ be the graph that arises from $G$ if all optional vertices $v$ with $f(v)=\ast$ are deleted. The remaining vertices are \emph{present}. So for an optional vertex the symbol $\ast$ means that it is absent. We say that $f$ is \emph{feasible} if the following holds for every edge $\{v,v'\}$ of $G_f$ for which $v$ is optional: both $v$ and $v'$ have the label $\lB$, or both have the label $\lT$. We write $\PP_f$, $X_f$, $Y_f$ for the objects that belong to the graph $G_f$, and put
\begin{equation}\label{eq:Zhat}
  \widehat Z(f)=2^{-\abs{V(G_f)}}\prod_{e\in E(G_f)}\Bigl(1-\frac{p_e}2\Bigr)^{-1}Z_{G_f}(f)\quad\text{if }f\text{ is feasible},
\end{equation}
and $\widehat Z(f)=0$ otherwise.
The prefactor is the reciprocal of the value that $Z_{G_f}(f)$ would have if $G_f$ were a tree without any labels.

\begin{lemma}[Lattice inequality]\label{lem:lattice}
For all labels $f,g$ on a finite graph
\begin{equation}\label{eq:lattice}
  \widehat Z(f)\,\widehat Z(g)\le\widehat Z(f\wedge g)\,\widehat Z(f\vee g).
\end{equation}
In particular, without optional vertices $Z(f)Z(g)\le Z(f\wedge g)Z(f\vee g)$.
\end{lemma}

For percolation the corresponding inequality is proved in the same way \cite[Lemma~3.2]{PercolationPaper}: one compares the clusters for two ordered labels by means of a Markov chain which resamples $Y_f$ given $X_f$ and $X_f$ given $Y_f$. For the random-cluster model the product measure has to be replaced by the monotonicity \ref{F-mon}. One could also use the correlation inequality of van den Berg, H\"aggstr\"om and Kahn \cite{vdBHK}.

\begin{proof}
We may assume that $f$ and $g$ are feasible.

\step{Monotonicity} Let $f\le g$ be feasible. We claim that there are random configurations $\omega_f$ and $\omega_g$ with the laws $\PP_f$ and $\PP_g$ on a common probability space such that
\begin{equation}\label{eq:couplingXY}
\begin{gathered}
  Y_f\supseteq Y_g,\text{ and every edge of }G_f-Y_f\text{ that is open in }\omega_f\\
  \text{is an edge of }G_g-Y_g\text{ and open in }\omega_g .
\end{gathered}
\end{equation}
It follows that $X_f\subseteq X_g$ and $X_f^{\mathrm h}\subseteq X_g^{\mathrm h}$, because every vertex with a label $\lB$, hard or soft, in $f$ has the same or a larger symbol in $g$. By symmetry there is also a coupling for which $X_f\subseteq X_g$ and the open edges of $G_g-X_g$ are contained in those of $G_f-X_f$. Then $Y_f^{\mathrm h}\supseteq Y_g^{\mathrm h}$.

To prove the claim, consider the following Markov chain for the label $f$. Start with the set $X^0$ of all vertices with label $\lB$. Given $X^{n-1}$, sample the edges of $G_f-X^{n-1}$ from the random-cluster model in which the vertices with label $\Th$ are wired, and let $Y^n$ be the set of vertices that are joined in $G_f-X^{n-1}$ to a label $\lT$. Given $Y^n$, sample the edges of $G_f-Y^n$ from the random-cluster model in which the vertices with label $\Bh$ are wired, and let $X^n$ be the set of vertices that are joined in $G_f-Y^n$ to a label $\lB$. By
\cref{lem:oneside} the joint law of $(X_f,Y_f)$ under $\PP_f$ is invariant. In every round there is a probability bounded from below that all sampled edges are closed, and then the past is forgotten. So $(X^n,Y^n)$ converges in law to $(X_f,Y_f)$, and the edges sampled in $G_f-Y^n$ converge in law to the restriction of $\PP_f$ to the edges outside $Y_f$.

Run the chains for $f$ and $g$ together and write $X^n_f,X^n_g$ etc. At the beginning $X^0_f\subseteq X^0_g$. Suppose that $X_f^{n-1}\subseteq X_g^{n-1}$. Let $v$ be a vertex of $G_g-X_g^{n-1}$. It does not have the label $\lB$ in $g$. If $v$ is optional, then $g(v)\ne\ast$, so $v$ has the label $\lT$ in $g$ and hence also in $f$, and $v$ is present in $f$. So $G_g-X_g^{n-1}$ is an induced subgraph of $G_f-X_f^{n-1}$. Moreover $g(v)=\Th$ implies $f(v)=\Th$. By \ref{F-mon} we can sample the edges for the two chains such that the open edges of
$G_g-X_g^{n-1}$ are also open in $G_f-X_f^{n-1}$. Then $Y_g^n\subseteq Y_f^n$. In the same way $G_f-Y_f^n$ is an induced subgraph of $G_g-Y_g^n$, the edges can be sampled such that the open edges of the first graph are open in the second one, and $X_f^n\subseteq X_g^n$. So the inclusions are preserved for ever. Since the state space is finite, we obtain \eqref{eq:couplingXY} along a subsequence $n\to\infty$.

\step{Raising one symbol} Let $v$ be a vertex. Let $f$ and $f^+$ be feasible labels that agree except at $v$, and let $f^+(v)$ be the symbol that follows $f(v)$ in the order $\Th,\Ts,\ast,\Bs,\Bh$. Let $\varrho_v(f)=\widehat Z(f^+)/\widehat Z(f)$. We claim: if $g\ge f$ agrees with $f$ at $v$, and $g$ and $g^+$ are feasible as well, then
\begin{equation}\label{eq:raise}
  \varrho_v(f)\le\varrho_v(g).
\end{equation}
First suppose that $f(v)=\ast$ and that $v$ is not optional. Then $f^+(v)=\Bs$, the number $k_0$ does not change, and $f^+$ is compatible if and only if $f$ is compatible and $v\notin Y_f$. So $\varrho_v(f)=\PP_f(v\notin Y_f)$, and \eqref{eq:raise} follows from Step~1. If $f(v)=\Bs$ and $f^+(v)=\Bh$, then compatibility does not change, whereas $k_0$ decreases by one unless the cluster of $v$ contains another hard label. Hence $\varrho_v(f)=\E_f\,2^{-\ind{v\notin X_f^{\mathrm h}}}$, and again Step~1 can be applied.

Now let $f(v)=\ast$ and let $v$ be optional. Then $v$ is absent in $f$ and present in $f^+$ with the label $\Bs$. Let $E_v(f)$ be the set of edges between $v$ and the vertices that are present in $f$. Since $f^+$ is feasible, the other endpoints of these edges have the label $\lB$. So the new edges do not destroy compatibility. For $J\subseteq E_v(f)$ let $n_f(J)$ be the number of clusters of $\omega_f$ that contain an endpoint of an edge in $J$, where all clusters with a label $\Bh$ together are counted as one. If precisely the edges in $J$ are opened, $k_0$ changes by
$1-n_f(J)$; this is true whether or not a cluster with a hard label is involved. Hence
\begin{equation}\label{eq:newvertex}
  \varrho_v(f)=\E_f\Bigl[\ \prod_{e\in E_v(f)}\Bigl(1-\frac{p_e}2\Bigr)^{-1}\sum_{J\subseteq E_v(f)}\ \prod_{e\in J}p_e\prod_{e\in E_v(f)\setminus J}(1-p_e)\;2^{-n_f(J)}\Bigr].
\end{equation}
Let $g\ge f$ be as above, and use the coupling \eqref{eq:couplingXY}. A neighbour of $v$ that is present in $f$ has the label $\lB$ in $f$ and therefore also in $g$. So $E_v(f)\subseteq E_v(g)$. Connections between vertices with label $\lB$ in $\omega_f$ also exist in $\omega_g$, and the same is true for connections with $\Bh$. So for $J\subseteq E_v(f)$ and $J'\subseteq E_v(g)\setminus E_v(f)$ we have $n_g(J\cup J')\le n_f(J)+\abs{J'}$. Since
\[
  \sum_{J'}\prod_{e\in J'}\frac{p_e}2\prod_{e\notin J'}(1-p_e)=\prod_{e\in E_v(g)\setminus E_v(f)}\Bigl(1-\frac{p_e}2\Bigr),
\]
the expression in the brackets in \eqref{eq:newvertex} for $g$ is at least as large as the one for $f$. This proves \eqref{eq:raise}.

The remaining cases are $f(v)\in\{\Th,\Ts\}$. They are symmetric: $1/\varrho_v(f)$ is the factor that belongs to lowering the symbol from $f^+(v)$ to $f(v)$. So it is given by the same formulas with $\lB$ and $\lT$ exchanged and with $f^+$ in place of $f$; for example $1/\varrho_v(f)=\PP_{f^+}(v\notin X_{f^+})$ if $f(v)=\Ts$ and $v$ is not optional. By Step~1, in the second version, these factors do not increase if $f^+$ is replaced by $g^+$.

\step{Conclusion} Let $U=\{v:f(v)>g(v)\}$. We obtain $f$ from $f\wedge g$, and $f\vee g$ from $g$, by raising the symbols at the vertices of $U$ from $g(v)$ to $f(v)$. We do this by steps to the next symbol, in the same order in both cases, as follows.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item First we raise the symbols at all optional vertices $v\in U$ with $g(v)<\ast$ to $\min(f(v),\ast)$.
\item Then we raise the symbols at all vertices of $U$ that are not optional to $f(v)$.
\item Finally we raise the symbols at the remaining optional vertices of $U$ to $f(v)$.
\end{enumerate}
At every stage the first label is at most as large as the second one, and they agree on $U$. We verify below that all labels that occur are feasible. By \eqref{eq:raise} every factor in the first procedure is at most the corresponding factor in the second one. Multiplication gives $\widehat Z(f)/\widehat Z(f\wedge g)\le\widehat Z(f\vee g)/\widehat Z(g)$, and this is \eqref{eq:lattice}.

\step{Feasibility} Let $v$ be an optional vertex that is present in $f\wedge g$, and let $v'$ be a neighbour that is present in $f\wedge g$. If $v$ has the label $\lT$ in $f\wedge g$, it has the label $\lT$ in $f$, say. Since $f$ is feasible, $v'$ has the label $\lT$ in $f$, or it is optional and absent in $f$. So $(f\wedge g)(v')\le f(v')\le\ast$, and since $v'$ is present, it has the label $\lT$. If $v$ has the label $\lB$ in $f\wedge g$, it has the label $\lB$ in $f$ and in $g$. Then $v'$ has the label $\lB$ in both of them, or it is optional and has a symbol in
$\{\ast,\Bs,\Bh\}$ in both of them; so it has the label $\lB$ in $f\wedge g$. Hence $f\wedge g$ is feasible, and by symmetry $f\vee g$ is feasible.

In stage (1) an optional vertex keeps the label $\lT$ or becomes absent. This does not destroy feasibility. In stage (2) let $v\in U$ not be optional, and let $v'$ be an optional neighbour that is present at this moment, with label $\lB$ or $\lT$. We have to show that $v$ has this label during the whole stage, that is, that both $g(v)$ and $f(v)$ have it. If $v'\in U$ and the current symbol of $v'$ is a label $\lT$, then it is $f(v')$; here $v'$ has the label $\lT$ in $f$ and, since $g(v')<f(v')$, also in $g$. If $v'\in U$ and the current symbol is a label $\lB$,
then it is $g(v')$, and $v'$ has the label $\lB$ in $g$ and in $f$. If $v'\notin U$, then $f(v')\le g(v')$, and the current symbol is $f(v')$ in the first procedure and $g(v')$ in the second one. If $f(v')$ is a label $\lB$, then $g(v')$ is one, too. If $g(v')$ is a label $\lT$, then $f(v')$ is one, too. In the remaining case the current symbol of $v'$ is a label $\lT$ in the first procedure, so $f(v)$ is a label $\lT$ by the feasibility of $f$, and $g(v)<f(v)$ as well; or it is a label $\lB$ in the second procedure, so $g(v)$ is a label $\lB$, and
$f(v)>g(v)$ as well. In the other cases the feasibility of $f$ and $g$ gives the claim.

In stage (3) let $v\in U$ be an optional vertex that gets the label $\lB$. Then $f(v)$ is a label $\lB$. All present neighbours of $v$ must have the label $\lB$. If $v'$ is not optional, then $f(v')$ is a label $\lB$, and the current symbol of $v'$ is at least $f(v')$. If $v'$ is optional, then $f(v')\ge\ast$ by the feasibility of $f$. So the current symbol of $v'$ is at least $\ast$ after stage (1), also if $v'\notin U$, and $v'$ is absent or has the label $\lB$.
\end{proof}

\paragraph{Overlays, sorting and log-supermodular weights}
We shall often put several labels on the same graph. Then it matters that they are compared one by one.

\begin{definition}[Overlay]\label{def:overlay}
Let $\alpha$ be a label with values in $\{\Th,\ast,\Bh\}$, and let $f_1,\dots,f_n$ be labels with values in $\{\Ts,\ast,\Bs\}$. They are \emph{consistent} if no vertex has the label $\lB$ in one of them and the label $\lT$ in another one. In this case the \emph{overlay} $\alpha\sqcup f_1\sqcup\dots\sqcup f_n$ has at $v$ the symbol $\alpha(v)$ if $\alpha(v)\ne\ast$, otherwise the common value of those $f_i(v)$ that are different from $\ast$, and $\ast$ if there are none. If the labels are not consistent, we put
$\widehat Z(\alpha\sqcup f_1\sqcup\dots\sqcup f_n)=Z(\alpha\sqcup f_1\sqcup\dots\sqcup f_n)=0$.
\end{definition}

If there are optional vertices, we always assume that the first soft label $f_1$ decides which of them are present. More precisely, we call $(\alpha,f_1,\dots,f_n)$ \emph{regular} if the following holds for every optional vertex $v$:
\begin{equation}\label{eq:regularlabels}
  \begin{gathered}
  \text{if }f_1(v)=\ast,\text{ then }\alpha(v)=\ast\text{ and }f_i(v)=\ast\text{ for all }i;\\
  \text{if }f_1(v)\ne\ast,\text{ then }f_1(v')=f_1(v)\text{ for every neighbour }v'\text{ of }v\text{ that is not optional}.
  \end{gathered}
\end{equation}
Without optional vertices this is no condition.

\begin{lemma}[Lattice inequality for overlays]\label{lem:overlay}
Let $(\alpha,f_1,\dots,f_n)$ and $(\alpha',f'_1,\dots,f'_n)$ be regular. Then
\begin{equation}\label{eq:overlay}
  \widehat Z\bigl(\alpha\sqcup f_1\sqcup\dots\sqcup f_n\bigr)\widehat Z\bigl(\alpha'\sqcup f_1'\sqcup\dots\sqcup f_n'\bigr)
  \le\widehat Z\bigl((\alpha\wedge\alpha')\sqcup\textstyle\bigsqcup_i(f_i\wedge f_i')\bigr)\,\widehat Z\bigl((\alpha\vee\alpha')\sqcup\bigsqcup_i(f_i\vee f_i')\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We may assume that both families are consistent and that their overlays $f$ and $f'$ are feasible. Consider the minima $\alpha\wedge\alpha'$, $f_i\wedge f_i'$ at a vertex $v$. At least one of them is a label $\lT$ if and only if $f(v)$ or $f'(v)$ is a label $\lT$, and at least one of them is $\Th$ if and only if $(f\wedge f')(v)=\Th$. If one of them, say $f_i\wedge f_i'$, is a label $\lB$, then $f_i(v)=f_i'(v)=\Bs$, so $f(v)$ and $f'(v)$ are labels $\lB$. Hence the minima are consistent. Their overlay $g$ agrees with $f\wedge f'$ where the latter is a label $\lT$ or $\ast$. If
$(f\wedge f')(v)=\Bh$, then $\alpha(v)=\alpha'(v)=\Bh$, and $g(v)=\Bh$. If $(f\wedge f')(v)=\Bs$, then $g(v)=\Bs$ if there is an index $i$ with $f_i(v)=f_i'(v)=\Bs$, and $g(v)=\ast$ if there is no such index. So $g$ and $f\wedge f'$ have the same hard labels, and $g$ may have fewer soft labels $\lB$.

Let $v$ be optional. If $(f\wedge f')(v)$ is a label $\lB$, then $f_1(v)\ne\ast$ and $f_1'(v)\ne\ast$ by \eqref{eq:regularlabels}, so $f_1(v)=f_1'(v)=\Bs$ by consistency, and $g(v)$ is a label $\lB$. So $f\wedge f'$ and $g$ have the same present vertices, and an optional vertex has the label $\lB$ in $g$ if and only if it has this label in $f\wedge f'$. In this case every neighbour $v'$ of $v$ that is not optional satisfies $f_1(v')=f_1'(v')=\Bs$ and has the label $\lB$ in $g$. Therefore $g$ is feasible, because $f\wedge f'$ is. Every configuration that is compatible with
$f\wedge f'$ is compatible with $g$, and $k_0(\omega,g)=k_0(\omega,f\wedge f')$. Hence $\widehat Z(f\wedge f')\le\widehat Z(g)$. In the same way $\widehat Z(f\vee f')$ is at most the second factor on the right side of \eqref{eq:overlay}, and the claim follows from \cref{lem:lattice}.
\end{proof}

\paragraph{Sorting}
Suppose that we are given $m$ regular families $(\alpha^s,f_1^s,\dots,f_n^s)$, $1\le s\le m$, such that all families that arise from them by repeated minima and maxima are regular again. For every vertex $v$ and every $i$ sort the symbols $f_i^1(v),\dots,f_i^m(v)$ in increasing order, and let $f_i^{(s)}(v)$ be the symbol of rank $s$; define $\alpha^{(s)}$ in the same way. Sorting can be carried out by finitely many steps in which two entries are replaced by their minimum and their maximum, and the same sequence of steps can be used for all $v$ and $i$. So \eqref{eq:overlay} gives
\begin{equation}\label{eq:sorting}
  \prod_{s=1}^m\widehat Z\bigl(\alpha^s\sqcup f_1^s\sqcup\dots\sqcup f_n^s\bigr)\le\prod_{s=1}^m\widehat Z\bigl(\alpha^{(s)}\sqcup f_1^{(s)}\sqcup\dots\sqcup f_n^{(s)}\bigr).
\end{equation}

\paragraph{Log-supermodular weights}
A function $\Phi\ge0$ on $\Z^m$ is \emph{log-supermodular} if $\Phi(g)\Phi(g')\le\Phi(g\wedge g')\Phi(g\vee g')$ for all $g,g'$, where the minimum and the maximum are taken in every coordinate. We use three standard facts about such functions; all sums below have finitely many nonzero terms.
\begin{enumerate}[label=\textup{(L\arabic*)},ref=(L\arabic*),leftmargin=3.2em]
\item\label{L-four} If four functions $\Phi_1,\dots,\Phi_4\ge0$ satisfy $\Phi_1(g)\Phi_2(g')\le\Phi_3(g\wedge g')\Phi_4(g\vee g')$ for all $g,g'$, the same inequality holds for the functions that arise by summation over one or several coordinates. This is the four functions theorem of Ahlswede and Daykin \cite{AhlswedeDaykin}. In particular, marginals of log-supermodular functions are log-supermodular.
\item\label{L-fkg} If $\Phi$ is log-supermodular and normalised to a probability distribution, then increasing functions are positively correlated \cite{FKG}.
\item\label{L-holley} If $\Phi_1$ and $\Phi_2$ are normalised and $\Phi_1(g)\Phi_2(g')\le\Phi_1(g\wedge g')\Phi_2(g\vee g')$ for all $g,g'$, then $\Phi_1$ is stochastically smaller than $\Phi_2$ \cite{Holley}.
\end{enumerate}
The functions $g\mapsto e^{-\kappa\abs{g_i-g_k}}$ with $\kappa\ge0$ are log-supermodular, because $\abs{a\wedge a'-b\wedge b'}+\abs{a\vee a'-b\vee b'}\le\abs{a-b}+\abs{a'-b'}$. So are the indicator functions of the sets $\{g:g_i-g_k\ge a\}$, since these sets are closed under minima and maxima. Products of log-supermodular functions are log-supermodular.

\subsection{The box and labels on columns}
\label{sec:box}

\paragraph{The physical label}
Let $P\ge H\ge2$ be integers, and let $L\in\{-H,1-H\}$. We consider the box $Q_P\times[L,H]$ with $Q_P=[-P,P]^2\cap\Z^2$. The cube of the main theorems is the case $P=H=N$ and $L=-N$; the other boxes are needed in the proof of the upper bound in \cref{sec:upper}. Let $\partial Q_P=\{x\in Q_P:\abs x=P\}$. It is convenient to replace the box by the \emph{extended box} $Q_P\times\Z$ with its nearest-neighbour edges, each of them with coupling $\beta$, and to describe the boundary condition by the \emph{physical label}
\begin{equation}\label{eq:physical}
  \alpha(x,z)=\begin{cases}
  \Bh&\text{if }z\le L,\text{ or }x\in\partial Q_P\text{ and }z\le0,\\
  \Th&\text{if }z\ge H,\text{ or }x\in\partial Q_P\text{ and }z\ge1,\\
  \ast&\text{otherwise}.
  \end{cases}
\end{equation}
The sets $\{z\le L\}$ and $\{z\ge H\}$ are called the lower and the upper \emph{cap}, and the columns over $\partial Q_P$ the \emph{lateral columns}.

An edge whose endpoints carry the same hard label has no influence on compatibility and on $k_0$. In \eqref{eq:Zf} the sum over its two states gives the factor one. So we may add and remove such edges, and vertices with a hard label all of whose neighbours have the same hard label. In particular \cref{def:labels} makes sense for the extended box, which reduces to a finite graph in this way. The same is true if soft labels are added which are consistent with $\alpha$.

Only the normalising factor in \eqref{eq:Zhat} has no meaning for an infinite graph, since it contains the numbers of vertices and edges. But in every inequality below only finitely many labels occur, including shifts of $\alpha$ and positions of the holes that are introduced below. For these labels we choose a common number $J_0$ such that all vertices with $\abs z\ge J_0$ are present in all of them and carry the hard label $\Bh$ if $z\le-J_0$ and $\Th$ if $z\ge J_0$, and we replace the extended box by its finite part
$\{\abs z\le J_0+1\}$. With this graph $\widehat Z$ is defined, and all facts of \cref{sec:hardsoft} can be used. A different choice of $J_0$ multiplies all values of $\widehat Z$ by the same factor. So it has no influence on inequalities like \eqref{eq:overlay} and \eqref{eq:sorting}, in which both sides have the same number of factors.

\begin{lemma}[Extension]\label{lem:extension}
Let $\sigma$ be the Ising model at inverse temperature $\beta$ in the box $\Lambda=Q_P\times[L,H]$, conditioned on $\sigma_{(x,z)}=1$ for all $(x,z)\in\partial\Lambda$ with $z\le0$ and $\sigma_{(x,z)}=-1$ for all $(x,z)\in\partial\Lambda$ with $z\ge1$. Let $\omega$ be its Edwards--Sokal configuration. The law of $\omega$, restricted to the edges with at least one endpoint outside $\partial\Lambda$, is the restriction of $\PP_\alpha$. Under this identification $X_\alpha\cap\Lambda$ and $Y_\alpha\cap\Lambda$ are the sets of vertices of $\Lambda$ that
are joined in $\Lambda$ to a vertex of $\partial\Lambda$ with spin $1$ and $-1$, respectively.
\end{lemma}

\begin{proof}
On $\Lambda$ the label $\alpha$ is $\Bh$ on the vertices of $\partial\Lambda$ with $z\le0$, $\Th$ on those with $z\ge1$, and $\ast$ elsewhere. So the first claim follows from the explanation after \cref{def:labels} and from the remark above on edges whose endpoints carry the same hard label. Every edge of $Q_P\times\Z$ that is not an edge of $\Lambda$ joins two vertices with the same hard label, and the graph outside $\Lambda$ is attached to $\Lambda$ only at the caps. So a shortest open path from a vertex of $\Lambda$ to the set of vertices with a given label stays in $\Lambda$.
\end{proof}

From now on we write $\mu=\PP_\alpha$, $X=X_\alpha$ and $Y=Y_\alpha$. Let
\begin{equation}\label{eq:heights}
  b(x)=\max\{z:(x,z)\in X\},\qquad t(x)=\min\{z:(x,z)\in Y\}\qquad(x\in Q_P).
\end{equation}
We have $L\le b(x)\le H-1$ and $L+1\le t(x)\le H$.

\paragraph{Shifts and the reflection}
For $s\in\Z$ let $\alpha^{[s]}(x,z)=\alpha(x,z-s)$ be the physical label shifted upwards by $s$. Since $\alpha(x,z)$ is nonincreasing in $z$, it is nondecreasing in $s$. Let $\alpha'$ be the image of $\alpha$ under the reflection $z\mapsto1-z$ together with the exchange of $\lB$ and $\lT$. This reflection preserves the label on the lateral columns. If $L=1-H$, then $\alpha'=\alpha$. If $L=-H$, then $\alpha'$ arises from $\alpha$ by raising both caps by one. In both cases
\begin{equation}\label{eq:reflected}
  \alpha\le\alpha'\le\alpha^{[1]} .
\end{equation}

\begin{lemma}[Distribution of the heights]\label{lem:heightlaw}
Let $S\subseteq Q_P$ be nonempty, and for $h\in\Z^S$ let $F(h)=\mu(b(x)\le h_x\text{ for all }x\in S)$. Then
\begin{equation}\label{eq:Flattice}
  F(h)F(h')\le F(h\wedge h')F(h\vee h'),\qquad F(h-1)F(h+1)\le F(h)^2,
\end{equation}
where $h\pm1$ means that every coordinate is changed by one. So $j\mapsto\mu(\max_Sb\le j)$ is log-concave, and by reflection $j\mapsto\mu(\min_St\ge j)$ is log-concave as well. Moreover, for $j\in\Z$
\begin{equation}\label{eq:btorder}
  \mu\bigl(\max_Sb\le j\bigr)\ge\mu\bigl(1-\min_St\le j\bigr)\ge\mu\bigl(\max_Sb+1\le j\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Let $\theta_h$ be the label which is $\Ts$ at all $(x,z)$ with $x\in S$ and $z>h_x$, and $\ast$ elsewhere. We have $b(x)\le h_x$ for all $x\in S$ if and only if no vertex with this label belongs to $X$, that is, if $\alpha\sqcup\theta_h$ is compatible. So $F(h)=Z(\alpha\sqcup\theta_h)/Z(\alpha)$. The label $\theta_h$ is nondecreasing in $h$, and $\theta_h\wedge\theta_{h'}=\theta_{h\wedge h'}$. Now \eqref{eq:overlay} for $(\alpha,\theta_h)$ and $(\alpha,\theta_{h'})$ gives the first inequality. For the second one we apply \eqref{eq:overlay} to $(\alpha,\theta_{h+1})$ and $(\alpha^{[1]},\theta_h)$:
\[
  Z(\alpha\sqcup\theta_{h+1})\,Z(\alpha^{[1]}\sqcup\theta_h)\le Z(\alpha\sqcup\theta_h)\,Z(\alpha^{[1]}\sqcup\theta_{h+1}).
\]
By a shift $Z(\alpha^{[1]}\sqcup\theta_h)=Z(\alpha\sqcup\theta_{h-1})$ and $Z(\alpha^{[1]}\sqcup\theta_{h+1})=Z(\alpha\sqcup\theta_h)$.

Let $h_x=j$ for all $x\in S$. The reflection shows that $\mu(1-\min_St\le j)=Z(\alpha'\sqcup\theta_j)/Z(\alpha')$. If $g\le g'$ are hard labels, then \eqref{eq:overlay} for $(g,\ast)$ and $(g',\theta_j)$ gives $Z(g)Z(g'\sqcup\theta_j)\le Z(g\sqcup\theta_j)Z(g')$. So $Z(g\sqcup\theta_j)/Z(g)$ is a nonincreasing function of $g$, and \eqref{eq:btorder} follows from \eqref{eq:reflected}.
\end{proof}

\paragraph{Labels on columns}
We now consider labels that are the same on all columns over a set of horizontal positions. Let $W$ be a positive even integer. We divide the heights into the \emph{blocks}
\begin{equation}\label{eq:blocksI}
  I_j=\{z\in\Z:jW-W/2<z\le jW+W/2\},\qquad j\in\Z.
\end{equation}
Let $S\subseteq Q_P$. A \emph{block label} on $S$ is a map $F:\Z\to\{\Ts,\ast,\Bs\}$ with $F(j)=\Bs$ for all sufficiently small $j$ and $F(j)=\Ts$ for all sufficiently large $j$. We identify it with the label on $Q_P\times\Z$ that has the symbol $F(j)$ at all vertices of $S\times I_j$ and $\ast$ outside $S\times\Z$. Let
\begin{equation}\label{eq:gl}
  g(F)=\#\{j:F(j)=\ast\},\qquad l(F)=\sum_{j\in\Z}\bigl(\ind{F(j)=\Bs}-\ind{j\le0}\bigr),
\end{equation}
and let $F^\uparrow$ be the block label with $F^\uparrow(j)=\Bs$ for $j\le l(F)$, $F^\uparrow(j)=\ast$ for $l(F)<j\le l(F)+g(F)$, and $F^\uparrow(j)=\Ts$ for $j>l(F)+g(F)$. In words, $F^\uparrow$ has the same number of symbols of each kind as $F$, but sorted from bottom to top in the order $\Bs,\ast,\Ts$.

\paragraph{Holes}
We shall remove finite pieces of the extended box. Let $U_1,\dots,U_n\subset Q_P\setminus\partial Q_P$ be finite nonempty sets, let $\partial^+U_i$ be the set of all $x\in Q_P\setminus U_i$ with a neighbour in $U_i$, and let $U_i^*\supseteq U_i\cup\partial^+U_i$ be pairwise disjoint sets that do not meet $\partial Q_P$. Let $\ell_1,\dots,\ell_n\ge1$ and $\ell_1^*,\dots,\ell_n^*\ge0$ be integers. We call $\ell_i$ the \emph{half-length} of the hole with index $i$. For $c\in\Z^n$ we delete the vertices in
\begin{equation}\label{eq:hole}
  D_i(c_i)=U_i\times\{z\in\Z:c_i-\ell_i<z\le c_i+\ell_i\},\qquad 1\le i\le n.
\end{equation}
The remaining graph is denoted by $G(c)$. The vector $c$ of the \emph{centres} is \emph{admissible} if the holes lie between the caps, with a margin given by the numbers $\ell_i^*$, that is, if
\begin{equation}\label{eq:admissible}
  L+\ell_i+\ell_i^*\le c_i\le H-1-\ell_i-\ell_i^*\qquad(1\le i\le n).
\end{equation}
The \emph{hole label} $\kappa_c$ is defined on the columns over $U_i^*$, $1\le i\le n$, by
\begin{equation}\label{eq:holelabel}
  \kappa_c(x,z)=\begin{cases}\Bs&\text{if }z\le c_i-\ell_i,\\ \ast&\text{if }c_i-\ell_i<z\le c_i+\ell_i,\\ \Ts&\text{if }z>c_i+\ell_i,\end{cases}
\end{equation}
and $\kappa_c=\ast$ on all other columns. See \cref{fig:hole}. So the columns over the hole carry the label $\lB$ below and the label $\lT$ above the hole, and the other columns over $U_i^*$ carry a copy of these labels. We take $V_{\mathrm{opt}}=\bigcup_iU_i\times\Z$ as the set of optional vertices. If $c$ is admissible, and if $f_2,\dots,f_{n'}$ are soft labels that vanish on $V_{\mathrm{opt}}$, then the family $(\alpha,\kappa_c,f_2,\dots,f_{n'})$ is regular in the sense of \eqref{eq:regularlabels}. Its overlay is feasible if it is consistent, and the present
vertices form the graph $G(c)$. The numbers of vertices and edges that are deleted do not depend on $c$. So
\begin{equation}\label{eq:ZhatZ}
  \widehat Z\bigl(\alpha\sqcup\kappa_c\sqcup f_2\sqcup\dots\bigr)=\mathrm{const}\cdot Z_{G(c)}\bigl(\alpha\sqcup\kappa_c\sqcup f_2\sqcup\dots\bigr)
\end{equation}
with a constant that does not depend on the vector $c$ and on the labels, but only on the sets $U_i$, the half-lengths $\ell_i$ and the truncation at $J_0$ that was described above. This constant cancels in all inequalities. If there is no hole, all statements below remain true with $\kappa_c\equiv\ast$ and $G(c)=Q_P\times\Z$. Then $Q_P\times\Z$ can also be replaced by $Q\times\Z$ with a subset $Q\subseteq Q_P$, since only the invariance under vertical shifts and under the reflection $z\mapsto1-z$ is used.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-hole}
\caption{A hole. (a) The set $U$ of columns over which vertices are removed, and the set $U^*$, which contains $U$ and the adjacent columns. (b) A vertical section along the dashed line. The vertices in the inner rectangle, over $U$, are deleted. The columns over $U^*$ carry the soft label $\lB$ below and $\lT$ above the hole. The two caps carry the hard physical labels. The height $c$ of the centre is variable, and the half-length $\ell$ is fixed.}
\label{fig:hole}
\end{figure}

\begin{lemma}[Sorting columns]\label{lem:sortcolumns}
Let $c$ be admissible, let $S_1,\dots,S_m$ be disjoint subsets of $Q_P\setminus\bigcup_iU_i$, and let $F_i$ be a block label on $S_i$. Then
\begin{equation}\label{eq:sortcolumns}
  Z_{G(c)}\bigl(\alpha\sqcup\kappa_c\sqcup F_1\sqcup\dots\sqcup F_m\bigr)\le Z_{G(c)}\bigl(\alpha\sqcup\kappa_c\sqcup F_1^\uparrow\sqcup\dots\sqcup F_m^\uparrow\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We may assume that the labels on the left side are consistent. Choose $M$ such that $F_i(j)=\Bs$ for $j\le-M$ and $F_i(j)=\Ts$ for $j\ge M$, for all $i$; then $\abs{l(F_i)}\le M$. For $J>4M$ consider the $2J+1$ families that arise if $\alpha,\kappa_c,F_1,\dots,F_m$ are shifted upwards by $sW$, $-J\le s\le J$. All overlays have the same partition function, because the graph $Q_P\times\Z$ and the couplings are invariant under vertical shifts. We sort these families as in \eqref{eq:sorting}.

In each column $\alpha$ and $\kappa_c$ are nonincreasing in the height. So the symbols of the shifted labels at a fixed vertex are nondecreasing in $s$, and the sorted family of rank $r$ contains just the shifts of $\alpha$ and $\kappa_c$ by $sW$ with $s=r-J-1$. In particular all families that occur during the sorting are regular.

Now consider $F_i$ at a block $j$ with $\abs j\le J-M$. The symbols at this block are $F_i(j-s)$, $-J\le s\le J$. Among them there are $g(F_i)$ symbols $\ast$ and
\[
  \#\{k\in[j-J,j+J]:F_i(k)=\Bs\}=l(F_i)+\#\{k\in[j-J,j+J]:k\le0\}=l(F_i)+J-j+1
\]
symbols $\Bs$. Since $\Ts<\ast<\Bs$, the symbol of rank $r$ is $\Bs$ if and only if $j-(r-J-1)\le l(F_i)$, and it is $\Ts$ if and only if $j-(r-J-1)>l(F_i)+g(F_i)$. This is the symbol of $F_i^\uparrow$, shifted by $s=r-J-1$.

Finally let $4M<r\le2J+1-4M$ and $j<-(J-M)$. At most $2M$ of the symbols $F_i(j-s)$ are different from $\Bs$, because this requires $-M<j-s\le j+J<M$. So the symbol of rank $r$ is $\Bs$. The shift of $F_i^\uparrow$ by $s=r-J-1$ has the symbol $\Bs$ there as well, because $j-s<-J+M-r+J+1\le-3M\le l(F_i)$. The case $j>J-M$ is symmetric.

So for $4M<r\le2J+1-4M$ the sorted family of rank $r$ is the shift of $(\alpha,\kappa_c,F_1^\uparrow,\dots,F_m^\uparrow)$ by $(r-J-1)W$. The other at most $8M$ factors on the right side of \eqref{eq:sorting} are at most $Z_{G(c)}(\alpha\sqcup\kappa_c)$, up to the constant in \eqref{eq:ZhatZ}, since removing the labels $F_i$ can only increase the partition function. We take the root of order $2J+1$ and let $J\to\infty$. This gives \eqref{eq:sortcolumns}.
\end{proof}

\paragraph{Windows}
Let $S\subseteq Q_P$ be nonempty, let $l$ be an integer, and let $q\ge0$ be an integer. Let $\omega^S_{l,q}$ be the block label on $S$ with $\omega_{l,q}^S(j)=\Bs$ for $j\le l$, $\omega^S_{l,q}(j)=\ast$ for $l<j\le l+q$, and $\omega_{l,q}^S(j)=\Ts$ for $j>l+q$. It requires in particular that over $S$ the set $X$ does not reach the blocks with $j>l+q$, and that $Y$ does not reach the blocks with $j\le l$. We want to sum the probability that such a window is compatible over all positions $l$.

\begin{lemma}[Window sums]\label{lem:windowsum}
Consider the extended box without holes. Let $f=\alpha\sqcup f'$ with a soft label $f'$ that is consistent with $\alpha$, let $S\subseteq Q_P$ be nonempty, let $l_-$ and $l_+$ be integers, and let $C_0,c_0>0$. It is not necessary that $l_-\le l_+$. Suppose that for all integers $l$ and $q\ge1$ with $l\le l_+$, $l+q\ge l_-$ and $Z(f\sqcup\omega_{l,q}^S)>0$, and for every set $J\subseteq(l,l+q]$ of $d\ge1$ consecutive integers
\begin{equation}\label{eq:segmenthyp}
  \PP_{f\sqcup\omega_{l,q}^S}\Bigl(\text{all vertices of }S\times\bigcup_{j\in J}I_j\text{ are neutral}\Bigr)\le C_0\exp\bigl(-c_0\sqrt d\,\bigr).
\end{equation}
Then, with a constant $C$ that depends only on $C_0$ and $c_0$,
\begin{equation}\label{eq:windowsum}
  \sum_{\substack{l\le l_+\\l+q\ge l_-}}Z\bigl(f\sqcup\omega_{l,q}^S\bigr)\le C(1+q)\,Z(f)\qquad(q\ge0).
\end{equation}
\end{lemma}

\begin{proof}
Write $\omega_{l,q}$ for $\omega_{l,q}^S$. We say that the position $l$ \emph{occurs} for the width $q$ if $l\le l_+$ and $l+q\ge l_-$. A position that occurs for the width $q$ also occurs for all larger widths. Let $K_q$ be the sum of $\PP_f(f\sqcup\omega_{l,q}\text{ is compatible})$ over all $l$ that occur for the width $q$. If $\omega_{l,q}$ is consistent with the two caps, then $I_l$ does not lie in the upper cap and $I_{l+q+1}$ does not lie in the lower one. So there are at most $q+C_H$ possible values of $l$, where $C_H$ depends on $H$ and $W$, and $K_q\le q+C_H$.

Suppose that for the same configuration $f\sqcup\omega_{l,q}$ and $f\sqcup\omega_{l+j,q}$ are both compatible, where $j>q$, and that $l$ and $l+j$ occur for the width $q$. Then $l\le l_+$ and $l+q+j\ge l_-$, that is, $l$ occurs for the width $q+j$. Moreover $f\sqcup\omega_{l,q+j}$ is compatible as well, because it arises from $f\sqcup\omega_{l,q}$ by removing labels. Consider a vertex $v$ in $S\times I_k$ with $l+q<k\le l+j$. It has the label $\lT$ in the first window, so it is not joined to a label $\lB$ of $f$ or of $\omega_{l,q}$. It has the label $\lB$ in the second window, so it is not joined to a label $\lT$ of $f$ or of $\omega_{l+j,q}$. Hence $v$ is neutral for
$f\sqcup\omega_{l,q+j}$. By \eqref{eq:segmenthyp} the probability under $\PP_f$ of this situation is at most
\[
  \PP_f\bigl(f\sqcup\omega_{l,q+j}\text{ is compatible}\bigr)\,C_0\exp\bigl(-c_0\sqrt{j-q}\,\bigr).
\]

Let $q\ge1$. In every configuration for which some window of width $q$ is compatible let $l_0$ be the smallest position of such a window that occurs for the width $q$. There are at most $2q$ compatible positions in $[l_0,l_0+2q)$. Every other one is of the form $l_0+j$ with $j\ge2q$. Taking expectations and summing over the possible values of $l_0$ we get
\[
  K_q\le2q+\sum_{j\ge2q}C_0\,e^{-c_0\sqrt{j-q}}\,K_{q+j}\qquad(q\ge1).
\]
Let $q_0\ge1$ and $\Sigma=\sup_{q\ge q_0}K_q/q$, which is finite by the first paragraph. With $i=j-q\ge q$ we have $q+j=2q+i\le3i$. So for $q\ge q_0$
\[
  \frac{K_q}q\le2+\Sigma\sum_{i\ge q}3C_0\,i\,e^{-c_0\sqrt i}\le2+\frac\Sigma2,
\]
if $q_0$ is large enough, depending on $C_0$ and $c_0$. So $\Sigma\le4$. For $q<q_0$ we use $K_q\le K_{q_0}\le4q_0$; this holds because $l$ occurs for the width $q_0$ whenever it occurs for the width $q$, and because $f\sqcup\omega_{l,q_0}$ is compatible whenever $f\sqcup\omega_{l,q}$ is. Dividing \eqref{eq:windowsum} by $Z(f)$ and using \eqref{eq:softcond} we see that this is the claim.
\end{proof}

\paragraph{Differences of heights}
Consider holes as above, disjoint nonempty sets $S_1,\dots,S_m\subseteq Q_P\setminus(\partial Q_P\cup\bigcup_iU_i)$ and integers $a_1,\dots,a_m\ge0$. For $h\in\Z$ let $\lambda_i(h)$ be the block label on $S_i$ that is $\Bs$ on the blocks $j<h-a_i$, $\Ts$ on the blocks $j>h+a_i$, and $\ast$ on the other blocks. We call it the window with centre $h$ and \emph{half-width} $a_i$. The following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\lambda_i(h)\le\lambda_i(h+1)$, and $\kappa_c$ is nondecreasing in $c$.
\item The shifts of $\lambda_i(h)$ and $\kappa_c$ by $W$ upwards are $\lambda_i(h+1)$ and $\kappa_{c+W}$; here $c+W$ means that $W$ is added to every coordinate.
\item The reflection $z\mapsto1-z$ together with the exchange of $\lB$ and $\lT$ maps $\lambda_i(h)$ to $\lambda_i(-h)$ and $\kappa_c$ to $\kappa_{-c}$.
\end{enumerate}
For (c) note that the reflection maps $I_j$ to $I_{-j}$, and the heights $c_i-\ell_i<z\le c_i+\ell_i$ to $-c_i-\ell_i<z\le-c_i+\ell_i$.

We use the index $0$ for the lateral columns and put $h_0=0$. Let $\gamma_{ik}=\gamma_{ki}\ge0$ for $0\le i<k\le m$. For $h\in\Z^m$ and admissible $c\in(W\Z)^n$ define
\begin{equation}\label{eq:heightweight}
  w(c,h)=Z_{G(c)}\bigl(\alpha\sqcup\kappa_c\sqcup\lambda_1(h_1)\sqcup\dots\sqcup\lambda_m(h_m)\bigr)\exp\Bigl(-\sum_{0\le i<k\le m}\gamma_{ik}\abs{h_i-h_k}\Bigr).
\end{equation}
Because of the caps, $w(c,h)\ne0$ for finitely many $(c,h)$ only. Assume that $w$ is not identically zero, and let $\nu$ be the probability distribution proportional to $w$.

\begin{lemma}[Differences of heights]\label{lem:differences}
For $0\le i,k,l\le m$ the following holds under $\nu$.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{dh:var} $\Var(h_i-h_k)\le\Var(h_i-h_l)+\Var(h_l-h_k)$ and $\abs{\E_\nu(h_i-h_k)}\le\frac12$.
\item\label{dh:tail} Let $i\ne k$ and $\varphi(j)=\nu(h_i-h_k=j)$. Then
  \begin{equation}\label{eq:strongconcave}
    \varphi(a)\varphi(b)\le\varphi(a+1)\varphi(b-1)\qquad\text{for all integers }a<b.
  \end{equation}
  In particular the set $\{\varphi>0\}$ is an interval, and $\varphi(j-1)\varphi(j+1)\le\varphi(j)^2$ for all $j$. Moreover $\varphi(j)\le2\varphi(j')$ whenever $0\le j'\le j$ or $j\le j'\le0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\step{A translation invariant weight} For $g=(g_0,\dots,g_m)\in\Z^{m+1}$ and $c'\in\Z^n$ let
\[
  \Phi(g,c')=Z_{G(Wc')}\bigl(\alpha^{[g_0W]}\sqcup\kappa_{Wc'}\sqcup\lambda_1(g_1)\sqcup\dots\sqcup\lambda_m(g_m)\bigr)\exp\Bigl(-\sum_{i<k}\gamma_{ik}\abs{g_i-g_k}\Bigr),
\]
if $Wc'$ is admissible for the physical label $\alpha^{[g_0W]}$, that is, if $L+g_0W+\ell_i+\ell_i^*\le Wc_i'\le H+g_0W-1-\ell_i-\ell_i^*$ for all $i$, and $\Phi(g,c')=0$ otherwise. The factor $Z_{G(Wc')}$ is the ordinary partition function of the graph $G(Wc')$, which arises from the extended box by deleting the holes; so $\Phi$ is defined for all $(g,c')$ at once, without a truncation. By (b), $\Phi$ does not change if the same integer is added to all coordinates.

We claim that $\Phi$ is log-supermodular. Let two points be given, and consider the labels that belong to these points, to their minimum and to their maximum. For these four labels we choose a common truncation as above. By \eqref{eq:ZhatZ} the values of $Z_{G(\cdot)}$ and of $\widehat Z$ for these labels differ by the same constant factor. So the inequality follows from (a), \eqref{eq:overlay} and the remarks after \ref{L-holley}; here it is used that the set of all $(g_0,c')$ which are admitted is closed under minima and
maxima, and that all families are regular.

Let $\Psi(g)=\sum_{c'}\Phi(g,c')$. By \ref{L-four} this is a log-supermodular function on
$\Z^{m+1}$, it is invariant under the addition of the same integer to all coordinates, and $\Psi(0,h)=\sum_cw(c,h)$. Hence, for every $k\in\{0,\dots,m\}$, the distribution proportional to $\Psi$ on $\{g:g_k=0\}$ is the law of $(h_i-h_k)_{0\le i\le m}$ under $\nu$.

\step{Variances} On $\{g:g_l=0\}$ the function $\Psi$ is log-supermodular in the remaining coordinates. So by \ref{L-fkg} the coordinates $g_i$ and $g_k$ are positively correlated, that is, $\Cov(h_i-h_l,h_k-h_l)\ge0$. This gives the first statement in \ref{dh:var}.

\step{Log-concavity} By \ref{L-four} the function $\psi(a,b)=\sum_{g:\,g_i=a,g_k=b}\Psi(g)$, in which the two coordinates $g_i$ and $g_k$ are fixed and all others are summed, is log-supermodular. It depends only on $a-b$ and is a multiple of $\varphi(a-b)$. Let $a<b$. Since $a\le b-1$, a comparison of the points $(a,0)$ and $(b-1,-1)$ gives $\psi(a,0)\psi(b-1,-1)\le\psi(a,-1)\psi(b-1,0)$, and this is \eqref{eq:strongconcave}. If $\varphi(a)>0$ and $\varphi(b)>0$ with $a<b$, then also $\varphi(a+1)>0$ and $\varphi(b-1)>0$, and by induction $\varphi$ is positive at all
integers between $a$ and $b$. The inequality for three successive integers is the case $a=j-1$, $b=j+1$.

\step{Comparison with the reflected law} Let $\nu'$ and $\nu^{(1)}$ be defined like $\nu$, but with $\alpha'$ and $h_0=0$, and with $\alpha^{[W]}$ and $h_0=1$, respectively; admissibility refers to the corresponding physical label. By (b), $\nu^{(1)}$ is the image of $\nu$ under the addition of one to all coordinates $h_i$ and of $W$ to all $c_i$. By (c), $\nu'$ is the image of $\nu$ under $(c,h)\mapsto(-c,-h)$. Let $w_0,w_1,w_2$ be the weights that belong to $\nu,\nu',\nu^{(1)}$. Since $\alpha\le\alpha'\le\alpha^{[W]}$ by \eqref{eq:reflected}, we have, again with a common truncation for the four labels,
$w_n(c,g)w_{n'}(c',g')\le w_n(c\wedge c',g\wedge g')w_{n'}(c\vee c',g\vee g')$ for $n\le n'$. By \ref{L-four} the same is true for the marginals of two coordinates of $h$. We deduce two things from \ref{L-holley}: the laws of a single coordinate $h_k$ increase stochastically with $n$; and if $b\le b'$, then the conditional law of $h_i$ given $h_k=b$ for the index $n$ is stochastically smaller than the conditional law of $h_i$ given $h_k=b'$ for the index $n'\ge n$.

Let first $i,k\ge1$. Sample $h_k$ for $n=0,1,2$ as quantiles with the same uniform variable. The value for $n=2$ is the value for $n=0$ plus one. So the value for $n=1$ exceeds the one for $n=0$ by $0$ or $1$. Given these three values, sample $h_i$ from the three conditional laws, again with a common uniform variable. The conditional law for $n=2$ is that for $n=0$ shifted by one. So again the value for $n=1$ exceeds the one for $n=0$ by $0$ or $1$. In this way we obtain variables $\Delta$ and $\Delta'$ with the laws of $h_i-h_k$ and of $-(h_i-h_k)$ under $\nu$ such that
$\abs{\Delta-\Delta'}\le1$. If $i=0$ or $k=0$, the same follows from the first sampling alone.

\step{Conclusion} Taking expectations we get $2\abs{\E_\nu(h_i-h_k)}=\abs{\E(\Delta'-\Delta)}\le1$. Moreover $\PP(\Delta\ge1)\le\PP(\Delta'\ge0)=\PP(\Delta\le0)$, and likewise $\PP(\Delta\le-1)\le\PP(\Delta\ge0)$. That is,
\begin{equation}\label{eq:medianzero}
  \sum_{j>0}\varphi(j)\le\sum_{j\le0}\varphi(j),\qquad\sum_{j<0}\varphi(j)\le\sum_{j\ge0}\varphi(j).
\end{equation}
By Step~3 the set $\{\varphi>0\}$ is an interval on which $\varphi$ is log-concave, and by \eqref{eq:medianzero} it contains $0$. Let $j>0$ and suppose that $\varphi(j)>\varphi(0)$. Put $u=(\varphi(j)/\varphi(0))^{1/j}>1$. By log-concavity $\varphi(n)\ge u^n\varphi(0)$ for $0\le n\le j$ and $\varphi(n)\le u^n\varphi(0)$ for $n\le0$. Inserting this into \eqref{eq:medianzero} we find
\[
  \frac{u(u^j-1)}{u-1}=\sum_{n=1}^ju^n\le\sum_{n\le0}u^n=\frac u{u-1},
\]
hence $u^j\le2$. So $\varphi(j)\le2\varphi(0)$ in all cases. Since $\varphi$ is unimodal, $\varphi(j')\ge\min(\varphi(0),\varphi(j))\ge\varphi(j)/2$ for $0\le j'\le j$. The case $j<0$ is symmetric.
\end{proof}

%% file: sections/05-tension.tex
\section{Separating surfaces}
\label{sec:tension}

Suppose that a box does not contain an open path from the bottom to the top. Then there is a surface of closed edges that separates the two sides. In this section we estimate the probability of such events under the random-cluster model without any further conditioning. We show how to glue compatible configurations, how to compare the cost of a tilted or irregular separating surface with that of a flat one, and that the cost per area of a flat surface can be computed, up to a small relative error, in a slab whose thickness is a large multiple of $R$. At the end we consider surfaces that separate two
regions in the wrong vertical order. The point is that all estimates are uniform in $\beta$ if lengths are measured in units of $R$.

The plan is the same as for percolation \cite[Section~5]{PercolationPaper}. The main difference is that disjoint sets of edges are not independent. So in general we have to keep a margin between two boxes before we can multiply probabilities. By \cref{prop:thinmargin} the influence of the boundary conditions beyond the margin decreases exponentially in the width of the margin, measured in units of $R$.

\paragraph{Conventions}
As before $\beta_c<\beta\le\beta_0$, and the constants $c,C$ do not depend on $\beta$. In this section $\Gamma$ denotes a finite subgraph of $\Z^3$, or of a periodic lattice, in which every edge has the coupling $\beta$, and $\xi$ is a partition of a set of vertices of $\Gamma$. Recall that vertices in the same class of $\xi$ are wired. We say that $(\Gamma,\xi)$ is \emph{homogeneous} in a set $D$ of
vertices if all nearest-neighbour edges between vertices of $D$ belong to $\Gamma$, and if a vertex of $D$ is not wired to another vertex unless it has a neighbour outside $D$ in the lattice. If $\Gamma$ is contained in a periodic lattice and $D$ is a box, we also require that the periods are larger than the side lengths of $D$; so $D$ is a box as in $\Z^3$. Then by \ref{F-markov} the edges in $E(D)$, given all other edges, have the law $\phi_D^{\xi'}$ with a partition $\xi'$ of $\partial D$. In contrast to \cref{def:homogeneous} this notion also prescribes the edges between two vertices of $\partial D$. So the results of \cref{sec:nearcritical} about boxes can be applied here without making the outer box smaller.

\subsection{Gluing, good blocks and colourings}
\label{sec:goodblocks}

The first lemma gives a lower bound for the probability that long open paths are absent.

\begin{lemma}[No long paths]\label{lem:nolong}
Let $0<b\le1$ and $C_1\ge1$. For a set $U$ of vertices of $\Gamma$ let $\cN_b(U)$ be the event that no open path leads from a vertex $u\in U$ to a vertex at distance at least $bR$ from $u$. There is a constant $C$, which depends on $b$ and $C_1$, such that
\begin{equation}\label{eq:nolong}
  \phi_\Gamma^\xi\bigl(\cN_b(U)\bigr)\ge e^{-Cn}
\end{equation}
for every set $U$ that is covered by $n$ cubes of side length $C_1R$, if no vertex at distance less than $bR$ from $U$ is wired to another vertex. Here $\Gamma$ can be an arbitrary subgraph; if it is periodic, the periods have to be at least $R$.
\end{lemma}

\begin{proof}
First let $R<16/b$. Then $U$ contains at most $C_{b,C_1}n$ vertices. If all edges with an endpoint in $U$ are closed, then $\cN_b(U)$ occurs. By \ref{F-markov} this has probability at least $e^{-Cn}$.

Now let $R\ge16/b$ and $t=\floor{bR/8}$. Cover $U$ by at most $Cn$ boxes $B(v,t)$ that meet $U$. If none of these boxes is joined inside $B(v,2t)$ to $\partial B(v,2t)$, then $\cN_b(U)$ occurs, because $3t<bR$. By \ref{F-FKG} it is enough to bound the probability of one of these events from below. By \ref{F-markov} the edges in $B(v,2t)$, given all others, form a random-cluster model whose boundary condition is a partition of $\partial B(v,2t)$. So the claim follows from the first part of
\eqref{eq:countcrossings}.
\end{proof}

It is important that the vertices near $U$ are not wired. Near a wired plane the absence of long paths can be much less likely, since a separating surface would have to end in a line on this plane. For the physical label the caps are wired. The next lemma replaces \cref{lem:nolong} at such places. It says that one can add labels $\lB$ on a set that is not close to a label $\lT$, also next to a cap with the hard label $\lB$.

\begin{lemma}[Adding labels]\label{lem:addlabels}
Let $0<b\le1$ and $C_1\ge1$. Let $f$ be a label on a finite subgraph $\Gamma$ of $\Z^3$, and let $S$ be a set of vertices that is covered by $n$ cubes of side length $C_1R$ and has distance at least $bR$ from all vertices with label $\lT$. Let $f'$ be the label that arises if the vertices in $S$ without label get the label $\Bs$. Then $Z(f')\ge e^{-Cn}Z(f)$, where $C$ depends on $b$ and $C_1$.

More generally, let $\cV_0$ be a set of vertices of $\Gamma$ that contains $S$, and suppose that the distance of $S$ from the other vertices of $\Gamma$ is at least $bR$. Then
\[
  \phi_\Gamma^{\mathrm h}\bigl(f'\text{ is compatible in }\cV_0\bigr)\ge e^{-Cn}\,\phi_\Gamma^{\mathrm h}\bigl(f\text{ is compatible in }\cV_0\bigr),
\]
where a label is called compatible in $\cV_0$ if its restriction to $\cV_0$ is compatible in the subgraph induced by $\cV_0$. Both statements are true with $\lB$ and $\lT$ exchanged, and for the extended box and subgraphs of it.
\end{lemma}

\begin{proof}
By \eqref{eq:prior} the first statement is the special case of the second one in which $\cV_0$ contains all vertices. Let $A$ be the union of the clusters of the vertices with label $\lB$ in the subgraph induced by $\cV_0$. The label $f$ is compatible in $\cV_0$ if and only if $A$ contains no vertex with label $\lT$. Suppose that this is the case, and let $A$ be given. The edges in $\cV_0$ between $A$ and $\cV_0\setminus A$ are closed, and the edges in $\cV_0\setminus A$ have not been read. We also read the edges between $A$ and the vertices outside $\cV_0$. The remaining edges are those of $\Gamma-A$, and given the edges that have been read, their law is a random-cluster model. A
vertex of $\Gamma-A$ at distance less than $bR$ from $S$ is not wired to another vertex, since the vertices with label $\Th$ and the vertices outside $\cV_0$ are far away. If $\cN_b(S\setminus A)$ occurs in $\Gamma-A$, then no vertex of $S\setminus A$ is joined in $\cV_0$ to a label $\lT$, and $f'$ is compatible in $\cV_0$. So the claim follows from \cref{lem:nolong}.
\end{proof}

The second tool tells us how configurations in overlapping regions can be glued. We compare probabilities of events for one and the same measure; therefore we can use \ref{F-FKG}. The hardness of labels plays no role for compatibility, and in the next lemma we use the symbols $\lB,\ast,\lT$ only.

\begin{lemma}[Gluing]\label{lem:gluing}
Let $r\ge R$ with $r>2$, and let $C_1\ge1$. If $\Gamma$ is a subgraph of a periodic lattice, let the periods be at least $R$. Suppose that the vertex set of $\Gamma$ is the union of sets $A_1,\dots,A_m$ such that every path in $\Gamma$ of diameter less than $r/2$ is contained in one of the sets $A_i$. Let $f_i$ be a label on $A_i$. Let $f$ be a label on $\Gamma$ such that $f(v)\ne\ast$ implies $f_i(v)=f(v)$ for all $i$ with $v\in A_i$. Let $O$ be the set of all vertices $v$ that belong to at least two of the sets $A_i$ and for which the symbols $f_i(v)$, $A_i\ni v$, are not all equal to $\lB$ and not all equal to $\lT$. Suppose that $O$ is covered by $n$ cubes of side length
$C_1r$, and that no vertex at distance less than $r/4$ from $O$ is wired. Then
\begin{equation}\label{eq:gluing}
  \phi_\Gamma^\xi(f\text{ is compatible})\ge e^{-Cn}\prod_{i=1}^m\phi_\Gamma^\xi\bigl(f_i\text{ is compatible in the subgraph induced by }A_i\bigr),
\end{equation}
where $C$ depends on $C_1$ and $r/R$ only.
\end{lemma}

\begin{proof}
Let $\cN$ be the event that no open path leads from a vertex $u\in O$ to a vertex at distance at least $r/4$ from $u$. By \cref{lem:nolong} with $b=\min(1,\frac r{4R})$ it has probability at least $e^{-Cn}$. All events in question are decreasing. So by \ref{F-FKG} it is enough to show that $f$ is compatible if $\cN$ occurs and every $f_i$ is compatible in $A_i$.

Let $\tilde f(v)$ be the common value of the symbols $f_i(v)$, $A_i\ni v$, if they are all equal, and $\tilde f(v)=\ast$ otherwise. Since $\tilde f=f$ where $f\ne\ast$, it is enough to show that $\tilde f$ is compatible. If not, there is an open path between a vertex with $\tilde f=\lB$ and a vertex with $\tilde f=\lT$, all of whose interior vertices satisfy $\tilde f=\ast$. If its diameter is less than $r/2$, it is contained in some $A_i$, which contradicts the compatibility of $f_i$. So let the diameter be at least $r/2$. Every interior vertex is joined by the path to a
vertex at distance at least $r/4$. Hence no interior vertex belongs to $O$. Since $\tilde f=\ast$ at the interior vertices, each of them belongs to exactly one of the sets $A_i$. Two successive vertices of the path are contained in a common set $A_i$, because they form a path of diameter $1<r/2$. So all vertices of the path, including the endpoints, are contained in the same $A_i$. This again contradicts the compatibility of $f_i$.
\end{proof}

\paragraph{Good blocks}
Let $s\ge R$ be an even integer. For $k\in\Z^3$ let
\[
  \mathfrak b_k=\mathfrak b^{(s)}_k=\{w\in\Z^3:sk_i-s/2<w_i\le sk_i+s/2,\ i=1,2,3\}.
\]
These \emph{$s$-blocks} are cubes with $s^3$ vertices, and they form a partition of $\Z^3$. In a periodic lattice we always assume that the periods are multiples of $s$ and larger than $50s$. The block is \emph{complete} (in $\Gamma$) if $(\Gamma,\xi)$ is homogeneous in $B(sk,20s)$. A complete block is \emph{good} if the following two things are true.
\begin{itemize}
\item There is an open path in $B(sk,4s)$ from $B(sk,s/8)$ to $\partial B(sk,4s)$.
\item Any two open paths in $B(sk,10s)$ with diameter at least $s/16$ are joined by an open path in $B(sk,20s)$.
\end{itemize}
Otherwise it is \emph{bad}. For a good block let the \emph{core} be an open path as in the first item, chosen by a fixed rule and stopped at its first visit of $\partial B(sk,4s)$. We use the following properties.
\begin{enumerate}[label=(B\arabic*),ref=(B\arabic*),leftmargin=3.2em]
\item\label{B-core} The core of a good block meets this block. If $\mathfrak b_k$ and $\mathfrak b_{k'}$ are good and $\abs{k-k'}\le1$, then their cores are joined by an open path in $B(sk,20s)$.
\item\label{B-long} If a cluster of diameter at least $s/4$ meets a good block, it contains the core of this block. Indeed, the cluster contains an open path of diameter at least $s/16$ in $B(sk,10s)$ that starts in the block.
\item\label{B-prob} Given all edges outside $B(sk,20s)$, a complete block is bad with conditional probability at most
\[
  \eta(s)=Ce^{-cs/R},
\]
by \cref{prop:longpaths}. Hence any $j$ given complete blocks are all bad with probability at most $\eta(s)^{j/C}$ with a numerical constant $C$, since a fixed proportion of them have disjoint boxes $B(sk,20s)$, and we can condition on the edges outside these boxes one after the other.
\end{enumerate}

We fix an even integer $K_0$ and put
\begin{equation}\label{eq:rpart3}
  r=K_0R .
\end{equation}
Here $K_0$ is so large that $\eta(r)$ is smaller than a numerical constant, which is determined by finitely many conditions below. In the rest of the paper $r$ has this meaning. The constants $c,C$ may depend on $K_0$.

\paragraph{Consistent colourings}
Let $f$ be a label on $\Gamma$ that is compatible with $\omega$. A \emph{colouring} assigns to every vertex one of the two symbols $\lB,\lT$. It is \emph{consistent} with $f$ if it is constant on every cluster and agrees with $f$ where $f\ne\ast$.

\begin{lemma}[Colouring good blocks]\label{lem:colouring}
Let $f$ be compatible. For $i=1,\dots,m$ let $s_i\ge R$ be even, and let $\cK_i$ be a set of good $s_i$-blocks such that the boxes $B(s_ik,20s_i)$, $\mathfrak b_k\in\cK_i$, contain no vertex with a label. Suppose that the distance between two blocks in $\cK_i$ and $\cK_{i'}$ with $i\ne i'$ is larger than $s_i+s_{i'}$. Then there is a colouring consistent with $f$ such that every block in $\bigcup_i\cK_i$ has only one colour, and two blocks $\mathfrak b_k,\mathfrak b_{k'}\in\cK_i$ with $\abs{k-k'}\le1$ have the same colour.
\end{lemma}

\begin{proof}
Clusters that contain a labelled vertex get the colour of the label. All other clusters that contain the core of a block in $\bigcup_i\cK_i$ get the colour $\lB$. Consider a cluster $\cC$ that contains neither a labelled vertex nor such a core, but meets a block in $\cK_i$. By \ref{B-long} its diameter is less than $s_i/4$. So it does not meet blocks in $\cK_{i'}$ with $i'\ne i$, all blocks in $\cK_i$ that it meets have indices of distance at most one, and by \ref{B-core} their cores belong to one cluster. We give $\cC$ the colour of this cluster. The remaining
clusters get the colour $\lB$. All vertices of a block in $\cK_i$ have the colour of its core, because every cluster that meets the block is of one of the kinds considered, and a labelled cluster that meets it has diameter at least $s_i/4$.
\end{proof}

\subsection{The cost of a flat surface}
\label{sec:flat}

For integers $a,b,H\ge1$ and $d\ge0$ let
\[
  D_d(a,b;H)=\{1,\dots,a\}\times\{1,\dots,b\}\times\{-d,\dots,H+d\},
\]
and let $P_d(a,b;H)$ be the probability under $\phi^{\free}_{D_d(a,b;H)}$ that no open path joins the layer $\{z=0\}$ to the layer $\{z=H\}$. Since such a path contains a path between these layers in the box $\{1,\dots,a\}\times\{1,\dots,b\}\times\{0,\dots,H\}$, this is an event that depends on the edges in this box only. Divide the base into smaller rectangles. If the large box is not crossed, none of the smaller boxes is crossed. Given the edges outside a small box of the form $D_d$, the law inside dominates the law with free boundary conditions, by \ref{F-mon}. So by
successive conditioning $P_d(a,b;H)$ is at most the product of the corresponding probabilities for the small boxes. Hence $-\log P_d(a,b;H)$ is superadditive in the base, and the limit
\begin{equation}\label{eq:taud}
  \tau_d(H)=\lim_{a,b\to\infty}\frac{-\log P_d(a,b;H)}{ab}=\sup_{a,b}\frac{-\log P_d(a,b;H)}{ab}
\end{equation}
exists. It is finite, because one can close all vertical edges between two layers. If $d$ increases, more edges are open, so $\tau_d(H)$ is nondecreasing in $d$. Let
\begin{equation}\label{eq:tau}
  \tau(H)=\sup_{d\ge0}\tau_d(H),\qquad\tau=\inf_{H\ge1}\tau(H),\qquad\sigma=r^2\tau .
\end{equation}
The number $\tau(H)$ is nonincreasing in $H$. Indeed, let $H_1<H_2$ and $d\ge0$, and put $d'=d+H_2-H_1$. Then $D_d(a,b;H_2)\subseteq D_{d'}(a,b;H_1)$, and a path from $\{z=0\}$ to $\{z=H_2\}$ meets the layer $\{z=H_1\}$. So $P_d(a,b;H_2)\ge P_{d'}(a,b;H_1)$ by \ref{F-mon}. Hence $\tau_d(H_2)\le\tau_{d'}(H_1)\le\tau(H_1)$, and we take the supremum over $d$. It follows that $\tau=\lim_{H\to\infty}\tau(H)$. The number $\sigma$ is the cost of a horizontal separating surface per base square of side length $r$. By symmetry it is the same for all coordinate directions. In \cref{part:geometry,part:lower} the letter $\sigma$ without index has this meaning if no spin configuration is considered.

\begin{lemma}[Flat surfaces]\label{lem:flat}
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{fl:sup} $P_d(a,b;H)\ge e^{-ab\,\tau(H)}$ for all $a,b,H,d$.
\item\label{fl:margin} $0\le R^2\bigl(\tau(H)-\tau_d(H)\bigr)\le Ce^{-cs}$ if $H\ge R$, $s\ge1$ and $d\ge sR$.
\item\label{fl:bounds} $c\le R^2\tau\le R^2\tau(H)\le C$ for $H\ge R$.
\item\label{fl:fill} Let $H\ge R$ and $s\ge1$, and let $Q$ be a translate of $\{1,\dots,a\}\times\{1,\dots,b\}\times\{0,\dots,H\}$. If $(\Gamma,\xi)$ is homogeneous in the set of all points with distance at most $\ceil{sR}$ from $Q$, then the probability under $\phi_\Gamma^\xi$ that no open path in $Q$ joins the bottom to the top of $Q$ is at least
\begin{equation}\label{eq:fill}
  \exp\Bigl(-ab\,\tau(H)-C\,e^{-cs}\,\frac aR\,\frac bR-C\,s\,\Bigl(1+\frac aR+\frac bR\Bigr)\Bigl(1+\frac HR\Bigr)\Bigr).
\end{equation}
\end{enumerate}
\end{lemma}

Part \ref{fl:bounds} says that $\tau$ is of order $R(\beta)^{-2}$. The surface tension can also be defined by the partition functions in cubes whose side length tends to infinity. For this definition bounds of the same order are proved in \cite[Corollary~1.7]{NearCritical}; see also \cite[Theorem~4.1]{GoelScaling}, where the critical exponent of the surface tension is determined, and \cite[Theorem~9.1]{XuWeak}, where the unit of length is defined in another way. We only use the number $\tau$ from \eqref{eq:tau}, and we do not compare the different definitions.

\begin{proof}
Part \ref{fl:sup} follows from \eqref{eq:taud}, since $\tau_d(H)\le\tau(H)$.

\step{Comparison of two graphs} Let $m=\ceil{sR}$ and $H\ge R$. Let $\cS(Q)$ be the event that $Q$ is not crossed by an open path from the bottom to the top. Suppose that $a,b>2m$, and let $Q_0\subset Q$ be the box that arises if the base is made smaller by $m$ on all four sides. The set of all points with distance at most $m$ from $Q_0$ is a translate of $D_m(a,b;H)$. Suppose that $(\Gamma,\xi)$ is homogeneous in this set. By \cref{prop:thinmargin}
\[
  \phi_\Gamma^\xi(\cS(Q_0))\ge\phi^{\free}_{D_m(a,b;H)}(\cS(Q_0))\exp(-C\,\mathsf J\,e^{-cs})
\]
with a number
\[
  \mathsf J\le C\Bigl(1+\frac aR\Bigr)\Bigl(1+\frac bR\Bigr)+C\Bigl(1+\frac aR+\frac bR\Bigr)\Bigl(1+\frac HR\Bigr).
\]
The first factor on the right side is at least $P_m(a,b;H)$, because $\cS(Q)\subseteq\cS(Q_0)$. Suppose moreover that no vertex at distance less than $R/3$ from $Q\setminus Q_0$ is wired. If $\cS(Q_0)$ occurs and if no open path leads from a vertex of $Q\setminus Q_0$ to distance $R/3$, then $\cS(Q)$ occurs; indeed every vertex of $Q$ has distance at least $H/2\ge R/3$ from the bottom or from the top of $Q$. The set $Q\setminus Q_0$ is covered by at most $Cs(1+a/R+b/R)(1+H/R)$ cubes of side length $R$. So by \cref{lem:nolong} and \ref{F-FKG}
\begin{equation}\label{eq:flatcompare}
  \phi_\Gamma^\xi(\cS(Q))\ge P_m(a,b;H)\exp\Bigl(-C\,e^{-cs}\,\frac aR\,\frac bR-C\,s\,\Bigl(1+\frac aR+\frac bR\Bigr)\Bigl(1+\frac HR\Bigr)\Bigr).
\end{equation}

\step{Parts \ref{fl:fill} and \ref{fl:margin}} If $a,b>2m$, then \eqref{eq:flatcompare} and \ref{fl:sup} give \eqref{eq:fill}. If $a\le2m$ or $b\le2m$, we apply \cref{lem:nolong} to the middle layer of $Q$: if no open path leads from this layer to distance $R/3$, then $\cS(Q)$ occurs. This layer is covered by $(1+a/R)(1+b/R)\le Cs(1+a/R+b/R)$ cubes of side length $R$, up to a constant factor. For \ref{fl:margin} let $d'\ge d\ge m$. We apply \eqref{eq:flatcompare} to $\Gamma=D_{d'}(a,b;H)$ with free boundary conditions, take logarithms, divide by $ab$ and let
$a,b\to\infty$. This gives $\tau_{d'}(H)\le\tau_m(H)+CR^{-2}e^{-cs}\le\tau_d(H)+CR^{-2}e^{-cs}$, and we take the supremum over $d'$.

\step{The bounds in \ref{fl:bounds}} The argument with the middle layer shows that $P_d(a,b;H)\ge\exp(-C(1+a/R)(1+b/R))$ for $H\ge R$. This gives the upper bound. For the lower bound it is enough to show that
\begin{equation}\label{eq:cube}
  P_{100r}(nr,nr;nr)\le e^{-cn^2}
\end{equation}
for all large integers $n$, because $\tau(H)$ is nonincreasing and at least the quotient in \eqref{eq:taud}. Consider the $r$-blocks whose horizontal indices lie in the middle half of the base and whose heights range from $-40r$ to $(n+40)r$. These blocks are complete. We declare the lowest and the highest layer of these blocks to be available, together with all good blocks. Suppose that there is a path of neighbouring available blocks from the lowest to the highest layer. By \ref{B-core} the cores of the successive good blocks are joined by open paths that stay within
distance $20r$ of these blocks. This gives an open path from a height below $0$ to a height above $nr$, and hence a crossing. So if there is no crossing, no such path of blocks exists. Let $\cV_0$ be the set of blocks that can be reached from the lowest layer by paths of available blocks, and let $\cV$ be the complement of that component of the complement of $\cV_0$ which contains the highest layer. For neighbouring blocks $k\in\cV$ and $k'\notin\cV$ we have $k\in\cV_0$ and $k'\notin\cV_0$, so $k'$ is bad. By \cref{lem:cuts} these bad blocks $k'$ form a $\star$-connected set.
This set meets every vertical column of blocks, so it has at least $cn^2$ elements, and a given column contains at most $n+81$ possible positions of one element. The number of $\star$-connected sets with $j$ elements that contain a given element is at most $C^j$, because a walk with at most $2j$ steps around a spanning tree visits all elements of such a set. So by \ref{B-prob} the probability is at most $\sum_{j\ge cn^2}(n+81)C^j\eta(r)^{j/C}\le e^{-cn^2}$, if $\eta(r)$ is smaller than a numerical constant.
\end{proof}

\subsection{Flux and slabs of finite thickness}
\label{sec:flux}

We now estimate the probability that prescribed labels at the boundary of a box are compatible. For a surface that separates $\lB$ from $\lT$ the relevant quantity is the flux, that is, the difference of the numbers of labels $\lT$ on opposite faces.

Fix the odd integer $\Lambda=10^4+1$ and put
\begin{equation}\label{eq:W}
  W=\Lambda r .
\end{equation}
For $u\in\Z^2$ let
\begin{equation}\label{eq:Qu}
  Q(u)=\{x\in\Z^2:ru_i-r/2<x_i\le ru_i+r/2,\ i=1,2\}.
\end{equation}
Let $w\in\{r,W\}$, and let $I_j=\{z\in\Z:jw-w/2<z\le jw+w/2\}$. We divide $\Z^3$ into the \emph{cells} $Q(u)\times I_j$, whose side lengths are $(r_1,r_2,r_3)=(r,r,w)$. For $w=r$ these are the $r$-blocks, and for $w=W$ every cell is the union of $\Lambda$ blocks, because $\Lambda$ is odd. Two cells have distance one if their indices have distance one in the maximum norm.

Let $\Pi$ be a box that consists of cells. Fix a coordinate direction $i$ and let $j,k$ be the two other directions. Let $H_i$ be the distance between the two \emph{end faces} of $\Pi$ that are perpendicular to the direction $i$. Each end face is divided into \emph{units}, one for every row of cells in the direction $i$. The \emph{lateral cells} are those that touch one of the four other faces. Every lateral cell and every cell at an end face carries one of the symbols $\lB,\lT,\ast$ at all of its vertices. Let $\cK_\Pi$ be the event that these labels are compatible in the graph
$\Pi$. We give every unit of the end faces a colour $\vartheta\in\{0,1\}$. It is $0$ if the cell at this unit has the label $\lB$ and $1$ if it has the label $\lT$; for units without label it is arbitrary. Define
\begin{itemize}
\item the \emph{flux} $k_i=\sum\vartheta-\sum\vartheta$, where the first sum extends over the units of the end face with larger $i$-th coordinate and the second one over those of the other end face;
\item $q_i$, the number of lateral cells with symbol $\ast$, plus the number of units of the end faces without label, plus the number of pairs of units of the same end face with distance one and opposite labels;
\item $u_i$, the number of rows of lateral cells in the direction $i$ whose two end units have different colours.
\end{itemize}

\begin{lemma}[Flux]\label{lem:flux}
There is a constant $C_2$ such that the following holds for all $n\ge2$ and all integers $s\ge C_2\log n$. Suppose that the side lengths of $\Pi$, counted in cells, lie between $2$ and $n$, and that $(\Gamma,\xi)$ is homogeneous in the set $\Pi^{(s)}$ of all points with distance at most $sr$ from $\Pi$. In a periodic lattice this includes the condition that the periods are larger than the side lengths of $\Pi^{(s)}$. Then for every $H$ with $\max(H_i,4r)\le H\le\infty$, where $\tau(\infty)=\tau$,
\begin{equation}\label{eq:flux}
  \phi_\Gamma^\xi(\cK_\Pi)\le\exp\bigl(-r_jr_k\,\tau(H)\,\abs{k_i}+C(s\,q_i+u_i+1)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
To simplify the language let $i$ be the vertical direction. If two units of the same end face with distance one have opposite labels, we replace the labels of the two corresponding cells by $\ast$. This can only increase the event $\cK_\Pi$. The colours of the units are kept, and $q_i$ changes at most by a constant factor. So we may assume that there are no such pairs.

\step{Reflected copies} Take an even number of copies of $\Pi$ in each of the two tangential directions, reflected alternately, such that neighbouring copies overlap in one layer of cells, and close them up periodically. Let $N$ be the total number of copies. Prolong the resulting slab by $sr$ layers of vertices at the bottom and at the top; we call them the \emph{added layers}. Let $\Gamma_+$ be the resulting graph with free boundary conditions. Its base is a torus with $\mathsf b$ points. If there are enough copies, $\Pi^{(s)}$ is embedded in $\Gamma_+$ for every copy, and
$\Gamma_+$ is homogeneous in it. So by \cref{prop:thinmargin} the event $\cK$ for a given copy has under $\phi_{\Gamma_+}$ a probability that is at least $e^{-1}\phi_\Gamma^\xi(\cK_\Pi)$; here the error $C\mathsf Je^{-csr/R}$ with $\mathsf J\le Cn^2$ is at most one, if $C_2$ is large. By \ref{F-FKG} all copies have the property $\cK$ with probability at least $(e^{-1}\phi_\Gamma^\xi(\cK_\Pi))^N$.

Overlapping cells are mirror images of each other, so the labels of the copies agree on the overlaps. Let $f$ be the label on $\Gamma_+$ that has the label of a unit at all vertices of the end face that belong to this unit and at all vertices of the added layers behind them, and $f=\ast$ elsewhere, in particular behind units without label. We claim that
\begin{equation}\label{eq:fluxglue}
  \phi_{\Gamma_+}(f\text{ is compatible})\ge\bigl(\phi_\Gamma^\xi(\cK_\Pi)\bigr)^Ne^{-CN(sq_i+1)} .
\end{equation}
To see this, let $O$ be the union of all lateral cells of the copies with symbol $\ast$ and of the parts of the added layers in which $f=\ast$. It is covered by $CNsq_i$ cubes of side length $r$. So by \cref{lem:nolong} and \ref{F-FKG} it is enough to show that $f$ is compatible if $\cK$ holds for all copies and if no open path leads from a vertex $v\in O$ to distance $r/4$ from $v$.

Let $\tilde f$ be the label that is equal to the labels of the lateral cells on these cells and equal to $f$ elsewhere. If $f$ is not compatible, there is an open path $\gamma$ between two vertices with opposite labels in $\tilde f$ whose interior vertices satisfy $\tilde f=\ast$. First let $\gamma$ have diameter less than $r/2$. Suppose that $\gamma$ contains a vertex $v$ of the added layers with $\tilde f(v)=\ast$, behind a unit $\mathsf u$ without label. The only labels at distance less than $r/2$ from $v$ are those of units of the same end face at distance one from $\mathsf u$ and
of the added layers behind them. If two such units have opposite labels, their distance is at least two, and the corresponding labels in $\tilde f$ have distance at least $r$. So the endpoints of $\gamma$ cannot have opposite labels, a contradiction. Hence $\gamma$ contains no such vertex. Then it does not leave the original slab, because an added layer with a label can only be entered through an end face with the same label. Since its diameter is less than $r/2$, it is contained in one copy. Now let $\gamma$ have diameter at least $r/2$. Then every interior vertex is joined by $\gamma$ to
distance $r/4$. So no interior vertex belongs to $O$, and each interior vertex lies in exactly one copy. Two successive vertices lie in a common copy. So again $\gamma$ is contained in one copy. In both cases this contradicts $\cK$ for this copy.

\step{Sorting} Consider the $\mathsf b$ translates of $f$ along the torus. They all have the same partition function. We sort them by \eqref{eq:sorting}. After the sorting every label is constant on the upper end face together with the added layers behind it, and the same is true for the lower one. Let $\mathsf b^{\lT}_\pm$ and $\mathsf b^{\lB}_\pm$ be the numbers of vertices with label $\lT$ and $\lB$ on the upper $(+)$ and lower $(-)$ end face. The sorted label of rank $\rho$ is $\lT$ on the upper face if $\rho\le\mathsf b^{\lT}_+$, and $\lB$ on the lower face if
$\rho>\mathsf b-\mathsf b^{\lB}_-$. So for at least $\mathsf b_+^{\lT}+\mathsf b_-^{\lB}-\mathsf b$ ranks the two faces have opposite labels. The same is true with the two faces interchanged. If the faces have opposite labels, the probability that the label is compatible is the probability $P^\circ$ that no open path in $\Gamma_+$ joins the two faces. Dividing \eqref{eq:sorting} by the partition function without labels we obtain
\[
  -\mathsf b\log\phi_{\Gamma_+}(f\text{ is compatible})\ge\max\bigl(\mathsf b_+^{\lT}+\mathsf b_-^{\lB}-\mathsf b,\ \mathsf b_-^{\lT}+\mathsf b_+^{\lB}-\mathsf b,\ 0\bigr)\,(-\log P^\circ).
\]
Let $\Theta_\pm$ be the number of vertices of the two faces that belong to units of colour $1$, and $\mathsf b^*$ the number of vertices of both faces with $f=\ast$. The maximum is at least $\abs{\Theta_+-\Theta_-}-\mathsf b^*$. A unit over a lateral row belongs to two or four copies. So in $\Theta_\pm$ it has the weight $\frac12$ or $\frac14$ per copy, and the other units have the weight one. If we replace all weights by one, the difference $\Theta_+-\Theta_-$ changes only by the contribution of lateral rows with different colours at their ends. Hence
$\abs{\Theta_+-\Theta_-}\ge Nr_jr_k(\abs{k_i}-u_i)$, and $\mathsf b^*\le CNr_jr_kq_i$.

\step{Conclusion} The law $\phi_{\Gamma_+}$ dominates the law on the box that arises if the torus is cut open. So $P^\circ\le P_{sr}(a,b;H_i)$ for the corresponding rectangle with $ab=\mathsf b$. Hence $-\log P^\circ\ge\mathsf b(\tau_{sr}(H_i)-\delta)$, where $\delta\to0$ if the numbers of copies in both directions tend to infinity. By \cref{lem:flat}\ref{fl:margin} $\tau_{sr}(H_i)\ge\tau(H_i)-Cr^{-2}e^{-cs}$. Together with \eqref{eq:fluxglue} we get
\[
  -\log\phi_\Gamma^\xi(\cK_\Pi)\ge r_jr_k\bigl(\tau(H_i)-Cr^{-2}e^{-cs}\bigr)\bigl(\abs{k_i}-u_i-Cq_i\bigr)^+-C(sq_i+1).
\]
Here $r_jr_k\tau(H_i)\le C$ by \cref{lem:flat}\ref{fl:bounds}, and $\abs{k_i}e^{-cs}\le n^2e^{-cs}\le1$. Finally $\tau(H_i)\ge\tau(H)$.
\end{proof}

\begin{proposition}[Finite thickness]\label{prop:thickness}
For all integers $h\ge2$
\begin{equation}\label{eq:thickness}
  0\le r^2\bigl(\tau(2hr)-\tau\bigr)\le C\,\frac{\log(2+h)}h .
\end{equation}
Consequently, for every $\eps>0$ there are $C_\eps<\infty$ and an integer $H_\eps\in[4r,C_\eps r]$ with the following property. Let $Q$ be a translate of $\{1,\dots,a\}\times\{1,\dots,b\}\times\{0,\dots,H_\eps\}$, and let $(\Gamma,\xi)$ be homogeneous in the set of all points with distance at most $C_\eps r$ from $Q$. Then under $\phi_\Gamma^\xi$ no open path in $Q$ joins the bottom to the top of $Q$ with probability at least
\begin{equation}\label{eq:fillslab}
  \exp\Bigl(-(\sigma+\eps)\,\frac{ab}{r^2}-C_\eps\Bigl(1+\frac ar+\frac br\Bigr)\Bigr).
\end{equation}
\end{proposition}

The second statement follows from the first one and from \eqref{eq:fill}: choose first $h$ and then $s$ large. For fixed $\beta$ it is trivial that $\tau(H)\to\tau$. What matters here is that the rate is uniform in $\beta$.

\begin{proof}
We may assume that $h$ is large. Let $s=\ceil{C_2\log(4h)}$, let $m\ge4h$, and let $\mathsf L$ be a large multiple of $h$. Consider the graph
\[
  \Gamma=(\Z/\mathsf Lr\Z)^2\times\{1-sr,\dots,(m+s)r\}
\]
with free boundary conditions. It consists of $r$-blocks, if they are shifted suitably; we number their layers by $1-s,\dots,m+s$ from bottom to top. Let $f$ be the label that is $\lB$ on the layers with numbers $\le1$ and $\lT$ on the layers with numbers $\ge m$, and $\ast$ elsewhere, and let $\cD$ be the event that $f$ is compatible. All constants below are independent of $h,m,\mathsf L$. By \cref{lem:nolong}, applied to a horizontal layer in the middle,
\begin{equation}\label{eq:Dlower}
  \phi_\Gamma(\cD)\ge e^{-C\mathsf L^2}.
\end{equation}

\step{A separating surface} Suppose that $\cD$ occurs, and choose a colouring as in \cref{lem:colouring}, where $\cK_1$ is the set of all good blocks in the layers from $23$ to $m-22$. Call all other blocks \emph{exceptional}. Two neighbouring blocks that are not exceptional have the same single colour. Let $\cA_0$ be the component of the set of vertices with colour $\lB$ that contains the lowest layer, and let $\cA$ be the complement of that component of the complement of $\cA_0$ which contains the highest layer. Then $\cA$ and $\cA^c$ are connected. An edge between them joins a vertex of $\cA_0$ to a
vertex with colour $\lT$. So it is closed. We recolour: vertices in $\cA$ get the colour $\lB$ and vertices in $\cA^c$ the colour $\lT$. This is again consistent with $f$, and the edges between different colours are exactly the edges in $\partial\cA$.

Let $\cS$ be the set of blocks that contain an endpoint of an edge in $\partial\cA$. Every cycle in $\Gamma$ is a sum of unit squares and of two cycles around the torus, which can be chosen in the lowest layer, where they do not meet $\partial\cA$. So by \cref{lem:cuts} the set $\partial\cA$ is connected with respect to common unit squares, and $\cS$ is $\star$-connected. A block outside $\cS$ has only one colour. Moreover
\begin{equation}\label{eq:samecolour}
  \mathfrak b_k,\mathfrak b_{k'}\notin\cS,\ \ \abs{k-k'}\le1,\ \ \norm{k-k'}_1\le2\quad\Longrightarrow\quad\mathfrak b_k\text{ and }\mathfrak b_{k'}\text{ have the same colour.}
\end{equation}
Indeed, there are vertices $v\in\mathfrak b_k$ and $v'\in\mathfrak b_{k'}$ that are joined by a path in $\Gamma$ with at most two edges. If their colours were different, one of these edges would belong to $\partial\cA$, and since there are at most two edges, one of its endpoints would be $v$ or $v'$. So one of the two blocks would belong to $\cS$. For blocks that touch each other only at a corner \eqref{eq:samecolour} is not true in general. We shall use it only for successive blocks of a column and for two blocks that touch the same face of a box. The two endpoints of an edge in $\partial\cA$ had different colours before the recolouring. So they lie in
two blocks, equal or neighbouring, of which at least one is exceptional. Therefore at least $\abs\cS/7$ blocks of $\cS$ are exceptional.

There are at most $46\mathsf L^2$ blocks in the layers $1,\dots,22$ and $m-21,\dots,m$. So if $\abs\cS=j\ge C_3\mathsf L^2$ with $C_3\ge1000$, then $\cS$ contains at least $j/14$ bad blocks. There are at most $m\mathsf L^2C^j$ sets $\cS$ of this size, and $2^j$ ways to choose the bad blocks. By \ref{B-prob} the probability of $\abs\cS\ge C_3\mathsf L^2$ is at most $m\mathsf L^2\sum_{j\ge C_3\mathsf L^2}(C\eta(r)^{1/C})^j\le2m\mathsf L^2e^{-C_3\mathsf L^2}$, if $\eta(r)$ is smaller than a numerical constant. We choose $C_3$ larger than the constant in \eqref{eq:Dlower}. Then
\begin{equation}\label{eq:Ssmall}
  \phi_\Gamma\bigl(\abs\cS\le C_3\mathsf L^2\bigm|\cD\bigr)\to1\qquad(\mathsf L\to\infty).
\end{equation}

\step{Cutting into boxes} We divide the layers $1,\dots,m$ of $\Gamma$ into boxes of side length $h$, measured in blocks, by a grid whose offset in each of the three directions is chosen uniformly among $h$ possibilities. In the vertical direction incomplete boxes at the bottom and the top are united with their neighbours. A face of a box is called \emph{inner} if it is not contained in the boundary of the union of these layers. We remove from every box all blocks with distance less than $s$ from an inner face; the remaining box is called a \emph{reduced box}. Its side lengths lie between $h/2$ and
$2h$, if $h$ is large, and different reduced boxes have disjoint enlargements $\Pi^{(s)}$. A box is \emph{active} if it contains a block of $\cS$. Walking around a spanning tree of $\cS$ we see that at most $C(1+\abs\cS/h)$ boxes are active, for every offset.

Let $\kappa_1$ be the number of blocks of $\cS$ whose distance from an inner face of their box is at most $s$, and let $\kappa_2$ be the number of blocks of $\cS$ that touch an inner face of a reduced box. A given block is counted in $\kappa_1$ with probability at most $Cs/h$ and in $\kappa_2$ with probability at most $C/h$. So for every configuration in \eqref{eq:Ssmall} there is an offset with $\kappa_1\le Cs\mathsf L^2/h$ and $\kappa_2\le C\mathsf L^2/h$.

Fix such an offset. We put the following labels on the reduced box $\Pi$ of an active box. The blocks of $\Pi$ in the layers $1$ and $m$ get the labels $\lB$ and $\lT$, respectively. Another block of $\Pi$ that touches an inner face of $\Pi$ gets its colour as a label if it does not belong to $\cS$, and the symbol $\ast$ if it belongs to $\cS$. These labels are compatible in $\Pi$. As the colour $\vartheta$ of a unit without label we use the colour of a fixed vertex of the corresponding block. We use the quantities $k_3,q_3,u_3$ of \cref{lem:flux} with cubic cells. By \eqref{eq:samecolour} two blocks at distance one with
labels on the same end face have the same label. So
\begin{equation}\label{eq:sumq}
  \sum_{\text{active boxes}}(q_3+u_3)\le C\kappa_2 ,
\end{equation}
because a lateral column of a reduced box whose end units have different colours contains a block of $\cS$, and this block touches an inner face.

If a box is not active, its reduced box has only one colour, and its flux vanishes. Consider a vertical column of blocks that is not removed entirely. The colour of its lowest unit is $0$ and that of its highest unit is $1$. If the column passes from one reduced box to the next one, the colour can change only if the column contains there a block of $\cS$ that is counted in $\kappa_1$; this follows from \eqref{eq:samecolour} for successive blocks of the column. The number of columns that are removed entirely is at most $Cs\mathsf L^2/h$. Hence
\begin{equation}\label{eq:sumk}
  \sum_{\text{active boxes}}k_3\ge\mathsf L^2-C\kappa_1-C\frac{s\mathsf L^2}h\ge\mathsf L^2-C\frac{s\mathsf L^2}h .
\end{equation}

\step{Counting and conclusion} The \emph{record} consists of the offset, the set of active boxes, and the following data for every inner face of their reduced boxes: the positions of the blocks of $\cS$ that touch this face and do not belong to the layers $1$ and $m$, the colours $\vartheta$ of the corresponding units if it is an end face, and the labels of the other blocks that touch it. The active boxes form a $\star$-connected set of at most $C\mathsf L^2/h$ boxes, if $\mathsf L^2\ge h$. Let $n_1\le C\mathsf L^2/h$ be the number of their inner faces. The number $n_2$ of the positions that are recorded is
at most $3\kappa_2\le C\mathsf L^2/h$. They can be distributed among the faces in at most $2^{n_1+n_2}$ ways, and each position, together with its colour, can be chosen in at most $Ch^2$ ways. The blocks in the layers $1$ and $m$ have known labels. If a face is a lateral one, we first omit the blocks in these two layers; what remains is a rectangle of blocks. If $k'$ of these blocks belong to $\cS$ and are removed as well, the other ones form at most $1+4k'$ components that are connected through common faces of blocks, because a removed block has at most four neighbours in the rectangle. By \eqref{eq:samecolour} each component has one label. So there are at most $n_1+4n_2$ components and $2^{n_1+4n_2}$ possibilities for their labels. Hence the number of records is at most
\[
  m\mathsf L^2h^3\exp\Bigl(C\,\frac{\mathsf L^2}h\log(2+h)\Bigr).
\]
It is essential here that the record does not say which of the blocks at the top and the bottom belong to $\cS$. There may be of order $\mathsf L^2$ blocks of this kind.

For a given record the labels have to be compatible in every active reduced box. The sets $\Pi^{(s)}$ are disjoint. So we can condition on the edges outside these sets one after the other, and by \cref{lem:flux} with $H=2hr$, by \eqref{eq:sumq} and \eqref{eq:sumk} the probability is at most
\[
  \exp\Bigl(-r^2\tau(2hr)\,\mathsf L^2+C\,\frac{s\mathsf L^2}h\Bigr).
\]
Together with \eqref{eq:Ssmall}
\[
  \phi_\Gamma(\cD)\le(1+o(1))\,m\mathsf L^2h^3\exp\Bigl(-r^2\tau(2hr)\mathsf L^2+C\mathsf L^2\,\frac{\log(2+h)}h\Bigr)\qquad(\mathsf L\to\infty).
\]
On the other hand, closing all edges along two seams of the torus costs a factor $e^{-C_{\beta,m,s}\mathsf L}$. Given that these edges are closed, $\cD$ has probability at least $\exp(-(\mathsf Lr)^2\tau((m-2)r+1))$ by \cref{lem:flat}\ref{fl:sup}. Dividing by $\mathsf L^2$ and letting $\mathsf L\to\infty$ we obtain
\[
  r^2\tau((m-2)r+1)\ge r^2\tau(2hr)-C\,\frac{\log(2+h)}h .
\]
Now let $m\to\infty$.
\end{proof}

\subsection{Regions in the wrong vertical order}
\label{sec:wrongorder}

Suppose that in a box of side length of order $d$ a region of colour $\lT$ lies at a distance $d$ below a region of colour $\lB$, and that both regions contain of order $d^3$ cells. Then a separating surface has to turn around, and its cost exceeds that of a flat surface at least by a multiple of $d^2$; see \cref{fig:wrongorder}. In this subsection the cells have the height $w=W$.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-wrongorder}
\caption{Two regions in the wrong vertical order, seen from the side. The colour is $\lB$ at the bottom and $\lT$ at the top of the box, but there is a region with colour $\lT$ near $x$ and a region with colour $\lB$ near $y$, at height $d$ above $x$. Both regions contain of order $d^3$ cells. So the cost of a separating surface exceeds the cost of a flat one at least by a multiple of $d^2$. In the proof the box is divided into small boxes with side length $l\ll d$, which are separated by margins (grey). In every small box the cost is bounded from below by means of the flux through this box.}
\label{fig:wrongorder}
\end{figure}

\begin{proposition}[Wrong order]\label{prop:wrongorder}
Let $0<c_1\le C_1$ and $C_4,\eps_1>0$ be fixed. There are $\gamma>0$, $C_5$ and $d_1$ such that the following holds for all integers $d\ge d_1$. Let $\Pi$ be a box that consists of cells, whose side lengths in cells lie between $c_1d$ and $C_1d$, and let $A$ be the number of cells in its base. Suppose that $(\Gamma,\xi)$ is homogeneous in the set of all points over the base of $\Pi$ whose vertical distance from $\Pi$ is at most $C_5r\log d$. Let $\cE$ be the event that there are a colouring of the vertices of $\Pi$ which is constant on the clusters in $\Pi$, and a set $\mathfrak E$ of cells of
$\Pi$, called \emph{exceptional}, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{wo:colour} The lowest layer of cells has the colour $\lB$ and the highest layer has the colour $\lT$. Every cell outside $\mathfrak E$ has only one colour, and two cells outside $\mathfrak E$ at distance one have the same colour.
\item\label{wo:number} $\abs{\mathfrak E}\le C_4d^2\log^2d$.
\item\label{wo:regions} There are cells of $\Pi$ with indices $x,y$ such that $y_3-x_3=d$ and $\abs{x_1-y_1}+\abs{x_2-y_2}\le d/3$, and such that at least $\eps_1d^3$ cells outside $\mathfrak E$ at distance at most $d/16$ from $x$ have the colour $\lT$, and at least $\eps_1d^3$ cells outside $\mathfrak E$ at distance at most $d/16$ from $y$ have the colour $\lB$.
\end{enumerate}
Then $\phi_\Gamma^\xi(\cE)\le\exp(-\sigma A-\gamma d^2)$.
\end{proposition}

No margin is required at the vertical faces of $\Pi$. The event $\cE$ depends only on the edges with both endpoints in $\Pi$, and it is decreasing: if open edges are closed, a colouring that is constant on the clusters in $\Pi$ keeps this property.

\begin{proof}
Let $d$ be large, and let
\[
  l=\floor{d/\log^3d},\qquad s=\ceil{C_2\log(3C_1d)} .
\]
On $\cE$ choose a colouring and a set $\mathfrak E$. The lowest and the highest layer of cells may belong to $\mathfrak E$, but their colour is known.

\step{Vertical margins} For an integer $t$ with $\sqrt d\le t\le2\sqrt d$ let $\Pi_t$ be the box of all cells of $\Pi$ whose distance from the vertical faces of $\Pi$ is at least $t$. A cell touches a vertical face of $\Pi_t$ for at most one $t$. So we can choose $t$ such that at most $Cd^{3/2}\log^2d$ exceptional cells touch a vertical face of $\Pi_t$. From now on we consider $\Pi'=\Pi_t$. Its base has $A'\ge A-Cd^{3/2}$ cells, and at most $Cd^{5/2}$ cells are lost. So \ref{wo:regions} remains true for $\Pi'$ with $\eps_1/2$ in place of $\eps_1$; here $x$ and $y$ need not belong to
$\Pi'$.

For an index $z$ of a cell of $\Pi'$ let $f(z)=1$ if the cell has the colour $\lT$, and $f(z)=0$ if it has the colour $\lB$. If the cell has vertices of both colours, $f(z)$ is given in the same way by the colour of a fixed vertex of the cell. So $f=0$ on the lowest and $f=1$ on the highest layer. If $f(z)\ne f(z')$ for two neighbours, then one of them is exceptional.

\step{Averages} Let $g(z)=l^{-3}\sum_{u\in\{0,\dots,l-1\}^3}f(z+u)$, if all these cells belong to $\Pi'$. For fixed $u$ we go from $z$ to $z+u$ along the three coordinate directions. Since $z$ is determined by the number of a step and the edge used in this step, $\sum_z\abs{f(z+u)-f(z)}$ is at most $3l$ times the number of pairs of neighbours with different $f$. Hence
\[
  \sum_z\abs{g(z)-f(z)}\le Cl\abs{\mathfrak E}\le C\,\frac{d^3}{\log d}.
\]
There are at most $Cld^2=o(d^3)$ cells at distance less than $4l$ from the complement of $\Pi'$. So by \ref{wo:regions}, if $d$ is large, there are at least $\eps_1d^3/4$ cells $z$ with $g(z)\ge\frac34$ and $\abs{z-x}\le d/16$, and at least $\eps_1d^3/4$ cells $z'$ with $g(z')\le\frac14$ and $\abs{z'-y}\le d/16$, all of them at distance at least $4l$ from the complement of $\Pi'$. There are at most $d^3$ possible differences $z'-z$. So there is a vector $v$ that occurs for at least $cd^3$ pairs $(z,z')$. It satisfies
\[
  v_3\ge\tfrac78d,\qquad\abs{v_1}+\abs{v_2}\le\tfrac d3+\tfrac d4<v_3 .
\]
We fix a sequence of $v_3$ steps of the form $e_3+u$ with $u\in\{0,\pm e_1,\pm e_2\}$ whose sum is $v$ and in which every coordinate changes monotonically, and we use it for all these pairs.

\step{Flux of small cubes} For a cube $P_a=a+\{0,\dots,l\}^3$ of cells and $i=1,2,3$ let $k_i(P_a)$ be the sum of $f$ over the face $\{z\in P_a:z_i=a_i+l\}$ minus the sum over the face $\{z\in P_a:z_i=a_i\}$. Put
\[
  \mathsf E(k)=\max_i\abs{k_i}-k_3\ge0 .
\]
Consider a step from $b$ to $b+e_3+u$, and let $a=b$ if $u\in\{0,e_1,e_2\}$ and $a=b+u$ if $u\in\{-e_1,-e_2\}$. Then
\begin{equation}\label{eq:stepflux}
  g(b+e_3+u)-g(b)=l^{-3}\bigl(u_1k_1+u_2k_2+k_3\bigr)(P_a)+O(l^{-2}).
\end{equation}
Indeed, $g(b+e_3)-g(b)$ is $l^{-3}$ times the difference of the sums of $f$ over two horizontal squares with $l\times l$ cells at the heights $b_3+l$ and $b_3$. Each of them differs from the corresponding face of $P_a$ by at most $Cl$ cells. The horizontal part of the step is treated in the same way. Since $-(u_1k_1+u_2k_2+k_3)\le\mathsf E(k)$, summation along the sequence from $z$ to $z'$ gives
\[
  \tfrac12\le g(z)-g(z')\le l^{-3}\sum\mathsf E(k(P_a))+Cd\,l^{-2},
\]
and $d/l^2\to0$. So for every pair the sum of $\mathsf E(k(P_a))$ along the sequence is at least $l^3/4$. For a given number of the step, different pairs have different $a$. There are at most $C_1d$ steps. Therefore
\begin{equation}\label{eq:Esum}
  (l+1)^{-3}\sum_a\mathsf E(k(P_a))\ge c\,d^2 .
\end{equation}
Here the sum extends over all cubes $P_a$ whose distance from the complement of $\Pi'$ is larger than $2l$; only such cubes occur, because the sequences stay in the boxes spanned by $z$ and $z'$.

\step{A grid with margins} Consider the cubes $P_a$ with $a\in o+(l+1+2s)\Z^3$, where the offset $o$ is uniformly distributed on $\{0,\dots,l+2s\}^3$. They are separated by gaps of width $2s$. In each coordinate direction we use only those gaps whose distance from the two corresponding faces of $\Pi'$ is at least $l$. They divide $\Pi'$ into \emph{small boxes}, whose side lengths lie between $l$ and $3l$, and gaps between them. The small boxes at distance larger than $2l$ from the complement of $\Pi'$ are complete cubes $P_a$. Let $\mathsf G$ be the sum of $\mathsf E(k(P))$ over these cubes. By
\eqref{eq:Esum} the mean of $\mathsf G$ with respect to the offset is at least $cd^2$. Let $\kappa$ be the number of pairs $(P,v)$ such that $P$ is a small box and $v$ is an exceptional cell of $P$ that touches a face of $P$ which is not contained in the bottom or the top of $\Pi'$, plus the number of exceptional cells in the horizontal gaps or next to them. An exceptional cell is counted because of a gap with probability at most $Cs/l$. So the mean of $\kappa$ is at most $C\frac sl\abs{\mathfrak E}+Cd^{3/2}\log^2d\le Cd^{3/2}\log^2d$. Consequently, for every constant $A_*$ and $d\ge d(A_*)$ there is an
offset with
\begin{equation}\label{eq:surplus}
  \mathsf G-A_*\,\kappa\log d\ge c\,d^2 .
\end{equation}

\step{Cost of a record} The record consists of $t$, an offset as in \eqref{eq:surplus}, the pairs counted in $\kappa$ with the values of $f$ for these cells, and the values of $f$ for the other cells that touch faces of the small boxes. It determines all numbers $k_i(P)$. There are at most $C\log^9d$ small boxes. If $k'$ exceptional cells are removed from a face, the remaining cells form at most $1+4k'$ connected components, and $f$ is constant on each of them. So the number of records with a given $\kappa$ is at most
\begin{equation}\label{eq:recordcount}
  \exp\bigl(C\log^{10}d+C\kappa\log d\bigr).
\end{equation}
Fix a record. Put the following labels on a small box $P$: a cell in the lowest or highest layer of $\Pi'$ gets the label $\lB$ or $\lT$, respectively; the other cells that touch a face of $P$ get the label given by $f$ if they are not exceptional, and $\ast$ otherwise. These labels have to be compatible in $P$. The enlargements $P^{(s)}$ of the small boxes are disjoint, and $(\Gamma,\xi)$ is homogeneous in them, because $\sqrt d\ge s$ and because of the assumption on the vertical margin with a large constant $C_5$. So we can condition on the edges outside these sets one after the other and use
\cref{lem:flux} with $H=\infty$ for every small box. Let $\kappa(P)$ be the number of pairs counted in $\kappa$ that belong to $P$.

Consider first a box $P$ that is counted in $\mathsf G$. It does not touch the faces of $\Pi'$. So every exceptional cell that touches one of the six faces of $P$ is counted in $\kappa(P)$. In every lateral row of $P$ whose end units have different values of $f$ there is an exceptional cell. Two cells on the same face at distance one do not have opposite labels. Hence $q_i+u_i\le C\kappa(P)$ for $i=1,2,3$, and we can use the direction $i$ for which $\abs{k_i}$ is maximal. Since $r_jr_k\tau\ge r^2\tau=\sigma$, the probability is at most $\exp(-\sigma(k_3+\mathsf E(k))+Cs\kappa(P)+C)$.

For all other boxes we use only the vertical direction. If such a box touches the bottom or the top of $\Pi'$, all cells of the corresponding end face have the same label. The vertical faces of $P$ are not contained in the bottom or the top of $\Pi'$, so the exceptional cells that touch them are counted. Thus we have again $q_3+u_3\le C\kappa(P)$, and the probability is at most $\exp(-\sigma k_3+Cs\kappa(P)+C)$.

Consider a vertical column of cells of $\Pi'$ that does not lie in a vertical gap. At the bottom $f=0$, at the top $f=1$, and where the column passes from one small box to the next one, $f$ can change only if one of the cells in the gap or next to it is exceptional. At most $Cds\,d/l$ columns lie in vertical gaps. So $\sum_Pk_3(P)\ge A'-\kappa-Cd^2s/l\ge A-\kappa-Cd^{3/2}-Cd\log^4d$. Altogether the probability that belongs to a record is at most $\exp(-\sigma(A+\mathsf G)+C\kappa\log d+Cd^{3/2})$. Inserting \eqref{eq:surplus} and summing over all records by \eqref{eq:recordcount} we find
\[
  \phi_\Gamma^\xi(\cE)\le\sum_{\kappa\ge0}\exp\bigl(-\sigma A-c\sigma d^2-\sigma A_*\kappa\log d+C\kappa\log d+Cd^{3/2}\bigr).
\]
By \cref{lem:flat}\ref{fl:bounds} $\sigma$ is bounded from below. So we can choose $A_*$ with $\sigma A_*\ge2C$, and the claim follows for large $d$.
\end{proof}

%% file: sections/06-neutral.tex
\section{Neutral clusters}
\label{sec:neutral}

Under the measure $\PP_f$ of \cref{sec:labels} the clusters $X_f$ and $Y_f$ are large. In this section we show that it is unlikely that a given cell meets a large cluster that belongs neither to $X_f$ nor to $Y_f$, and we derive three consequences: it is unlikely that a given long segment of a column is neutral, windows can be summed over all positions, and it is unlikely that a long thin arm of a cluster starts in a given cell. The last statement will be used for the cells that contain the extremal points of $X_f$ and $Y_f$.

For percolation there is a short argument for the first statement \cite[Lemmas~3.13 and~5.12]{PercolationPaper}: an inequality for relative entropies bounds the probability under $\PP_f$ that an unlabelled cluster has a certain property by a power of the probability under the product measure. In the random-cluster model the conditional probability that the next edge of an exploration is open depends on the whole configuration, and this argument fails. We use the following idea instead. Where a neutral cluster $\cC$ ends, something prevents it from continuing: an irregularity of the configuration, or the vicinity of
$X_f$ or $Y_f$, or the vicinity of a labelled vertex. Irregularities are rare. In the other cases $\cC$ has a positive chance to be joined to $X_f$, to $Y_f$ or to the label. Since $\cC$ is neutral, this does not happen at any place, and if there are many places of this kind, the probability is small.

\paragraph{The results}
In this section and in \cref{sec:cone} the cells have the height $W=\Lambda r$. For $u\in\Z^2$ with $Q(u)\cap Q_P\ne\emptyset$ and $j\in\Z$ the set
\begin{equation}\label{eq:cell}
  C(u,j)=\bigl(Q(u)\cap Q_P\bigr)\times I_j
\end{equation}
is a \emph{cell} of the extended box, and $(u,j)\in\Z^3$ is its index. Distances between cells are distances of their indices. For a cell $v$ let $C_a(v)$ be the union of all cells at distance at most $a$ from $v$. The \emph{cell diameter} of a set of vertices is the diameter of the set of the indices of all cells that it meets. We always assume that $H\ge r$.

\begin{definition}[Admissible labels]\label{def:admissible}
A label $f$ on the extended box $Q_P\times\Z$ is \emph{admissible} if $f=\alpha\sqcup f'$, where $f'$ is a soft label that is constant on every cell and consistent with $\alpha$, and if any two vertices with opposite labels have distance at least $r$, unless both of them lie in the lateral columns. A set of cells is \emph{central} if the distance of these cells from the lateral columns is at least $2r$.
\end{definition}

Without soft labels $f=\alpha$ is admissible. In all statements below the constants do not depend on $f$, $P$, $H$ and $L$.

\begin{proposition}[Neutral clusters]\label{prop:neutral}
Let $f$ be admissible. Let $v_1,\dots,v_m$ be cells, let $\ell_1,\dots,\ell_m\ge0$ be integers, and suppose that the sets $V_i=C_{\ell_i}(v_i)$ are central and that their mutual distances are at least three. Let $a_i,n_i\ge0$, and let $F_i$ be the event that $v_i$ contains a vertex whose cluster is neutral for $f$, lies in $V_i$, meets a cell at distance at least $a_i$ from $v_i$, and meets at least $n_i$ cells. Then
\begin{equation}\label{eq:neutral}
  \PP_f(F_1\cap\dots\cap F_m)\le\prod_{i=1}^mC\exp\bigl(-c(a_i+n_i^{2/3})\bigr).
\end{equation}
\end{proposition}

\begin{proposition}[Neutral segments]\label{prop:segments}
Let $f$ and $V_1,\dots,V_m$ be as in \cref{prop:neutral}. For $i=1,\dots,m$ let $u_i\in\Z^2$, and let $J_i$ be a set of $d_i\ge1$ consecutive integers such that $V_i$ contains the cells $C(u_i,j)$, $j\in J_i$. Let $F_i$ be the event that all vertices of $Q(u_i)\times\bigcup_{j\in J_i}I_j$ are neutral for $f$ and that their clusters lie in $V_i$. Then
\begin{equation}\label{eq:segments}
  \PP_f(F_1\cap\dots\cap F_m)\le\prod_{i=1}^mCe^{-cd_i}.
\end{equation}
\end{proposition}

\begin{proposition}[Large neutral clusters]\label{prop:unconfined}
Let $f$ be admissible, let $v$ be a cell whose distance from the lateral columns is at least $P/4$, and let $a\ge1$. The $\PP_f$-probability that $v$ contains a vertex whose cluster is neutral and meets a cell at distance at least $a$ from $v$ is at most $C\exp(-c\min(a,\sqrt{P/r}\,))$.
\end{proposition}

The last bound is uniform in $\beta$, but it is not exponential in $a$ if $a$ is much larger than $\sqrt{P/r}$. For $f=\alpha$ we can improve it if we allow constants that depend on $\beta$.

\begin{proposition}[Fixed temperature]\label{prop:fixedbeta}
For every $\beta\in(\beta_c,\beta_0]$ there are $C_\beta<\infty$ and $c_\beta>0$ such that for all $P\ge H\ge r$ and $L\in\{-H,1-H\}$, all cells $v$ and all $a\ge0$ the $\PP_\alpha$-probability that $v$ contains a vertex whose cluster is neutral and has cell diameter at least $a$ is at most $C_\beta e^{-c_\beta a}$.
\end{proposition}

\begin{proposition}[Windows]\label{prop:windows}
Let $f=\alpha\sqcup f'$ be admissible, and let $u\in\Z^2$ be such that $Q(u)\subseteq Q_P$, that the distance of $Q(u)$ from $\partial Q_P$ is at least $P/4$, and that $f'=\ast$ on all columns over $Q(u')$ with $\abs{u-u'}\le1$. Then
\begin{equation}\label{eq:windows}
  \sum_{l\in\Z}Z\bigl(f\sqcup\omega_{l,q}^{Q(u)}\bigr)\le C(1+q)\,Z(f)\qquad(q\ge0).
\end{equation}
\end{proposition}

\begin{lemma}[Thin arms]\label{lem:thinarms}
There is $\eps_0>0$ such that the following holds. Let $f$ be admissible. Let $v_1,\dots,v_m$ be cells and $a_i\ge1$ integers such that the sets $C_{a_i}(v_i)$ are central and have mutual distances at least three. Let $F_i$ be the event that $v_i$ contains a vertex whose cluster in the subgraph induced by $C_{a_i}(v_i)$ meets a cell at distance $a_i$ from $v_i$, contains no vertex labelled by $f$, and meets fewer than $\eps_0a_i^3$ cells. Then
\begin{equation}\label{eq:thinarms}
  \PP_f(F_1\cap\dots\cap F_m)\le\prod_{i=1}^mCe^{-ca_i}.
\end{equation}
\end{lemma}

\subsection{Tests and trials}
\label{sec:testboxes}

\paragraph{Scales}
We use a length $k=K_1R$, where $K_1$ is a large even integer, and the numerical multiples
\begin{equation}\label{eq:rhos}
  \rho_0=22k,\qquad\rho_1=2\rho_0,\qquad\rho_{\mathrm s}=10\rho_1,\qquad\rho_2=4\rho_{\mathrm s},\qquad\rho_{\mathrm c}=10\rho_2,\qquad\rho_3=4\rho_{\mathrm c}.
\end{equation}
Let $J_0\ge10^3$ be a large integer. We take
\begin{equation}\label{eq:rk}
  r=10^3J_0\,k ,\qquad\text{so that}\qquad r\ge10\rho_3 .
\end{equation}
So $K_0=10^3J_0K_1$ in \eqref{eq:rpart3}. We first choose $K_1$ and then $J_0$; the conditions are formulated below.

\paragraph{Three kinds of tests}
A test is a local experiment in a box of a fixed size. It asks whether all open paths that lead from the boundary of the box to its inner part are joined, inside the box, to each other or to a label. Let $\Gamma$ be a finite subgraph of $\Z^3$ with a boundary condition $\xi$; as in \cref{sec:tension} every edge of $\Gamma$ has the coupling $\beta$. Let $z\in\Z^3$ and $W_z=B(z,4\rho)$. We consider the following situations.
\begin{itemize}
\item \emph{Contact test}: $\rho=\rho_1$, and $(\Gamma,\xi)$ is homogeneous in $W_z$.
\item \emph{Label test}: $\rho=\rho_2$, $(\Gamma,\xi)$ is homogeneous in $W_z$, and $\mathfrak S$ is a set of vertices that contains a box $B(z',\rho_{\mathrm s}/3)\subset B(z,\rho/2)$.
\item \emph{Cap test}: $\rho=\rho_3$, and there is a height $L'$ with $\abs{z_3-L'}\le\rho_{\mathrm c}$ such that the vertices of $\Gamma$ in $W_z$ are the vertices of height at least $L'$, all nearest-neighbour edges between them belong to $\Gamma$, the vertices of height $L'$ are wired, and no other vertex of $W_z\setminus\partial W_z$ is wired. We call the vertices of height $L'$ the cap. The set $\mathfrak S$ consists of the vertices of the cap in $W_z$. The case that the cap lies above $z$ is symmetric.
\end{itemize}
Choose a \emph{random radius} $r_z$ uniformly in $\{\rho,\rho+1,\dots,2\rho\}$, independently of the configuration, and let $D_z$ be the set of vertices of $\Gamma$ in $B(z,r_z)$. We write $E(W_z)$ and $E(D_z)$ for the sets of edges of $\Gamma$ with both endpoints in $W_z$ and in $D_z$. The \emph{annular record} consists of $r_z$ and the states of the edges in $E(W_z)\setminus E(D_z)$. Consider the clusters that are formed by these edges alone. Those which meet $D_z$ and $\partial W_z$ are called the \emph{arms} of the test; in a cap test they must not contain a vertex of the
cap. We say when a test is a \emph{success}; see \cref{fig:tests}(a).
\begin{itemize}
\item A contact test is a success if any two arms are joined by an open path in $W_z$.
\item A label test is a success if any two arms are joined by an open path in $W_z$ and every arm is joined to $\mathfrak S$ by an open path in $W_z$.
\item A cap test is a success if every arm is joined to a vertex of the cap by an open path in $W_z$. Here different arms may arrive at different vertices of the cap. We do not require that they are joined to each other by open paths.
\end{itemize}

The radius is random for the following reason. In order to join the arms inside $D_z$ we use that every arm has a positive chance to be continued into $D_z$ up to a depth of order $\rho$. A fixed cluster in $W_z$ that meets $D_z$ can only fail to reach this depth if it ends close to the boundary of $B(z,r_z)$, and this is true only for radii in a short interval. Given the edges outside $E(W_z)$, the mean number of the clusters that have to be considered is bounded, and the radius is independent of the configuration. So, on average over the radius, it is unlikely that one of these clusters ends too early. We do not claim that for every configuration most of the radii are good; different clusters may be responsible for different radii. In the proof of the next lemma we first estimate the probability that an arm is not continued. Then we deduce that with high probability the annular record is such that every arm has a positive conditional chance to be continued.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig-tests}
\caption{(a) A contact test. The states of the edges in the annulus between $D_z$ and $W_z$ are known. There are three arms, and the test is a success if they are joined to each other by paths that use the unread edges inside $D_z$. (b) The boundary of a neutral cluster $\cC$ (dark). The large squares are the cubes of side length $Jk$. At the boundary of the filled set there are places (circles) where $\cC$ comes close to $X$ (light); at each such place a successful test would join $\cC$ to $X$.}
\label{fig:tests}
\end{figure}

\begin{lemma}[Tests]\label{lem:tests}
Let $\eps>0$ and consider one of the three kinds of tests. There is a constant $\alpha>0$, which depends on $\eps$ and $K_1$, and a set of \emph{eligible} annular records with the following properties, if $\beta$ is sufficiently close to $\beta_c$.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{te:eligible} Given the states of all edges outside $E(W_z)$, the conditional probability that the annular record is not eligible is at most $\eps$.
\item\label{te:success} Given an eligible record and the states of all other edges outside $E(D_z)$, the conditional probability of a success is at least $\alpha$.
\end{enumerate}
\end{lemma}

\begin{proof}
The constants $c,C$ in this proof may depend on $K_1$, and from Step~4 on also on $\eps$.

\step{The number of arms} Let $N$ be the number of arms. Every arm contains an open path in the annulus $B(z,4\rho)\setminus B(z,2\rho)$ from $\partial B(z,2\rho+1)$ to $\partial B(z,4\rho)$, and different arms contain different clusters of the configuration restricted to this annulus. In a cap test we first reveal the clusters in this annulus that contain vertices of the cap, and delete them. So by \eqref{eq:countcrossings} the conditional probability of $N\ge j$ is at most $(1-\kappa)^j$ with a constant $\kappa>0$.

\step{Arms that do not enter} Let $\delta\in(0,1)$ and $a=\floor{\delta\rho}$. For an arm $\mathsf a$ let $\cH_{\mathsf a}$ be the event that $\mathsf a$ is joined in $W_z$ to $B(z,r_z-a)$ or, in a cap test, to the cap. We claim that, given the edges outside $E(W_z)$, the probability that $\cH_{\mathsf a}$ fails for some arm is at most $C\delta$. To see this, reveal all edges in $E(W_z)$, and list all clusters in $W_z$ that meet $\partial B(z,4\rho)$ and $B(z,2\rho)$ and, in a cap test, do not contain vertices of the cap. Let $N'$ be their number. If $\cH_{\mathsf
a}$ fails, then the cluster $\cC'$ in $W_z$ that contains $\mathsf a$ belongs to this list, and $r_z-a<\min_{v\in\cC'}\abs{v-z}\le r_z$. For a fixed cluster $\cC'$ this is true for at most $a$ of the $\rho+1$ values of $r_z$; they are successive integers. The radius is independent of the configuration. So, given all edges, the conditional probability that $\cH_{\mathsf a}$ fails for some arm is at most $N'a/(\rho+1)\le\delta N'$. By the same argument as in Step~1 the mean of $N'$ is bounded by a constant, and this proves the claim.

\step{Eligible records} Let $\psi$ be the conditional law of the edges in $E(D_z)$ given the annular record, if the boundary conditions on $\partial W_z$ are free and, in a cap test, the cap is wired. We call a record eligible if $N\le N_0$ and $\psi(\cH_{\mathsf a})\ge\lambda$ for every arm $\mathsf a$. If the states of the edges outside $E(W_z)$ are given as well, some of the vertices of $\partial W_z$ are wired. Consider the number of mergers that are necessary to take this wiring into account; the number of components in \eqref{eq:fk} is reduced by this number. It is equal to $\mathsf m_0-j$, where $\mathsf m_0$ is the number for the case that all edges in $E(D_z)$ are closed, and where $0\le j\le N$: the edges in $E(D_z)$ can only make mergers superfluous by joining arms with each other or with the cap. The number $\mathsf m_0$ does not
depend on the edges in $E(D_z)$ and has no influence on their law. Hence, if $N\le N_0$, the density of the conditional law with respect to $\psi$ is at most $2^{N_0}$. So the probability that $N\le N_0$ and that $\cH_{\mathsf a}$ occurs for some arm with $\psi(\cH_{\mathsf a})<\lambda$ is at most $N_02^{N_0}\lambda$. If a record is not eligible, then $N>N_0$, or $\cH_{\mathsf a}$ fails for some arm, or this last event occurs. Therefore \ref{te:eligible} holds if we first choose $N_0$ large, then $\delta$ small, and then $\lambda$ small.

\step{Success in a contact test} Given an eligible record, let $\Gamma'$ be the graph that arises from $W_z$ if the closed edges of the annular record are deleted and the open ones are contracted. Other edges can become loops in this way. A loop has no influence on the clusters, and it is open with probability $p$ independently of all other edges. By \ref{F-markov} $\psi=\phi_{\Gamma'}$. Every arm $\mathsf a$ is a vertex of $\Gamma'$, and $\psi(\mathsf a\conn v)=G_{\Gamma'}(\mathsf a,v)$ by \eqref{eq:ES}. We fix $u=\floor{c_1R}$ with a small $c_1$ such that $C_*u\le a/8$ and $u\le c_*R$ in \cref{prop:local}. Cover $B(z,r_z-a)$ by a bounded number of boxes $B(x_i,u)$ with centres in this set. Since $\psi(\cH_{\mathsf a})\ge\lambda$,
one of them satisfies $\psi(\mathsf a\conn B(x_i,u))\ge c$, and \eqref{eq:hitbox} gives $G_{\Gamma'}(\mathsf a,x_i)\ge c\sqrt{a_u}\ge cM$, because $a_u\ge M^2$. By repeated use of \eqref{eq:harnack} along a bounded chain of boxes we get
\begin{equation}\label{eq:armtocentre}
  G_{\Gamma'}(\mathsf a,v)\ge cM\qquad\text{for all }v\in B(z,\rho/2).
\end{equation}
If $\mathsf a,\mathsf a'$ are two arms, \cref{lem:threepoint} at the point $z$ gives $G_{\Gamma'}(\mathsf a,\mathsf a')\ge cG_{\Gamma'}(\mathsf a,z)G_{\Gamma'}(z,\mathsf a')/M^2\ge c$. By \ref{F-FKG} all arms are joined to the first one with $\psi$-probability at least $c^{N_0}$. Further wiring can only increase this probability, by \ref{F-mon}. This proves \ref{te:success} for contact tests.

\step{Label tests} In addition we have to join one of the arms $\mathsf a$ to $\mathfrak S$. Let $B'=B(z',u)$, where $z'$ is the centre of the box in $\mathfrak S$, and let $\mathsf n$ be the number of $v\in B'$ with $\mathsf a\conn v$. By \eqref{eq:armtocentre} $\E_\psi\mathsf n\ge cMu^3$, and by \eqref{eq:localG} and \eqref{eq:apower}
\[
  \E_\psi\mathsf n^2\le\sum_{v,w\in B'}G_{\Gamma'}(v,w)\le Cu^3\sum_{s\le2u+1}s^2a_s\le Cu^6a_u\le Cu^6M^2 .
\]
So $\psi(\mathsf n\ge1)\ge(\E_\psi\mathsf n)^2/\E_\psi\mathsf n^2\ge c$. Together with \ref{F-FKG} this gives \ref{te:success}.

\step{Cap tests} Now $\mathsf t$ denotes the vertex of $\Gamma'$ that represents the cap. An open path in $\Gamma'$ from an arm to $\mathsf t$ corresponds to an open path in $W_z$ from this arm to some vertex of the cap. Let $\mathsf a$ be an arm; so $\psi(\cH_{\mathsf a})\ge\lambda$. It is enough to show $\psi(\mathsf a\conn\mathsf t)\ge c$. Let $\delta'\in(0,1)$ and $B''=B(z,r_z-\floor{a/2})$, and let $\mathfrak U$ be the set of all vertices in $B''$ whose height is larger than $L'+\delta'R$. So the other vertices of $\Gamma$ in $B''$ belong to the cap or to the layer $\mathfrak L=\{v:L'<v_3\le L'+\delta'R\}$. If $\cH_{\mathsf a}$ occurs, then $\mathsf a\conn\mathsf t$, or $\mathsf a\conn\mathfrak U$, or the cluster of $\mathsf a$ contains neither the cap nor a vertex of $\mathfrak U$, but meets
$B(z,r_z-a)$. We estimate the probability of the third case. Reveal the clusters of the cap and of all vertices in $\mathfrak U$, delete them, and then reveal all edges that are not contained in $B''$. What is left in $B''$ is a subgraph of the layer $\mathfrak L$, and its edges have the law of a random-cluster model with a boundary condition on $\partial B''$. In the third case an open path in this subgraph joins $\partial B''$ to $B(z,r_z-a)$. The probability of this is largest if the vertices of each of these two sets are wired, and then it is equal to the correlation in
\eqref{eq:twoend}. By \cref{prop:thin} with one coordinate plane it is at most $C\delta'^{-3}\exp(-c\delta\rho/(\delta'R))$. We choose $\delta'$ such that this is at most $\lambda/3$.

Since $\psi(\cH_{\mathsf a})\ge\lambda$, we have $\psi(\mathsf a\conn\mathsf t)\ge\lambda/3$, and we are done, or $\psi(\mathsf a\conn\mathfrak U)\ge\lambda/3$. In the second case we cover $\mathfrak U$ by a bounded number of boxes $B(x_i,u)$ with $x_i\in\mathfrak U$, where now $C_*u\le\min(a/8,\delta'R/2)$. So the boxes $B(x_i,C_*u)$ do not meet the cap, and they are contained in $D_z$. As in Step~4 there is one with $G_{\Gamma'}(\mathsf a,x_i)\ge cM$. Next we show that
\begin{equation}\label{eq:captoxi}
  G_{\Gamma'}(\mathsf t,x_i)\ge cM .
\end{equation}
Let $z_0$ be the point above or below $z$ with height $L'+\floor{\rho/4}$. The box $B(z_0,\floor{\rho/4})$ is contained in $D_z$, and its lower face is contained in the cap. By \eqref{eq:subadd} and by symmetry the magnetisation at the centre of a box all of whose faces are pinned plus is at most six times the magnetisation if only one face is pinned. So by \ref{I-GKS} $G_{\Gamma'}(\mathsf t,z_0)\ge M/6$. Moving from $z_0$ to $x_i$ along a bounded chain of boxes of radius $u$ and using \eqref{eq:harnack} we get \eqref{eq:captoxi}. Now \cref{lem:threepoint} at the point
$x_i$ gives $\psi(\mathsf a\conn\mathsf t)=G_{\Gamma'}(\mathsf a,\mathsf t)\ge c$. By \ref{F-FKG} all arms are joined to the cap with probability at least $c^{N_0}$.
\end{proof}

\paragraph{Trials}
The next lemma uses many disjoint tests. Consider a cluster $\cC$ that does not meet a given set $T$, for instance the set of labelled vertices. We explore $\cC$ and carry out a test whenever we arrive at one. Every test at which both $\cC$ and a cluster that is joined to $T$ have arms must fail. However, when we carry out the test we may not know yet that the second arm is joined to $T$; this connection may pass through other tests. We cannot condition on such a connection, because this would change the probabilities. The lemma overcomes this difficulty by comparing two filtrations.

\paragraph{Set-up}
Let $\Gamma$ be a finite graph, let $T$ be a set of vertices, and let $\phi$ be the random-cluster model on $\Gamma$ in which a subset of $T$ is wired. Let $E_i$, $i\in\cI$, be disjoint sets of edges, which we call \emph{holes}. The states of all other edges are given. An \emph{exterior cluster} is a cluster that is formed by these edges alone. A set of vertices \emph{touches} the hole $i$ if it contains an endpoint of an edge in $E_i$. For every $i\in\cI$ let $V_i$ be a set of vertices, let $\cJ_i$ be the set of all exterior clusters that meet $V_i$, and let $\cZ_i$ be an event that is determined by the given edges and the states of the edges in $E_i$; it must not depend on the edges in other holes. Finally let
$\mathcal R$ be a set of vertices, called the \emph{roots}, and let $\cC$ be the union of all clusters that meet $\mathcal R$. We assume:
\begin{enumerate}[label=(T\arabic*),ref=(T\arabic*),leftmargin=3.2em]
\item\label{T-prob} given the states of all edges outside $E_i$, the conditional probability of $\cZ_i$ is at least $\alpha\in(0,1)$;
\item\label{T-arms} if an exterior cluster touches the hole $i$, contains no vertex of $T$, and contains a root or touches another hole, then it belongs to $\cJ_i$.
\end{enumerate}
In the applications $V_i$ consists of one vertex of every arm of a test, and $\cZ_i$ is the event that the test is a success. Let $\mathsf{Vis}$ be the set of holes that are touched by $\cC$, and let $\mathsf{Con}$ be the set of all $i\in\mathsf{Vis}$ such that some member of $\cJ_i$ is joined to $T$.

\begin{lemma}[Trials]\label{lem:trials}
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{tr:contact} Suppose that $\cZ_i$ is the event that any two vertices of $V_i$ are joined by an open path whose edges belong to a given set $E_i^+\supseteq E_i$, which contains no edges of other holes. Let $w_i\in[0,1]$, $i\in\cI$, and $\mathsf m\ge0$, $\mathsf v>0$. Then
\begin{equation}\label{eq:trials}
  \phi\Bigl(\cC\cap T=\emptyset,\ \sum_{i\in\mathsf{Con}}w_i\ge\mathsf m,\ \sum_{i\in\mathsf{Vis}}w_i^2\le\mathsf v\Bigr)\le\exp\Bigl(-\frac{\alpha^2\mathsf m^2}{2\mathsf v}\Bigr).
\end{equation}
\item\label{tr:simple} Suppose that $\cZ_i$ implies that all vertices of $V_i$ are joined to $T$. Then $\phi(\cC\cap T=\emptyset,\ \abs{\mathsf{Vis}}\ge\mathsf m)\le(1-\alpha)^{\mathsf m}$ for all integers $\mathsf m\ge0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\step{The exploration} At every time the \emph{reached set} is the union of the clusters of the roots with respect to the edges whose states are known. If it meets $T$, we stop. Otherwise we choose the first hole, in a fixed order, that is touched by the reached set and has not been opened yet, and reveal all its edges; if there is none, we stop. Suppose that the hole $i$ is opened. The reached set contains an open path from a root to the hole $i$ that does not use edges of $E_i$. Its last part, after the last use of an edge of another hole, lies in an exterior cluster which touches the hole
$i$ and contains a root or touches another hole. By \ref{T-arms} it belongs to $\cJ_i$. If $\cC\cap T=\emptyset$, then at the end precisely the holes in $\mathsf{Vis}$ have been opened.

In the situation of \ref{tr:simple} the event $\cZ_i$ fails for every hole that is opened, if $\cC\cap T=\emptyset$. When the hole $i$ is opened, we learn whether $\cZ_i$ occurs, because this event is determined by the given edges and by $E_i$. By \ref{T-prob}, averaged over the holes that have not been opened yet, it fails with conditional probability at most $1-\alpha$ given the past. This proves \ref{tr:simple}.

\step{Two filtrations} For \ref{tr:contact} let $i_1,i_2,\dots$ be the holes in the order in which they are opened. Let $\cF_{n-1}$ be the information that is available immediately before $i_n$ is opened, and put $Z_n=\indic{\cZ_{i_n}}$ and $b_n=\phi(Z_n=1\mid\cF_{n-1})\ge\alpha$. So $Z_n$ is measurable with respect to $\cF_n$. Let $S$ be the union of all clusters that meet $T$, and let $\cG_{n-1}=\cF_{n-1}\vee\sigma(S)$. Let $I_n$ be the indicator of the event that some member of $\cJ_{i_n}$ is contained in $S$; it is measurable with respect to $\cG_{n-1}$. We claim that
\begin{equation}\label{eq:secondfiltration}
  \phi(Z_n=1\mid\cG_{n-1})\le b_n\qquad\text{if }I_n=0 .
\end{equation}
Let $S=A$ be given. This means that all edges between $A$ and its complement are closed and that every vertex in $A$ is joined inside $A$ to $T$. Since all wired vertices belong to $T\subseteq A$, the edges outside $A$ have the law of the random-cluster model on $\Gamma-A$ with free boundary conditions, conditioned on the revealed edges in $\Gamma-A$. If $I_n=0$, all vertices of $V_{i_n}$ lie outside $A$, and a path between two of them cannot meet $A$, because the edges that leave $A$ are closed. So on $\{S=A\}$ the event $\cZ_{i_n}$ occurs if and only if it occurs in the configuration in
which all edges with an endpoint in $A$ are closed. The conditional probability of the latter event in $\Gamma-A$ is not larger than the probability of $\cZ_{i_n}$ given $\cF_{n-1}$, by \ref{F-mon}, because $\cZ_{i_n}$ is increasing and we have closed edges and deleted vertices.

\step{A martingale and a supermartingale} Write $w(n)=w_{i_n}$ and
\[
  \mathsf A=\sum_nw(n)(b_n-Z_n),\qquad\mathsf B=\sum_nw(n)(1-I_n)(Z_n-b_n),\qquad\mathsf V=\sum_nw(n)^2 ,
\]
where the sums extend over all holes that are opened. The increments of $\mathsf A$ have conditional mean zero with respect to $(\cF_n)$, and by \eqref{eq:secondfiltration} the increments of $\mathsf B$ have nonpositive conditional means with respect to $(\cG_n)$. So the partial sums of $\mathsf A$ form a martingale, but those of $\mathsf B$ in general only a supermartingale. This is sufficient, because we only use exponents $\lambda\ge0$. Given the past, each increment takes values in an interval of length $w(n)$. So by Hoeffding's lemma, for $\lambda\ge0$,
\[
  \E\,e^{\lambda\mathsf A-\lambda^2\mathsf V/8}\le1,\qquad\E\,e^{\lambda\mathsf B-\lambda^2\mathsf V/8}\le1 .
\]
By the Cauchy--Schwarz inequality $\E\,e^{\lambda(\mathsf A+\mathsf B)/2-\lambda^2\mathsf V/8}\le1$. Let the event in \eqref{eq:trials} occur. If $I_n=1$, some member of $\cJ_{i_n}$ is joined to $T$, and another one belongs to $\cC$. Since $\cC\cap T=\emptyset$, they are not joined to each other, and $Z_n=0$. Hence
\[
  \mathsf A+\mathsf B=\sum_nw(n)I_n(b_n-Z_n)=\sum_nw(n)I_nb_n\ge\alpha\sum_{i\in\mathsf{Con}}w_i\ge\alpha\mathsf m,
\]
and $\mathsf V\le\mathsf v$. So the probability in question is at most $\exp(-\lambda\alpha\mathsf m/2+\lambda^2\mathsf v/8)$, and $\lambda=2\alpha\mathsf m/\mathsf v$ gives \eqref{eq:trials}.
\end{proof}

In the applications $T$ is the set of all vertices with label $\lB$, say. Vertices with a soft label are not wired. This is why we allow that only a subset of $T$ is wired.

\subsection{The boundary of a neutral cluster}
\label{sec:neutralboundary}

We now consider a neutral set at two scales: blocks of side length $k$ and cubes that consist of $J^3$ such blocks. In this subsection $\mathfrak b_y=\mathfrak b_y^{(k)}$, $y\in\Z^3$, are the $k$-blocks from \cref{sec:goodblocks}. For an integer $J$ and $m\in\Z^3$ let
\[
  \Theta_m=Jm+\{0,\dots,J-1\}^3\subset\Z^3 .
\]
This is a cube of $J^3$ indices $y$. The idea is as follows. In a box with side length of order $J$ around a cube $\Theta_m$ at the boundary of a large cluster $\cC$ let $\mathsf v$ be the number of $k$-blocks that are visited by $\cC$, and let $\mathsf s$ be the number of visited blocks next to the unvisited exterior. By the isoperimetric inequality $\mathsf s$ is at least of order $\mathsf v^{2/3}$, and $\mathsf v$ is at least of order $J$. In \eqref{eq:trials} we have at least of order $\mathsf s$ contacts and at most of order $\mathsf v$ trials. So we gain a factor whose logarithm is at least of order $\mathsf s^2/\mathsf v\ge c\,\mathsf v^{1/3}\ge cJ^{1/3}$ for every cube. If
$J$ is large, this is more than the entropy of the choice of the cubes.

\begin{proposition}[Boundary cubes]\label{prop:boundarycubes}
If $K_1$ is sufficiently large, there are $J_*$ and $c>0$ such that the following holds for all $J\ge J_*$, for all $r\ge10\rho_3$ in the definition of the cells, and for all admissible labels $f$. Let $\mathfrak K$ be a union of sets $\mathfrak K_i$ of diameter at most $10k$, let $\mathcal R\subseteq\mathfrak K$ be a set of vertices, let $\cC$ be the union of the clusters that meet $\mathcal R$, and let $\cA=\{y\in\Z^3:\mathfrak b_y\cap\cC\ne\emptyset\}$. Let $\cT\subset\Z^3$ be a finite set with $\abs{m-m'}\ge30$ for different elements, such that for every $m\in\cT$ the union of the blocks
$\mathfrak b_y$ with $y\in\Theta_{m'}$, $\abs{m'-m}\le10$, has distance at least $r$ from the lateral columns and meets at most one of the sets $\mathfrak K_i$. Let $\cE(\cT)$ be the event that
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{bc:neutral} $\cC$ is neutral for $f$;
\item\label{bc:long} every connected component of $\cA$ has diameter at least $20J$;
\item\label{bc:outer} for every $m\in\cT$ the cube $\Theta_m$ meets $\cA$, and there is a neighbour $m'$ of $m$ such that $\Theta_{m'}$ is contained in the infinite component of $\Z^3\setminus\cA$.
\end{enumerate}
Then $\PP_f(\cE(\cT)\mid\omega_{E(\mathfrak K)})\le\exp(-cJ^{1/3}\abs\cT)$, where $E(\mathfrak K)$ is the set of all edges with both endpoints in the same set $\mathfrak K_i$, and $\omega_{E(\mathfrak K)}$ denotes the states of these edges.
\end{proposition}

We shall also need two elementary facts about finite sets of cubes.

\begin{lemma}[Isoperimetry]\label{lem:isoperimetry}
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{is:relative} Let $\mathfrak Q\subset\Z^3$ be a cube and $\cU\subset\mathfrak Q$ with $\abs\cU\le\abs{\mathfrak Q}/2$. There are at least $c\abs\cU^{2/3}$ pairs of neighbours in $\mathfrak Q$ with exactly one element in $\cU$.
\item\label{is:boundary} Let $\cM\subset\Z^3$ be finite and connected, and let $\widehat\cM$ be the union of $\cM$ and the finite components of its complement. The set $\partial\cM$ of all $m\in\widehat\cM$ with a neighbour outside $\widehat\cM$ is a $\star$-connected subset of $\cM$ with at least $c(\diam\cM+\abs\cM^{2/3})$ elements.
\end{enumerate}
\end{lemma}

\begin{proof}
If $n_1,n_2,n_3$ are the numbers of elements of the three projections of a finite set $\cU$ to the coordinate planes, then $\abs\cU^2\le n_1n_2n_3$ by the inequality of Loomis and Whitney \cite{LoomisWhitney}. So one of the projections has at least $\abs\cU^{2/3}$ elements. Let $q$ be the side length of $\mathfrak Q$ in \ref{is:relative}. At most $\abs\cU/q\le2^{-1/3}\abs\cU^{2/3}$ of the lines that belong to this projection are entirely contained in $\cU$, and every other one contains a pair as in the statement.

In \ref{is:boundary} the set $\widehat\cM$ and its complement are connected. An element of $\widehat\cM$ with a neighbour outside $\widehat\cM$ belongs to $\cM$, because otherwise it would belong to the infinite component of the complement. So $\partial\cM\subseteq\cM$, and it is $\star$-connected by \cref{lem:cuts}. Every line that meets $\widehat\cM$ contains an extremal point of $\widehat\cM$, and this point belongs to $\partial\cM$. This gives the bound $\abs{\widehat\cM}^{2/3}$. Finally, if $\cM$ has diameter $n$ in the direction $e_i$, each of the $n+1$ planes perpendicular to $e_i$ that
meet $\cM$ contains an element of $\partial\cM$.
\end{proof}

\begin{proof}[Proof of \cref{prop:boundarycubes}]
In this proof ``numerical'' constants are independent of $K_1$; the other constants may depend on $K_1$, but not on $J$. All statements refer to the conditional law given $\omega_{E(\mathfrak K)}$. By \ref{F-markov} this only changes the graph near $\mathfrak K$, and no test below will be made there. As in the proof of \cref{lem:tests} we delete the closed edges in $E(\mathfrak K)$ and contract the open ones; a contracted set has a label if one of its vertices has it, and a hard label if one of its vertices has a hard label. All graphs below are subgraphs of the graph that remains, also the graphs of the random-cluster models that we get from \cref{lem:oneside}. An edge with unknown state that becomes a loop by the contraction is open with probability $p$, independently of all other edges, and it has no influence on the clusters.

\step{The outer cut} Let $\widehat\cA$ be the complement of the infinite component of $\Z^3\setminus\cA$, and let $\partial\widehat\cA$ be the set of all pairs $(y,y')$ of neighbours with $y\in\widehat\cA$ and $y'\notin\widehat\cA$. Then $y\in\cA$ for every such pair. Suppose that $\cE(\cT)$ occurs, and let $m\in\cT$. For an integer $h$ let $B_m(h)$ be the set of all $y\in\Z^3$ with $\abs{y-Jm}\le h$, and let
\[
  \mathsf v_m(h)=\abs{\cA\cap B_m(h)},\qquad\mathsf s_m(h)=\#\{(y,y')\in\partial\widehat\cA:y\in B_m(h)\}.
\]
Let $3J\le h\le5J$. By \ref{bc:long} a component of $\cA$ that meets $\Theta_m$ leaves $B_m(h)$, so $\mathsf v_m(h)\ge J$. We apply \cref{lem:isoperimetry}\ref{is:relative} to $\mathfrak Q=B_m(h)$ and to the smaller one of the two sets $\widehat\cA\cap\mathfrak Q$ and $\mathfrak Q\setminus\widehat\cA$. The first one has at least $\mathsf v_m(h)$ elements, and the second one contains $\Theta_{m'}$ with $J^3\ge c\,\mathsf v_m(h)$ elements. Hence, with numerical constants,
\begin{equation}\label{eq:sversusv}
  c\,\mathsf v_m(h)^{2/3}\le\mathsf s_m(h)\le6\,\mathsf v_m(h),\qquad J\le\mathsf v_m(h)\le CJ^3 .
\end{equation}
Let $b=\ceil{C_0\log J}$ with a large numerical constant $C_0$. There is $h_m\in[3J,4J]\cap(3J+b\Z)$ such that
\begin{equation}\label{eq:holedoubling}
  \mathsf v_m(h_m+b)\le2\mathsf v_m(h_m),\qquad\mathsf s_m(h_m+b)\le2\mathsf s_m(h_m);
\end{equation}
otherwise the product $\mathsf v_m(h)\mathsf s_m(h)$ would be multiplied at least by $2^{J/b-1}$ between $3J$ and $4J$, which contradicts \eqref{eq:sversusv} for large $J$. Put $\mathsf v_m=\mathsf v_m(h_m)$ and $\mathsf s_m=\mathsf s_m(h_m)$. Let $\cY_m$ be the set of all $y\in B_m(h_m)$ with $(y,y')\in\partial\widehat\cA$ for some $y'$. So $\mathsf s_m/6\le\abs{\cY_m}\le\mathsf s_m$.

\step{The number of cuts} We claim that for given $h_m$ and $\mathsf s_m$ there are at most $C_1^{\mathsf s_m}$ possibilities for the set of all pairs $(y,y')\in\partial\widehat\cA$ with $y\in B_m(h_m)$, where $C_1$ is numerical. Let $\widehat\cA_1,\widehat\cA_2,\dots$ be the components of $\widehat\cA$. Each of them has a connected complement, since every other component has a neighbour in the infinite component of $\Z^3\setminus\cA$. By \cref{lem:cuts} the set $\partial\widehat\cA_i$ of its boundary pairs is connected, if two pairs are called adjacent when they lie in a common unit square. It has at least $20J$
elements by \ref{bc:long}. Consider all pairs in $\partial\widehat\cA$ with $y\in B_m(h_m+b)$, and the connected components of this set which contain a pair with $y\in B_m(h_m)$. Each of them has at least $b/2$ elements, because it contains one of the sets $\partial\widehat\cA_i$ or a pair with $\abs{y-Jm}\ge h_m+b-1$. Together they have at most $2\mathsf s_m$ elements. So there are at most $4\mathsf s_m/b$ components. Each is determined by one of its pairs, for which there are at most $CJ^3$ possibilities, and by at most $C^j$ possibilities for a connected set with $j$ elements. The sizes $j$ can be chosen in at
most $2^{2\mathsf s_m+1}$ ways. Since $(CJ^3)^{4\mathsf s_m/b}\le C^{\mathsf s_m}$, the claim follows.

\step{Types of places} For $y\in\cY_m$ let $z=ky$ be the centre of the block $\mathfrak b_y$. We say that $y$ is \emph{usable} if the distance of $z$ from $\mathfrak K$ is at least $10\rho_3$. By assumption all but a numerical number of elements of $\cY_m$ are usable, hence at least $\mathsf s_m/12$ of them if $J$ is large. Every usable place has at least one of the following types.
\begin{itemize}
\item The types $(\mathrm{cap},\lB)$ and $(\mathrm{cap},\lT)$: the distance of $z$ from the lower, or the upper, cap is at most $\rho_{\mathrm c}$.
\item The types $(\mathrm{label},\lB)$ and $(\mathrm{label},\lT)$: $y$ has none of the previous types, and there is a vertex with the label $\Bs$, or $\Ts$, at distance at most $\rho_{\mathrm s}$ from $z$.
\item The types $(\mathrm{contact},\lB)$ and $(\mathrm{contact},\lT)$: $y$ has none of the previous types, and $X_f$, or $Y_f$, meets $B(z,\rho_0)$. Both may be true.
\item The \emph{irregular} type: all places that have none of the other types.
\end{itemize}
Moreover, we divide $\Z^3$ into a numerical number of classes such that the boxes $B(ky,10\rho_3)$ with $y$ in the same class are disjoint. For a type and a class let $F_m$ be the set of all usable places $y\in\cY_m$ that have this type and belong to this class. So for every $m\in\cT$ there are a type and a class with $\abs{F_m}\ge c_1\mathsf s_m$, where $c_1$ is numerical. Hence there are a type, a class and a set $\cT'\subseteq\cT$ with $\abs{\cT'}\ge c\abs\cT$, where $c$ is numerical, such that $\abs{F_m}\ge c_1\mathsf s_m$ for all $m\in\cT'$.

Let $\bar{\mathsf v}_m$ and $\bar{\mathsf s}_m$ be the powers of $2$ with $\bar{\mathsf v}_m\le\mathsf v_m<2\bar{\mathsf v}_m$ and $\bar{\mathsf s}_m\le\mathsf s_m<2\bar{\mathsf s}_m$. There are at most $C2^{\abs\cT}(CJ\log^2J)^{\abs\cT}$ possibilities for the type, the class, the set $\cT'$ and the numbers $h_m,\bar{\mathsf v}_m,\bar{\mathsf s}_m$, $m\in\cT'$. We take a union bound over these possibilities: for fixed values of all these data we estimate the probability that $\cE(\cT)$ occurs, that the numbers have the given values, and that $\abs{F_m}\ge c_1\mathsf s_m$ for
all $m\in\cT'$. We do not condition on anything else; in particular we do not require that the given type is the most frequent one. So it is enough to show that for every choice of these data the probability of this event is at most
\begin{equation}\label{eq:perchoice}
  \exp\bigl(-cJ^{1/3}\abs{\cT'}\bigr),
\end{equation}
if $J$ is large. We fix such a choice. By \eqref{eq:sversusv}
\begin{equation}\label{eq:sizes}
  \bar{\mathsf s}_m\ge cJ^{2/3},\qquad\frac{\bar{\mathsf s}_m^2}{\bar{\mathsf v}_m}\ge cJ^{1/3}.
\end{equation}

\step{Irregular places} Let $y\in F_m$ be irregular, and let $(y,y')\in\partial\widehat\cA$. Then there is no label at distance at most $\rho_{\mathrm s}$ from $z$, and $X_f\cup Y_f$ does not meet $B(z,\rho_0)$. Consider the graph $\Gamma$ that arises if $X_f$ and $Y_f$ are deleted. Since $\rho_0=22k$, the blocks $\mathfrak b_y$ and $\mathfrak b_{y'}$ are complete in $\Gamma$. A cluster in $\cC$ that meets $\mathfrak b_y$ contains a root, and therefore its diameter is at least $k/4$. So if both blocks were good, $\cC$ would contain the core of $\mathfrak b_y$ by \ref{B-long} and hence the core of $\mathfrak b_{y'}$ by \ref{B-core}, and $y'$ would belong to $\cA$.
So $\mathfrak b_y$ or $\mathfrak b_{y'}$ is bad. By \cref{lem:oneside}, given $X_f$ and $Y_f$ the edges of $\Gamma$ have the law $\phi_\Gamma^{\free}$. By \ref{B-prob} the conditional probability that given $j$ complete blocks are all bad is at most $\eta(k)^{j/C}$. We take a union bound over all possible values of the cuts in the sets $B_m(h_m)$, $m\in\cT'$, which are counted in Step~2, and over all subsets of their places. So the probability is at most
\[
  \prod_{m\in\cT'}\ \sum_{s\ge cJ^{2/3}}C^{s}\,\eta(k)^{c\,s}\le\exp\bigl(-cJ^{2/3}\abs{\cT'}\bigr),
\]
if $K_1$ is so large that $\eta(k)$ is smaller than a numerical constant. This is the first condition on $K_1$; the second one is in the proof of \cref{prop:segments}.

\step{Places that are retained} Now let the type belong to the symbol $\lB$; the other case is symmetric. Let $\rho=\rho_3,\rho_2,\rho_1$ for the types $(\mathrm{cap},\lB)$, $(\mathrm{label},\lB)$, $(\mathrm{contact},\lB)$, respectively. Since $f$ is admissible and $r\ge10\rho_3$, there is no label $\lT$ at distance less than $9\rho$ from $z=ky$ for $y\in F_m$. We call $y\in F_m$ \emph{retained} if $Y_f$ does not meet $B(z,5\rho)$.

Reveal $X_f$. If it contains a root, the event in question does not occur. Otherwise reveal the clusters of the roots in the remaining graph. If one of them contains a label, the event does not occur either, and we stop. Otherwise, by \cref{lem:oneside} and \ref{F-markov}, the remaining edges have the law of a random-cluster model on a subgraph in which only vertices with label $\Th$ are wired. The sets $F_m$ are known, because the types that belong to the symbol $\lB$ are defined in terms of $\cC$, $X_f$, the caps and the labels; it is not important whether a place also has the type $(\mathrm{contact},\lT)$. The place $y$ is certainly retained if in the remaining graph no open path crosses the annulus between $B(z,5\rho)$ and $\partial B(z,9\rho)$. By \eqref{eq:countcrossings} this has probability at least $\kappa>0$, given all edges outside this annulus. The annuli for different places are disjoint. So the number of retained places in $F_m$ is stochastically larger than a binomial variable with
parameters $\abs{F_m}$ and $\kappa$, and for different $m$ these bounds are independent. Therefore the probability that for more than $\frac14\abs{\cT'}$ of the indices $m\in\cT'$ fewer than $\frac\kappa2\abs{F_m}$ places in $F_m$ are retained is at most
\[
  2^{\abs{\cT'}}\exp\bigl(-c\,\kappa\,J^{2/3}\abs{\cT'}\bigr)\le\exp\bigl(-c'J^{2/3}\abs{\cT'}\bigr).
\]

\step{Places that are not eligible} For the next two steps we start again and reveal $Y_f$ only. Let $\Gamma$ be the graph that remains if $Y_f$ is deleted. By \cref{lem:oneside} its edges have the law of the random-cluster model in which the vertices with label $\Bh$ are wired, without any condition. Let $\cY$ be the set of all $y$ in the chosen class with the following properties: $y\in B_m(h_m)$ for some $m\in\cT'$; the block $\mathfrak b_y$ contains a vertex without hard label; the point $z=ky$ has distance at least $10\rho_3$ from $\mathfrak K$; its position relative to the caps and the labels is the one required for the chosen type; and $Y_f$ does not meet $B(z,5\rho)$. Except for the last one these conditions only concern the position of $y$. The second one is needed because $\cC$ is not known at this moment, and $\cY$
also contains places that are not met by $\cC$. For $y\in F_m$ it is satisfied, since $\cC$ meets $\mathfrak b_y$ and contains no labelled vertex. So all retained places in $F_m$ belong to $\cY$.

For every
$y\in\cY$ we carry out a test with centre $z=ky$ in $\Gamma$: a cap test, a label test or a contact test. The random radii of the different tests are independent of each other and of the configuration. The assumptions of these tests are satisfied. Consider first the type $(\mathrm{cap},\lB)$. The lower cap is the whole set $\{z\le L\}$, and the distance of $z$ from it is at most $\rho_{\mathrm c}$; this gives $z_3\le L+\rho_{\mathrm c}$. Since $\mathfrak b_y$ contains a vertex without hard label, we have $z_3>L-k/2$. So $\abs{z_3-L}\le\rho_{\mathrm c}$. We delete all vertices below the height $L$ from $\Gamma$; they have the same hard label as all their neighbours, so this
does not change anything, see \cref{sec:box}. Then the cap of the test is the layer of height $L'=L$, and its vertices are wired. In a label test $\mathfrak S$ is the set of vertices with label $\Bs$, and since $f'$ is constant on cells, a labelled vertex at distance at most $\rho_{\mathrm s}$ from $z$ belongs to a cube of side length $\rho_{\mathrm s}$ with the same label, which is contained in $B(z,2\rho_{\mathrm s})=B(z,\rho_2/2)$.

Let $\eps>0$, and let $\alpha$ be the constant of \cref{lem:tests}. Since the boxes $W_z$ are disjoint, \cref{lem:tests}\ref{te:eligible} implies that $j$ given places belong to $\cY$ and have records that are not eligible with probability at most $\eps^j$. Summing over all possible cuts as in Step~4 we find: the probability that for more than $\frac14\abs{\cT'}$ of the indices $m\in\cT'$ the set $F_m$ contains at least $\frac\kappa4\abs{F_m}$ places that are retained and not eligible is at most
\[
  2^{\abs{\cT'}}\Bigl(\sum_{s\ge cJ^{2/3}}C^s\eps^{c\kappa s}\Bigr)^{\abs{\cT'}/4}\le\exp\bigl(-cJ^{2/3}\abs{\cT'}\bigr),
\]
if $\eps$ is small enough. Here the constant $C$ is numerical, and $\eps$ is chosen after $\kappa$.

\step{Trials} If the exceptional events of the last two steps do not occur, there is a set $\cT''\subseteq\cT'$ with $\abs{\cT''}\ge\frac12\abs{\cT'}$ such that for $m\in\cT''$ at least $\frac\kappa4\abs{F_m}\ge c\,\bar{\mathsf s}_m$ places $y\in F_m$ belong to $\cY$ and have eligible records. We sum over the at most $2^{\abs{\cT'}}$ possibilities for $\cT''$. Reveal $Y_f$, the radii and all edges outside the sets $E(D_z)$, and then also the edges in $E(D_z)$ if the record is not eligible or if $y\notin\bigcup_{m\in\cT''}B_m(h_m)$. We apply \cref{lem:trials} to the remaining holes $E(D_z)$. Here $T$ is the set of all vertices with label
$\lB$, $\cZ$ is the event that the test is a success, the sets $V$ consist of one vertex of every arm, and $E^+=E(W_z)$. Since the boxes $W_z$ are disjoint, $E(W_z)$ contains no edges of other holes, and $\cZ$ is determined by the given edges and the edges of its own hole. The assumption \ref{T-prob} is \cref{lem:tests}\ref{te:success}. For \ref{T-arms} note that the roots and the other holes lie outside $W_z$. So an exterior cluster that touches the hole and contains a root or touches another hole contains an arm, unless it contains a vertex of the cap in a cap test, and then it meets $T$.

Let $m\in\cT''$, and let $y\in F_m$ be a place that belongs to $\cY$ and has an eligible record. Its hole has not been read in advance. It is visited, because $\cC$ meets $\mathfrak b_y$ and $\cC\cap\mathfrak b_y\subseteq D_z$: the vertices of $\cC$ carry no label and do not belong to $Y_f$, so they are vertices of $\Gamma$ in $B(z,k)$. In a cap test the block $\mathfrak b_y$ itself may also contain vertices below the height $L$, which have been deleted. For every $m\in\cT''$ there are at least $c\,\bar{\mathsf s}_m$ places of this kind. For the types $(\mathrm{cap},\lB)$ and $(\mathrm{label},\lB)$ a success joins all arms to $T$. So \cref{lem:trials}\ref{tr:simple} gives the bound
\[
  (1-\alpha)^{c\sum_{m\in\cT''}\bar{\mathsf s}_m}\le\exp\bigl(-cJ^{2/3}\abs{\cT'}\bigr).
\]
Let the type be $(\mathrm{contact},\lB)$. For each of the places $y$ just described there is an open path in $\Gamma$ from a vertex with label $\lB$ to $B(z,\rho_0)\subset D_z$. It starts outside $W_z$, because there are no labels in $W_z$. So it contains an arm which is joined to $T$, and the hole belongs to $\mathsf{Con}$. We use the weights $w=\bar{\mathsf s}_m/(12\bar{\mathsf v}_m)\le1$ for all holes with $y\in B_m(h_m)$. Then
\[
  \sum_{\mathsf{Con}}w\ge c\sum_{m\in\cT''}\frac{\bar{\mathsf s}_m^2}{\bar{\mathsf v}_m}.
\]
If a hole with $y\in B_m(h_m)$ is touched by $\cC$, there is an element of $\cA$ at distance at most $2\rho_1/k+2\le b$ from $y$, and for different $y$ in the same class these elements are different. So by \eqref{eq:holedoubling} at most $\mathsf v_m(h_m+b)\le4\bar{\mathsf v}_m$ holes that belong to $m$ are touched, and
\[
  \sum_{\mathsf{Vis}}w^2\le C\sum_{m\in\cT''}\bar{\mathsf v}_m\,\frac{\bar{\mathsf s}_m^2}{\bar{\mathsf v}_m^2}=C\sum_{m\in\cT''}\frac{\bar{\mathsf s}_m^2}{\bar{\mathsf v}_m}.
\]
By \eqref{eq:trials} the probability is at most $\exp(-c\sum_{m\in\cT''}\bar{\mathsf s}_m^2/\bar{\mathsf v}_m)$, and with \eqref{eq:sizes} we get \eqref{eq:perchoice}. Here $c$ depends on $\alpha$ and $\kappa$, but not on $J$. So for large $J$ the factors $2^{\abs{\cT'}}$ and the number of choices in Step~3 are absorbed.
\end{proof}

From now on $K_1$ is fixed, and we choose $J_0$ in \eqref{eq:rk} so large that $J_0\ge J_*$ and that the estimates below are true.

\subsection{Proofs of the estimates}
\label{sec:neutralproofs}

\paragraph{Roots}
A cell has of order $r^3$ vertices, so we should not take a union bound over its vertices. Instead we read the edges in an annulus. Let $\mathfrak b$ be a $k$-block with centre $z$ and let $\mathfrak K=B(z,5k)\setminus B(z,2k-1)$. We say that a cluster of the subgraph induced by $\mathfrak K$ is a \emph{crossing} if it meets both $\partial B(z,2k)$ and $\partial B(z,5k)$ and contains no vertex labelled by $f$. Let $\mathsf n(\mathfrak b)$ be the number of crossings. We claim that
\begin{equation}\label{eq:rootcount}
  \PP_f\bigl(\mathsf n(\mathfrak b)\ge j\bigm|\text{all edges outside }E(\mathfrak K)\bigr)\le(1-\kappa)^j\qquad(j\ge0)
\end{equation}
for all blocks at distance at least $r$ from the lateral columns. To see this, reveal first the clusters in $\mathfrak K$ that contain a vertex with a hard label, and then, in a fixed order, the clusters in $\mathfrak K$ of the vertices of $\partial B(z,2k)$, one after the other. Consider a time at which some of these clusters have been revealed completely. Let $P'$ and $Q'$ be the sets of all vertices of $\partial B(z,2k)$ and of $\partial B(z,5k)$ that do not belong to them, and let $\psi$ be the conditional law, under the prior, of the edges in the remaining graph. This is a random-cluster model whose boundary condition is a partition of a subset of $P'\cup Q'$. Under $\PP_f$ these edges have the law $\psi$ conditioned on the event that $f$ is compatible, and this is a decreasing event. The event that there is a further crossing is not monotone: an additional open edge can complete a crossing, but it can also join a crossing to a vertex with a soft label. However, if there is a further crossing, then $P'\conn Q'$ in the remaining graph, and this event is increasing. So by \ref{F-FKG} and the first part of \eqref{eq:countcrossings}, with $k$ in place of $s$,
\begin{align*}
  \psi(\text{there is a further crossing}\mid f\text{ is compatible})&\le\psi(P'\conn Q'\mid f\text{ is compatible})\\
  &\le\psi(P'\conn Q')\le1-\kappa .
\end{align*}
We use this bound after the first part of the exploration, and then every time a crossing has been revealed. This gives \eqref{eq:rootcount} by induction on $j$.

If a neutral cluster meets $\mathfrak b$ and a vertex at distance at least $5k$ from $z$, it contains a crossing. So we can take a vertex of this crossing as a root. If $\mathfrak b^1,\dots,\mathfrak b^n$ are blocks such that the corresponding annuli are disjoint, then \eqref{eq:rootcount} and successive conditioning give $\E_f\prod_i\mathsf n(\mathfrak b^i)\le C^n$.

\begin{proof}[Proof of \cref{prop:neutral}]
We take $J=J_0$. Since $r=10^3J_0k$, the sets of cubes $\Theta_m$ that meet different sets $V_i$ have large distances from each other. We may omit all indices $i$ for which $a_i+n_i$ is smaller than a given constant. Consider the other ones. The vertex of $v_i$ in the definition of $F_i$ belongs to one of a bounded number of $k$-blocks $\mathfrak b^i$; we fix one of them for every $i$. Given the edges in the corresponding annuli $\mathfrak K_i$, we choose one crossing for every $i$, and a root $x_i\in\mathfrak K_i$ in it. Let $\mathcal R=\{x_1,\dots,x_m\}$. It is enough to estimate the conditional probability that the clusters
$\cC_i$ of $x_i$ have the properties required in $F_i$; then we sum over the $\prod_i\mathsf n(\mathfrak b^i)$ choices and take the expectation.

Let $\cM_i$ be the set of all $m$ such that $\Theta_m$ meets $\{y:\mathfrak b_y\cap\cC_i\ne\emptyset\}$. This is a connected set. The ratio of the side lengths of a cell and of a cube $\Theta_m$ is bounded from above and below. So by \cref{lem:isoperimetry}\ref{is:boundary} $\partial\cM_i$ has at least $c(a_i+n_i^{2/3})$ elements. Since $V_i$ is a box and the sets $V_i$ have distance at least three from each other, the complement of the union of all filled sets $\widehat\cM_i$ is connected. So for $m\in\partial\cM_i$ there is a neighbour $m'$ for which $\Theta_{m'}$ is contained in the infinite component of
$\Z^3\setminus\cA$. Choose a maximal set $\cT_i\subseteq\partial\cM_i$ with $\abs{m-m'}\ge30$ for different elements; then $\abs{\cT_i}\ge c\abs{\partial\cM_i}$. Let $\cT=\bigcup_i\cT_i$. The event $\cE(\cT)$ of \cref{prop:boundarycubes} occurs, if the constant at the beginning is large. So for given sets $\partial\cM_i$ with $n_i'$ elements the probability is at most $\exp(-cJ_0^{1/3}\sum_in_i')$. The set $\partial\cM_i$ is $\star$-connected and contains an element at distance at most $n'_i$ from the cube of the root. So there are at most $C^{n_i'}$ possibilities for it, with a numerical constant. If $J_0$ is large, we get
\[
  \prod_i\ \sum_{n'\ge c(a_i+n_i^{2/3})}C^{n'}e^{-cJ_0^{1/3}n'}\le\prod_iC\exp\bigl(-c(a_i+n_i^{2/3})\bigr).\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{prop:segments}]
For $j\in J_i$ let $z_{ij}$ be a point with coordinates in $k\Z$ whose distance from the centre of the cell $C(u_i,j)$ is at most $k$, and let $\mathfrak b_{ij}$ be the $k$-block with centre $z_{ij}$. Let $\cL_{ij}$ be the event that there is an open path from $\mathfrak b_{ij}$ to $\partial B(z_{ij},100J_0k)$ in this box, which is contained in the cell.

\step{Most blocks have long arms} Let $\Gamma$ be the graph that remains if $X_f$ and $Y_f$ are deleted. If $F_i$ occurs, the cells $C(u_i,j)$ with $j\in J_i$ contain no vertex of $X_f$ and $Y_f$, and $\Gamma$ is homogeneous in them. Given $X_f$, $Y_f$ and the edges outside the cell, $\cL_{ij}$ fails with probability at most $Ce^{-cK_1}$. Indeed, consider the scales $2^lk$, $l\ge0$, up to $50J_0k$. By \cref{prop:longpaths} there is at every scale an open path from $B(z_{ij},2^lk/8)$ to $\partial B(z_{ij},2^{l+2}k)$, and the paths for successive scales are joined to each other, except with probability at most
$\sum_lC\exp(-c2^lK_1)$. So, if $K_1$ was chosen large enough, the probability that $F_i$ occurs for all $i$ and that for the indices $i$ in a given set $\cI_1$ at least $d_i/2$ of the events $\cL_{ij}$ fail is at most
\[
  \prod_{i\in\cI_1}2^{d_i}(Ce^{-cK_1})^{d_i/2}\le\prod_{i\in\cI_1}e^{-d_i}.
\]

\step{Many long arms} Let $\cI_2$ be the complement of $\cI_1$. For $i\in\cI_2$ there is a set $J_i'\subseteq J_i$ with $\ceil{d_i/2}$ elements such that $\cL_{ij}$ occurs for $j\in J_i'$. We sum over these sets. Let $\mathcal R$ be the union of the blocks $\mathfrak b_{ij}$ with $i\in\cI_2$ and $j\in J'_i$, and apply \cref{prop:boundarycubes} with $J=J_0$ and $\mathfrak K=\mathcal R$. Every component of $\cA$ contains the index of some block $\mathfrak b_{ij}$ and has diameter at least $20J_0$. Let $\cM_i$ be the set of all $m$ for which $\Theta_m$ meets $\cA\cap\{y:\mathfrak b_y\cap V_i\ne\emptyset\}$, and let
$\widehat\cM_i$ and $\partial\cM_i$ be defined as in \cref{lem:isoperimetry}; here $\cM_i$ may have several components. Consider the line in the direction $e_1$ through the cube that belongs to $z_{ij}$. Its last element in $\widehat\cM_i$ belongs to $\partial\cM_i$. For different $j$ these elements are different, because $W$ is much larger than $J_0k$. So $\partial\cM_i$ has at least $d_i/2$ elements. Every component of $\widehat\cM_i$ contains the cube of some $z_{ij}$. The boundary of a component with $n'$ elements is $\star$-connected and contains an element at distance at most $n'$ from this cube. So there are at most
$2^{d_i}C^{n_i'}\le C^{n_i'}$ possibilities for a set $\partial\cM_i$ with $n_i'\ge d_i/2$ elements: we choose the first block $\mathfrak b_{ij}$ in every component, the sizes of the boundaries, and then the boundaries. As in the last proof we choose $\cT_i\subseteq\partial\cM_i$ with $\abs{\cT_i}\ge cn_i'$ and obtain the bound
\[
  \prod_{i\in\cI_2}2^{d_i}\sum_{n'\ge d_i/2}C^{n'}e^{-cJ_0^{1/3}n'}\le\prod_{i\in\cI_2}e^{-d_i},
\]
if $J_0$ is large. Finally we combine the two steps. For given $\cI_1$ the probability is at most the minimum of the two products, hence at most the square root of their product. We sum over the at most $2^m$ sets $\cI_1$.
\end{proof}

\begin{proof}[Proof of \cref{prop:unconfined}]
We may assume that $P/r$ is large. Let $a_1=\floor{P/(20r)}$. First let $2^la\le a_1$ with $l\ge0$. If the cluster meets a cell at distance at least $2^la$ from $v$, but none at distance at least $2^{l+1}a$, it is contained in $C_{2^{l+1}a}(v)$, which is central, and \cref{prop:neutral} with $m=1$ gives the bound $Ce^{-c2^la}$. So it is enough to show that the event in the proposition has probability at most $C\exp(-c\sqrt{P/r})$ for $a=a_1$.

Let a neutral cluster $\cC$ meet $v$ and a cell at distance at least $a_1$ from $v$. As in the proof of \cref{prop:neutral} we fix a $k$-block in $v$, the edges in the corresponding annulus and a root in $\cC$; the expected number of choices is bounded. Let $J$ be the maximum of $J_*$ and $\ceil{\log^4(P/r)}$, and let $\cM$ be the set of all $m$ such that $\Theta_m$ contains some $y$ with $\mathfrak b_y\cap\cC\ne\emptyset$. Let $N$ be the integer part of $a_1r/(100Jk)$; it is at least $c(P/r)/\log^4(P/r)$.

Suppose first that $\cC$ contains vertices at horizontal distance at least $a_1r/2$ from $v$. The horizontal projection of $\cM$ is a connected set. So for $i=1,\dots,N$ there is an element $m_i\in\cM$ whose horizontal projection has distance $i$ from the projection of the cube of the root. We may take the highest $m_i$ with this projection. Then all cubes above $m_i$ are not visited, and for $m'=m_i+e_3$ the cube $\Theta_{m'}$ is contained in the infinite component of $\Z^3\setminus\cA$. In the second case $\cC$ has a large vertical extension, but all its vertices have horizontal distance less than $a_1r/2$ from $v$. Then for
$i=1,\dots,N$ there is an element of $\cM$ at vertical distance $i$ from the cube of the root, and we take the one with the largest first coordinate; now $m'=m_i+e_1$ has the same property. In both cases let $\cT$ be the set of all $m_i$ with $i$ divisible by $30$. The cubes are far from the lateral columns. There are at most $(CP/r)^{3N}$ possibilities for $\cT$. So by \cref{prop:boundarycubes} the probability is at most
\[
  C\,(CP/r)^{3N}\exp(-cJ^{1/3}N)\le C\exp(-N)\le C\exp(-c\sqrt{P/r}\,),
\]
because $J^{1/3}\ge\log^{4/3}(P/r)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:fixedbeta}]
In this proof all constants may depend on $\beta$, and hence on $R$, $k$ and $r$. We need \cref{prop:boundarycubes} also near the lateral columns, but only for $f=\alpha$ and for a single root $x$, that is, for $\mathfrak K=\mathcal R=\{x\}$. Then $E(\mathfrak K)$ is empty, and no states of edges are prescribed. We first show that there are $J_\beta$ and $c_\beta>0$ such that for $J\ge J_\beta$
\begin{equation}\label{eq:lateralcubes}
  \PP_\alpha(\cE(\cT))\le\exp(-c_\beta J^{1/3}\abs\cT)
\end{equation}
without the assumption on the distance of the cubes from the lateral columns. Steps~1 and 2 of the proof of \cref{prop:boundarycubes} remain unchanged. In Step~3 we add two types. A usable place $y$ with $z=ky$ is \emph{lateral} if the distance of $z$ from the lateral columns is less than $2r$. For such a place let $\mathfrak Q_y$ be the set of all vertices in $B(z,3r)$ without a hard label. Since $\cC$ meets $\mathfrak b_y$, this block contains a vertex $v$ without hard label. So $\mathfrak Q_y$ is a nonempty box, and it contains a neighbour of a vertex in a lateral column: we move $v$ horizontally, in the direction of the nearest lateral column. We choose one edge $e_y=\{v_y,w_y\}$ with $v_y\in\mathfrak Q_y$ and $w_y$ in a
lateral column by a fixed rule, and we say that $y$ has the type $(\mathrm{lateral},\lB)$ or $(\mathrm{lateral},\lT)$ according to the label of $w_y$. The other types are only used for the places that are not lateral. For them the classes, the constant $c_1$ and Steps~4 to 7 remain as they were. Only for the two lateral types do we use finer classes, such that the boxes $B(ky,4r)$ with $y$ in the same class are disjoint. Their number depends on $r/k$. So for the lateral types the constant $c_1$ is replaced by a smaller one, which
depends on $\beta$.

Now fix the data as in Step~3, and let the type be $(\mathrm{lateral},\lB)$; the other case is symmetric. We call $y\in F_m$ retained if $Y_\alpha$ does not meet $\mathfrak Q_y$.

\emph{Retained places.} We reveal $X_\alpha$. If $x\in X_\alpha$, the event does not occur. Otherwise we reveal the cluster $\cC$ of $x$; if it contains a label, the event does not occur either. Let $\Gamma'$ be the graph that remains if $X_\alpha$ and $\cC$ are deleted. All edges between $X_\alpha\cup\cC$ and $\Gamma'$ are closed, and the edges of $\Gamma'$ have not been read. Their law is that of the random-cluster model on $\Gamma'$ in which the vertices with label $\Th$ are wired. The sets $F_m$ are known. Let
$y\in F_m$. Given all other edges of $\Gamma'$, the edges of $\Gamma'$ with an endpoint in $\mathfrak Q_y$ are all closed with a conditional probability of at least $(1-p)^{Cr^3}$, by \ref{F-markov}. If this happens, then $y$ is retained: the vertices of $\mathfrak Q_y$ in $\Gamma'$ are isolated in $\Gamma'$ and carry no label, and the other vertices of $\mathfrak Q_y$ belong to $X_\alpha\cup\cC$. For different places $y$ in the same class these sets of edges are disjoint. So we can argue as in Step~5, with
$\kappa_\beta=(1-p)^{Cr^3}$ in place of $\kappa$.

\emph{Trials.} We start again and reveal $Y_\alpha$ only. By \cref{lem:oneside} the edges of the graph without $Y_\alpha$ have the law of the random-cluster model in which the vertices with label $\Bh$ are wired, without any condition. Consider all places $y$ of the given class with $y\in\bigcup_{m\in\cT'}B_m(h_m)$ for which the distance of $ky$ from the lateral columns is less than $2r$ and $\mathfrak b_y$ contains a vertex without hard label. As in Step~6 the last condition only concerns the position of $y$, it is satisfied for the places in $F_m$, and it implies that $\mathfrak Q_y$ is not empty, so that $e_y$ and $w_y$ are defined. If moreover $w_y$ has the label $\lB$ and $\mathfrak Q_y\cap Y_\alpha=\emptyset$, we consider the hole $E_y$ which consists of all edges with both endpoints in $\mathfrak Q_y$ and of the edge $e_y$. None of these edges has an endpoint in $Y_\alpha$. All other
edges are read. Let $\cZ_y$ be the event that all edges in $E_y$ are open, and let $V_y=\mathfrak Q_y$. Given all other edges, $\cZ_y$ has a conditional probability of at least $(p/(2-p))^{Cr^3}$ by \ref{F-markov}, and it implies that all vertices of $V_y$ are joined to the vertex $w_y$ with label $\lB$. Let $T$ be the set of all vertices with label $\lB$. If an exterior cluster touches the hole $E_y$ and does not meet $T$, it contains a vertex of $\mathfrak Q_y=V_y$. So \ref{T-arms} is true, and we can apply
\cref{lem:trials}\ref{tr:simple}. Every retained place in $F_m$ is visited by $\cC$, because $\cC$ meets $\mathfrak b_y$ in vertices without label. We obtain a bound $\exp(-c_\beta J^{2/3}\abs{\cT'})$ in place of \eqref{eq:perchoice}. If $J\ge J_\beta$, the number of the choices in Step~3 is absorbed, and \eqref{eq:lateralcubes} is proved.

Now fix one of the vertices of $v$ as the root $x$ and consider its cluster $\cC$. Let $\cM$ be the set of all $m$ for which $\Theta_m$ contains some $y$ with $\mathfrak b_y\cap\cC\ne\emptyset$. If the cell diameter of $\cC$ is at least $a$, then $\partial\cM$ has at least $c_{\beta,J}a-1$ elements by \cref{lem:isoperimetry}. There are at most $C^{n'}$ possibilities for a set $\partial\cM$ with $n'$ elements, and $\partial\cM$ contains a subset $\cT$ with at least $cn'$ elements and mutual distances at least $30$. We choose $J$ so large that $cc_\beta J^{1/3}\ge1+\log C$. Then the
probability is at most $\sum_{n'}e^{-n'}$, where $n'\ge c_{\beta,J}a-1$, if $a$ is larger than a constant.
\end{proof}

\begin{proof}[Proof of \cref{prop:windows}]
Let $S=Q(u)$. We use \cref{lem:windowsum}, where $l_+$ is the largest integer such that $I_{l_+}$ has distance at least $r$ from the upper cap, and $l_-$ is the smallest integer such that $I_{l_-+1}$ has distance at least $r$ from the lower cap. If the box is so low that one of the sets $I_j$ comes close to both caps, then $l_-=l_++1$ is possible; the lemma includes this case. If $\omega_{l,q}^S$ is consistent with $\alpha$ and $l>l_+$ or $l+q<l_-$, then $I_l$ contains a vertex at distance less than $r$ from the upper cap and does not meet it, or $I_{l+q+1}$ contains a vertex at distance less than $r$ from the lower cap and does not meet it. So there are at most $6$ values of $l$ of this kind, and each of them contributes at most $Z(f)$ to the sum.

It remains to verify \eqref{eq:segmenthyp}. Let $l\le l_+$, $l+q\ge l_-$ and $q\ge1$, and let $J\subseteq(l,l+q]$ be a set of $d\ge1$ consecutive integers. If a cell $C(u,j)$ with $j\in J$ meets a cap, the probability in \eqref{eq:segmenthyp} is zero. So we may assume that all these cells lie between the caps. Then $dW<2H\le2P$, and hence $d\le P/(5000r)$; in particular $P\ge5000r$. The label $g=f\sqcup\omega_{l,q}^S$ is admissible: there is at least one cell between the two parts of the window, the two parts have distance at least $r$ from the
opposite caps by the choice of $l_\pm$ and from the labels of $f'$ by the last assumption on $u$, and the distance of $Q(u)$ from the lateral columns is at least $P/4$. Let $V$ be the set of all cells at distance at most $2d$ from a cell $C(u,j)$ in the middle of the segment; it is central. If all vertices of
$S\times\bigcup_{j\in J}I_j$ are neutral for $g$ and their clusters lie in $V$, we use \cref{prop:segments} with $m=1$ and obtain the bound $Ce^{-cd}$. Otherwise one of the $d$ cells contains a vertex with a neutral cluster that meets a cell at distance at least $d$ from this cell. By \cref{prop:unconfined} the probability is at most $Cd\exp(-c\min(d,\sqrt{P/r}))\le C\exp(-c\sqrt d)$.
\end{proof}

\begin{proof}[Proof of \cref{lem:thinarms}]
We may assume that all $a_i$ are large. First we describe the construction for one cell $v$ and $a=a_i$.

\step{A thin shell} Let $y\in v$ be a vertex as in $F_i$, let $\cC^j$ be its cluster in $C_j(v)$, and let $\mathsf V_j$ be the number of cells that it meets. Let $0<\alpha_0\le\frac14$; this number is chosen in Step~3, and $\eps_0$ is chosen after it. If $\eps_0$ is small enough, depending on $\alpha_0$, there is $j$ with $a/2\le j\le3a/4$ and
\begin{equation}\label{eq:thinshell}
  \mathsf V_{j+1}-\mathsf V_j\le\frac{\alpha_0\mathsf V_{j+1}^{2/3}}{\log(e^3a^3/\mathsf V_{j+1})}.
\end{equation}
Suppose not. The function $g(s)=s^{-2/3}\log(e^3a^3/s)$ is decreasing on $(0,a^3]$. So the integral of $g$ over $[\mathsf V_j,\mathsf V_{j+1}]$ is larger than $\alpha_0$ for all these $j$. Summing over $j$ we get $c\alpha_0a\le\int_0^{\eps_0a^3}g(s)\,ds\le C\eps_0^{1/3}\log(e/\eps_0)\,a$, which is false for small $\eps_0$.

Let $n=\mathsf V_j$, let $\cK$ be the set of cells at distance exactly $j+1$ from $v$ that $\cC^{j+1}$ meets, and $q=\abs\cK$. These cells are not met by $\cC^j$, so $q\le\mathsf V_{j+1}-\mathsf V_j$. By \eqref{eq:thinshell} $\mathsf V_{j+1}\le2n$ if $a$ is large.

\step{Closing the shell} Fix $j$, $n$ and $\cK$. Let $\mathrm{Sh}$ be the subgraph induced by the cells at distance exactly $j+1$ from $v$. Read all edges that do not belong to $\mathrm{Sh}$, and then the clusters in $\mathrm{Sh}$ of the vertices with a hard label. Delete these clusters, and let $\mathrm{Sh}'$ be the remaining part of $\mathrm{Sh}$; the edges of $\mathrm{Sh}'$ have not been read. Let $\cP$ be the set of all $y\in v$ whose cluster in $C_j(v)$ meets $n$ cells and a cell at distance $j$. For the edges of $\mathrm{Sh}'$ we keep two necessary conditions: $f$ is compatible; and for some $y\in\cP$ the cluster $\cC^{j+1}$ of $y$ contains no labelled vertex and meets no cell at distance $j+1$ outside $\cK$.
Given the edges that have been read, both conditions are decreasing. The prior of the unread edges is a random-cluster model in which only those vertices of $\mathrm{Sh}$ are wired that have a neighbour in $C_j(v)$ or outside $C_{j+1}(v)$. We add a third decreasing condition, which concerns only the unread graph: no open path in $\mathrm{Sh}'$ leads from a vertex in a cell of $\cK$ whose distance from $C_j(v)$ lies between $r/3$ and $2r/3$ to a vertex at distance at least $r/10$ from it. By \cref{lem:nolong} it has conditional probability at least $e^{-Cq}$ under the prior. Hence by \ref{F-FKG} the conditional probability of the first two conditions is at most $e^{Cq}$
times the conditional probability of all three.

If all three conditions hold, the cluster of $y$ in the whole graph does not leave $C_{j+1}(v)$. Otherwise follow an open path from $y$ to its first vertex outside $C_{j+1}(v)$, and consider the part after the last visit of $C_j(v)$. Until it leaves $C_{j+1}(v)$, this part belongs to $\cC^{j+1}$ and lies in cells of $\cK$. It does not meet one of the deleted clusters. Otherwise a path in this cluster, which lies in $\mathrm{Sh}$ and hence in $C_{j+1}(v)$, would join it to a vertex with a hard label, and $\cC^{j+1}$ would contain a labelled vertex. So until it leaves $C_{j+1}(v)$, it is a path in $\mathrm{Sh}'$. It contains a vertex whose distance from $C_j(v)$ lies between $r/3$ and $2r/3$ and which is joined in $\mathrm{Sh}'$ to a vertex at distance at least
$r/4$ from it. This contradicts the third condition. So the cluster of $y$ is $\cC^{j+1}$; it is neutral for $f$, it lies in $C_{j+1}(v)$, it meets a cell at distance $j\ge a/2$, and it meets at least
$n$ cells.

\step{Summation} We apply Step~2 to all cells $v_i$ simultaneously, for given $j_i,n_i,\cK_i$; here we read all edges outside the union of the shells. We average over the edges that have been read and divide by the probability that $f$ is compatible. Since $j_i+1\le a_i$, \cref{prop:neutral} can be applied. So the probability is at most
\[
  \prod_ie^{Cq_i}\,C\exp\bigl(-c(a_i/2+n_i^{2/3})\bigr).
\]
There are at most $\binom{Ca_i^2}{q_i}$ sets $\cK_i$. The function $s\mapsto s\log(eCa^2/s)$ is increasing for $s\le Ca^2$. Inserting $q\le\alpha_0(2n)^{2/3}/\log(e^3a^3/(2n))$ we find
\[
  q\log\frac{eCa^2}q\le\frac{C\alpha_0n^{2/3}}{\log(e^3a^3/n)}\Bigl(\log\frac C{\alpha_0}+\frac23\log\frac{a^3}n+\log\log\frac{e^3a^3}n\Bigr)\le C\alpha_0\log\frac C{\alpha_0}\;n^{2/3}.
\]
The constants $c,C$ do not depend on $\alpha_0$ and $\eps_0$. So we can choose $\alpha_0$ so small that the factors $e^{Cq_i}$ and the numbers of choices of $\cK_i$ are absorbed by $\exp(-cn_i^{2/3}/2)$. The sums over $j_i\le a_i$, $n_i\le a_i^3$ and $q_i$ cost a polynomial in $a_i$.
\end{proof}

%% file: sections/07-cone.tex
\section{The cone condition}
\label{sec:cone}

The two clusters $X$ and $Y$ are complicated sets, and in a single column they can alternate many times. The main result of \cref{part:geometry} says that on a large scale they nevertheless behave like the two sides of a surface with bounded slope: the highest point of $X$ and the lowest point of $Y$ over squares of side length $r$ satisfy a cone condition with a random number $\ell_u$, which depends on the place $u$. The probability that this number is large is exponentially small, up to additional terms that come from the caps and from the lateral boundary of the box; see \eqref{eq:envelopetail} and \eqref{eq:envelopefixed}. We also need an estimate for several distant places. It does not concern the joint tail of the numbers $\ell_u$ themselves, but the places which are responsible for large values, the \emph{maximal witnesses}. Let some places be given that are separated from each other and from the lateral boundary. The probability that all of them are maximal witnesses and that the highest point of $X$ is not close to the caps at any of them is bounded by a product of small numbers; see \cref{thm:cone}\ref{co:list} for the precise conditions.

In \cref{sec:conestatement} we define the defects and state the cone condition. The proof relies on the following operation: around a place where a part of $X$ lies above a part of $Y$ we cut a hole into the graph, and later we fill it again. This operation is studied in \cref{sec:holes}. \Cref{sec:coneproof} contains the proof of the cone condition.

\subsection{Defects and the envelope}
\label{sec:conestatement}

We consider the physical label $\alpha$ and write $\mu=\PP_\alpha$, $X=X_\alpha$, $Y=Y_\alpha$ as in \cref{sec:box}. \emph{Neutral} refers to $\alpha$ unless another label is mentioned. Let $\cQ_0$ be the set of all $u\in\Z^2$ with $Q(u)\subset Q_P$ for which the distance of $Q(u)$ from $\partial Q_P$ is at least $P/4$. We write $\varpi(z)=j$ if $z\in I_j$. For $u\in\cQ_0$ let
\begin{equation}\label{eq:BuTu}
  B_u=\max_{x\in Q(u)}\varpi(b(x)),\qquad T_u=\min_{x\in Q(u)}\varpi(t(x)).
\end{equation}
So $C(u,B_u)$ is the highest cell over $Q(u)$ that contains a vertex of $X$, and $C(u,T_u)$ is the lowest one that contains a vertex of $Y$.

\begin{definition}[Defects]\label{def:defects}
Let $A_{\mathrm{def}}=10^9$ and $B_{\mathrm{def}}=10^{11}$, and let $\eps_0>0$ be the constant from \cref{lem:thinarms}. Let $u\in\cQ_0$ and $d\ge1$. We say that there is a \emph{defect of size $d$ at $u$} if one of the following four conditions holds; see \cref{fig:defects}.
\begin{enumerate}[label=(D\arabic*),ref=(D\arabic*),leftmargin=3.2em]
\item\label{D-over} $d=B_v-T_u>0$ for some $v\in\cQ_0$ with $\abs{u-v}\le d/8$.
\item\label{D-gap} $d=T_u-B_u>0$.
\item\label{D-neutral} $d=B_{\mathrm{def}}D'$, where $D'\ge1$ is the cell diameter of a neutral cluster that contains a vertex of some cell $C(u,j)$ with $\abs{j-B_u}\le A_{\mathrm{def}}D'$ or $\abs{j-T_u}\le A_{\mathrm{def}}D'$.
\item\label{D-thin} $d=B_{\mathrm{def}}a$, where $1\le a\le P/(10r)$ is an integer with the following property. One of the cells $v=C(u,B_u)$ and $v=C(u,T_u)$ contains a vertex whose cluster in $C_a(v)$ meets a cell at distance $a$ from $v$, contains no vertex with a physical label, and meets fewer than $\eps_0a^3$ cells.
\end{enumerate}
Define the \emph{envelope}
\begin{equation}\label{eq:envelope}
  \ell_x=\max\Bigl(\{1\}\cup\Bigl\{d-\frac{\abs{x-u}}{100}:\text{there is a defect of size }d\text{ at }u\Bigr\}\Bigr),\qquad x\in\cQ_0.
\end{equation}
A pair $(u,d)$ is called a \emph{maximal witness} if there is a defect of size $d$ at $u$ and $\ell_u=d$.
\end{definition}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-defects}
\caption{The four kinds of defects at a place $u$. \ref{D-over}: $X$ is found far above $Y$ at a small horizontal distance. \ref{D-gap}: there is a large gap between $X$ and $Y$. \ref{D-neutral}: there is a large neutral cluster near the interface. \ref{D-thin}: a thin arm starts in the highest cell over $Q(u)$ that contains a vertex of $X$, or in the lowest one that contains a vertex of $Y$. The picture shows the simplest case, in which the extreme point of $X$ belongs to the arm; the definition does not require this.}
\label{fig:defects}
\end{figure}

What we shall use is the absence of a defect \ref{D-thin}, but only at places where there are no labels nearby. Let $v=C(u,B_u)$, let $a$ be an integer with $1\le a\le P/(10r)$, and suppose that $C_a(v)$ contains no vertex with the physical label $\lB$. The cell $v$ contains a vertex of $X$. An open path from this vertex to a vertex with the label $\lB$ has to leave $C_a(v)$. So the cluster of the vertex in $C_a(v)$ meets a cell at distance $a$ from $v$, and it contains no vertex with a physical label. If there is no defect \ref{D-thin} of size $B_{\mathrm{def}}a$ at $u$, it follows that $X$ meets at least $\eps_0a^3$ cells of $C_a(v)$.

\begin{theorem}[Cone condition]\label{thm:cone}
There are constants $c,C,d_0,C_0,C_0'$ such that the following holds for all $P\ge H\ge C_0'r$ and $L\in\{-H,1-H\}$, if $\beta$ is sufficiently close to $\beta_c$. Let
\begin{equation}\label{eq:Dstar}
  D_*=\ceil{C_0\log^5(H/r)} .
\end{equation}
Here the coefficient $C_0$ is chosen first, and then $C_0'$ is so large that $\max(2,d_0)\le D_*\le H/(2W)$ and $800\,D_*\le H/r$ for $H\ge C_0'r$. All indices $u$, $v$ and $u_i$ in the following statements are elements of $\cQ_0$; in particular $Q(u)$, $Q(v)$ and $Q(u_i)$ are contained in $Q_P$.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{co:lip} For all $u,v$ and $\mathsf E,\mathsf E'\in\{B,T\}$
\begin{equation}\label{eq:cone}
  \abs{\ell_u-\ell_v}\le\frac{\abs{u-v}}{100},\qquad\abs{\mathsf E_u-\mathsf E'_v}\le4\ell_u+10\abs{u-v}.
\end{equation}
\item\label{co:witness} If $\ell_u>1$, there is a maximal witness $(v,d)$ with $\ell_u=d-\abs{u-v}/100$. In particular $d\ge\ell_u$ and $\abs{u-v}\le100d$.
\item\label{co:list} Let $(u_1,d_1),\dots,(u_m,d_m)$ satisfy $d_0\le d_i\le P/(1000r)$, $\dist(Q(u_i),\partial Q_P)\ge P/3$ and $\abs{u_i-u_k}\ge1000(d_i+d_k)$ for $i\ne k$. Then
\begin{equation}\label{eq:witnesslist}
\begin{aligned}
  &\mu\bigl(\text{all }(u_i,d_i)\text{ are maximal witnesses, and }W\abs{B_{u_i}}\le H-100d_iW\text{ for all }i\bigr)\\
  &\qquad\le\exp\Bigl(-c\sum_id_i\Bigr).
\end{aligned}
\end{equation}
\item\label{co:large} For $m=1$ and $d_1\ge D_*$ the estimate \eqref{eq:witnesslist} holds without the condition on $B_{u_1}$.
\item\label{co:tail} If $\dist(Q(u),\partial Q_P)\ge P/2$, then for all $d\ge1$
\begin{equation}\label{eq:envelopetail}
  \mu(\ell_u\ge d)\le C\,e^{-cd}+C\exp\bigl(-c\sqrt{P/r}\,\bigr)+C\,\frac rH\log^5\Bigl(\frac Hr\Bigr)\,\ind{d<D_*}.
\end{equation}
\item\label{co:fixed} For every $\beta$ there are $C_\beta<\infty$ and $c_\beta>0$, which do not depend on $P$, $H$, $L$ and $u$, such that under the assumption of \ref{co:tail}
\begin{equation}\label{eq:envelopefixed}
\begin{aligned}
  \mu(\ell_u\ge d)&\le C_\beta e^{-c_\beta d}&&(d\ge D_*),\\
  \mu\bigl(\ell_u\ge d,\ W\abs{B_u}\le H-2000\,WD_*\bigr)&\le C_\beta e^{-c_\beta d}&&(d\ge1).
\end{aligned}
\end{equation}
\end{enumerate}
\end{theorem}

The last term in \eqref{eq:envelopetail} comes from defects near the caps. It is not optimal, but it tends to zero as $H/r\to\infty$. Parts \ref{co:lip} and \ref{co:witness} are immediate. The first inequality in \eqref{eq:cone} holds by definition. For the second one note that $\abs{B_u-T_u}\le\ell_u$ by \ref{D-gap} and by \ref{D-over} with $v=u$, and that $B_v-T_u\le\max(\ell_u,8\abs{u-v})$ by \ref{D-over}. So
\[
  B_v-B_u\le2\ell_u+8\abs{u-v},\qquad T_v-\mathsf E_u\le\ell_v+(B_v-\mathsf E_u)\le3\ell_u+9\abs{u-v},
\]
and the opposite differences are estimated by exchanging $u$ and $v$ and using the first inequality. For \ref{co:witness} let $\ell_u=d-\abs{u-v}/100>1$ with a defect of size $d$ at $v$; such a pair exists, because the maximum in \eqref{eq:envelope} is attained and is larger than one. If $\ell_v$ were larger than $d$, then $\ell_u\ge\ell_v-\abs{u-v}/100$ would be larger than $d-\abs{u-v}/100$.

The other parts will be proved in \cref{sec:coneproof}. The defects \ref{D-gap}--\ref{D-thin} involve neutral clusters or unlabelled pieces of clusters, for which we have the estimates of \cref{sec:neutral}. The essential case is \ref{D-over}: here a part of $X$ lies above a part of $Y$. This alone does not force the separating surface to have a large additional area, because $X$ may reach the height $d$ by a thin arm. We treat thin arms separately, as the defects \ref{D-thin}, using the exponential upper bound in \cref{lem:thinarms}. At a maximal witness of size $d$ there is no defect \ref{D-thin} of size larger than $2d$ nearby. So both parts meet at least of order $d^3$ cells, and then \cref{prop:wrongorder} shows that the additional cost is at least of order $d^2$.

\subsection{Filling holes}
\label{sec:holes}

Suppose that at some place a part of $X$ lies above a part of $Y$, at a vertical distance of $d$ cells. In \cref{sec:coneproof} we shall cut out a square of columns around this place and estimate separately what happens inside and outside. The outside keeps the information about the labels on a wall around the hole. We have to sum over all possible labels on the wall, and then to fill the hole again. The loss must be smaller than the gain of order $d^2$ which \cref{prop:wrongorder} provides for the inside.

For percolation one can simply delete all vertices over a square $U$ \cite[Section~5.4]{PercolationPaper}. In the random-cluster model this is not so easy, because the deletion changes the partition function and the law of the remaining edges. We can show that the effect is small if the wall is thick, and for a hole whose height is of order $H$ our estimates require a thickness that grows with $\log(H/r)$. Therefore we consider two situations. If the distance of the place from the caps is large compared with $d$, we delete only a piece whose height is of order $d$. This piece moves up and down with the interface, and we have to sum over its position. This is the reason for the movable holes in \cref{sec:box}. If we know nothing about this distance, but $d$ is larger than a power of $\log(H/r)$, we
delete all vertices over $U$.

\paragraph{The results}
Let $K\ge1$ be an integer. For $i=1,\dots,m$ let $u_i\in\Z^2$, and let $b_i,d_i$ be integers with $K\le d_i$ and $d_i/8\le b_i\le d_i$. Put
\begin{equation}\label{eq:UiSi}
\begin{gathered}
  U_i=\{u\in\Z^2:\abs{u-u_i}\le b_i\},\qquad S_i=\{u\in\Z^2:b_i<\abs{u-u_i}\le b_i+10K\},\\
  A_i=\abs{U_i}=(2b_i+1)^2 ,
\end{gathered}
\end{equation}
and $S=S_1\cup\dots\cup S_m$. We call $S_i$ the \emph{wall} around $U_i$. We assume that the sets $U_i\cup S_i$ have mutual distances at least $20K$, and that
\[
  Q(u)\subseteq Q_P\quad\text{and}\quad\dist(Q(u),\partial Q_P)\ge P/4\qquad\text{for all }u\in U_i\cup S_i,\ 1\le i\le m .
\]
The first condition does not follow from the second one, because $Q(u)$ is defined for all $u\in\Z^2$, and a square outside $Q_P$ can also have a large distance from $\partial Q_P$. For $t\ge0$ let
\[
  \cU_i^{[t]}=\bigcup_{\abs{u-u_i}\le b_i+t}Q(u),\qquad\cU_i=\cU_i^{[0]} .
\]
We write $G=Q_P\times\Z$ for the extended box, and we consider two situations.
\begin{itemize}
\item \emph{Movable holes.} We use the holes of \cref{sec:box} over the sets $\cU_i$, with half-lengths $\ell_i=20d_iW$, with margins $\ell_i^*=20KW$, and with $\cU_i^{[10K]}$ in the role of $U_i^*$. Let $\mathbb K$ be the set of all admissible vectors $c$ of centres with $c_i\in W\Z$ for all $i$.
\item \emph{One tall hole.} Here $m=1$, and we assume
\begin{equation}\label{eq:tall}
  K\ge C_6\log(2+H/r),\qquad d_1\le H/r
\end{equation}
with a large constant $C_6$. In this case $G(c)$ denotes the graph $(Q_P\setminus\cU_1)\times\Z$, we put $\kappa_c\equiv\ast$, and $\mathbb K$ consists of a single element without meaning.
\end{itemize}
Let $\mathsf P=\phi_G^{\mathrm h}(\alpha\text{ is compatible})$. For $h,a\in\Z^S$ with $a_u\ge0$ let $\lambda_a(h)$ be the overlay of the windows with centre $h_u$ and half-width $a_u$ on $Q(u)$, $u\in S$: the symbol is $\Bs$ on the blocks $j<h_u-a_u$ and $\Ts$ on the blocks $j>h_u+a_u$. Put
\begin{equation}\label{eq:Vh}
  V(h)=\sum_{\{u,u'\}}\abs{h_u-h_{u'}},
\end{equation}
where the sum extends over all pairs of neighbours that belong to the same wall $S_i$. The factor $e^{-V(h)}$ below has no probabilistic meaning. It is introduced in order to make differences of neighbouring heights summable.

\begin{proposition}[Filling the holes]\label{prop:filling}
For every $\eps>0$ there are $K_\eps$ and $C_\eps$ such that for $K\ge K_\eps$ in both situations
\begin{equation}\label{eq:filling}
\begin{aligned}
  &\sum_{c\in\mathbb K}\ \sum_{h\in\Z^S}e^{-V(h)}\,\phi_{G(c)}^{\mathrm h}\bigl(\alpha\sqcup\kappa_c\sqcup\lambda_a(h)\text{ is compatible}\bigr)\\
  &\qquad\le\mathsf P\,\exp\Bigl((\sigma+\eps)\sum_iA_i+C_\eps\sum_iKd_i^{3/2}+C_\eps\sum_{u\in S}(1+a_u)\Bigr).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proposition}[Sum over the labels of the walls]\label{prop:walllabels}
Let $C_1\ge1$ and $\kappa_1,\dots,\kappa_m\ge1$. Consider all pairs $(h^0,F)$, where $h^0\in\Z^m$ and $F=(F_u)_{u\in S}$ is a family of block labels $F_u$ on $Q(u)$ with the following properties for every $i$.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{wl:range} For $u\in S_i$, $F_u(j)=\Bs$ if $j<h_i^0-C_1d_i$ and $F_u(j)=\Ts$ if $j>h_i^0+C_1d_i$.
\item\label{wl:number} The number of symbols $\ast$ in the $F_u$, $u\in S_i$, plus the number of pairs $(u,j)$, $u\in S_i$, with $F_u(j)\ne F_u(j+1)$, plus the number of triples $(u,u',j)$ such that $u,u'\in S_i$ are neighbours and $\{F_u(j),F_{u'}(j)\}=\{\Bs,\Ts\}$, is at most $\kappa_i$.
\item\label{wl:centre} In the case of movable holes the vector $c=Wh^0$ belongs to $\mathbb K$.
\end{enumerate}
Then for $\eps>0$ and $K\ge K_\eps$
\begin{equation}\label{eq:walllabels}
\begin{aligned}
  &\sum_{(h^0,F)}\phi_{G(c)}^{\mathrm h}\bigl(\alpha\sqcup\kappa_c\sqcup F\text{ is compatible}\bigr)\\
  &\qquad\le\mathsf P\,\exp\Bigl((\sigma+\eps)\sum_iA_i+C_\eps\sum_i\bigl(Kd_i^{3/2}+(Kd_i+\kappa_i)\log(2+d_i)\bigr)\Bigr),
\end{aligned}
\end{equation}
where $C_\eps$ depends on $\eps$ and $C_1$. For a tall hole $c$ has no meaning.
\end{proposition}

It is important that the constants $C_\eps$ do not depend on $K$. For movable holes we shall use a fixed large $K$, and for a tall hole $K$ is of order $\log(H/r)$.

\paragraph{The effect of a hole on the prior}
In the case of movable holes let
\[
  D_i^{[t]}(c)=\cU_i^{[t]}\times\{z:c_i-\ell_i-tW<z\le c_i+\ell_i+tW\},
\]
so that $D_i^{[0]}(c)=D_i(c_i)$ is the hole. For a tall hole let $D_1^{[t]}(c)=\cU_1^{[t]}\times\Z$. Let $\cQ(c)=\cQ_{G(c)}$ be the number from \eqref{eq:prior}.

\begin{lemma}[Change of the graph]\label{lem:changegraph}
There is $\delta\ge0$ with the following properties: $\delta\le Ce^{-cK}\sum_id_i^2$ for movable holes, and $\delta\le C$ for a tall hole.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{cg:event} If an event $\cF$ depends only on edges that are not contained in any of the sets $E(D_i^{[2K]}(c))$, then
\[
  e^{-2\delta}\phi_G^{\mathrm h}(\cF)\le\phi_{G(c)}^{\mathrm h}(\cF)\le e^{2\delta}\phi_G^{\mathrm h}(\cF).
\]
\item\label{cg:partition} $\cQ(c)\le e^{2\delta}\cQ(c')$ for $c,c'\in\mathbb K$.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider movable holes. Let $\cO_i(c)$ be the event that all edges of $G$ with an endpoint in $D_i(c_i)$ are closed. Under $\phi_G^{\mathrm h}(\,\cdot\mid\bigcap_i\cO_i(c))$ the deleted vertices are isolated, and the remaining edges have the law $\phi_{G(c)}^{\mathrm h}$. The event $\cO_i(c)$ depends on the edges in the box of all points with distance at most one from $D_i(c_i)$. The set $D_i^{[2K]}(c)$ contains all points at distance at most $Kr$ from this box, and no vertex with a hard label. So by \cref{prop:thinmargin} the conditional probability of $\cO_i(c)$, given the states of all edges outside $E(D_i^{[2K]}(c))$,
differs from $p_i=\phi^{\free}_{D_i^{[2K]}(c)}(\cO_i(c))$ at most by a factor $e^{\pm\delta_i}$, where
\[
  \delta_i\le Ce^{-cK}\Bigl(1+\frac{d_i}K\Bigr)^2\le Ce^{-cK}d_i^2 .
\]
Let $\delta=\sum_i\delta_i$. Conditioning successively we see that $\phi_G^{\mathrm h}(\cF\cap\bigcap_i\cO_i(c))$ lies between $e^{-\delta}\phi_G^{\mathrm h}(\cF)\prod_ip_i$ and $e^\delta\phi_G^{\mathrm h}(\cF)\prod_ip_i$. We divide by the same expression for the certain event and obtain \ref{cg:event}. By translation invariance $p_i$ does not depend on $c$. Moreover
\[
  \cQ_G\;\phi_G^{\mathrm h}\Bigl(\bigcap_i\cO_i(c)\Bigr)=\cQ(c)\;2^{\sum_i\abs{D_i(c_i)}}\prod_e(1-p_e),
\]
where the product extends over all edges with an endpoint in a hole; all factors except for $\cQ(c)$ are independent of $c$. This gives \ref{cg:partition}.

For a tall hole we argue in the same way with the event $\cO$ that all edges with an endpoint in $\cU_1\times\{L<z<H\}$ are closed, and with the second part of \cref{prop:thinmargin}, where $\cW$ is the union of the two caps. The error is at most
\[
  Ce^{-cK}\Bigl(1+\frac{d_1}K\Bigr)\Bigl(1+\frac{d_1}K+\frac H{Kr}\Bigr)\le C ,
\]
by \eqref{eq:tall}, if $C_6$ is large. Deleting vertices with a hard label all of whose neighbours have the same hard label changes nothing.
\end{proof}

\paragraph{The proofs}
We now prove \cref{prop:filling}. Let $\eps>0$. The constants $C$ do not depend on $\eps$ and $K$, whereas $C_\eps$ may depend on $\eps$. Let $H_{\eps/4}$ and $C_{\eps/4}$ be the numbers from \cref{prop:thickness}, and let $C_7\ge C_{\eps/4}$ be an integer. We assume that $K\ge K_\eps$ is large compared with $C_7+H_{\eps/4}/r$.

\begin{proof}[Proof of \cref{prop:filling}]
\step{Fluctuations along the walls} Let
\[
  \cM(a)=\sum_{c\in\mathbb K}\sum_{h\in\Z^S}e^{-V(h)}Z_{G(c)}\bigl(\alpha\sqcup\kappa_c\sqcup\lambda_a(h)\bigr).
\]
If there is no admissible vector of centres, or if all summands vanish, then the left side of \eqref{eq:filling} is zero, and there is nothing to prove. So let $\cM(a)>0$, and let $\nu$ be the probability distribution on $\mathbb K\times\Z^S$ proportional to the summand. We apply \cref{lem:differences}; for a tall hole we use its version without holes for the graph $(Q_P\setminus\cU_1)\times\Z$. Let $u,u'$ be neighbours in the same wall, and let $\varphi(j)$ be proportional to the total weight of $\{h_u-h_{u'}=j\}$, computed without the factor $e^{-\abs{h_u-h_{u'}}}$. By part \ref{dh:tail} of the lemma, $\varphi(j)\le2\varphi(j-k)$ for $j\ge k\ge0$. So
\[
  \nu(h_u-h_{u'}\ge k)=\frac{\sum_{j\ge k}e^{-j}\varphi(j)}{\sum_je^{-\abs j}\varphi(j)}\le\frac{2e^{-k}\sum_{j\ge k}e^{-(j-k)}\varphi(j-k)}{\sum_je^{-\abs j}\varphi(j)}\le2e^{-k},
\]
and the same holds with $u$ and $u'$ exchanged. Hence $\Var_\nu(h_u-h_{u'})\le C$. In every wall $S_i$ choose $y_i$ such that $a_{y_i}=\min_{u\in S_i}a_u$. Any point of $S_i$ is joined to $y_i$ by a path of at most $Cd_i$ steps in $S_i$. So by \cref{lem:differences}\ref{dh:var} the variance of $h_u-h_{y_i}$ is at most $Cd_i$, and its mean is at most $\frac12$ in absolute value. Since $\abs{S_i}\le CKd_i$, the quantity
\begin{equation}\label{eq:Uh}
  \mathsf U(h)=\sum_i\sum_{u\in S_i}\abs{h_u-h_{y_i}}\qquad\text{satisfies}\qquad\E_\nu\mathsf U\le CK\sum_id_i^{3/2}.
\end{equation}

\step{The exterior} Let $(c,h)$ be such that $Z_{G(c)}(\alpha\sqcup\kappa_c\sqcup\lambda_a(h))>0$. We define a label $f_0$ on $G(c)$. For movable holes $f_0=\alpha\sqcup\kappa_c\sqcup\lambda_a(h)$. For a tall hole we first modify the windows near the caps. We remove all labels $\Ts$ of $\lambda_a(h)$ at heights below $L+(C_7+1)r$ and all labels $\Bs$ at heights above $H-(C_7+1)r$. Then we give the label $\Bs$ to all vertices over the squares $Q(u)$, $u\in S_1$, with heights $L<z\le L+C_7r$, and the label $\Ts$ to those with heights $H-C_7r\le z<H$. Removing labels increases the partition function. So by two
applications of \cref{lem:addlabels} we get in both situations
\begin{equation}\label{eq:lift}
  Z_{G(c)}(f_0)\ge e^{-C_\eps\abs S}\,Z_{G(c)}\bigl(\alpha\sqcup\kappa_c\sqcup\lambda_a(h)\bigr).
\end{equation}
Let $\cV_0$ be the set of all vertices of $G$ outside $\bigcup_iD_i^{[3K]}(c)$, and let $\cF_0$ be the event that the restriction of $f_0$ to $\cV_0$ is compatible in the subgraph induced by $\cV_0$. It contains the event that $f_0$ is compatible in $G(c)$. By \cref{lem:changegraph}\ref{cg:event}
\begin{equation}\label{eq:exterior}
  \phi_G^{\mathrm h}(\cF_0)\ge e^{-2\delta}\phi_{G(c)}^{\mathrm h}(\cF_0)\ge e^{-2\delta-C_\eps\abs S}\,\frac{Z_{G(c)}(\alpha\sqcup\kappa_c\sqcup\lambda_a(h))}{\cQ(c)} .
\end{equation}

\step{Flat slabs} We want to put a flat slab into every hole. Let $\cV_i=D_i^{[6K]}(c)$. Since the window over $Q(y_i)$ is consistent with $\alpha\sqcup\kappa_c$, the height $Wh_{y_i}$ differs by at most $(a_{y_i}+1)W$ from some height between $c_i-\ell_i$ and $c_i+\ell_i$, or between $L$ and $H$ in the case of a tall hole. Hence there is a height $z_i$ with $\abs{z_i-Wh_{y_i}}\le W(a_{y_i}+C_\eps)$ and
\[
  c_i-\ell_i+C_7r\le z_i\le c_i+\ell_i-C_7r-H_{\eps/4},\qquad\text{or}\qquad L+C_7r\le z_1\le H-C_7r-H_{\eps/4}.
\]
Let $\chi_i$ be the label on $\cV_i$ that is $\lB$ at heights $z\le z_i$ and $\lT$ at heights $z\ge z_i+H_{\eps/4}$. It is compatible in the subgraph induced by $\cV_i$ if the slab between the heights $z_i$ and $z_i+H_{\eps/4}$ over $\cU_i^{[6K]}$ is not crossed by an open path. The prior $\phi_G^{\mathrm h}$ is homogeneous in the set of all points at distance at most $C_7r$ from this slab. The base consists of $(2b_i+1+12K)^2\le A_i+CKd_i$ squares $Q(u)$. So by \eqref{eq:fillslab}
\begin{equation}\label{eq:interior}
  \phi_G^{\mathrm h}\bigl(\chi_i\text{ is compatible in }\cV_i\bigr)\ge\exp\bigl(-(\sigma+\eps/4)A_i-C_\eps Kd_i\bigr).
\end{equation}

\step{Gluing} We glue under the measure $\phi_G^{\mathrm h}$. The sets $\cV_0,\cV_1,\dots,\cV_m$ cover $G$, and every path of diameter less than $r/2$ is contained in one of them. For $u\in S_i$ let
\begin{equation}\label{eq:aplus}
  a_u^+=a_u+\abs{h_u-h_{y_i}}+a_{y_i}+C'_\eps .
\end{equation}
Let $f=\alpha\sqcup\lambda_{a^+}(h)$. If $C'_\eps$ is large enough, the following is true: if $f(v)$ is a label $\lT$, then $f_0(v)$ is a label $\lT$ if $v\in\cV_0$, and $\chi_i(v)=\lT$ if $v\in\cV_i$; the same is true for $\lB$. Indeed on a block $j>h_u+a_u^+$ the window $\lambda_a(h)$ has the label $\Ts$; for a tall hole this label has not been removed, because $(h_u+a_u+2)W>L$ by consistency; and all heights in $I_j$ are larger than $W(h_{y_i}+a_{y_i}+C'_\eps-1)\ge z_i+H_{\eps/4}$.

Next we determine the vertices $v\in\cV_0\cap\cV_i$ at which $f_0(v)$ and $\chi_i(v)$ are not equal. Consider movable holes. If $v$ lies over $\cU_i^{[3K]}$, its height is larger than $c_i+\ell_i$ or at most $c_i-\ell_i$, because $v\notin D_i^{[3K]}(c)$. Then $\kappa_c$ gives the same label to $f_0(v)$ as $\chi_i(v)$. The other vertices lie over squares $Q(u)$ with $u\in S_i$; if $v$ belongs to a block $j$ with $\abs{j-h_u}>a_u^+$, the labels agree by what has just been said, and the same is true if the height of $v$ is not contained in $(c_i-\ell_i,c_i+\ell_i]$. For a tall hole all vertices of $\cV_0\cap\cV_1$ lie
over squares $Q(u)$ with $u\in S_1$, and the labels agree also if the distance of $v$ from a cap is at most $C_7r$. So the set $O$ in \cref{lem:gluing} is covered by $C\sum_{u\in S}(1+a_u^+)$ cubes of side length $r$, and its distance from the vertices with a hard label is at least $r$. Hence
\begin{align*}
  &\phi_G^{\mathrm h}\bigl(\alpha\sqcup\lambda_{a^+}(h)\text{ is compatible}\bigr)\\
  &\qquad\ge\exp\Bigl(-C\sum_{u\in S}(1+a_u^+)\Bigr)\,\phi_G^{\mathrm h}(\cF_0)\prod_i\phi_G^{\mathrm h}\bigl(\chi_i\text{ is compatible in }\cV_i\bigr).
\end{align*}
Here $\sum_{u\in S}a_u^+\le2\sum_{u\in S}a_u+\mathsf U(h)+C'_\eps\abs S$ by the choice of $y_i$, and $\abs S\ge c\sum_iKd_i$. Together with \eqref{eq:exterior} and \eqref{eq:interior} we get
\begin{equation}\label{eq:glued}
\begin{aligned}
  &\phi_G^{\mathrm h}\bigl(\alpha\sqcup\lambda_{a^+}(h)\text{ is compatible}\bigr)\\
  &\ \ge\frac{Z_{G(c)}(\alpha\sqcup\kappa_c\sqcup\lambda_a(h))}{\cQ(c)}\exp\Bigl(-2\delta-\Bigl(\sigma+\frac\eps4\Bigr)\sum_iA_i-C\,\mathsf U(h)-C_\eps\sum_{u\in S}(1+a_u)\Bigr).
\end{aligned}
\end{equation}

\step{Summation} We multiply \eqref{eq:glued} by $\cQ(c)e^{-V(h)}$ and sum over all $(c,h)$ for which the right side is positive. On the left side we keep only the windows at the points $y_i$, whose half-widths $a^+_{y_i}=2a_{y_i}+C'_\eps$ do not depend on $h$. For given $h$ the number of possible $c$ is at most $\prod_iC(d_i+a_{y_i})$, because $c_i\in W\Z$ and $\abs{c_i-Wh_{y_i}}\le\ell_i+(a_{y_i}+1)W$. For given values $h_{y_i}$ we take a spanning tree in every wall. The increments of $h$ along the edges of the tree determine $h$, and $V(h)$ is at least the sum of their absolute values. So
\[
  \sum_{h:\,h_{y_i}\text{ given}}e^{-V(h)}\le C^{\abs S}.
\]
Finally we sum over the heights $h_{y_i}$, one after the other, by \cref{prop:windows}. Let us check that all labels are admissible. For a tall hole there is only one window. For movable holes the label $\Bs$ of the window with index $i$ occurs at heights at most $(h_{y_i}-a^+_{y_i})W\le c_i+\ell_i+W\le H-r$, and $\Ts$ occurs at heights larger than $L+r$, in the same way; and the squares $Q(y_i)$ have large distances from each other. So the left side is at most
\[
  \max_c\cQ(c)\;\prod_iC(d_i+a_{y_i})\,C_\eps(1+a_{y_i})\;C^{\abs S}\;\mathsf P\le\max_c\cQ(c)\;\mathsf P\;\exp\Bigl(C_\eps\sum_{u\in S}(1+a_u)\Bigr).
\]
The right side is equal to
\[
  \cM(a)\;\E_\nu e^{-C\mathsf U}\;\exp\Bigl(-2\delta-\Bigl(\sigma+\frac\eps4\Bigr)\sum_iA_i-C_\eps\sum_{u\in S}(1+a_u)\Bigr),
\]
and $\E_\nu e^{-C\mathsf U}\ge\exp(-C\,\E_\nu\mathsf U)\ge\exp(-CK\sum_id_i^{3/2})$ by Jensen's inequality and \eqref{eq:Uh}. Comparing the two bounds and dividing by $\min_c\cQ(c)$, which is possible by \cref{lem:changegraph}\ref{cg:partition}, we get \eqref{eq:filling} with the additional term $4\delta$ in the exponent. For movable holes $4\delta\le\frac\eps4\sum_iA_i$ if $K_\eps$ is large, because $A_i\ge d_i^2/16$. For a tall hole $\delta\le C$.
\end{proof}

\begin{proof}[Proof of \cref{prop:walllabels}]
In this proof the constants $C$ may depend on $C_1$. Let $(h^0,F)$ be a pair with the properties (a)--(c), and let $g_u=g(F_u)$ and $l_u=l(F_u)$ as in \eqref{eq:gl}. \Cref{lem:sortcolumns} gives $Z_{G(c)}(\alpha\sqcup\kappa_c\sqcup F)\le Z_{G(c)}(\alpha\sqcup\kappa_c\sqcup F^\uparrow)$, and since $F_u^\uparrow$ contains the window with centre $l_u$ and half-width $g_u$, this is at most $Z_{G(c)}(\alpha\sqcup\kappa_c\sqcup\lambda_g(l))$. For neighbours $u,u'$ in $S_i$
\[
  \abs{l_u-l_{u'}}\le\sum_j\bigl|\ind{F_u(j)=\Bs}-\ind{F_{u'}(j)=\Bs}\bigr|\le\#\bigl\{j:\{F_u(j),F_{u'}(j)\}=\{\Bs,\Ts\}\bigr\}+g_u+g_{u'} .
\]
So $V(l)\le5\sum_i\kappa_i$. We divide by $\cQ(c)$ and obtain
\[
  \phi_{G(c)}^{\mathrm h}\bigl(\alpha\sqcup\kappa_c\sqcup F\text{ is compatible}\bigr)\le e^{5\sum_i\kappa_i}\,e^{-V(l)}\,\phi_{G(c)}^{\mathrm h}\bigl(\alpha\sqcup\kappa_c\sqcup\lambda_g(l)\text{ is compatible}\bigr).
\]

How many pairs $(h^0,F)$ lead to the same $(g,l)$? By (a), $\abs{l_u-h_i^0}\le C_1d_i+1$ for $u\in S_i$, so there are at most $Cd_i$ possible values of $h_i^0$, and $c=Wh^0$ is determined by $h^0$. Given $h_i^0$, the labels $F_u$, $u\in S_i$, are determined by the at most $\kappa_i$ places where a symbol changes, among at most $CKd_i^2$ possible places, and by the symbols there. Since $K\le d_i$, this gives at most $\exp(C(d_i+\kappa_i)\log(2+d_i))$ possibilities. The number of possible $(g_u)_{u\in S_i}$ is at most $2^{\abs{S_i}+\kappa_i}$. So the left side of \eqref{eq:walllabels} is at most
\[
  \exp\Bigl(C\sum_i(Kd_i+\kappa_i)\log(2+d_i)\Bigr)\ \max_g\ \sum_{c\in\mathbb K}\sum_{l\in\Z^S}e^{-V(l)}\phi^{\mathrm h}_{G(c)}\bigl(\alpha\sqcup\kappa_c\sqcup\lambda_g(l)\text{ is compatible}\bigr),
\]
and \cref{prop:filling} gives the claim, because $\sum_{u\in S_i}(1+g_u)\le CKd_i+\kappa_i$.
\end{proof}

\subsection{Proof of the cone condition}
\label{sec:coneproof}

We first prove parts \ref{co:list} and \ref{co:large} of \cref{thm:cone}, and we treat them together. So let $(u_i,d_i)$, $1\le i\le m$, be as in \ref{co:list}, and suppose that one of the following is true.
\begin{itemize}
\item \emph{Situation 1}: the condition $W\abs{B_{u_i}}\le H-100d_iW$ belongs to the event that we consider.
\item \emph{Situation 2}: $m=1$ and $d_1\ge D_*$.
\end{itemize}
Each maximal witness has one of the four types \ref{D-over}--\ref{D-thin}. We sum over the at most $4^m$ possible assignments of types and keep only the witnesses of the type for which $\sum d_i$ is largest. This costs a factor $4^m$ and a factor $\frac14$ in the exponent. So it is enough to prove the bound if all witnesses have the same type. By the definition of a maximal witness and by \eqref{eq:cone}, for all $y\in\cQ_0$
\begin{equation}\label{eq:nearwitness}
  \ell_y\le d_i+\frac{\abs{y-u_i}}{100},\qquad\abs{\mathsf E_y-h_i}\le4d_i+10\abs{y-u_i}\quad(\mathsf E=B,T),
\end{equation}
where the \emph{reference height} $h_i$ is $T_{u_i}$ for \ref{D-over}, $B_{u_i}$ for \ref{D-gap}, and for \ref{D-neutral}, \ref{D-thin} it is the number $B_{u_i}$ or $T_{u_i}$ that occurs in the condition. In Situation~1 we have $W\abs{h_i}\le H-90d_iW$.

\paragraph{Windows}
By the assumptions on $u_i$ and $d_i$ all $u$ with $\abs{u-u_i}\le2d_i$ belong to $\cQ_0$. Let $\bar u_i=u_i+2d_ie_1$, and let $\omega_i(h)$ be the block label on $Q(\bar u_i)$ with the symbol $\Bs$ on the blocks $I_j$ with $j\le h-100d_i$ and $\Ts$ on those with $j\ge h+100d_i$. We claim: if all $(u_i,d_i)$ are maximal witnesses with reference heights $h_i$, then the label
\begin{equation}\label{eq:fh}
  f_h=\alpha\sqcup\omega_1(h_1)\sqcup\dots\sqcup\omega_m(h_m)
\end{equation}
is compatible. By \eqref{eq:nearwitness} $B_{\bar u_i}\le h_i+24d_i$ and $T_{\bar u_i}\ge h_i-24d_i$. So no new label $\Ts$ is put at a vertex of $X$, and no new label $\Bs$ at a vertex of $Y$. If $f_h$ were not compatible, a cluster $\cC$ would contain a new label $\Bs$ over $Q(\bar u_i)$ and a new label $\Ts$ over $Q(\bar u_k)$; by what we have just said, $\cC$ is neutral for $\alpha$. Let $D'$ be its cell diameter, and let $I_j$ be the block that contains the label $\Bs$. If $k=i$, then $D'\ge200d_i$ and $h_i+100d_i-D'\le j\le
h_i-100d_i$. If $k\ne i$, then $D'\ge900(d_i+d_k)$, and \eqref{eq:nearwitness} gives $\abs{h_i-h_k}\le11D'$; so $j\ge h_k-D'\ge h_i-12D'$. In both cases $\abs{j-B_{\bar u_i}}\le13D'\le A_{\mathrm{def}}D'$, because $\abs{B_{\bar u_i}-h_i}\le24d_i$. So by \ref{D-neutral} there is a defect of size $B_{\mathrm{def}}D'>2d_i$ at $\bar u_i$. This contradicts \eqref{eq:nearwitness}.

The reference heights satisfy $\abs{h_i}\le H/W+1$. For such $h$ the label $f_h$ is admissible in the sense of \cref{def:admissible}. By \cref{prop:windows}, applied to one window after the other,
\begin{equation}\label{eq:windowcost}
  \sum_h\PP_\alpha(f_h\text{ is compatible})\le\prod_iCd_i ,
\end{equation}
where the sum extends over all $h\in\Z^m$ with $\abs{h_i}\le H/W+1$.
So it is enough to estimate, for fixed $h$, the conditional probability under $\PP_{f_h}$ of a necessary condition for the witnesses.

\paragraph{The types \ref{D-gap}--\ref{D-thin}}
For \ref{D-gap} all vertices over $Q(u_i)$ in the blocks $I_j$ with $h_i<j<h_i+d_i$ are neutral for $\alpha$. By \ref{D-neutral} the cell diameter of their clusters is less than $d_i/A_{\mathrm{def}}$, since otherwise there would be a defect of size at least $B_{\mathrm{def}}d_i/A_{\mathrm{def}}>d_i$ at $u_i$. So these clusters do not meet the windows; they are neutral for $f_h$ and lie in $C_{\floor{3d_i/2}}(u_i,h_i)$. \Cref{prop:segments} bounds the conditional probability by $\prod_iCe^{-cd_i}$.

For \ref{D-neutral} let $D_i'=d_i/B_{\mathrm{def}}$. There is a neutral cluster of cell diameter $D'_i$ that contains a vertex of a cell $C(u_i,j)$ with $\abs{j-h_i}\le A_{\mathrm{def}}D'_i=d_i/100$. It does not meet the windows, so it is neutral for $f_h$. There are at most $d_i$ possibilities for $j$, the cluster lies in $C_{D_i'}(u_i,j)$, and it meets a cell at distance at least $D_i'/2$ from $C(u_i,j)$. \Cref{prop:neutral} gives the bound $\prod_iCd_ie^{-cd_i}$.

For \ref{D-thin} let $a_i=d_i/B_{\mathrm{def}}$. There are no windows in $C_{a_i}(u_i,h_i)$. \Cref{lem:thinarms}, applied to the cells $C(u_i,h_i)$, gives the bound $\prod_iCe^{-cd_i}$.

Together with \eqref{eq:windowcost} we obtain in all three cases the bound $\prod_iCd_i^2e^{-cd_i}$, and the factors $Cd_i^2$ are absorbed if $d_0$ is large.

\paragraph{The type \ref{D-over}}
Now let all witnesses have the type \ref{D-over}. Let $h_i=T_{u_i}$ and $h_i+d_i=B_{v_i}$ with $\abs{v_i-u_i}\le d_i/8$. Since $B_{v_i}$ and $T_{u_i}$ are indices of blocks that meet $[L,H]$, we have $d_i\le2H/W+1\le H/r$. Put $a_i=\floor{d_i/8}$, and let $P_i$ be the box of all cells $C(u,j)$ with $\abs{u-u_i}\le3a_i$ and $\abs{j-h_i}\le16d_i$. We add to $\alpha$ the label $\Bs$ on all cells $C(u,j)$ with $\abs{u-u_i}\le3a_i$ and $j\le h_i-16d_i$, and $\Ts$ if $j\ge h_i+16d_i$, for all $i$. Let $f^+$ be the resulting label. By \eqref{eq:nearwitness} the extreme heights over
the base of $P_i$ differ from $h_i$ by less than $8d_i$. So we can repeat the argument for the windows, with $32d_i$ in place of $200d_i$, and find that $f^+$ is compatible.

\paragraph{Exceptional cells}
Let $C_3$ be a large constant, and put
\begin{equation}\label{eq:Ji}
  J_i=2\Lambda\ceil{C_3\log d_i},\qquad s_i=J_ir .
\end{equation}
For $t\ge0$ let $P_i^{(t)}$ be the set of all vertices of $P_i$ whose distance from the complement of $P_i$ is larger than $tr$. Let $\cK_i^*$ be the set of all $s_i$-blocks $\mathfrak b_k$ for which $B(s_ik,20s_i)$ is contained in $P_i^{(4)}$ and contains no vertex labelled by $f^+$, and let $\cK_i\subseteq\cK_i^*$ be the set of the good ones, in the sense of \cref{sec:goodblocks}. We use the colouring of \cref{lem:colouring} for the label $f^+$ and the families $\cK_i$.

Let $\mathfrak E_i$ be the set of all cells of $P_i$ that belong to the lowest or the highest layer of $P_i$, or that are not contained in a cap and meet an $s_i$-block which does not belong to $\cK_i$. A cell of $P_i$ outside $\mathfrak E_i$ is contained in a cap, or all blocks that meet it belong to $\cK_i$; these blocks have mutual distances at most one, because $J_i\ge\Lambda$. So every cell outside $\mathfrak E_i$ has only one colour, and two such cells at distance one have the same colour. If $n_i$ is the number of bad blocks in $\cK_i^*$, then
\begin{equation}\label{eq:exceptional}
  \abs{\mathfrak E_i}\le CJ_i^3\,n_i+CJ_i\,d_i^2 .
\end{equation}

\paragraph{Two large regions}
Let $x=(u_i,h_i)$, $y=(v_i,h_i+d_i)$, and put $s'_i=\floor{d_i/1000}$. The cell $C(u_i,h_i)$ contains a vertex of $Y$. Follow an open path from it to a vertex with $\alpha=\Th$. The lateral columns are far away, and the upper cap does not meet $C_{s_i'}(u_i,h_i)$, because $X$ has a vertex in $I_{h_i+d_i}$. So the path leaves $C_{s'_i}(u_i,h_i)$. The cluster of its first vertex in $C_{s_i'}(u_i,h_i)$ contains no labelled vertex, and it meets a cell at distance $s'_i$. If it met fewer than $\eps_0s_i'^3$ cells, there would be a defect \ref{D-thin} of size $B_{\mathrm{def}}s'_i>2d_i$ at $u_i$, contrary to
\eqref{eq:nearwitness}. So at least $\eps_0s_i'^3$ cells at distance at most $s_i'$ from $x$ contain a vertex of $Y$, and this vertex has the colour $\lT$. In the same way, at least $\eps_0s_i'^3$ cells at distance at most $s_i'$ from $y$ contain a vertex with colour $\lB$; here the lower cap is far away because $Y$ has a vertex in $I_{h_i}$.

\paragraph{Good and bad boxes}
We call $P_i$ \emph{bad} if $n_i\ge C_4d_i^2/J_i$, where the constant $C_4$ will be chosen below. We sum over the $2^m$ possible sets of indices of bad boxes, and we keep either the bad or the other boxes, whichever have the larger sum $\sum d_i^2$. Let $I$ be the set of the indices that are kept. The conditions for the indices $i\notin I$ are omitted, and we also forget the reference heights $h_i$ with $i\notin I$. So below we sum only over the heights $h_i$ with $i\in I$.

\paragraph{Bad boxes}
Suppose that the boxes $P_i$, $i\in I$, are bad, and let $f_I=\alpha\sqcup\bigsqcup_{i\in I}\omega_i(h_i)$. The windows do not meet the boxes $P_i$. We compare probabilities under the prior $\phi_G^{\mathrm h}$ on the extended box $G=Q_P\times\Z$. Let
\[
  \cV_0=V(G)\setminus\bigcup_{i\in I}P_i^{(4)},
\]
and let $\cF_0$ be the event that $f_I$ is compatible in $\cV_0$, in the sense of \cref{lem:addlabels}. It does not depend on the edges inside $P_i^{(4)}$.

\paragraph{An upper bound}
By \ref{B-prob}, given all edges that are not contained in a set $P_i^{(4)}$, the probability that $n$ given blocks in $\cK_i^*$ are all bad is at most $\eta(s_i)^{n/C}\le e^{-cJ_in}$. There are at most $(Cd_i^3)^n$ sets of $n$ blocks. If $C_3$ is large, the number of choices is absorbed. Hence
\[
  \phi_G^{\mathrm h}\bigl(f_I\text{ is compatible, and }P_i\text{ is bad for all }i\in I\bigr)\le\phi_G^{\mathrm h}(\cF_0)\prod_{i\in I}\exp\bigl(-c\,C_4d_i^2\bigr).
\]

\paragraph{A lower bound}
We claim that, with a constant $C_5$ that does not depend on $C_4$,
\begin{equation}\label{eq:badlower}
  \phi_G^{\mathrm h}(f_I\text{ is compatible})\ge\phi_G^{\mathrm h}(\cF_0)\,\exp\Bigl(-C_5\sum_{i\in I}d_i^2\Bigr).
\end{equation}
In Situation~1 the boxes $P_i$ contain no label of $f_I$, and we use \cref{lem:gluing} for the sets $\cV_0$ and $P_i$, $i\in I$. The overlaps are covered by $Cd_i^2$ cubes of side length $r$, and they are far from the caps.

In Situation~2 the box $P_1$ may contain vertices of the caps, and \cref{lem:gluing} cannot be applied directly. Let $S_{\lB}$ and $S_{\lT}$ be the sets of all vertices of $P_1\setminus P_1^{(2)}$ with heights $L<z\le L+r$ and $H-r\le z<H$, respectively. Their distance from $P_1^{(4)}$ is at least $r$. So by two applications of \cref{lem:addlabels} we may add the label $\Bs$ on $S_{\lB}$ and the label $\Ts$ on $S_{\lT}$: the resulting label $f'_I$ is compatible in $\cV_0$ with probability at least $e^{-Cd_1^2}\phi_G^{\mathrm h}(\cF_0)$. On $P_1$ we consider the label $f_1$ that arises from $\alpha$ if the
label $\Bs$ is added at all heights $L<z\le L+r$ and the label $\Ts$ at all heights $H-r\le z<H$. It is compatible in $P_1$ with probability at least $e^{-Cd_1^2}$. This is trivial if at most one of the two labels occurs in $P_1$. Otherwise we apply \cref{lem:nolong} to the intersection of $P_1$ with the layer $\{z=0\}$. Now we use \cref{lem:gluing} for the sets $V(G)\setminus P_1^{(2)}\subseteq\cV_0$ and $P_1$, with the labels $f'_I$ and $f_1$. The two labels agree in the overlap $P_1\setminus P_1^{(2)}$ at all vertices whose distance from a cap is at most $r$. This proves \eqref{eq:badlower}.

\paragraph{Conclusion for the bad boxes}
We choose $C_4$ such that $cC_4\ge C_5+1$. Then under $\PP_{f_I}$ all boxes $P_i$, $i\in I$, are bad with probability at most $\exp(-\sum_{i\in I}d_i^2)$, and the sum over the heights $h_i$, $i\in I$, costs only the factor $\prod_{i\in I}Cd_i$ as in \eqref{eq:windowcost}.

\paragraph{Good boxes}
Now let $n_i<C_4d_i^2/J_i$ for $i\in I$. By \eqref{eq:exceptional}
\begin{equation}\label{eq:fewexceptional}
  \abs{\mathfrak E_i}\le C\,d_i^2\log^2d_i .
\end{equation}

\paragraph{Order of the constants}
The constants in \eqref{eq:fewexceptional} are fixed now. Let $\gamma$ be the constant that \cref{prop:wrongorder} provides for the constants that occur below and for $\eps_1=10^{-10}\eps_0$. Then we choose $\eps>0$ such that $\eps(2d+1)^2\le\gamma d^2/4$ for all $d\ge1$. Let $K_\eps$ be the constant from \cref{prop:filling}. In Situation~1 we take $K=K_\eps$, and $d_0$ is chosen large, depending on $K_\eps$. In Situation~2 we take
\begin{equation}\label{eq:Ktall}
  K=\max\bigl(K_\eps,\ceil{C_6\log(2+H/r)}\bigr)\le C_\eps\,d_1^{1/5},
\end{equation}
where the last inequality holds by \eqref{eq:Dstar}. In both situations $K\le a_i/40$, if $d_0$, $C_0$ and $C_0'$ are large.

\paragraph{The choice of the walls}
For $2a_i\le b\le\frac52a_i$ consider the ring of all $u$ with $b<\abs{u-u_i}\le b+10K$. Every $u$ belongs to at most $10K$ of these rings. So by \eqref{eq:fewexceptional} there is $b_i$ in this range such that at most $CKd_i\log^2d_i$ cells of $\mathfrak E_i$ lie over the ring that belongs to $b_i$. We use the notation of \cref{sec:holes}: $U_i$ is the square with centre $u_i$ and radius $b_i$, and $S_i$ is the ring just mentioned. Both are contained in the base of $P_i$. All squares $Q(u)$ with $u\in U_i\cup S_i$ are contained in $Q_P$ and have distance at least $P/4$ from $\partial Q_P$, as is required there: $u_i\in\cQ_0$, $\dist(Q(u_i),\partial Q_P)\ge P/3$, and $\abs{u-u_i}\le3a_i\le d_i\le P/(1000r)$ for $u\in U_i\cup S_i$. In Situation~1 we use movable holes with centres $c_i=Wh_i$. This vector is admissible, since $W\abs{h_i}\le H-90d_iW$. In Situation~2 we use one
tall hole. Let $\Pi_i$ be the part of $P_i$ over $U_i$.

\paragraph{The inside}
Consider the event $\cE_i$ of \cref{prop:wrongorder} for the box $\Pi_i$ and $d=d_i$. It asks for the existence of a colouring, of a set of exceptional cells and of two indices $x,y$. We have seen that the colouring chosen above, the set of those cells of $\mathfrak E_i$ that lie over $U_i$, and the points $x=(u_i,h_i)$ and $y=(v_i,h_i+d_i)$ have the required properties, if $d_0$ is large: the lowest and the highest layer of cells of $\Pi_i$ are labelled by $f^+$; every cell outside $\mathfrak E_i$ has only one colour, and two such cells at distance one have the same colour; the number of exceptional cells is bounded by \eqref{eq:fewexceptional}; the horizontal $\ell^1$-distance of $x$ and $y$ is at most $d_i/4$; and the two regions contain at least $\eps_0s_i'^3-\abs{\mathfrak E_i}\ge\eps_1d_i^3$ cells outside $\mathfrak E_i$ of the required colours. So $\cE_i$ occurs. The colouring and the set $\mathfrak E_i$ are determined by the whole configuration, but inside $\Pi_i$ we use them only to show this. The event $\cE_i$ itself depends only on
edges inside $\Pi_i$. Therefore we need not sum over the possible colourings and sets of exceptional cells in $\Pi_i$, and we do not condition on them.

\paragraph{The outside}
For $u\in S_i$ let $F_u(j)=\Bs$ for $j\le h_i-16d_i$ and $F_u(j)=\Ts$ for $j\ge h_i+16d_i$. For $\abs{j-h_i}<16d_i$ let $F_u(j)$ be the soft label that belongs to the colour of the cell $C(u,j)$ if this cell does not belong to $\mathfrak E_i$, and $F_u(j)=\ast$ otherwise. Since the colouring is consistent with $f^+$, the label $\alpha\sqcup\kappa_c\sqcup F$ is compatible in the graph $G(c)$; for movable holes note that the label $\kappa_c$ differs from $\ast$ only on blocks where $f^+$ has the same label. Two cells outside $\mathfrak E_i$ at distance one have the same colour. So the assumptions of
\cref{prop:walllabels} hold with $h_i^0=h_i$, $C_1=17$ and $\kappa_i\le CKd_i\log^2d_i$. The family $F$ depends on the configuration, because it records the colours and the exceptional cells over the walls. So, in contrast to the inside, we have to sum over all families $F$ that satisfy these assumptions.

\paragraph{Conclusion for the good boxes}
For movable holes let $D_i=D_i(c_i)$, and for a tall hole let $D_1$ be the set of all $(x,z)$ with $x\in\cU_1$ and $\abs{z-Wh_1}<20d_1W$. The vertices in $D_i$ do not belong to $G(c)$. So the event that $\alpha\sqcup\kappa_c\sqcup F$ is compatible in $G(c)$ depends only on edges without endpoint in $\bigcup_iD_i$. Given all edges that are not contained in a set $E(D_i)$, the edges in $E(D_i)$ have a law that dominates $\phi_{D_i}^{\free}$, by \ref{F-mon}. Since $\cE_i$ is a decreasing event, its conditional probability is at most
\[
  \phi_{D_i}^{\free}(\cE_i)\le\exp(-\sigma A_i-\gamma d_i^2)
\]
by \cref{prop:wrongorder}; the required vertical margin is available, because $D_i$ contains all vertices $(x,z)$ with $x\in\cU_i$ and $\abs{z-Wh_i}<20d_iW$. Moreover the event outside is decreasing, and $\phi_{G(c)}^{\mathrm h}$ is dominated by the restriction of $\phi_G^{\mathrm h}$ to the edges of $G(c)$. So for given $(h_i)_{i\in I}$ and $F$
\[
  \phi_G^{\mathrm h}\Bigl(\alpha\sqcup\kappa_c\sqcup F\text{ is compatible in }G(c),\ \bigcap_{i\in I}\cE_i\Bigr)\le\phi_{G(c)}^{\mathrm h}\bigl(\alpha\sqcup\kappa_c\sqcup F\text{ is compatible}\bigr)\prod_{i\in I}e^{-\sigma A_i-\gamma d_i^2}.
\]
We sum over $(h_i)_{i\in I}$ and $F$ with \cref{prop:walllabels}, and over the at most $Cd_i^3$ possible values of $b_i$ and $v_i$. Dividing by $\mathsf P=\phi_G^{\mathrm h}(\alpha\text{ is compatible})$ we find that the probability under $\mu$ is at most
\[
  \prod_{i\in I}Cd_i^3\exp\Bigl(-\gamma d_i^2+\eps A_i+C_\eps\bigl(Kd_i^{3/2}+Kd_i\log^3(2+d_i)\bigr)\Bigr).
\]
Here the terms with $\sigma A_i$ have cancelled. We have $\eps A_i\le\gamma d_i^2/4$, and the last terms are at most $\gamma d_i^2/8$: in Situation~1 if $d_0$ is large, and in Situation~2 if $C_0$ is large, because there \eqref{eq:Ktall} gives the bound $C_\eps\bigl(d_1^{17/10}+d_1^{6/5}\log^3(2+d_1)\bigr)$. So the bound is at most $\exp(-\frac\gamma2\sum_{i\in I}d_i^2)$. This completes the proof of \ref{co:list} and \ref{co:large}.

\paragraph{Heights near the caps and the tail of the envelope}
In \cref{part:lower} we move parts of the interface up and down, and this is possible only if the interface is not close to the caps. Let $u_0\in\cQ_0$ be an index with $\dist(Q(u_0),\partial Q_P)\ge P/2$. So $Q(u_0)\subset Q_P$, and all $u$ with $\abs{u-u_0}\le P/(8r)$ belong to $\cQ_0$ as well. Let
\[
  B^+=\max_{x\in Q(u_0)}b(x),\qquad T^-=\min_{x\in Q(u_0)}t(x).
\]

\begin{proposition}[Distance from the caps]\label{prop:caps}
Let $P\ge H\ge C_0'r$ with the constant $C_0'$ of \cref{thm:cone}, and let $u_0$ be as above. For $l\ge0$
\begin{equation}\label{eq:capbound}
  \mu(B^+\ge H-l)+\mu(T^-\le L+l)\le C\,\frac{l+1}H .
\end{equation}
For $l\ge0$, $a\ge1$ and $0\le n\le P/(8r)$
\begin{equation}\label{eq:capmax}
  \mu\Bigl(\max_{\abs{u-u_0}\le n}\max\bigl(W\abs{B_u},W\abs{T_u}\bigr)\ge H-l\Bigr)\le C\,\frac{l+1+r(n+a)}H+\mu(\ell_{u_0}>a).
\end{equation}
\end{proposition}

We prove this proposition together with the parts \ref{co:tail} and \ref{co:fixed} of \cref{thm:cone}.

\begin{proof}
\step{Very large defects} A defect \ref{D-over} or \ref{D-gap} has size at most $2H/W+1$, and this is smaller than $P/(1000r)$, because $W>10^4r$ and $H/r$ is large. Consider defects \ref{D-neutral} and \ref{D-thin} of size at least $P/(1000r)$ at places in $\cQ_0$. In both cases we can name a cell over $\cQ_0$ at a height between the two caps, hence one of at most $C(P/r)^3$ cells, which contains a vertex as in \cref{prop:unconfined} or in \cref{lem:thinarms} with $a\ge cP/r$. So the probability that there is such a defect is at most
\begin{equation}\label{eq:verylarge}
  C\Bigl(\frac Pr\Bigr)^3\exp\bigl(-c\sqrt{P/r}\,\bigr)\le C\exp\bigl(-c'\sqrt{P/r}\,\bigr).
\end{equation}
If we use \cref{prop:fixedbeta} in place of \cref{prop:unconfined}, we get the bound $C_\beta e^{-c_\beta P}$. Note also that the size of a defect is at most $CP/r$.

\step{Large defects} Let $d\ge D_*$ and $\ell_u\ge d$, where $u\in\cQ_0$ and $\dist(Q(u),\partial Q_P)\ge P/2$. By \ref{co:witness} there is a maximal witness $(v,d')$ with $d'\ge d$ and $\abs{u-v}\le100d'$; here $v\in\cQ_0$, because defects are only defined at places in $\cQ_0$. If $d'\le P/(1000r)$, then $\dist(Q(v),\partial Q_P)\ge P/3$, and we can apply \ref{co:large}. Together with Step~1
\begin{equation}\label{eq:largetail}
  \mu(\ell_u\ge d)\le\sum_{d'\ge d}Cd'^2e^{-cd'}+C\exp\bigl(-c\sqrt{P/r}\,\bigr)\le Ce^{-cd}+C\exp\bigl(-c\sqrt{P/r}\,\bigr)\qquad(d\ge D_*).
\end{equation}
For fixed $\beta$ the last term can be replaced by $C_\beta e^{-c_\beta P}$, and this is at most $C_\beta e^{-c'_\beta d}$ for all sizes $d$ that can occur. This proves the first part of \eqref{eq:envelopefixed}.

\step{The cap bound} Since $B^+$ and $T^-$ are integers, we may replace $l$ by $\floor l$ in \eqref{eq:capbound}. So let $l$ be an integer. Let $F(j)=\mu(B^+\le j)$. By \cref{lem:heightlaw} $F$ is log-concave, and by \eqref{eq:btorder}
\[
  \mu(B^+>j)\le\mu(T^-<1-j),\qquad\mu(T^-<1-j)\le\mu(B^+\ge j)\qquad(j\in\Z).
\]
Let $j_0=\floor{H/2}$. If $B^+>j_0$ and $T^-<1-j_0$, then $B^+-T^-\ge2j_0\ge H-1$, hence $\ell_{u_0}\ge B_{u_0}-T_{u_0}\ge H/(2W)\ge D_*$ by the choice of $C_0'$. By \eqref{eq:largetail} this has probability at most $\frac12$, if $C_0'$ is large. So
\[
  2\mu(B^+>j_0)\le\mu(B^+>j_0)+\mu(T^-<1-j_0)\le1+\mu(B^+>j_0,\ T^-<1-j_0)\le\tfrac32,
\]
and $F(j_0)\ge\frac14$. Moreover $F(H-1)=1$. Since $\log F$ is concave, $\log F(j)\ge-\log4\,\frac{H-1-j}{H-1-j_0}$ for $j_0\le j\le H-1$, and $1-F(j)\le C(H-1-j)/H$. With $j=H-l-1$ this is the bound for $B^+$ in \eqref{eq:capbound}, if $l<H/3$; for other $l$ it is trivial. The bound for $T^-$ follows from the second inequality above.

If $\ell_{u_0}\le a$, then \eqref{eq:cone} shows that $WB_u$ and $WT_u$ lie between $T^--Cr(n+a)$ and $B^++Cr(n+a)$ for all $u$ with $\abs{u-u_0}\le n$. So \eqref{eq:capmax} follows from \eqref{eq:capbound}, with $l+Cr(n+a)$ in place of $l$.

\step{Small defects} Let $1\le d<D_*$. If $d<\max(2,d_0)$, then \eqref{eq:envelopetail} and the second part of \eqref{eq:envelopefixed} are trivial, if the constants in front of the exponentials are large. So let $d\ge\max(2,d_0)$ and $\ell_u\ge d$. Then $\ell_u>1$, and by \ref{co:witness} there is a maximal witness $(v,d')$ with $d'\ge d$ and $\abs{u-v}\le100d'$. If $d'\ge D_*$, we argue as in Step~2. Let $d'<D_*$. If $W\abs{B_v}\le H-100d'W$, we can apply \ref{co:list} with $m=1$. The sum over all such
$(v,d')$ is at most $Ce^{-cd}$. If $W\abs{B_v}>H-100d'W$, then $\max_{\abs{u'-u}\le100D_*}W\abs{B_{u'}}\ge H-100D_*W$. By \eqref{eq:capmax} with $u_0=u$ and $n=a=100D_*\le P/(8r)$, and by
\eqref{eq:largetail}, this has probability at most $CrD_*/H+C\exp(-c\sqrt{P/r})+Ce^{-cD_*}$. Since $D_*\le C\log^5(H/r)$ and $e^{-cD_*}\le Cr/H$, we obtain \eqref{eq:envelopetail}.

For the second part of \eqref{eq:envelopefixed} let $W\abs{B_u}\le H-2000WD_*$ and $d'<D_*$. By \eqref{eq:cone} and since $\ell_v=d'$, we have $\abs{B_v-B_u}\le4d'+1000d'$, hence $W\abs{B_v}\le H-100d'W$. So only the first case in the last paragraph can occur, and the cases with $d'\ge D_*$ have been treated in Step~2.
\end{proof}

%% file: sections/08-shell.tex
\section{The shell}
\label{sec:shell}

In \cref{part:lower} we assign a height $h_0$ to the interface over a large square that contains the origin, and we show that it takes every single value with probability at most $C/\sqrt{\log N}$, for a law that is very close to the original one (\cref{prop:spread}). This is the quantitative form of roughening. In \cref{sec:proofs} we transfer the result to the heights $b(0)$ and $t(0)$. We consider the cube, that is, the box of \cref{sec:box} with $P=H=N$ and $L=-N$. The idea is as follows. We read a part of the configuration near the interface and describe it in coordinates that move with the interface. Given this \emph{record} we ask for the conditional law of the heights of the interface over a family of large columns. We want to show that, apart from unlikely records, this law is a product of factors that depend on few neighbouring heights. We also want to show for $\beta$ close to $\beta_c$ that, at a given place, it is unlikely that these factors change by much if the height is changed there by a fixed number $t$ of lattice spacings. Here the probability refers to the joint law of the record and the heights, and we have to exclude a sparse set of places, which is determined by the record (\cref{prop:hypotheses}). This leads to a question about integer-valued fields on $\Z^2$, which is answered by the reconstruction theorem in \cref{sec:charges}.

The part is organised as follows. In this section we define the part of the configuration that is read first, the \emph{shell}. In \cref{sec:blocks} we change the law of the spins above and below the shell in such a way that, except for a sparse set of places, all spins in large blocks next to the shell have a prescribed sign: they are $-1$ above the shell and $1$ below it. Then we also record the spins inside the columns near the shell. The spins behind the solid blocks are still random, but the sums over them give common factors, which cancel. So we only have to sum over the spins in a thin region, and we use this to compute the conditional law of the heights. \Cref{sec:steps} contains the choice of the step $t$ and the conclusion.

\paragraph{Conventions}
Throughout \cref{part:lower} the parameter $\beta$ is fixed, $K$ is a large multiple of $100$, and
\begin{equation}\label{eq:Bn}
  \mathsf B=KR,\qquad n=\floor{N^{1/10}},\qquad\mathsf D=\floor{N^{1/2}} .
\end{equation}
The constants $c,C$ do not depend on $\beta$, $K$ and $N$. We assume that $K$ is larger than a constant; in particular $\mathsf B$ is much larger than the sizes $r=K_0R$ and $W=\Lambda r$ of the cells in \cref{part:geometry}. Moreover $N$ is always larger than a number that depends on $\beta$ and $K$. We say that the probability of an event is \emph{negligible} if it is at most $N^{-c}$, and \emph{superpolynomially small} if it is smaller than every power of $N^{-1}$ for large $N$.

Let $\sigma$ be the Ising model in the cube with spin $1$ on the lower and $-1$ on the upper half of the boundary, extended by the hard labels to $Q_P\times\Z$ with $P=N$ as in \cref{lem:extension}, and let $\omega$ be its Edwards--Sokal configuration. So $\omega$ has the law $\mu=\PP_\alpha$, the spins are $1$ on $X$ and $-1$ on $Y$, and the signs of the neutral clusters are independent and fair given $\omega$. We write $\PP$ for the law of $(\sigma,\omega)$ and of further random variables which will be introduced below.

\subsection{Large columns and two surfaces}
\label{sec:largecolumns}

For $i\in\Z^2$ let
\begin{equation}\label{eq:Ci}
  \mathsf C_i=\mathsf Bi+\{0,\dots,\mathsf B-1\}^2,\qquad\mathbb I_m=\{i\in\Z^2:\abs i\le m\}.
\end{equation}
We call $\mathsf C_i\times\Z$ the \emph{large column} with index $i$. For $i\in\mathbb I_{40n}$ let $\vartheta_i$ be uniformly distributed on $\{0,\dots,\mathsf B-1\}$; these \emph{offsets} are independent of each other and of $(\sigma,\omega)$. In this part a \emph{cell} is a pair $(i,z)$ with $i\in\mathbb I_{40n}$ and $z\in\vartheta_i+\mathsf B\Z$ such that $\{z,\dots,z+\mathsf B-1\}$ meets $[-N+\mathsf D,N-\mathsf D]$. It stands for the cube $\mathsf C_i\times\{z,\dots,z+\mathsf B-1\}$. The random offsets have the following purpose. The height that we assign to the interface over a large column will be the lower end of a cell, so it determines the offset of this column. Since all values of the offset have the same probability, the offsets contribute the same factor for all values of the heights, and we can compare configurations in which single columns are shifted by a few lattice spacings. This does not mean that the law of the heights is invariant under such shifts; the other factors will be estimated in \cref{sec:blocks,sec:steps}.

The \emph{core} of a cell is the concentric cube with side length $\mathsf B/2$. Consider the open paths in the core with diameter at least $\mathsf B/5$. If there are such paths, we choose one of them by a fixed rule that is invariant under translations. The spin is constant on an open path. The \emph{sign} of the cell is the spin of the chosen path, and it is $0$ if there is no such path. Two different cells $(i,z)$ and $(j,z')$ are \emph{adjacent} if $\abs{i-j}\le1$ and $\abs{z-z'}\le3\mathsf B$. A cell is \emph{bad} if its sign is $0$, or if it is adjacent to a cell with sign $0$ or with the opposite sign.

\begin{definition}[Shell]\label{def:shell}
Let $\cS$ be the smallest set of cells with the following properties: it contains all cells $(i,z)$ with $\abs i=40n$, and it contains every bad cell that is adjacent to a cell in $\cS$. Let $\cP$ be the set of all cells that can be reached from $\cS$ by at most two steps to adjacent cells. We call $\cP$ the \emph{shell}.
\end{definition}

So we start at the outer ring and explore all bad cells that are connected with it. If $K$ is large, then a cell far below the interface has the sign $1$ with a probability close to one, and a cell far above the interface has the sign $-1$ with a probability close to one. Where the sign changes the cells are bad. We shall see that with high probability every column with $\abs i\le30n$ contains bad cells that are connected with the ring; see \cref{prop:shell} and \cref{fig:shell}. To decide whether a cell adjacent to $\cS$ is bad we need the signs of its adjacent cells. So the exploration can be carried out by reading only the spins and the edges in the cores of the cells in $\cP$. The cores have distance at least $\mathsf B/2$ from
each other.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-shell}
\caption{The shell, in a vertical section (simplified and not to scale). The cells in different columns have different offsets. Cells with sign $1$, $-1$ and $0$ are marked by $+$, $-$ and $0$. The bad cells that are connected to the outer ring are grey. In fact there are more of them than in the picture, since all cells $(i,z)$ and $(j,z')$ with $\abs{i-j}\le1$ and $\abs{z-z'}\le3\mathsf B$ are adjacent. The height $h_i$ is the bottom of the lowest grey cell in the column $i$. The platforms $v_i^\pm$ lie above and below the cells that have been read in the column $i$, at a distance of at least $D_4\mathsf B$. Typically this distance is of order $\mathsf B$, but it can be larger near exceptional places; see \cref{lem:platforms}\ref{pl:close}.}
\label{fig:shell}
\end{figure}

\paragraph{Two surfaces}
We use the cone condition for the coarse columns $Q(u)$ of side length $r$. For $i\in\Z^2$ let $u(i)$ be the index $u$ for which $Q(u)$ contains the corner $\mathsf Bi$ of $\mathsf C_i$. The heights $B_u$ and $T_u$ are defined for $u\in\cQ_0$. Since $n\mathsf B$ is much smaller than $N$, the set $\cQ_0$ contains all $u$ for which $Q(u)$ meets one of the columns $\mathsf C_i$ with $\abs i\le60n$. For $\abs i\le60n$ we put
\begin{equation}\label{eq:bstar}
  b_i^*=WB_{u(i)} ,
\end{equation}
and we let $\bar b_i$ be the maximum of $WB_u+W/2$, and $\bar t_i$ the minimum of $WT_u-W/2$, over all $u$ for which $Q(u)$ meets $\mathsf C_i$. Let $D_1=20\Lambda$, where $\Lambda=W/r$ is the number from \eqref{eq:W}, and define for $\abs i\le60n$
\begin{equation}\label{eq:Hpm}
  \mathsf H_i^+=\max_{\abs j\le60n}\bigl(\bar b_j-D_1\mathsf B\abs{i-j}\bigr),\qquad\mathsf H_i^-=\min_{\abs j\le60n}\bigl(\bar t_j+D_1\mathsf B\abs{i-j}\bigr).
\end{equation}

\begin{lemma}\label{lem:Hpm}
For $\abs i,\abs j\le60n$
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{Hp:XY} all vertices of $X$ over $\mathsf C_i$ have height at most $\mathsf H_i^+$, and all vertices of $Y$ over $\mathsf C_i$ have height at least $\mathsf H_i^-$;
\item\label{Hp:lip} $\abs{\mathsf H_i^\pm-\mathsf H_j^\pm}\le D_1\mathsf B\abs{i-j}$;
\item\label{Hp:center} $\abs{\mathsf H_i^\pm-b_i^*}\le C(\mathsf B+W\ell_{u(i)})$.
\end{enumerate}
Moreover $\mathsf H^+$ is determined by $X$, and $\mathsf H^-$ is determined by $Y$.
\end{lemma}

\begin{proof}
Part \ref{Hp:XY} holds because $b(x)\le\bar b_i\le\mathsf H_i^+$ for $x\in\mathsf C_i$, and \ref{Hp:lip} is clear. If $Q(u)$ meets $\mathsf C_j$, then $\abs{u-u(i)}\le\frac{\mathsf B}r(1+\abs{i-j})+1$, and \eqref{eq:cone} gives
\[
  \abs{WB_u-b_i^*}\le W\bigl(4\ell_{u(i)}+10\abs{u-u(i)}\bigr)\le4W\ell_{u(i)}+10\Lambda\mathsf B(1+\abs{i-j})+10W,
\]
and the same is true for $T_u$. Since $D_1\ge10\Lambda$, this implies \ref{Hp:center}.
\end{proof}

We call a cell $(i,z)$ an \emph{upper cell} if $z\ge\mathsf H_i^++D_2\mathsf B$, and a \emph{lower cell} if $z+\mathsf B\le\mathsf H_i^--D_2\mathsf B$, where $D_2=20D_1+20$. By \cref{lem:Hpm} the set of all points at distance at most $10\mathsf B$ from an upper cell does not meet $X$, and no vertex of $X$ is a neighbour of this set.

That a cell is not bad is a statement about the signs in its neighbourhood. It does not say that the chosen paths of neighbouring cells belong to the same cluster. In order to find large clusters we need a stronger property. It has to be local, because we shall condition on the configuration elsewhere. For a cell $v$ let $z_v$ be a lattice point at distance at most one from its centre. So $v$ and all cells that are adjacent to $v$ are contained in $B(z_v,4\mathsf B)$. We call the cell $v$ \emph{well connected} if
\begin{itemize}
\item $v$ and every cell that is adjacent to $v$ contain in their cores an open path with diameter at least $\mathsf B/5$, and
\item any two open paths in $B(z_v,6\mathsf B)$ with diameter at least $\mathsf B/5$ are joined by an open path in $B(z_v,9\mathsf B)$.
\end{itemize}
This property is determined by the edges with both endpoints in $B(z_v,9\mathsf B)$, and not only by those in the cores. It plays no role in the definition of the shell and of the records below; it is only used in \cref{lem:uppercells} and in the proof of \cref{prop:shell}.

\begin{lemma}[Upper cells]\label{lem:uppercells}
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{uc:good} A well connected cell is not bad, and its chosen path belongs to the same cluster as the chosen paths of all adjacent cells.
\item\label{uc:prob} Given $X$ and the offsets, the conditional probability that $j$ given upper cells are all not well connected is at most $e^{-cKj}$. In particular the same bound holds for the event that they are all bad. Both statements are true for lower cells, given $Y$ and the offsets.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $v$ be well connected. The cores of $v$ and of the adjacent cells lie in $B(z_v,6\mathsf B)$. So their chosen paths are joined by open paths. Hence these cells have the same sign, which is different from $0$, and $v$ is not bad. This is \ref{uc:good}.

Let $G=Q_P\times\Z$ with $P=N$ be the extended box. Given $X$, the edges outside $X$ have the law of the random-cluster model on $G-X$ in which the vertices with the label $\Th$ are wired; see \cref{lem:oneside}. Let $v$ be an upper cell, and let $\mathbb B_v=B(z_v,9\mathsf B)$. All points of $\mathbb B_v$ have distance at most $9\mathsf B$ from $v$. So $\mathbb B_v$ does not meet $X$, it contains no vertex with a hard label, and all nearest-neighbour edges in $\mathbb B_v$ belong to $G-X$. Hence, given $X$ and the states of all edges that do not have both endpoints in $\mathbb B_v$, the edges in $\mathbb B_v$ have the law $\phi_{\mathbb B_v}^\xi$ with some partition $\xi$ of $\partial\mathbb B_v$. By
\cref{prop:longpaths}\ref{lp:unique} with $s=6\mathsf B$, $\alpha=\frac1{30}$ and $\eta=\frac12$ the second property in the definition fails with conditional probability at most $Ce^{-cK}$. For the first one let $v'$ be one of the boundedly many cells in question. We use \cref{prop:longpaths}\ref{lp:cross} for the centre $z_{v'}$ with $s=\frac{23}{100}\mathsf B$, $a=\frac1{20}$, $b=1$ and $\eta=\frac1{25}$. The box with centre $z_{v'}$ and radius $(1+\eta)s=0.2392\,\mathsf B$ is contained in the core of $v'$, because this radius is smaller than $\frac14\mathsf B-2$. An open path
from $B(z_{v'},as)$ to $\partial B(z_{v'},s)$ has a diameter of at least $(1-a)s-1=0.2185\,\mathsf B-1>\frac15\mathsf B$. So this property also fails with conditional probability at most $Ce^{-cK}$.

We have shown that an upper cell $v$ is not well connected with conditional probability at most $Ce^{-cK}$, given $X$ and all edges outside $\mathbb B_v$. Among $j$ upper cells we can choose at least $cj$ cells for which the boxes $\mathbb B_v$ are disjoint. Whether these cells are well connected is determined by the edges in disjoint boxes, and we can take the conditional expectation for one box after the other, given all edges outside this box.
\end{proof}

\subsection{Lists of squares}
\label{sec:lists}

With high probability the shell follows the interface closely, except at a sparse set of exceptional places. We describe these places by lists of squares in the index plane $\Z^2$.

\begin{definition}[Lists]\label{def:lists}
A \emph{list} is a random finite set $\cL$ of pairs $(z,d)$ with $z\in\Z^2$ and $d\in\{1,2,\dots\}$. The pair $(z,d)$ stands for the square $\{i:\abs{i-z}\le d\}$. For $i\in\Z^2$ let $e_i(\cL)$ be the largest $d$ for which there is a pair $(z,d)\in\cL$ with $\abs{i-z}\le d$, and $e_i(\cL)=0$ if there is no such pair. Let $\cG$ be an event and $\kappa\ge0$. We say that $\cL$ is $\kappa$-\emph{sparse on} $\cG$ if for any finite number of different pairs $(z_1,d_1),(z_2,d_2),\dots$
\begin{equation}\label{eq:sparse}
  \PP\bigl(\cG,\ (z_l,d_l)\in\cL\text{ for all }l\bigr)\le\exp\Bigl(-\kappa\sum_ld_l\Bigr).
\end{equation}
\end{definition}

Two operations will be used. For an integer $M\ge1$ let $M\cL=\{(z,Md):(z,d)\in\cL\}$. If $\cL$ is $\kappa$-sparse, then $M\cL$ is $\frac\kappa M$-sparse. If $\cL_1,\dots,\cL_q$ are $\kappa$-sparse on $\cG$, then $\cL_1\cup\dots\cup\cL_q$ is $\kappa'$-sparse on $\cG$ with $\kappa'=\max(0,\frac\kappa q-\log q)$. To see this, let $j$ different pairs be given. We sum over the at most $q^j$ ways to assign each of them to one of the lists, and use H\"older's inequality for the $q$ events. So the probability is at most $q^j\exp(-\frac\kappa q\sum_ld_l)$, and $j\le\sum_ld_l$. Of course it is also at most one.

\begin{proposition}[Position of the shell]\label{prop:shell}
There are an event $\cG_1$ and a list $\cL_1$ which is $cK$-sparse on $\cG_1$, such that $\PP(\cG_1^c)$ is negligible and the following holds on $\cG_1$. Write $e_i=e_i(\cL_1)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{sh:columns} For $\abs i\le30n$ there is a cell $(i,z)\in\cS$.
\item\label{sh:close} For $\abs i\le50n$ we have $W\ell_{u(i)}\le\mathsf B\max(1,e_i)$ and $\abs{\mathsf H_i^\pm-b_i^*}\le C\mathsf B(1+e_i)$. For $\abs i\le30n$ we have $\abs{z-b_i^*}\le C\mathsf B(1+e_i)$ for all cells $(i,z)\in\cP$.
\item\label{sh:caps} $\abs{\mathsf H_i^\pm}\le N-5\mathsf D$ for $\abs i\le60n$, and $\abs z\le N-4\mathsf D$ for all $(i,z)\in\cP$ with $\abs i\le30n$.
\item\label{sh:neutral} No neutral cluster that contains a vertex over a column $\mathsf C_i$ with $\abs i\le50n$ has a diameter of at least $\sqrt n\,\mathsf B$, and every square in $\cL_1$ has radius at most $\sqrt n$.
\end{enumerate}
\end{proposition}

\begin{proof}
\step{Exceptional events} The envelope and the defects refer to \cref{sec:cone}. We use \cref{thm:cone} and \cref{prop:caps} with $P=H=N$. All columns $\mathsf C_i$ with $\abs i\le60n$ are close to the axis of the cube, compared with $N$. By the first part of \eqref{eq:envelopefixed} and a union bound it is superpolynomially unlikely that there is a place $u$ with
\begin{equation}\label{eq:centralenvelope}
  \abs{ru}\le N/3\qquad\text{and}\qquad\ell_u\ge D_* ,
\end{equation}
because $D_*\ge c\log^5N$; note also that $D_*\le C\log^5N$. Next we show that the event $\abs{\mathsf H_i^\pm}\le N-6\mathsf D$ for all $\abs i\le60n$ fails with probability at most $N^{-1/3}$. We use \eqref{eq:capmax} only once, for the index $u_0$ with $0\in Q(u_0)$ and for a number $n'\le C(1+n\mathsf B/r)$ which is so large that $\abs{u-u_0}\le n'$ for all $u$ for which $Q(u)$ meets one of the columns $\mathsf C_i$, $\abs i\le60n$. With $a=D_*$ and $l=6\mathsf D+W$ we obtain the bound
\[
  C\,\frac{6\mathsf D+W+1+r(n'+D_*)}N+\mu(\ell_{u_0}>D_*)\le N^{-1/3},
\]
because $n\mathsf B\le\mathsf D=\floor{N^{1/2}}$ for large $N$, and because the last term is superpolynomially small by \eqref{eq:envelopefixed}. If the event in \eqref{eq:capmax} does not occur, then $W\abs{B_u}$ and $W\abs{T_u}$ are smaller than $N-6\mathsf D-W$ for all these $u$, and $\abs{\mathsf H_i^\pm}\le N-6\mathsf D$ by \eqref{eq:Hpm}. By
\cref{prop:fixedbeta} the first part of \ref{sh:neutral} fails with a superpolynomially small probability. We exclude all these exceptional events in the definition of $\cG_1$. Further events will be excluded below. A list that is sparse on an event is also sparse on every smaller event.

\step{Squares from witnesses} Let $\abs i\le50n$. If $W\ell_{u(i)}\le\mathsf B$, then $\abs{\mathsf H_i^\pm-b_i^*}\le C\mathsf B$ by \cref{lem:Hpm}. For all other $i$ we choose by \cref{thm:cone}\ref{co:witness} a maximal witness $(v_i,s_i)$ with
\[
  \ell_{u(i)}=s_i-\frac{\abs{u(i)-v_i}}{100}>\frac{\mathsf B}W .
\]
So $s_i\ge\ell_{u(i)}$ and $\abs{u(i)-v_i}\le100s_i$. We claim that on $\cG_1$
\begin{equation}\label{eq:witnessclose}
  s_i<D_*\qquad\text{and}\qquad\abs{rv_i}\le60n\mathsf B .
\end{equation}
A priori the witness could be very far away. Suppose that $\abs{u(i)-v_i}>100D_*$. Let $u'\in\cQ_0$ be a point at distance $100D_*$ from $u(i)$ on a shortest path of $\star$-neighbours from $u(i)$ to $v_i$ in $\cQ_0$, so that $\abs{u'-v_i}=\abs{u(i)-v_i}-100D_*$. By the definition of the envelope
\[
  \ell_{u'}\ge s_i-\frac{\abs{u'-v_i}}{100}=\ell_{u(i)}+D_*>D_* .
\]
But $\abs{ru'}\le51n\mathsf B+100rD_*\le N/3$, and this contradicts the exclusion of \eqref{eq:centralenvelope}. So $\abs{u(i)-v_i}\le100D_*$. This gives the second part of \eqref{eq:witnessclose}. Since $(v_i,s_i)$ is a maximal witness, $s_i=\ell_{v_i}$, and this is smaller than $D_*$.

We go through the set of these witnesses in the order of decreasing $s$, and retain a witness $(v,s)$ if $\abs{v-v'}\ge1000(s+s')$ for all witnesses $(v',s')$ that have been retained before. For every witness $(v,s)$ there is a retained one $(v',s')$ with $s'\ge s$ and $\abs{v-v'}\le2000s'$.

Let $M_1$ be a large integer constant. We fix it now, and it will not be changed later. It has to be so large that the statements about the squares in this step and in Step~4 are true. These conditions involve only numerical constants, and they do not refer to the events that will be excluded in Step~3. For every retained witness $(v,s)$ let $z(v)$ be the index of the large column that contains the point $rv$, and put the pair $(z(v),M_1\ceil{sW/\mathsf B})$ into the list $\cL_1'$. If $(v',s')$ is the retained witness that belongs to $(v_i,s_i)$, then $\abs{u(i)-v'}\le2100s'$. So, if $M_1$ is large, the square of $(v',s')$ contains $i$, and $W\ell_{u(i)}\le Ws'\le\mathsf Be_i(\cL_1')$. This gives the first part of \ref{sh:close} for $\cL_1'$.

We show that $\cL_1'$ is $cK$-sparse on the event $\cG_1$ as it has been defined so far. Let $(z_l,d_l)$ be different pairs with $d_l=M_1m_l$. A witness $(v,s)$ that leads to the pair $(z_l,d_l)$ satisfies $s\ge\max(1,m_l-1)\mathsf B/W\ge cKm_l$, and there are at most $C(\mathsf B/r)^2\,m_l\mathsf B/W\le CK^3m_l$ possibilities for it. The witnesses for different pairs are different, and they satisfy the assumptions of \cref{thm:cone}\ref{co:list}. Indeed $d_0\le s<D_*\le N/(1000r)$ if $K$ is large, and the places $v$ are close to the axis by \eqref{eq:witnessclose}. On $\cG_1$ we have $W\abs{B_v}\le N-5\mathsf D\le N-100sW$: the numbers $WB_v$ and $WT_v$ differ by at most $WD_*$, and they lie between $\mathsf H_j^--W$ and $\mathsf H_j^++W$ up to this error, where $j$ is the index of the large column that contains $rv$. So the probability in \eqref{eq:sparse}, with $\cG=\cG_1$, is at most $\prod_lCK^3m_le^{-cKm_l}$.

\step{Squares from bad cells} Consider the graph of all bad upper cells with the relation of adjacency. Let $\cK$ be a connected component of this graph with $s$ elements which contains a cell $(i,z)$ that is adjacent to a cell which is not an upper cell; we call $i$ a root. Then we put $(i,M_1s)$ into a list $\cL_1''$ for one root $i$ of $\cK$, chosen by a fixed rule. This list is $cK$-sparse on the whole probability space, and hence also on $\cG_1$. To see this, let $(i_l,M_1s_l)$ be different pairs. Given $X$ and the offsets, there is a bounded number of upper cells over $\mathsf C_{i_l}$ that are adjacent to a cell which is not an upper cell, by
\cref{lem:Hpm}\ref{Hp:lip}. Every cell has a bounded number of adjacent cells. So there are at most $C^{s_l}$ possibilities for a connected set of $s_l$ cells that contains a given cell. Different components are disjoint. Hence by \cref{lem:uppercells} the conditional probability that all pairs belong to $\cL_1''$ is at most $\prod_lC^{s_l}e^{-cKs_l}$. In the same way we define a list $\cL_1'''$ by means of lower cells.

Let $\cL_1$ be the union of $\cL'_1$, $\cL_1''$ and $\cL_1'''$. It is $cK$-sparse on the event $\cG_1$ as it has been defined so far, if $K$ is large. On this event all squares in $\cL_1$ have centres in $\mathbb I_{60n}$: for $\cL_1'$ this follows from \eqref{eq:witnessclose}, and all roots belong to $\mathbb I_{40n}$. Summing \eqref{eq:sparse} over all single pairs with such centres we see that it is superpolynomially unlikely that this event occurs and that at the same time a square in $\cL_1$ has a radius larger than $\sqrt n$. We exclude this in the definition of $\cG_1$, too; so the second part of \ref{sh:neutral} is true on $\cG_1$. By the argument at the beginning of this step it is superpolynomially unlikely that there is a connected set of at least $\sqrt n$ bad upper cells in columns with $\abs i\le40n$, even if it has no root; for this we sum over all positions of one of its elements. The same is true for bad lower cells. We exclude both events as well.

\step{Cells of the shell} Let $(i,z)\in\cS$ with $\abs i\le35n$. Suppose that it is an upper cell. It is joined to the ring $\{\abs i=40n\}$ by a path of cells in $\cS$ in which successive cells are adjacent. All of them, except perhaps the last one, are bad. If all these cells were upper cells, there would be a connected set of more than $\sqrt n$ bad upper cells. So the component of bad upper cells that contains $(i,z)$ has a root. If $s$ is the number of its elements, then \cref{lem:Hpm} shows that $z\le\mathsf H_i^++C\mathsf Bs$. The index $i$ has distance less than $s$ from the root. So the square that belongs to this component contains all $j$ with $\abs{i-j}\le2$, because $M_1\ge3$, and hence $e_j\ge s$ for these $j$.
Lower cells are treated in the same way. All other cells $(i,z)\in\cS$ satisfy $\mathsf H_i^--D_2\mathsf B-\mathsf B\le z\le\mathsf H_i^++D_2\mathsf B$. This proves the second part of \ref{sh:close} for the cells in $\cS$. If $(j,z')\in\cP$, there is a cell $(i,z)\in\cS$ with $\abs{i-j}\le2$ and $\abs{z-z'}\le6\mathsf B$. By \cref{lem:Hpm}\ref{Hp:lip} the numbers $\mathsf H_i^\pm$ and $\mathsf H_j^\pm$ differ by at most $2D_1\mathsf B$. So the bounds for $z$ imply the corresponding bounds for $z'$ with the index $j$, and we get the claim for $\cP$. Since $\sqrt n\mathsf B$ is much smaller than $\mathsf D$, \ref{sh:caps} follows.

\step{Crossings of the strips} It remains to prove \ref{sh:columns}. Let $\abs{i_2}\le30n$ be given. For $\abs{i_1}\le40n$ and $0\le k\le2n$ consider the cell over $\mathsf C_{(i_1,i_2)}$ that contains the height $N-3\mathsf D-k\mathsf B$. Let $\cA_+$ be the event that all these cells, for all $i_1$, $i_2$ and $k$, are upper cells. It is determined by $X$ and the offsets, and it contains $\cG_1$. We regard the pairs $(i_1,k)$ as points of a rectangle in $\Z^2$. Cells that belong to neighbouring points are equal or adjacent. If there is no path of neighbouring points with well connected cells from $\{i_1=-40n\}$ to $\{i_1=40n\}$, then by planar duality there is a $\star$-connected set of points whose cells are not well connected and which joins the sides
$\{k=0\}$ and $\{k=2n\}$. Given $X$ and the offsets with $\cA_+$, this has conditional probability at most $Cn\sum_{j\ge2n}C^je^{-cKj}$ by \cref{lem:uppercells}\ref{uc:prob}. So it is superpolynomially unlikely that $\cA_+$ occurs and that for some $i_2$ with $\abs{i_2}\le30n$ there is no crossing by well connected cells. We exclude this possibility in the definition of $\cG_1$. Hence on $\cG_1$, where we argue from now on, there is such a crossing for every $i_2$. By \cref{lem:uppercells}\ref{uc:good} the chosen paths of all cells on the crossing belong to one cluster. This cluster does not meet $X$, and its diameter is larger than $\sqrt n\,\mathsf B$. So by \ref{sh:neutral} it is not neutral, and it
belongs to $Y$. Hence all cells of the crossing have the sign $-1$. In the same way, given $Y$ and the offsets, there is for every $i_2$ a crossing near the height $-N+3\mathsf D$ whose cells have the sign $1$. From now on only the signs of the cells on the crossings will be used.

\step{A topological argument} Consider the graph $\mathbb G$ with vertex set $\mathbb I_{40n}\times([-N+\mathsf D,N-\mathsf D]\cap\Z)$ and nearest-neighbour edges. We give a vertex $(i,z)$ the sign of the cell that contains $z$ over $\mathsf C_i$; if this sign is $0$, we replace it by $1$. Let $\mathbb E$ be the set of all edges whose endpoints have different signs. The cells of the two endpoints of an edge in $\mathbb E$ are adjacent, one of them has the sign $-1$ and the other one the sign $1$ or $0$. So both are bad. Every unit square contains an even number of edges of $\mathbb E$. Call two
edges of $\mathbb E$ connected if they lie in a common unit square, and let $\mathbb E_1,\mathbb E_2,\dots$ be the connected components of $\mathbb E$. Every unit square contains an even number of edges of each $\mathbb E_m$. Every cycle in $\mathbb G$ is a sum modulo two of unit squares. So every cycle uses an even number of edges of $\mathbb E_m$.

Suppose that some edge of $\mathbb E_m$ has an endpoint $(i,z)$ with $\abs i=40n$. The cells of all endpoints of two edges in a common unit square are equal or adjacent. So going from edge to edge we see that the cells of all endpoints of edges in $\mathbb E_m$ belong to $\cS$.

Let $\abs i\le30n$. Consider the following path in $\mathbb G$. It starts at a vertex with $\abs{i_1}=40n$, follows the lower crossing with the second index $i_2$ to the column $i$, moves vertically to the upper crossing, and follows this crossing to a vertex with $\abs{i_1}=40n$. Between two successive cells of a crossing the path visits only these two cells. So the sign changes only on the vertical segment in the column $i$, and the number of changes is odd. Hence there is a component $\mathbb E_m$ of which the path uses an odd number of edges. If no edge of $\mathbb E_m$ had an endpoint with
$\abs{i}=40n$, we could close the path inside the set of these vertices and obtain a cycle which uses $\mathbb E_m$ an odd number of times, a contradiction. So the cells of the endpoints of all edges in $\mathbb E_m$ belong to $\cS$, and one of these edges lies in the column $i$.
\end{proof}

\subsection{Relative coordinates and platforms}
\label{sec:relativecoord}

For $\abs i\le30n$ let
\begin{equation}\label{eq:hi}
  h_i=\min\{z:(i,z)\in\cS\}.
\end{equation}
If some column with $\abs i\le30n$ contains no cell of $\cS$, we say that the configuration is \emph{inadmissible}, and nothing more is done. By \cref{prop:shell} this is negligible. The number $h_i$ is the height of the shell and not the height of the interface itself. On the event $\cG_1$ of \cref{prop:shell} it differs from $b_i^*$ at most by $C\mathsf B(1+e_i(\cL_1))$. But even for a flat interface the difference is of order $\mathsf B$, because a cell $(i,z)$ is already bad if there is a cell $(i,z')$ with the opposite sign and $\abs{z-z'}\le3\mathsf B$; see the example in \cref{sec:atoms}. Only the heights $h_i$ with $\abs i\le n$ will be considered as variable. We now describe the shell in coordinates that move with these heights.

For $\abs i,\abs j\le30n$ with $\abs{i-j}=1$ let
\begin{equation}\label{eq:kij}
  k_{ij}=\Bigl\lfloor\frac{h_j-h_i}{\mathsf B}\Bigr\rfloor .
\end{equation}
Both $k_{ij}$ and $k_{ji}$ are used; they determine whether $h_j-h_i$ is a multiple of $\mathsf B$.

\begin{definition}[Shell record]\label{def:shellrecord}
The \emph{shell record} $\mathfrak S_0$ consists of the following data.
\begin{itemize}
\item For $n<\abs i\le40n$: the offset $\vartheta_i$, the sets $\{z:(i,z)\in\cS\}$ and $\{z:(i,z)\in\cP\}$, and the spins and edges in the cores of the cells $(i,z)\in\cP$.
\item For $\abs i\le n$: the same sets and the same spins and edges, but shifted downwards by $h_i$. So the record contains the sets $\{z-h_i:(i,z)\in\cS\}$ and $\{z-h_i:(i,z)\in\cP\}$, which consist of multiples of $\mathsf B$. The offset $\vartheta_i$ and the height $h_i$ are not recorded.
\item The numbers $k_{ij}$ for all $\abs i,\abs j\le30n$ with $\abs{i-j}=1$.
\end{itemize}
\end{definition}

Given a shell record we call $\tilde h\in\Z^{\mathbb I_{30n}}$ a \emph{candidate} if $\tilde h_i=h_i$ for $n<\abs i\le30n$, which is known, and
\begin{equation}\label{eq:candidate}
  \Bigl\lfloor\frac{\tilde h_j-\tilde h_i}{\mathsf B}\Bigr\rfloor=k_{ij}\qquad\text{for all }\abs i,\abs j\le30n\text{ with }\abs{i-j}=1 .
\end{equation}
If $\tilde h$ and $\tilde h'$ are candidates and $\abs{i-j}=1$, then $\tilde h_j-\tilde h_i$ and $\tilde h'_j-\tilde h'_i$ differ by less than $\mathsf B$. Going from $i$ to an index with $\abs j>n$ we see that
\begin{equation}\label{eq:candidatedistance}
  \abs{\tilde h_i-\tilde h_i'}\le(2n+2)\mathsf B .
\end{equation}
We call the shell record \emph{safe} if for every candidate $\tilde h$ all cells $(i,\tilde h_i+a\mathsf B)$ with $\abs i\le n$ that correspond to cells of $\cP$ have heights in $[-N+3\mathsf D,N-3\mathsf D]$. By \eqref{eq:candidatedistance} and \cref{prop:shell}\ref{sh:caps} this is true on $\cG_1$.

\begin{lemma}[Repeating the exploration]\label{lem:repeatshell}
Let $\mathfrak S_0$ be a safe shell record and $\tilde h$ a candidate. The shell record is $\mathfrak S_0$ and the heights are $(\tilde h_i)_{\abs i\le n}$ if and only if $\vartheta_i\equiv\tilde h_i$ modulo $\mathsf B$ for $\abs i\le n$, the offsets for $n<\abs i\le40n$ are the recorded ones, and the spins and edges in the cores of the cells
\[
  (i,z)\ \ (n<\abs i\le40n),\qquad(i,\tilde h_i+a\mathsf B)\ \ (\abs i\le n),
\]
that correspond to $\cP$ are the recorded ones.
\end{lemma}

\begin{proof}
The conditions are necessary. Suppose that they hold. We compare the configuration that is described by the record, in which the heights are $(h_i)$, with the present one. Consider the map
\begin{equation}\label{eq:cellmap}
  (i,h_i+a\mathsf B)\mapsto(i,\tilde h_i+a\mathsf B),\qquad\abs i\le30n,\ a\in\Z ,
\end{equation}
which is defined for \emph{all} integers $a$, and which is the identity for $n<\abs i\le30n$. We extend it by the identity to all cells in the columns with $30n<\abs i\le40n$. Two elements $(i,\tilde h_i+a\mathsf B)$ and $(j,\tilde h_j+a'\mathsf B)$ with $\abs i,\abs j\le30n$ and $\abs{i-j}=1$ are adjacent if and only if
\[
  \frac{\tilde h_j-\tilde h_i}{\mathsf B}\ge a-a'-3\qquad\text{and}\qquad\frac{\tilde h_i-\tilde h_j}{\mathsf B}\ge a'-a-3 ,
\]
and since the right sides are integers, this depends only on $k_{ij}$ and $k_{ji}$, which are the same for $h$ and $\tilde h$. Within one column adjacency is the condition $0<\abs{a-a'}\le3$. So \eqref{eq:cellmap} and its inverse preserve adjacency on the whole infinite grid. This means two things: adjacent cells remain adjacent, and a cell does not get a new neighbour by the shifts.

The truncation of the set of cells at the heights $\pm(N-\mathsf D)$ has no influence. Since the record is safe and $h$ and $\tilde h$ are candidates, all cells in the columns with $\abs i\le n$ that correspond to $\cP$ have heights in $[-N+3\mathsf D,N-3\mathsf D]$ in both configurations. So for every cell that corresponds to $\cP$ in one of these columns, and for every cell adjacent to it, all adjacent places in the grid are cells. In the other columns nothing has been moved.

Now we carry out the exploration in both configurations. We start at the ring $\{\abs i=40n\}$, where all positions are recorded. Suppose that after some steps the sets that have been found correspond to each other. By what has just been said the cells adjacent to these sets correspond to each other, too. They belong to $\cP$, and the same is true for the cells adjacent to them. So their signs are the recorded ones, and a cell in question is bad in the present configuration if and only if the corresponding cell is bad in the recorded one. By induction the exploration takes the same course, and it ends
with the sets that correspond to $\cS$ and $\cP$. In particular the lowest cell of $\cS$ in the column $i$ is $(i,\tilde h_i)$.
\end{proof}

\paragraph{Platforms}
In the next section solid blocks of spins will be placed above and below the shell. We need surfaces at which these regions begin. They must not intersect the shell, they must have bounded slopes, and their position relative to $h_i$ has to be determined by the record.

For $\abs i\le30n$ let $h_i+\mathsf Bm_i^+$ be the smallest height above all cells of $\cP$ in the column $i$, and let $h_i-\mathsf Bm_i^-$ be the bottom of the lowest of these cells. Let $D_3$ be a large integer constant, and let
\begin{equation}\label{eq:Mi}
  M_i^+=\max_\gamma\Bigl(m^+_{i_q}+\sum_{p<q}(k_{i_pi_{p+1}}+1-D_3)\Bigr),\quad
  M_i^-=\max_\gamma\Bigl(m^-_{i_q}+\sum_{p<q}(k_{i_{p+1}i_p}+1-D_3)\Bigr),
\end{equation}
where the maximum extends over all nearest-neighbour paths $\gamma=(i_0,\dots,i_q)$ in $\mathbb I_{30n}$ with $i_0=i$ and $q\ge0$. Put
\begin{equation}\label{eq:uili}
  u_i=h_i+\mathsf BM_i^+,\qquad l_i=h_i-\mathsf BM_i^- .
\end{equation}

\begin{lemma}[Platforms]\label{lem:platforms}
For $\abs i\le30n$ the following holds.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{pl:record} The integers $M_i^\pm$ are finite and determined by the shell record.
\item\label{pl:above} All cells of $\cP$ in the column $i$ lie between the heights $l_i$ and $u_i$.
\item\label{pl:slope} $\abs{u_i-u_j}\le D_3\mathsf B$ and $\abs{l_i-l_j}\le D_3\mathsf B$ if $i$ and $j$ are neighbours.
\item\label{pl:close} On $\cG_1$ we have $\abs{u_i-b_i^*}\le C\mathsf B(1+e_i)$ and $\abs{l_i-b_i^*}\le C\mathsf B(1+e_i)$, where $e_i=e_i(M_2\cL_1)$ with an integer constant $M_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $k_{ij}\mathsf B\le h_j-h_i<(k_{ij}+1)\mathsf B$, we have for every path $\gamma$
\[
  \frac{h_{i_q}-h_i}{\mathsf B}-D_3q\le\sum_{p<q}(k_{i_pi_{p+1}}+1-D_3)\le\frac{h_{i_q}-h_i}{\mathsf B}-(D_3-1)q .
\]
So a closed part of a path contributes a negative number, and it is enough to consider paths without repeated vertices. This proves \ref{pl:record}, and
\begin{equation}\label{eq:uibound}
  h_i+\mathsf Bm_i^+\le u_i\le\max_{\abs j\le30n}\bigl(h_j+\mathsf Bm_j^+-(D_3-1)\mathsf B\norm{i-j}_1\bigr).
\end{equation}
The first inequality gives \ref{pl:above}. If $i,j$ are neighbours, we can put the edge from $i$ to $j$ in front of a path that starts at $j$. So
\[
  u_i\ge h_i+\mathsf B(k_{ij}+1-D_3+M_j^+)\ge h_j-D_3\mathsf B+\mathsf BM_j^+=u_j-D_3\mathsf B ,
\]
and exchanging $i$ and $j$ we get \ref{pl:slope}. By \cref{prop:shell}\ref{sh:close} and \cref{lem:Hpm}\ref{Hp:lip} the right side of \eqref{eq:uibound} is at most
\[
  \mathsf H_i^++\max_j\bigl(C\mathsf B(1+e_j(\cL_1))-(D_3-1-D_1)\mathsf B\norm{i-j}_1\bigr).
\]
Let $D_3\ge D_1+2$. If the expression in the brackets is larger than $2C\mathsf B$, then $e_j(\cL_1)\ge1$ and $\norm{i-j}_1\le2Ce_j(\cL_1)$, and the square of radius $e_j(\cL_1)$ that contains $j$ contains $i$ after a multiplication of its radius by a constant integer $M_2$. This gives the upper bound in \ref{pl:close}, and the lower bound follows from \ref{pl:above} and \cref{prop:shell}\ref{sh:close}. The statements for $l_i$ are proved in the same way; here one uses $-h_i$ in place of $h_i$ and $k_{ji}=\floor{(h_i-h_j)/\mathsf B}$ in place of $k_{ij}$.
\end{proof}

Let $D_4$ be a large integer constant, which will be chosen in \cref{sec:failures}. The heights
\begin{equation}\label{eq:vi}
  v_i^+=u_i+D_4\mathsf B,\qquad v_i^-=l_i-D_4\mathsf B\qquad(\abs i\le30n)
\end{equation}
are called the upper and the lower \emph{platform}. The differences $v_i^\pm-h_i$ are multiples of $\mathsf B$ and determined by the shell record. So for another candidate $\tilde h$ the platforms in the column $i$ are shifted by $\tilde h_i-h_i$, like the recorded cells in this column. In addition to the condition above we require for a safe shell record that $\abs{v_i^\pm}\le N-4\mathsf D$ for all $\abs i\le30n$ and for all candidates. By \cref{lem:platforms}\ref{pl:close}, \cref{prop:shell}\ref{sh:close}--\ref{sh:neutral} and \eqref{eq:candidatedistance} this is also true on $\cG_1$.

%% file: sections/09-blocks.tex
\section{Solid blocks and the thin region}
\label{sec:blocks}

The shell lies near the interface, and the spins above and below it are still random. If we compute the conditional law of the heights now, we meet the partition functions of the large regions above and below the shell, with the recorded spins as a boundary condition. It is not clear how such a partition function depends on the heights. So we change the law of the spins outside the shell. In the new law there are large blocks above the shell in which all spins are $-1$, and large blocks below the shell in which all spins are $1$. We call
them \emph{solid}. In \cref{sec:weights} we shall also record the spins inside the columns near the shell. After that two kinds of spins are not known: those in the thin gaps between the recorded pieces and the solid blocks, and those in the regions that are surrounded by solid blocks. The sums over the spins of the second kind give common factors, which cancel (\cref{lem:plusweight}). So finally we only have to sum over spins in a thin graph.

Of course it is extremely unlikely in the Ising model that all spins in a large block are equal to $-1$. Therefore we divide by the probability of this event in a reference model. Consider a block $A$ in the middle of a box $D$, and let $d$ be the probability that all spins in $A$ are $-1$ if the boundary spins of $D$ are $-1$. If the boundary spins are $s$, then this probability is a number $u(s)\le d$. (If some other blocks in $D$ are already solid, both probabilities are conditional probabilities, given that the spins in these blocks are $-1$; see \eqref{eq:trial}.) In the region above the interface the boundary spins look like those of the minus state, and the ratio $u(s)/d$ is close to one with high probability. In a \emph{trial}
we toss a coin. With probability $u(s)/d$ the block $A$ becomes solid, and with the remaining probability $1-u(s)/d$ we do nothing. After the trial the joint law of the spins and the result of the trial has an explicit density with respect to the Ising model: a successful trial contributes the factor $1/d$ times the indicator that $A$ is solid, and an unsuccessful trial contributes the factor $1-u(s)/d$. This is true for a sequence of trials, too. The spins in the shell are not changed, and so the law of the heights remains the same.

\subsection{Blocks and trials}
\label{sec:trialsdef}

Let $\delta\in(0,1)$ be a small constant, which will be fixed in \cref{sec:weights}, and put
\begin{equation}\label{eq:wthin}
  w=\floor{\delta R} .
\end{equation}
We always assume that $R$ is so large that $w\ge10^3$. For $\abs i\le20n$ let $g_i^+,g_i^-$ be independent random variables with the uniform distribution on $\{\ceil{w/16},\dots,\floor{w/8}\}$, which are independent of $(\sigma,\omega)$ and the offsets. We call them \emph{displacements}. Their purpose will become clear in \cref{sec:commonstep}. The following construction is carried out only if the shell record is safe; otherwise there are no blocks and no trials. We consider the regions
\begin{equation}\label{eq:Upm}
\begin{aligned}
  \mathsf U^+&=\bigcup_{\abs i\le20n}\mathsf C_i\times\{v_i^++g_i^+,\dots,N-2\mathsf D-1\},\\
  \mathsf U^-&=\bigcup_{\abs i\le20n}\mathsf C_i\times\{-N+2\mathsf D+1,\dots,v_i^--g_i^-\}.
\end{aligned}
\end{equation}
We write $\tau=-\sigma$ on the upper side and $\tau=\sigma$ on the lower side. So on both sides $\tau=1$ is the \emph{solid} sign. Here the sides are not only the sets $\mathsf U^+$ and $\mathsf U^-$: below we consider boxes around blocks, which may contain vertices outside $\mathsf U^\pm$, and in such a box we always use the sign that belongs to the side of the block. We describe the blocks for $\mathsf U^+$; those in $\mathsf U^-$ are defined symmetrically.

For $\abs i\le20n$ and $k\ge1$ consider the sets
\begin{equation}\label{eq:blocksdef}
  \mathsf C_i\times\bigl(v_i^++g_i^++\{(k-1)\mathsf B,\dots,k\mathsf B-1\}\bigr),\qquad
  \mathsf C_i\times\bigl(N-2\mathsf D-\{(k-1)\mathsf B+1,\dots,k\mathsf B\}\bigr).
\end{equation}
\begin{itemize}
\item If $\abs i\le n$, we use the first sets with $k\le\mathsf D/(4\mathsf B)$; they are called \emph{near blocks} and have the index $(i,k)$. We also use the second sets with $k\le\mathsf D/(4\mathsf B)$; they are called \emph{far blocks} and have the index $(i,-k)$. The part of the column between the near blocks and the far blocks is not divided.
\item If $n<\abs i\le20n$, the height $h_i$ is not variable, and we divide the whole column. We use the first sets for $k<\kappa_i$, and the rest of the column, which is the \emph{last block} $(i,\kappa_i)$. The number $\kappa_i$ is chosen such that the height of the last block belongs to $[\mathsf B,2\mathsf B)$. All these blocks are also called near blocks.
\end{itemize}
For a safe record we have $\abs{v_i^\pm}\le N-4\mathsf D$. So near blocks with $\abs i\le n$ have a distance of more than $\mathsf D$ from far blocks. The indices do not depend on the heights $h_i$ with $\abs i\le n$. We add the side $+$ or $-$ to the index if necessary.

\paragraph{Neighbours}
Let $M_3=24D_3+20$. Two different blocks on the same side are called \emph{neighbours} if their distance is at most $12\mathsf B$, or if both are near blocks and their indices $(i,k)$ and $(j,l)$ satisfy $\abs{i-j}\le12$ and $\abs{k-l}\le M_3$. By \cref{lem:platforms}\ref{pl:slope} the heights $v_i^++g_i^+$ and $v_j^++g_j^+$ differ by at most $(24D_3+1)\mathsf B$ if $\abs{i-j}\le12$. So two near blocks with distance at most $12\mathsf B$ always satisfy the second condition. In other words, \emph{whether two near blocks are neighbours depends only on their indices}.

\paragraph{Starting blocks}
The following blocks are called \emph{starting blocks}: the near blocks $(i,k)$ with $k\le D_3+3$; all blocks in the columns with $\abs i=20n$; the far blocks $(i,-1)$, and the last blocks. Every vertex of $\mathsf U^+$ that has a neighbour outside $\mathsf U^+$ belongs to a starting block. For the lateral neighbours in a column $j$ this is again a consequence of \cref{lem:platforms}\ref{pl:slope}.

\paragraph{Trials}
For a finite box $D\subset\Z^3$ with inner boundary $\partial D$ (the set of all vertices of $D$ that have a neighbour outside $D$) and for $s\in\{-1,1\}^{\partial D}$ let $\pi_D^s$ be the Ising model on $D$ with coupling $\beta$, without field, conditioned on the spins $s$ on $\partial D$. For a block $A$ let $D_A$ be the box of all points at distance at most $5\mathsf B$ from $A$.

We choose the constant $D_4$ in \eqref{eq:vi} larger than $12D_3+20$. Then \cref{lem:platforms} shows that the boxes $D_A$ of blocks on different sides are disjoint, and that they do not meet the cells of $\cP$. So $\tau$ is well defined on the union of all these boxes: $\tau=-\sigma$ on $D_A$ for an upper block $A$, and $\tau=\sigma$ on $D_A$ for a lower one. The boxes are also far from the boundary of the cube $\Lambda_N$, because the blocks have distance at least $\mathsf D$ from it. If two blocks on the same side are not neighbours, then their boxes $D_A$ are disjoint.

\paragraph{The procedure}
We fix an order of all indices. The blocks are processed one after the other. At each time there is a set of blocks that have been processed, and each of them has one of the states \emph{solid}, \emph{failed} and \emph{skipped}. Blocks that are failed or skipped are called \emph{unsealed}. The next block to be processed is the first block $A$ in the fixed order that has not been processed and that is a starting block or a neighbour of an unsealed block. If there is no such block, the procedure stops.

If $A$ is a neighbour of a failed block, it is skipped. Otherwise we make a trial. Let $P_A$ be the set of all vertices of $D_A\setminus\partial D_A$ that belong to blocks which are solid at this time, and let $s$ be the current configuration $\tau$ on $\partial D_A$. Put
\begin{equation}\label{eq:trial}
  \mathsf u_A(s)=\pi^s_{D_A}(A^+\mid P_A^+),\qquad\mathsf d_A=\mathsf u_A(+),\qquad\mathsf R_A(s)=1-\frac{\mathsf u_A(s)}{\mathsf d_A},
\end{equation}
where $+$ denotes the configuration that is equal to one. By \ref{I-FKG} $\mathsf u_A$ is nondecreasing, so $0\le\mathsf R_A(s)\le1$. With probability $\mathsf R_A(s)$ the trial \emph{fails}, and the spins are not changed. With probability $1-\mathsf R_A(s)$ the block $A$ becomes \emph{solid}, and $\tau$ is replaced in $D_A\setminus\partial D_A$ by a random configuration with the law $\pi_{D_A}^s(\,\cdot\mid P_A^+\cap A^+)$. This law dominates $\pi_{D_A}^s(\,\cdot\mid P_A^+)$. So there is a transition kernel which
transforms the second law into the first one and never decreases a spin \cite{Strassen}. We choose the new configuration by means of this kernel, applied to the current configuration.

The list of the indices of the processed blocks with their states, in the order in which they are processed, is called the \emph{history} and is denoted by $\mathfrak h$. The next index is determined by the history and the relation of being neighbours.

\begin{definition}\label{def:confined}
The history is \emph{confined} if every block that has been processed in a column with $\abs i\le15n$ is a near block $(i,k)$ with $k\le n$ or has a distance of at most $n\mathsf B$ from one of the planes $\{z=\pm(N-2\mathsf D)\}$.
\end{definition}

If the history is confined, the trials do not come close to the undivided parts of the columns with $\abs i\le n$. If a block of such a column whose index has the modulus $\floor{\mathsf D/(4\mathsf B)}$ is processed, we stop the procedure; then the history is not confined.

\paragraph{The law after the trials}
Let $\xi$ be the spin configuration after the last trial. The spins in the shell are not changed by the trials, and neither are the spins on the boundary of the cube. Recall that the Ising model in the cube $\Lambda_N$ has fixed spins on $\partial\Lambda_N$: they are $1$ on $\partial_{\mathrm{low}}\Lambda_N$ and $-1$ on $\partial_{\mathrm{up}}\Lambda_N$; see \eqref{eq:dobrushinlaw}. We have to keep track of this condition. Let
\begin{equation}\label{eq:interiorcube}
  \Lambda_N^\circ=\Lambda_N\setminus\partial\Lambda_N=[-N+1,N-1]^3\cap\Z^3
\end{equation}
be the set of the vertices whose spins are not fixed. We call a configuration $\xi\in\{-1,1\}^{\Lambda_N}$ \emph{allowed} if $\xi=1$ on $\partial_{\mathrm{low}}\Lambda_N$ and $\xi=-1$ on $\partial_{\mathrm{up}}\Lambda_N$.

\begin{lemma}[Weight of a history]\label{lem:trialweight}
Let $\mathfrak S_0$ be a safe shell record, $h$ a candidate, $g$ a configuration of the displacements and $\mathfrak h$ a confined history. If $\mathfrak h$ is compatible with the rule for the order of the blocks, then the probability that the shell record, the heights, the displacements and the history have these values, and that the spins after the trials are equal to $\xi$, is
\begin{equation}\label{eq:trialweight}
  c_N\,\ind{\xi\text{ is allowed}}\,\mathsf K(\xi)\,\exp\Bigl(\beta\sum_{\{x,y\}}\xi_x\xi_y\Bigr)\prod_{A\textup{ solid}}\frac{\ind{\tau=1\text{ on }A}}{\mathsf d_A}\prod_{A\textup{ failed}}\mathsf R_A(\tau|_{\partial D_A}).
\end{equation}
Here $\tau=\pm\xi$ as above, the sum extends over all edges of $\Lambda_N$ with at least one endpoint in $\Lambda_N^\circ$, and $c_N$ depends only on $N$, $\beta$ and $K$. The number $\mathsf K(\xi)$ is zero if $\xi$ does not agree with the recorded spins in the cores of the cells of $\cP$. Otherwise it is the conditional probability that the edges in these cores are the recorded ones, given the spins; this number is determined by $\mathfrak S_0$ alone.
\end{lemma}

Whether $\xi$ agrees with the recorded spins depends on $h$, since the record describes the spins in the columns with $\abs i\le n$ relative to $h_i$. But if this is the case, the value of $\mathsf K(\xi)$ is the same for all candidates $h$.

\begin{proof}
By \cref{lem:repeatshell} the shell record and the heights have the given values if and only if the offsets have certain values and the spins and edges in the cores are the recorded ones. All values of the offsets and displacements have the same probability, which depends on $N$, $\beta$ and $K$. The spins have the law \eqref{eq:dobrushinlaw}; the energies of the edges between two vertices of $\partial\Lambda_N$ are constant for allowed configurations, and they are included in $c_N$. So the formula is true before the first trial. Suppose that it is true at some time, and that $A$ is the next block. If $A$ is skipped, nothing changes. Otherwise fix all spins outside $D_A\setminus\partial D_A$, and let $s$ be the restriction of $\tau$ to $\partial D_A$. As a function of the spins in $D_A\setminus\partial D_A$ the weight before the trial is a constant $\mathsf a$ times the
weight of the model $\pi_{D_A}^s$ times the indicator of $P_A^+$. Indeed, this set does not meet the cores and the boundary of the cube. It does not meet $\partial D_{A'}$ for a failed block $A'$, because $A$ and $A'$ are not neighbours and $D_A\cap D_{A'}=\emptyset$. So these spins have the conditional law $\pi_{D_A}^s(\,\cdot\mid P_A^+)$.

If the trial fails, the weight is multiplied by $\mathsf R_A(s)$. If it is successful, the new spins have the law $\pi^s_{D_A}(\,\cdot\mid P_A^+\cap A^+)$ by the definition of the kernel. Let $\mathsf z$ be the total weight of the model $\pi_{D_A}^s$. Then the new weight is
\[
  \mathsf a\,\mathsf z\,\pi_{D_A}^s(P_A^+)\cdot\frac{\mathsf u_A(s)}{\mathsf d_A}\cdot\frac{\pi_{D_A}^s(\,\cdot\,)\,\indic{P_A^+\cap A^+}}{\pi_{D_A}^s(P_A^+\cap A^+)}=\mathsf a\,\mathsf z\,\pi^s_{D_A}(\,\cdot\,)\,\indic{P_A^+}\,\frac{\indic{A^+}}{\mathsf d_A},
\]
because $\mathsf u_A(s)=\pi^s_{D_A}(A^+\mid P_A^+)$. So the old weight is multiplied by $\indic{A^+}/\mathsf d_A$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-trials}
\caption{Trials above the shell, in a vertical section (simplified and not to scale). The blocks begin at the heights $v_i^++g_i^+$. Solid blocks are dark. The trial of the block marked by $\times$ has failed, and those of its neighbours that had not been processed before have been skipped; so further blocks were processed. (In this figure only adjacent blocks are regarded as neighbours, and the two lowest blocks of each column are the starting blocks.) The remaining blocks have not been processed, and they are surrounded by solid blocks. The box $D_A$ of a block $A$ is dashed.}
\label{fig:trials}
\end{figure}

\subsection{Why a trial fails}
\label{sec:failures}

Trials fail because of spins with the wrong sign on $\partial D_A$. We now show that failures are rare, and that there are bounds in product form for the probability of failures at several distant places. A difficulty is that the positions of the blocks depend on the spins in the shell. So we consider all blocks that are possible, given the offsets and displacements.

\paragraph{Possible blocks}
Since $v_i^+\equiv h_i\equiv\vartheta_i$ modulo $\mathsf B$, every block in $\mathsf U^+$ belongs to one of the following families:
\begin{itemize}
\item the sets $\mathsf C_i\times\{z,\dots,z+\mathsf B-1\}$ with $\abs i\le20n$, $z\equiv\vartheta_i+g_i^+$ modulo $\mathsf B$ and $-N+2\mathsf D+1\le z\le N-2\mathsf D-\mathsf B$;
\item the far blocks;
\item for $n<\abs i\le20n$ the set $\mathsf C_i\times\{z,\dots,N-2\mathsf D-1\}$ with $z\equiv\vartheta_i+g_i^+$ modulo $\mathsf B$ and a height in $[\mathsf B,2\mathsf B)$.
\end{itemize}
We call these sets the \emph{possible} upper blocks. They are determined by the offsets and
displacements. There are at most $CN^3$ of them, all of them lie between the heights $-N+2\mathsf D+1$ and $N-2\mathsf D-1$ over the columns with $\abs i\le20n$, and every cube with side length $\mathsf B$ meets at most $C$ of them. For a possible block $A$ let $z_A$ be a lattice point with distance at most one from its centre. The box $D_A$ is defined as before. For $s\in\{-1,1\}^{\partial D_A}$ let
\begin{equation}\label{eq:fA}
  f_A(s)=\max_P\Bigl(1-\frac{\pi_{D_A}^s(A^+\mid P^+)}{\pi_{D_A}^+(A^+\mid P^+)}\Bigr),
\end{equation}
where $P$ runs through all unions of possible blocks, intersected with $D_A\setminus\partial D_A$. Then $f_A$ is nonincreasing and $\mathsf R_A\le f_A$.

Let $\sigma$ denote the original spins. For a possible upper block $A$ we put $\tau^0=-\sigma$ in all boxes around $A$ that are used below, and for a possible lower block $\tau^0=\sigma$. So the meaning of $\tau^0$ is determined by the side of the block that is considered, and not by the shell. For the blocks that really occur the boxes $D_A$ of different sides are disjoint. So by the choice of the kernel the current configuration always satisfies $\tau\ge\tau^0$ on $D_A$ if $A$ is such a block. We do not claim anything of this kind for the other possible blocks. We use independent random variables $V_A$ with the uniform distribution on $[0,1]$, one for each possible block and independent of everything else, for the decisions in the trials. Then
\begin{equation}\label{eq:failure}
  \text{the trial of }A\text{ fails}\quad\Longrightarrow\quad V_A\le f_A(\tau^0|_{\partial D_A}).
\end{equation}

\paragraph{Local events}
Let $s_0$ be a large power of two and $C_*=s_0+10$. Let $D_A^*=B(z_A,C_*\mathsf B)$, and let $\tau^*$ be the following configuration on $D_A^*$. Consider the clusters of the graph that consists of the open edges in $E(D_A^*)$. If such a cluster meets $\partial D_A^*$, then $\tau^*=1$ on it. On all other clusters let $\tau^*=\tau^0$. Let $J_A$ be the event that $V_A\le f_A(\tau^*|_{\partial D_A})$. Moreover, for $s\ge s_0$ let $N_{A,s}$ be the event that there is a cluster of $\omega$ that contains a vertex of $D_A$ and has a diameter in
$[s\mathsf B,2s\mathsf B)$. Whether $N_{A,s}$ occurs is determined by the edges in $E(B(z_A,8s\mathsf B))$: if we explore the cluster of a vertex in $D_A$ and reach a distance of more than $(2s+8)\mathsf B$ from $z_A$, then its diameter is at least $2s\mathsf B$.

\begin{lemma}\label{lem:localevents}
Let $A$ be a possible upper block. Given $X$, the offsets, the displacements and all edges that are not contained in $E(B(z_A,3C_*\mathsf B))$, the conditional probability of $J_A$ is at most $Ce^{-cK}$, if the cube $B(z_A,3C_*\mathsf B+1)$ contains no vertex of $X$ and no vertex with a label. Similarly, the conditional probability of $N_{A,s}$, given $X$, the offsets, the displacements and all edges that are not contained in $E(B(z_A,8s\mathsf B))$, is at most $Ce^{-cKs}$, if $B(z_A,8s\mathsf B+1)$ contains no vertex of $X$ and no vertex with a label.
\end{lemma}

\begin{proof}
By \cref{lem:oneside} the edges outside $X$ have, given $X$, the law of a random-cluster model that is homogeneous in the cubes mentioned in the lemma. So we consider the model in such a cube with an arbitrary boundary condition.

\step{The event $J_A$: comparison with the plus state} Let $D^{**}=B(z_A,3C_*\mathsf B)$. Given $\omega$, the signs of the clusters that do not meet $\partial D^*_A$ are independent and fair, since these clusters contain no labels. So the conditional probability of $J_A$ given $\omega$ is a function of the edges in $E(D_A^*)$, and by \cref{thm:mixing} its expectation under an arbitrary boundary condition on $D^{**}$ is at most $C$ times its expectation under $\phi_{D^{**}}^{\wired}$. For the wired boundary condition we give the sign $1$ to the cluster of $\partial D^{**}$, and
independent fair signs to the others. This is the Edwards--Sokal coupling of the Ising model with plus boundary condition. If we use the same signs for the clusters in $D_A^*$ that do not meet $\partial D_A^*$, then these spins are not larger than $\tau^*$. Since $f_A$ is nonincreasing, and since the plus boundary condition in a finite cube dominates the infinite-volume plus state, it follows that the conditional probability of $J_A$ is at most $C\,\pip(f_A(\sr{\partial D_A}))$.

\step{The mean of $f_A$} The number of sets $P$ in \eqref{eq:fA} is bounded by a constant. So it is enough to estimate the mean for one $P$. For sets $U,V$ put
\[
  \Delta(U,V)=1-\frac{\pip(U^+)}{\pip(U^+\mid V^+)} .
\]
If $U$ is contained in a cube of side length $C\mathsf B$, we divide it into $CK^3$ pieces of diameter at most $R$. Hence \eqref{eq:pinsdecay} and \cref{lem:pins}\ref{pins:sub} give
\begin{equation}\label{eq:Deltabound}
  0\le\Delta(U,V)\le CK^3\exp\Bigl(-c\,\frac{\dist(U,V)}R\Bigr),
\end{equation}
and by \cref{lem:pins}\ref{pins:field} this quantity does not increase if further vertices are pinned plus in all probabilities. Let $P_0$ be the set of all vertices of $P$ whose distance from $A$ is at most $2\mathsf B$, and $P_1=P\setminus P_0$. Write $Y=\partial D_A$. By \ref{I-FKG} and the monotonicity of $\Delta$
\[
  \pip(A^+\mid P^+,\sr{Y}=s)\ge\pip(A^+\mid P_0^+,\sr{Y}=s),\quad
  \pip(A^+\mid P^+,Y^+)\le\frac{\pip(A^+\mid P_0^+,Y^+)}{1-\Delta(A,P_1)} .
\]
So for every $s$
\begin{equation}\label{eq:twoterms}
  1-\frac{\pip(A^+\mid P^+,\sr{Y}=s)}{\pip(A^+\mid P^+,Y^+)}\le\Delta(A,P_1)+\Bigl(1-\frac{\pip(A^+\mid P_0^+,\sr{Y}=s)}{\pip(A^+\mid P_0^+,Y^+)}\Bigr).
\end{equation}
If $s$ has the law of $\sr{Y}$ under $\pip(\,\cdot\mid P_0^+)$, the mean of the last bracket is $1-\pip(A^+\mid P_0^+)/\pip(A^+\mid P_0^+,Y^+)\le\Delta(A,Y)$. We need the mean with respect to the law under $\pip$. The density of the first law with respect to the second one is
\[
  \frac{\pip(P_0^+\mid\sr{Y}=s)}{\pip(P_0^+)}\le\frac{\pip(P_0^+\mid Y^+)}{\pip(P_0^+)}=\frac1{1-\Delta(P_0,Y)} .
\]
So the total variation distance of both laws is at most $\Delta(P_0,Y)$. Since the bracket in \eqref{eq:twoterms} takes values in $[0,1]$, its mean under $\pip$ is at most $\Delta(A,Y)+\Delta(P_0,Y)$. The distances that occur in $\Delta(A,P_1)$, $\Delta(A,Y)$ and $\Delta(P_0,Y)$ are at least $2\mathsf B$. So \eqref{eq:Deltabound} gives the bound $Ce^{-cK}$ for the mean of $f_A$.

\step{The event $N_{A,s}$} By \cref{prop:longpaths}, applied on the scale $5s\mathsf B$, the following is true in the cube $B(z_A,8s\mathsf B)$ with conditional probability at least $1-Ce^{-cKs}$: there is an open path in $B(z_A,5s\mathsf B)$ from $B(z_A,4s\mathsf B)$ to $\partial B(z_A,5s\mathsf B)$, and any two open paths in $B(z_A,5s\mathsf B)$ with diameter at least $s\mathsf B/2$ are joined by an open path. Suppose that a cluster contains a vertex of $D_A$ and has diameter at least $s\mathsf B$. It contains an open path in $B(z_A,5s\mathsf B)$ with diameter at least
$s\mathsf B/2$ that starts in $D_A$. So it is joined to $\partial B(z_A,5s\mathsf B)$, and its diameter is at least $(5s-7)\mathsf B\ge2s\mathsf B$. Hence $N_{A,s}$ does not occur.
\end{proof}

\paragraph{The level of a block}
For a possible upper block $A$ in the column $i$ with lowest height $z$ let
\begin{equation}\label{eq:level}
  \lambda(A)=\frac{z-\mathsf H_i^+}{\mathsf B}
\end{equation}
be its \emph{level}. Let $1\le s\le\max(3C_*,8\sqrt n\,)$. If $\lambda(A)\ge(D_1+1)(s+3)$, then the cube $B(z_A,s\mathsf B+1)$ contains no vertex of $X$ and no vertex with a label. Indeed, it lies over columns $\mathsf C_j$ with $\abs{j-i}\le s+2$, hence $\abs j\le60n$, and over $\mathsf C_j$ the vertices of $X$ have heights at most $\mathsf H_j^+\le\mathsf H_i^++D_1(s+2)\mathsf B$ by \cref{lem:Hpm}. Since $s\mathsf B$ is much smaller than $\mathsf D$, the cube is contained in $\Lambda_N^\circ$. The levels of neighbours differ by at most a constant. In this subsection let
\[
  e_i=e_i(M_2\cL_1)
\]
with the integer $M_2$ of \cref{lem:platforms}. By this lemma and by \cref{prop:shell}\ref{sh:close} there is a constant $C_{10}$, which does not depend on $D_4$, such that on $\cG_1$ the level of the near block $(i,k)$ satisfies
\begin{equation}\label{eq:levelofblock}
  \bigl|\lambda(A)-D_4-k\bigr|\le C_{10}(1+e_i)\qquad(\abs i\le20n) .
\end{equation}
On $\cG_1$ the far blocks with $\abs i\le n$ and the last blocks have levels larger than $\mathsf D/\mathsf B$.

\begin{lemma}[Reasons for a failure]\label{lem:reasons}
Suppose that $s_0$ and $D_4$ are sufficiently large constants. On the event $\cG_1$ the following is true. If the trial of an upper block $A$ in the column $i$ fails, then at least one of these statements holds:
\begin{enumerate}[label=\textup{(W\arabic*)},ref=(W\arabic*),leftmargin=3.2em]
\item\label{F-local} $\lambda(A)\ge(D_1+1)(3C_*+3)$, and $J_A$ occurs;
\item\label{F-neutral} $\lambda(A)\ge(D_1+1)(8s+3)$, and $N_{A,s}$ occurs for a power of two $s$ with $s_0\le s\le\sqrt n$;
\item\label{F-low} $e_i\ge1$ and $\lambda(A)\le Ce_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $L_0=(D_1+1)(3C_*+3)$. This number depends on $s_0$, and $D_4$ is chosen after $s_0$. If $\lambda(A)<L_0$, then $A$ is a near block. If $e_i=0$, then $\lambda(A)\ge D_4-C_{10}$ by \eqref{eq:levelofblock}, and this is larger than $L_0$ if $D_4$ is large. So $e_i\ge1$, and \ref{F-low} holds.

Let $\lambda(A)\ge L_0$, and suppose that $J_A$ does not occur. By \eqref{eq:failure} there is a vertex $y\in\partial D_A$ with $\tau^*_y=1$ and $\tau^0_y=-1$. So $y$ is joined to $\partial D_A^*$ by an open path, and $\sigma_y=1$. The cluster $\cC$ of $y$ is neither contained in $X$, because $D_A^*$ does not meet $X$, nor in $Y$, because there $\sigma=-1$. So it is neutral, and its diameter is at least $(C_*-8)\mathsf B\ge s_0\mathsf B$. By \cref{prop:shell}\ref{sh:neutral} it is less than $\sqrt n\mathsf B$. Let $s$ be the power of two with $s\mathsf B\le\diam\cC<2s\mathsf B$. If
$\lambda(A)\ge(D_1+1)(8s+3)$, then \ref{F-neutral} holds.

Suppose finally that $\lambda(A)<(D_1+1)(8s+3)$. Let $y$ belong to the cell $C(u,j)$ of \cref{sec:cone}. The distance of $y$ from $A$ is at most $5\mathsf B$, so $\abs{u-u(i)}\le8\mathsf B/r$, and by \eqref{eq:cone} and \cref{lem:Hpm}\ref{Hp:center}
\begin{align*}
  W\abs{j-B_u}&\le\abs{y_3-\mathsf H_i^+}+\abs{\mathsf H_i^+-b_i^*}+\abs{b_i^*-WB_u}+W\\
  &\le(D_1+1)(8s+3)\mathsf B+C\mathsf B+CW\ell_{u(i)} .
\end{align*}
Let $s_0$ be so large that $C\le s_0$. If $CW\ell_{u(i)}\ge s\mathsf B$, then $W\ell_{u(i)}\ge cs\mathsf B$. Otherwise the last expression is at most $20D_1s\mathsf B$. The cell diameter $D'$ of $\cC$ is at least $s\mathsf B/W-1\ge s\mathsf B/(2W)$. For the constants $A_{\mathrm{def}}$ and $B_{\mathrm{def}}$ of \cref{def:defects} we have $20D_1=400\Lambda<\frac12A_{\mathrm{def}}$, and hence $\abs{j-B_u}\le A_{\mathrm{def}}D'$. So there is a defect \ref{D-neutral} of size $B_{\mathrm{def}}D'$ at $u$, and
\[
  W\ell_{u(i)}\ge W\Bigl(\ell_u-\frac{\abs{u-u(i)}}{100}\Bigr)\ge\frac{B_{\mathrm{def}}s\mathsf B}2-\Lambda\mathsf B\ge s\mathsf B .
\]
In both cases $W\ell_{u(i)}\ge cs\mathsf B$, and this is larger than $\mathsf B$ if $s_0$ is large. By \cref{prop:shell}\ref{sh:close} $e_i\ge cs$. Hence \ref{F-low} holds.
\end{proof}

\subsection{Where the unsealed blocks are}
\label{sec:unsealed}

\begin{proposition}[Unsealed blocks]\label{prop:unsealed}
There are an event $\cG_2\subseteq\cG_1$ and a list $\cL_2$ which is $cK$-sparse on $\cG_2$, such that $\PP(\cG_2^c)$ is negligible and the following holds on $\cG_2$ for $\abs i\le15n$, with $e_i=e_i(\cL_2)$.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{us:confined} The history is confined.
\item\label{us:unsealed} If the column $i$ contains an unsealed near block $(i,k)$ with $k\le n$, then $e_i\ge1$.
\item\label{us:processed} If a near block $(i,k)$ with $k\le n$ has been processed, then $k\le C(1+e_i)$.
\item\label{us:span} $v_i^+-v_i^-\le C\mathsf B(1+e_i)$.
\end{enumerate}
\end{proposition}

\begin{proof}
We consider the upper side; on the lower side the argument is the same, with $Y$ in place of $X$. Each list will be multiplied by integer constants several times, and we do not always mention this. The statement \ref{us:span} follows from \cref{lem:platforms}\ref{pl:close}.

\step{Witnesses} A \emph{witness} is a pair $(A,1)$ with the property \ref{F-local}, or a pair $(A,s)$ with the property \ref{F-neutral}. Here $A$ is a possible block. Let $C_8$ be a large integer constant. By \cref{lem:localevents}, for deterministic pairs $(A_1,s_1),\dots,(A_p,s_p)$ for which the cubes $B(z_{A_l},C_8s_l\mathsf B)$ are disjoint,
\begin{equation}\label{eq:jointwitnesses}
  \PP\bigl(\text{all }(A_l,s_l)\text{ are witnesses}\mid X,\vartheta,g\bigr)\le\prod_lCe^{-cKs_l} .
\end{equation}
Indeed, given $\omega$ the signs and the variables $V_A$ that are used in different cubes are independent. So the conditional probability given $\omega$ is a product of functions of the edges in the different cubes, and we can integrate over the edges in one cube after the other.

Call an unsealed block \emph{low} if it is failed and has the property \ref{F-low}, or if it is a neighbour of a failed block with this property. By \cref{lem:reasons} every failed block that is not low is the first component of a witness. From all witnesses we select a set $\cW_0$: we go through them in the order of decreasing $s$ and select a witness if its cube $B(z_A,C_8s\mathsf B)$ is disjoint from the cubes of all witnesses that have been selected before. If $C_8$ is large, then every unsealed block $A$ that is not low has a distance $\abs{z_A-z_{A'}}\le3C_8s'\mathsf B$ from
a selected witness $(A',s')$; we choose one and denote it by $\mathsf w(A)$. Two selected witnesses $(A,s)$ and $(A',s')$ are called \emph{linked} if $\abs{z_A-z_{A'}}\le4C_8(s+s')\mathsf B$. If $A$ and $A'$ are neighbours, unsealed and not low, then $\mathsf w(A)$ and $\mathsf w(A')$ are equal or linked.

\step{Chains} A \emph{chain} is a sequence $(A_0,s_0'),\dots,(A_p,s_p')$ of different selected witnesses such that successive ones are linked. Its \emph{size} is $m=\sum_ls'_l$. We count the possible chains of size $m$ with a given first block $A_0$. There are at most $2^m$ sequences $(s'_l)$ with sum $m$. Given $A_{l}$, there are at most $C(s'_l+s'_{l+1})^3\le C\exp(s'_l+s'_{l+1})$ possible blocks $A_{l+1}$. So the number of chains is at most $C^m$. By \eqref{eq:jointwitnesses}, if $K$ is large,
\begin{equation}\label{eq:chains}
  \PP\bigl(\text{there is a chain of size }m\text{ that begins at }A_0\mid X,\vartheta,g\bigr)\le e^{-cKm} .
\end{equation}
Let $c_0$ be a small constant. The sum over all possible blocks $A_0$ and all $m\ge c_0n$ shows that the existence of a chain of size at least $c_0n$ is superpolynomially unlikely. This event is excluded in the definition of $\cG_2$.

Let $\cK$ be a connected component of the graph of all selected witnesses, and let $\mathsf w_0=(A_0,s_0')$ be an element of $\cK$. We choose by a fixed rule an element $(A,s)$ for which $\abs{z_A-z_{A_0}}+4C_8s\mathsf B$ is maximal, and a chain in $\cK$ from $\mathsf w_0$ to it. If $m$ is the size of this chain, then
\begin{equation}\label{eq:componentsize}
  \abs{z_{A'}-z_{A_0}}+4C_8s'\mathsf B\le12C_8m\mathsf B\qquad\text{for all }(A',s')\in\cK .
\end{equation}
We denote $m$ by $m(\cK,\mathsf w_0)$. On $\cG_2$ it is at most $c_0n$.

\step{Roots} Let $A^{(1)}$ be an unsealed block that is not low. If it is not a starting block, it has an unsealed neighbour $A^{(2)}$ that was processed before it. We continue in this way, until we find a starting block or a low block $A^{(q)}$. Let $A^{(p)}$ be the last block in this sequence that is not low. Then $\mathsf w(A^{(1)}),\dots,\mathsf w(A^{(p)})$ belong to the same component $\cK$. We say that $\mathsf w_0=\mathsf w(A^{(p)})$ is a \emph{root} of $\cK$. There are two cases.

\emph{Case 1: $A^{(p)}$ is a near block $(i,k)$ with $k\le D_3+3$ or a neighbour of a low block.} Let $e$ be the maximum of the numbers $e_j(M_2\cL_1)$ over all columns $j$ with $\abs{j-i}\le24$, where $i$ is the column of $A^{(p)}$. By \eqref{eq:levelofblock} and \ref{F-low} we have $\lambda(A^{(p)})\le C(1+e)$.

\emph{Case 2: $A^{(p)}$ is a starting block in a column with $\abs i=20n$, a far block, or a last block.} On $\cG_2$ all blocks $A$ with $\mathsf w(A)\in\cK$ are close to $A^{(p)}$: by \eqref{eq:componentsize} their distance is at most $n\mathsf B/10$, if $c_0$ is small.

\step{The list} Let $\cK$ be a component with a root $\mathsf w_0=(A_0,s_0')$ of the kind described in Case~1, and let $m=m(\cK,\mathsf w_0)$; if there are several possibilities for $\mathsf w_0$ and $A^{(p)}$, we choose one of them by a fixed rule. If $e\le m$, we put the pair $(i(A_0),M_5m)$ into the list $\cL_2^+$, where $i(A_0)$ is the column of $A_0$ and $M_5$ a large integer constant. This constant and the multiple of $\cL_1$ that is used below are fixed now; they do not depend on the event that will be excluded at the end of this step.

We show that $\cL_2^+$ is $cK$-sparse on $\cG_1$. Let different pairs $(j_l,M_5m_l)$ be given. If they belong to $\cL_2^+$, there are components $\cK_l$ with these data. They are different, so there are chains of sizes $m_l$ with disjoint cubes, and the chain with the number $l$ begins at a possible block $A_0$ in the column $j_l$ with a level $\lambda(A_0)\le\lambda(A^{(p)})+Cs_0'\le Cm_l$. Since $A_0$ is the first component of a witness, its level is also positive, by \ref{F-local} and \ref{F-neutral}. Given $X$, $\vartheta$ and $g$, there are at most $Cm_l$ possible blocks with this property. So by the argument that led to \eqref{eq:chains}, the conditional probability that all pairs
belong to $\cL_2^+$ and that $\cG_1$ occurs is at most $\prod_lCm_le^{-cKm_l}$.

Let $\cL_2$ be the union of $\cL_2^+$, the corresponding list for the lower side and a large multiple of $\cL_1$. It is $cK$-sparse on the event $\cG_2$ as it has been defined so far. So by \eqref{eq:sparse} it is superpolynomially unlikely that this event occurs and that at the same time a square of $\cL_2$ that meets $\mathbb I_{20n}$ has a radius larger than $\sqrt n$. We exclude this in the definition of $\cG_2$, too.

\step{Positions of the unsealed blocks} Let $A$ be an unsealed block in the column $i$ with $\abs i\le16n$. It may be a near block, a last block or a far block. We show that on $\cG_2$ one of the following statements is true:
\begin{enumerate}[label=(\arabic*),ref=(\arabic*)]
\item\label{pos:near} $e_i(\cL_2)\ge1$ and $\lambda(A)\le Ce_i(\cL_2)$;
\item\label{pos:plane} the distance of $A$ from the plane $\{z=N-2\mathsf D\}$ is at most $n\mathsf B/5$.
\end{enumerate}
If $A$ is low, then \ref{pos:near} holds, if the multiple of $\cL_1$ is large. Suppose that $A$ is not low, and let $\cK$ be the component of $\mathsf w(A)$. First suppose that $\cK$ has a root as in Case~1, and consider the one that was chosen above, with the numbers $e$ and $m$. If $e\le m$, then by \eqref{eq:componentsize} the square of the pair $(i(A_0),M_5m)$ contains $i$, and $\lambda(A)\le Cm\le Ce_i(\cL_2)$. If $e>m$, then the distance of $A$ from the block $A^{(p)}$ that belongs to this root is at most $Ce\mathsf B$. So a
multiple of the square in $\cL_1$ that determines $e$ contains $i$, and again $\lambda(A)\le Ce_i(\cL_2)$. In both cases \ref{pos:near} holds. If $\cK$ has no such root, then the sequence that starts at $A$ leads to Case~2. So $A$ has a distance of at most $n\mathsf B/10$ from a far block $(j,-1)$ or a last block, or from a column with $\abs j=20n$. The second alternative is impossible for $\abs i\le16n$, and \ref{pos:plane} holds.

On $\cG_2$ we have $e_i(\cL_2)\le\sqrt n$. So \ref{pos:near} implies $\lambda(A)\le C\sqrt n$. The levels of the far blocks with $\abs i\le n$ and of the last blocks are larger than $\mathsf D/\mathsf B$, and this is much larger than $\sqrt n$. Hence for these blocks only \ref{pos:plane} is possible. Conversely, if \ref{pos:near} holds, then $A$ is a near block $(i,k)$ with $k\le C(1+e_i(\cL_2))\le C\sqrt n$ by \eqref{eq:levelofblock}.

\step{Conclusion} Every processed block is a starting block or a neighbour of an unsealed block. Let $A'$ be a processed block in the column $i$ with $\abs i\le15n$. If it is a starting block, then it is a near block $(i,k)$ with $k\le D_3+3$, or it is a far block $(i,-1)$ or a last block, which has distance at most $\mathsf B$ from the plane $\{z=N-2\mathsf D\}$. Otherwise it is a neighbour of an unsealed block $A$ in a column $j$ with $\abs j\le16n$. If \ref{pos:near} holds for $A$, then $A$ is a near block with a number of at most $C(1+e_j(\cL_2))$. So $A'$ is a near block
$(i,k)$ as well, with $k\le C(1+e_j(\cL_2))+M_3\le n$. If \ref{pos:plane} holds for $A$, then $A'$ has a distance of at most $n\mathsf B/5+C\mathsf B\le n\mathsf B$ from the plane. So the history is confined. In particular no block with $\abs i\le n$ whose index has the modulus $\floor{\mathsf D/(4\mathsf B)}$ is processed, because this number is much larger than $n$; so the procedure only ends when there are no further blocks to be processed. This proves \ref{us:confined}.

A near block $(i,k)$ with $k\le n$ has a distance of more than $\mathsf D$ from the plane, since $v_i^+\le N-4\mathsf D$. So if such a block is unsealed, \ref{pos:near} holds, and we get \ref{us:unsealed}. If it has been processed, then it is a starting block or a neighbour of an unsealed block with the property \ref{pos:near}, and $k\le C(1+e_j(\cL_2))$ with $\abs{i-j}\le13$. So \ref{us:processed} is true if $e_i$ refers to a fixed multiple of $\cL_2$. The statements \ref{us:unsealed} and \ref{us:span} remain true for this multiple, and it is $cK$-sparse on $\cG_2$. We denote it again by $\cL_2$. The bound $\sqrt n$ for the radii was only used for the original list.
\end{proof}

\paragraph{Repeating the trials}
Let $\mathfrak S_0$ be a safe shell record, and let $h$ and $\tilde h$ be two candidates. If we replace $h$ by $\tilde h$ and keep the displacements, then the near blocks in the columns with $\abs i\le n$ are shifted by $\tilde h_i-h_i$, while the far blocks and all blocks in the columns with $\abs i>n$ remain at their places.

\begin{lemma}\label{lem:repeattrials}
Let $\mathfrak h$ be a confined history. Then $\mathfrak h$ is compatible with the rule for the order of the blocks for the heights $h$ if and only if this is true for $\tilde h$. In particular \eqref{eq:trialweight} holds for both with the same indices of solid, failed and skipped blocks.
\end{lemma}

\begin{proof}
The next index is determined by the previous indices, their states and the relation of being neighbours. Consider a block that has been processed, and a second block. If the first one belongs to a column with $\abs i>15n$, the second one belongs to a column with $\abs j>n$ if they are neighbours, and nothing depends on the candidate. Let $\abs i\le15n$. Since the history is confined, the first block is a near block with number at most $n$ or a block near the plane $\{z=\pm(N-2\mathsf D)\}$. In the first case its neighbours are near blocks, and whether two near blocks are neighbours depends only
on the indices. In the second case its neighbours in the columns with $\abs j\le n$ are far blocks, whose positions do not depend on the candidate.
\end{proof}

\subsection{Templates and comparison with plus spins}
\label{sec:weights}

After the trials there are solid blocks above and below the shell, but the region between them still has a thickness of several $\mathsf B$. In order to get a thin region, we also record the spins inside each column, again in coordinates that move with $h_i$. In the region between the solid blocks only the spins close to the lateral faces of the columns and close to the platforms are not recorded; see \cref{fig:templates}. The spins in the regions that are surrounded by solid blocks are not recorded either. We sum over them in the proof of \cref{lem:plusweight}, and the resulting factors cancel. So if the height $h_i$ changes, a large rigid object is shifted vertically, and the spins in the thin gaps between these objects act like a lubricant. The conditional probability of the heights is then given by the partition
function of the gaps, multiplied by the factors from the trials. Our aim is to write this probability as a product of terms which are local up to exponentially small errors.

\paragraph{Templates}
Now we fix the constant $\delta$ in \eqref{eq:wthin}: it is the number $\delta_0$ that \cref{prop:thin} provides for $b=16$. So $w\le\delta_0R$.

Let $\mathfrak S_0$ be a safe shell record, $h$ a candidate, $g$ a configuration of the displacements and $\mathfrak h$ a confined history. Let $\mathsf A^+$ be the set of all vertices of $\mathsf U^+$ that do not belong to an unsealed block, together with the upper half $\partial_{\mathrm{up}}\Lambda_N$ of the boundary of the cube. So $\mathsf A^+$ consists of the solid blocks, the blocks that have not been processed, the undivided parts of the columns, and the boundary vertices with the fixed spin $-1$. After the trials the spins are known to be equal to $-1$ only on the solid blocks and on the boundary; the sum over the other spins in $\mathsf A^+$ is carried out in the proof of \cref{lem:plusweight}. The set $\mathsf A^-$ is defined in the same way for the lower side; it contains $\partial_{\mathrm{low}}\Lambda_N$, where the spin is fixed to $1$. Hence $\partial\Lambda_N\subseteq\mathsf A^+\cup\mathsf A^-$. In the rest of this section an edge always means an edge of
$\Lambda_N$ with at least one endpoint in $\Lambda_N^\circ$. The energies of the other edges are constant.

Let $\mathsf Z$ be the set of all $(x,z)\in\Lambda_N$ with $x\in\mathsf C_i$ for some $\abs i\le6n$ and $\abs z\le N-3\mathsf D$. An index $i$ with $\abs i\le6n$ is called \emph{special} if there is an unsealed near block with number $k\le n$ in a column $j$ with $\abs{j-i}\le14$. Otherwise it is called \emph{regular}.

\begin{definition}[Templates]\label{def:templates}
If $i$ is special, the \emph{template} $T_i$ is the set of all vertices of $\mathsf Z$ over $\mathsf C_i$ that do not belong to $\mathsf A^+\cup\mathsf A^-$. If $i$ is regular, we put
\begin{equation}\label{eq:template}
  T_i=\bigl\{x\in\mathsf C_i:\dist(x,\Z^2\setminus\mathsf C_i)\ge w/4\bigr\}\times\bigl([v_i^-+w/8,\ v_i^+-w/8]\cap\Z\bigr).
\end{equation}
Let $T_\infty$ be the set of all vertices of $\Lambda_N^\circ\setminus\mathsf Z$ that do not belong to $\mathsf A^+\cup\mathsf A^-$, and let $T$ be the union of $T_\infty$ and all $T_i$ with $\abs i\le6n$. The set
\[
  \mathsf F=\Lambda_N^\circ\setminus(\mathsf A^+\cup\mathsf A^-\cup T)
\]
is called the \emph{free region}.
\end{definition}

It is important that the vertices of $\partial\Lambda_N$ belong to $\mathsf A^+\cup\mathsf A^-$ and not to $T$. Their spins are fixed by the model. So they must not be treated like the recorded spins on $T$, which can have arbitrary values.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-templates}
\caption{Templates in regular columns, in a vertical section. The templates (grey) contain the cores of the shell. The sets $\mathsf A^+$ and $\mathsf A^-$ begin at the heights $v_i^++g_i^+$ and $v_i^--g_i^-$. The free region $\mathsf F$ (white) is contained in strips of width at most $w$ around the faces of the columns and the platforms. If the height $h_i$ changes, the template, the lower face of $\mathsf A^+$ and the upper face of $\mathsf A^-$ in this column are shifted, whereas the far ends of $\mathsf A^+$ and $\mathsf A^-$ remain at their places.}
\label{fig:templates}
\end{figure}

If the height $h_i$ with $\abs i\le n$ is replaced by another candidate, then the template $T_i$ is shifted, and the same is true for the lower face of $\mathsf A^+$ and the upper face of $\mathsf A^-$ in this column. The sets outside $\mathsf Z$ do not change. For $\abs i\le15n$ let $\bar k_i$ be the largest number $k\le n$ such that a near block $(i,k)$ has been processed on one of the two sides. The number
\begin{equation}\label{eq:si}
  s_i=1+\frac{v_i^+-v_i^-}{\mathsf B}+\bar k_i
\end{equation}
is called the \emph{span} of the column $i$.

\begin{lemma}[Geometry]\label{lem:geometry}
Let $K$ be larger than a constant.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{ge:cores} The cores of all cells of $\cP$ are contained in $T$. For every failed block $A$ the set $\partial D_A$ is contained in the union of $T$ and the solid blocks.
\item\label{ge:planes} Every vertex of $\mathsf F$ lies over a regular column $\mathsf C_i$, and it has a distance of at most $w/4+1$ from one of the planes $\{x_1=k\mathsf B\}$, $\{x_2=k\mathsf B\}$ with $k\in\Z$ or $\{x_3=v_i^\pm\}$. In particular, for every $v\in\Z^3$ all vertices in $B(v,R)$ that belong to $\mathsf F$ or have a neighbour in $\mathsf F$ have distance at most $w$ from the union of ten coordinate planes.
\item\label{ge:regular} If $i$ is regular, then $T_i$ has a distance of at least $w/8$ from all other templates and from $\mathsf A^+\cup\mathsf A^-$.
\item\label{ge:solid} For $\abs i\le6n$ the distance between $\mathsf A^+\cap\mathsf Z\cap(\mathsf C_i\times\Z)$ and $\mathsf A^-$ is at least $\mathsf B$.
\item\label{ge:cover} For $\abs i\le6n$ let
\begin{equation}\label{eq:Ni}
  N_i=C_5K^3\sum_{\abs{j-i}\le2}s_j .
\end{equation}
If $C_5$ is a sufficiently large constant, which does not depend on $K$, then $T_i$ and the set of all vertices of $\mathsf A^\pm$ over $\mathsf C_i$ that have a neighbour in $\mathsf F$ can be covered by $N_i$ sets with diameter at most $w$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{ge:cores} Consider a cell $(i,z)\in\cP$. If $\abs i\le20n$, then it lies below the upper platform and above the lower one, and so it does not meet $\mathsf U^+\cup\mathsf U^-$. For $\abs i>20n$ this is true because $\mathsf U^\pm$ contains only columns with index at most $20n$; platforms are not needed there. The cells of $\cP$ do not meet $\partial\Lambda_N$ either. Hence the core is contained in $T_\infty$ if $\abs i>6n$. If $i$ is special, it is contained in $T_i$ for the same reason. If $i$ is regular, it is contained in $T_i$, because the core has a distance of at least $\mathsf B/4-1\ge w/4$ from the other columns. Let $A$ be a failed block in the column $i$. If $A$ is a near block with number $k\le n$, then all columns $j$ that meet $D_A$ satisfy $\abs{j-i}\le6$. So those with $\abs j\le6n$ are special, and there are no free vertices over $\mathsf C_j$. Otherwise, if $\abs i\le15n$, then $A$
has a distance of at most $n\mathsf B$ from one of the planes $\{z=\pm(N-2\mathsf D)\}$, and $D_A$ does not meet $\mathsf Z$; for $\abs i>15n$ this is clear. So $\partial D_A\subseteq T\cup\mathsf A^+\cup\mathsf A^-$ in all cases, and it does not meet $\partial\Lambda_N$. Let $A$ be an upper block. Then $D_A$ does not meet $\mathsf A^-$. We have to show that a vertex of $\partial D_A\cap\mathsf A^+$ belongs to a solid block. If it belongs to a block $A'$, then $A'$ and $A$ are neighbours, because their distance is at most $5\mathsf B$. Since $A$ is unsealed
and the procedure has stopped, $A'$ has been processed; and since $A'$ meets $\mathsf A^+$, it is not unsealed. So it is solid. If the vertex belonged to an undivided part of a column $j$ with $\abs j\le n$, then $\abs i\le n+6$, and $A$ would be at a height where no block has been processed by \cref{def:confined}.

\ref{ge:planes} Over a regular column all near blocks with $k\le n$ on both sides are solid or have not been processed. Since the history is confined, no other block over $\mathsf C_i$ that meets $\mathsf Z$ has been processed. So in $\mathsf Z\cap(\mathsf C_i\times\Z)$ the set $\mathsf A^+$ consists of all vertices with $z\ge v_i^++g_i^+$, and $\mathsf A^-$ of all vertices with $z\le v_i^--g_i^-$. The first statement follows, since $g_i^\pm\le w/8$. Let $x\in B(v,R)$ belong to $\mathsf F$ or have a neighbour in $\mathsf F$. Then the distance of $x$ from one of the planes in the first statement is at most $w/4+2\le w$. This plane meets the cube $B(v,R+w+1)$, and if it is a plane $\{x_3=v_i^\pm\}$, then the column $\mathsf C_i\times\Z$ meets this cube, too. Since $2(R+w+1)<\mathsf B$, the cube $B(v,R+w+1)$ meets at most one of the planes $\{x_1=k\mathsf B\}$, at most one of the planes $\{x_2=k\mathsf B\}$, and at most four columns with two platforms each.

\ref{ge:regular} The horizontal distance of $T_i$ from the other columns is at least $w/4$, and the vertical distance from $\mathsf A^\pm$ is at least $w/8+g_i^\pm$. \ref{ge:solid} The distance of $\mathsf Z$ from $\partial\Lambda_N$ is at least $\mathsf D$, so we only have to consider points of $\mathsf A^-\cap\mathsf U^-$. If the horizontal distance is less than $\mathsf B$, then the columns $i$ and $j$ of the two points satisfy $\abs{i-j}\le1$, and
\[
  v_i^+-v_j^-\ge u_i-l_j+2D_4\mathsf B\ge l_i-l_j+2D_4\mathsf B\ge(2D_4-2D_3)\mathsf B\ge\mathsf B .
\]

\ref{ge:cover} For a special column $T_i$ is contained in the part of the column between the heights $v_i^--(s_i+1)\mathsf B$ and $v_i^++(s_i+1)\mathsf B$. If a vertex of $\mathsf A^\pm$ over $\mathsf C_i$ has a neighbour in $\mathsf F$ over $\mathsf C_j$, then its height lies between $v_j^--w$ and $v_j^++w$, and $\abs{i-j}\le1$. Since $v_i^\pm-v_j^\pm$ is bounded by $C\mathsf B$, the sets are contained in a part of the column whose volume is at most $C\mathsf B^3\sum_{\abs{j-i}\le2}s_j$. It can be divided into cubes of side length $w/2$, and $\mathsf B/w\le CK$, because $\delta$ is an absolute constant.
\end{proof}

\paragraph{Comparison with plus spins}
Let $\nu^+$ be the Ising model in $\Lambda_N$ with coupling $\beta$ and with the spin $1$ at all vertices of $\partial\Lambda_N$. For $a,b\in\{-1,1\}$ and $\eta\in\{-1,1\}^T$ let
\begin{equation}\label{eq:Psi}
  \Psi(a,b,\eta)=\log\sum_\xi\exp\Bigl(\beta\sum_{\{x,y\}}\xi_x\xi_y\Bigr),
\end{equation}
where the first sum extends over all spin configurations $\xi$ with $\xi=a$ on $\mathsf A^+$, $\xi=b$ on $\mathsf A^-$ and $\xi=\eta$ on $T$, and the second one over all edges of $\Lambda_N$ with at least one endpoint in $\Lambda_N^\circ$. So only the spins in $\mathsf F$ are variable. Here the spins on the boundary of the cube are changed together with the other spins of $\mathsf A^+$ and $\mathsf A^-$: for the given model we need $a=-1$ and $b=1$, and for $\nu^+$ we need $a=b=1$. More generally, we use this notation if $a$ and $b$ are configurations on $\mathsf A^+$ and $\mathsf A^-$. The fixed spins are exactly those on $\mathsf A^+\cup\mathsf A^-\cup T$, and this set contains $\partial\Lambda_N$. Since the energy does not change if all spins change their sign,
\begin{equation}\label{eq:flip}
  \Psi(a,b,\eta)=\Psi(-a,-b,-\eta).
\end{equation}

Let $\Sigma$ be the union of all solid blocks, and for a solid block $A$ let $\Sigma_{<A}$ be the union of the blocks that became solid before $A$. Put
\begin{equation}\label{eq:rA}
  r_A=\frac{\nu^+(A^+\mid\Sigma_{<A}^+)}{\mathsf d_A}=\frac{\nu^+(A^+\mid\Sigma_{<A}^+)}{\nu^+(A^+\mid\Sigma_{<A}^+\cap\partial D_A^+)} .
\end{equation}
The second equation holds by the Markov property. On the upper side it also uses that the probabilities in \eqref{eq:trial} do not change if all spins are reversed.

\begin{lemma}\label{lem:plusweight}
Let $\eta\in\{-1,1\}^T$ agree with the recorded spins in the cores. The sum of \eqref{eq:trialweight} over all $\xi$ with $\xi|_T=\eta$ is equal to $c_N'\,\mathsf K\,\mathsf m(h)$, where $c_N'$ depends only on $N$, $\beta$ and $K$, where $\mathsf K$ is determined by $\mathfrak S_0$, and
\begin{equation}\label{eq:mh}
  \mathsf m(h)=\prod_{A\textup{ failed}}\mathsf R_A\ \prod_{A\textup{ solid}}r_A\ \cdot\ \nu^+(T^+\mid\Sigma^+)\ \exp\bigl(\Psi(-1,1,\eta)-\Psi(1,1,1)\bigr).
\end{equation}
Here $\mathsf R_A=\mathsf R_A(\tau|_{\partial D_A})$ is determined by $\eta$ and the solid spins.
\end{lemma}

\begin{proof}
Let $V$ be a connected component of the set of all vertices of $\mathsf U^+\cup\mathsf U^-$ that do not belong to processed blocks. Let $y\notin V$ be a vertex with a neighbour $x\in V$. If $y$ did not belong to $\mathsf U^\pm$, then $x$ would belong to a starting block, and these have been processed. In particular $y\notin\partial\Lambda_N$. So $y$ belongs to a processed block $A$. This block is solid: otherwise the block that contains $x$ would also have been processed, as a neighbour of $A$; and if $x$ belongs to an undivided part of a column, this is excluded by \cref{def:confined}. Hence all neighbours of $V$ have the same spin $\zeta$, which is $-1$ on the upper side and $1$ on the lower side. Let $Z_V^\zeta$ be the
sum over the spins in $V$ of the factors $\exp(\beta\xi_x\xi_y)$ that involve $V$, and let $z_V^\zeta$ be the term in which all spins in $V$ are equal to $\zeta$. By symmetry $\varrho_V=Z_V^\zeta/z_V^\zeta$ does not depend on $\zeta$.

We sum \eqref{eq:trialweight} over all $\xi$ with $\xi|_T=\eta$. Only allowed configurations occur in which all solid blocks have the solid spin. So $\xi$ is given on $\partial\Lambda_N$, on $T$ and on the solid blocks, and it is variable on $\mathsf F$ and on the sets $V$. By \cref{lem:geometry}\ref{ge:cores} the numbers $\mathsf K(\xi)=\mathsf K$ and $\mathsf R_A$ are determined by $\eta$ and the solid spins. So the sum is
\[
  c_N\mathsf K\prod_{A\textup{ failed}}\mathsf R_A\prod_{A\textup{ solid}}\frac1{\mathsf d_A}\ \exp\bigl(\Psi(-1,1,\eta)\bigr)\prod_V\varrho_V .
\]
On the other hand let $Z^+$ be the sum of $\exp(\beta\sum_{\{x,y\}}\xi_x\xi_y)$ over all $\xi\in\{-1,1\}^{\Lambda_N}$ with $\xi=1$ on $\partial\Lambda_N$. This is the normalising sum of $\nu^+$; it depends only on $N$ and $\beta$. The same calculation for the spins $1$ gives
\[
  Z^+\,\nu^+(\Sigma^+\cap T^+)=\exp\bigl(\Psi(1,1,1)\bigr)\prod_V\varrho_V .
\]
We solve the last equation for $\prod_V\varrho_V$, insert the result into the first expression, and use that $\nu^+(\Sigma^+)$ is the product of the numbers $\nu^+(A^+\mid\Sigma^+_{<A})$ over all solid blocks. This gives \eqref{eq:mh} with $c_N'=c_NZ^+$.
\end{proof}

\paragraph{An identity}
The difference $\Psi(-1,1,\eta)-\Psi(1,1,1)$ cannot be written as a sum of local terms in a naive way. If we change the sign of the solid spins in one column after the other, we get large energies from the contact between neighbouring columns, and these energies depend on the heights. The following trick avoids this. Let
\begin{equation}\label{eq:Ieta}
  I(\eta)=\Psi(1,1,\eta)+\Psi(-1,-1,\eta)-\Psi(-1,1,\eta)-\Psi(1,-1,\eta).
\end{equation}
By \eqref{eq:flip} we have $\Psi(-1,-1,\eta)=\Psi(1,1,-\eta)$ and $\Psi(1,-1,\eta)=\Psi(-1,1,-\eta)$. Hence
\begin{equation}\label{eq:halfidentity}
\begin{aligned}
  2\bigl(\Psi(-1,1,\eta)-\Psi(1,1,1)\bigr)&=\bigl(\Psi(1,1,\eta)-\Psi(1,1,1)\bigr)+\bigl(\Psi(1,1,-\eta)-\Psi(1,1,1)\bigr)\\
  &\quad+\bigl(\Psi(-1,1,\eta)-\Psi(-1,1,-\eta)\bigr)-I(\eta).
\end{aligned}
\end{equation}
In each of the three brackets only the spins on the templates change, and these can be changed one after the other. The term $I(\eta)$ measures the dependence between the spins on $\mathsf A^+$ and $\mathsf A^-$ that is transmitted by the free spins. We shall write it as a sum of contributions $I_i$ of the single columns with $\abs i\le6n$ and a contribution $I_\infty$ of all the other ones. For $\abs i\le6n$ we have $0\le I_i\le CN_ie^{-cK}$ by \eqref{eq:Iismall}, because the vertices of $\mathsf A^+$ over $\mathsf C_i$ that have a neighbour in $\mathsf F$ are far away from those of $\mathsf A^-$. The factor $N_i$ contains the spans of the columns near $i$. The exterior contribution $I_\infty$ collects many columns and can be large. For $I_\infty$ we only need that it hardly depends on the heights $h_i$ with $\abs i\le n$; see \cref{lem:exterior}. In particular we do not claim that the sum over all columns is small.

\paragraph{Columns}
Let $\mathbb J=\{\infty\}\cup\mathbb I_{6n}$, with an order in which $\infty$ is the first element. For $i\in\mathbb J$ let $T_{<i}$ be the union of all $T_j$ with $j<i$. For two configurations $\eta,\eta'$ on $T$ let $[\eta,\eta']_i$ be the configuration which is equal to $\eta$ on all $T_j$ with $j\le i$ and equal to $\eta'$ on the others, and let $[\eta,\eta']_{<i}$ be defined in the same way with $j<i$. Put
\begin{equation}\label{eq:aibi}
\begin{aligned}
  a_i&=\nu^+(T_i^+\mid\Sigma^+\cap T_{<i}^+),\\
  b_i^{(1)}&=\Psi(1,1,[\eta,1]_i)-\Psi(1,1,[\eta,1]_{<i}),\\
  b_i^{(2)}&=\Psi(1,1,[-\eta,1]_i)-\Psi(1,1,[-\eta,1]_{<i}),\\
  b_i^{(3)}&=\Psi(-1,1,[\eta,-\eta]_i)-\Psi(-1,1,[\eta,-\eta]_{<i}) .
\end{aligned}
\end{equation}
Similarly, let $\mathsf A_i^+=\mathsf A^+\cap\mathsf Z\cap(\mathsf C_i\times\Z)$ for $\abs i\le6n$, and let $\mathsf A_\infty^+$ be the rest of $\mathsf A^+$. Let $\epsilon_i$ be the configuration on $\mathsf A^+$ that is equal to $-1$ on all $\mathsf A_j^+$ with $j\le i$ and equal to $1$ on the others, and let $\epsilon_{<i}$ be defined with $j<i$. Put
\begin{equation}\label{eq:Ii}
  I_i=\bigl(\Psi(\epsilon_{<i},1,\eta)-\Psi(\epsilon_i,1,\eta)\bigr)-\bigl(\Psi(\epsilon_{<i},-1,\eta)-\Psi(\epsilon_i,-1,\eta)\bigr).
\end{equation}
Finally let $\cN_i$ for $\abs i\le6n$ be the set of all solid near blocks $(i,k)$ with $k\le n$ on both sides, and let $\cN_\infty$ be the set of all other solid blocks. Then \eqref{eq:halfidentity} and \cref{lem:plusweight} give
\begin{equation}\label{eq:mproduct}
  \mathsf m(h)=\prod_{A\textup{ failed}}\mathsf R_A\prod_{i\in\mathbb J}P_i,\qquad
  P_i=a_i\,\exp\Bigl(\tfrac12\bigl(b_i^{(1)}+b_i^{(2)}+b_i^{(3)}-I_i\bigr)\Bigr)\prod_{A\in\cN_i}r_A .
\end{equation}

\subsection{Influence in a thin graph and windows}
\label{sec:influence}

The next lemma is the reason for the definition of the free region. It says that in a thin graph distant spins have almost no influence, \emph{whatever the fixed spins are}. It follows from \cref{prop:thin} and the inequality of Ding, Song and Sun.

\begin{lemma}[Influence]\label{lem:influence}
Let $D$ be a finite graph that satisfies the assumptions of \cref{prop:thin} for $b=16$ and the number $w$ of \eqref{eq:wthin}. Let $\pi$ be the Ising model on $D$ with an arbitrary real field. Let $P,Q$ be disjoint sets of vertices with $\dist(P,Q)\ge C_1w$, where $C_1$ is a large constant. For $p,p'\in\{-1,1\}^P$ and $q\in\{-1,1\}^Q$ let
\[
  \varrho(q)=\frac{\pi(\sr{P}=p\mid\sr{Q}=q)}{\pi(\sr{P}=p'\mid\sr{Q}=q)} .
\]
Then for all $q,q'$
\begin{equation}\label{eq:influence}
  \abs{\log\varrho(q)-\log\varrho(q')}\le C\,n_w(P)\,\exp\Bigl(-c\,\frac{\dist(P,Q)}w\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
We can change $p$ into $p'$ in $n_w(P)$ steps, in each of which only the spins in a set of diameter at most $w$ are changed. The other spins in $P$ are fixed during such a step. By the Markov property they act as a field on a smaller graph, which also satisfies the assumptions of \cref{prop:thin}. So we may assume $n_w(P)=1$. Let
\[
  \Delta(p,q)=\log\frac{\pi(\sr{P}=p,\sr{Q}=q)\,\pi(P^-\cap Q^-)}{\pi(\sr{P}=p,Q^-)\,\pi(P^-,\sr{Q}=q)} .
\]
The marginal law on $P\cup Q$ satisfies the lattice condition in \ref{I-FKG}. So $\Delta(p,q)$ is nonnegative and nondecreasing in $p$ and $q$, and hence $0\le\Delta\le\Delta(1,1)$. The left side of \eqref{eq:influence} is a combination of four terms $\Delta$, and it is at most $2\Delta(1,1)$.

Identify $P$ to one vertex $\mathsf p$ and $Q$ to one vertex $\mathsf q$. In the model on the new graph with the same field the joint law of $(\sigma_{\mathsf p},\sigma_{\mathsf q})$ has weights proportional to $\exp(J\sigma_{\mathsf p}\sigma_{\mathsf q}+h_1\sigma_{\mathsf p}+h_2\sigma_{\mathsf q})$, and $\Delta(1,1)=4J$. In particular $J\ge0$. If we add the fields $-h_1$ and $-h_2$ at the two vertices, their covariance becomes $\tanh J$. By \ref{I-DSS} and \cref{prop:thin}
\[
  \tanh J\le G_D[P,Q]\le C\exp\Bigl(-c\,\frac{\dist(P,Q)}w\Bigr)\le\frac12 ,
\]
if $C_1$ is large. So $\Delta(1,1)=4J\le8\tanh J$, and \eqref{eq:influence} follows.
\end{proof}

We shall use the lemma for the graph that consists of a subset $\mathsf F'$ of the free region, all neighbours of $\mathsf F'$, and all edges with an endpoint in $\mathsf F'$. By \cref{lem:geometry}\ref{ge:planes} it satisfies the assumptions with $b=16$; there are at most ten coordinate planes in each cube, and so we may add up to six further ones if this is necessary. If $\Psi$ changes because the spins in a set $P$ of fixed vertices change from $p'$ to $p$, then the difference of the two values of $\Psi$ is
\begin{equation}\label{eq:direct}
  \Delta\mathsf E+\log\frac{\pi(\sr{P}=p\mid\cdots)}{\pi(\sr{P}=p'\mid\cdots)} .
\end{equation}
Here $\Delta\mathsf E$ is the difference of the energies of the edges whose endpoints are both fixed (and at least one of them lies in $\Lambda_N^\circ$), $\pi$ is the Ising model without field on this graph with $\mathsf F'=\mathsf F$, and the dots stand for the other fixed spins. Only the vertices of $P$ that have a neighbour in $\mathsf F$ contribute to the last term.

\paragraph{Windows}
Now we show that the numbers $P_i$ with $i\ne\infty$ are almost determined by the configuration in the columns near $i$. The radius $\rho$ of a window is always an integer. For $\abs i\le6n$ and $\rho\ge1$ let
\[
  \mathsf Q_\rho(i)=\bigcup_{\abs{j-i}\le\rho}\mathsf C_j\times\Z
\]
be the \emph{window} with centre $i$ and radius $\rho$, and let $S_\rho(i)$ be the set of all vertices of $\Lambda_N\setminus\mathsf Q_\rho(i)$ that have a neighbour in $\mathsf Q_\rho(i)$. We define $a_i^{[\rho]}$, $b_i^{(l),[\rho]}$ and $I_i^{[\rho]}$ by the formulas for $a_i$, $b_i^{(l)}$ and $I_i$ with the following change: all spins in $S_\rho(i)$ are fixed and equal to $1$, and only the vertices and edges in $\mathsf Q_\rho(i)$ and the edges between $\mathsf Q_\rho(i)$ and $S_\rho(i)$ are used. So
\[
  a_i^{[\rho]}=\nu^+\bigl(T_i^+\mid\Sigma^+\cap T_{<i}^+\cap S_\rho(i)^+\bigr),
\]
and in the definition of $b_i^{(l),[\rho]}$ and $I_i^{[\rho]}$ the function $\Psi$ is replaced by the logarithm of the partition function for the free spins in the window. For a solid block $A\in\cN_i$ let $r_A^{[0]}=1$, and for $\rho\ge1$
\[
  r_A^{[\rho]}=\frac{\nu^+(A^+\mid\Sigma_{<A}^+\cap S_\rho(A)^+)}{\mathsf d_A},
\]
where $S_\rho(A)$ is the inner boundary of the box of all points at distance at most $(\rho+5)\mathsf B$ from $A$.

\begin{proposition}[Local approximation]\label{prop:localfactors}
Let $K$ be larger than a constant. For $\abs i\le6n$ and all integers $1\le\rho\le n$
\begin{align}
  &\bigl|\log a_i^{[\rho]}-\log a_i\bigr|+\sum_{l=1}^3\bigl|b_i^{(l),[\rho]}-b_i^{(l)}\bigr|+\bigl|I_i^{[\rho]}-I_i\bigr|\le CN_i\,e^{-c\rho K},\label{eq:localfactors}\\
  &0\le I_i\le CN_i\,e^{-cK},\label{eq:Iismall}\\
  &0\le\log r_A^{[\rho]}-\log r_A\le C\,e^{-c(\rho+1)K}\qquad(A\in\cN_i,\ \rho\in\Z,\ 0\le\rho\le n).\label{eq:rAlocal}
\end{align}
\end{proposition}

\begin{proof}
\step{The terms $b_i^{(l)}$} Here the spins on $T_i$ are changed, while all other fixed spins remain the same. Consider \eqref{eq:direct}. The energies of the edges between fixed vertices that have an endpoint in $T_i$ are the same in the full system and in the window, and the other energies cancel. Let $P$ be the set of all vertices of $T_i$ that have a neighbour in $\mathsf F$, and let $Q$ be the set of all vertices of $S_\rho(i)$ that have a neighbour in $\mathsf F\cap\mathsf Q_\rho(i)$. We consider the graph for $\mathsf F'=\mathsf F\cap\mathsf Q_\rho(i)$. Given the spins $q$ on $Q$, the spins in the window do not depend
on the spins outside. So in the full system the quotient in \eqref{eq:direct} is a mean value of the quotients $\varrho(q)$ of \cref{lem:influence}, and in the window it is equal to $\varrho(1)$. The distance of $P$ and $Q$ is at least $\rho\mathsf B\ge\rho Kw$. By \cref{lem:geometry}\ref{ge:cover} the difference of the logarithms is at most $CN_ie^{-c\rho K}$.

\step{The terms $I_i$} The set $\mathsf A_i^+$ has distance at least $\mathsf B$ from $\mathsf A^-$ by \cref{lem:geometry}\ref{ge:solid}. So there is no edge between these sets. Consider the energies of the edges between two fixed vertices in the four terms of \eqref{eq:Ii}. If such an edge has no endpoint in $\mathsf A_i^+$, its energies in the two terms of the same bracket agree. If it has an endpoint in $\mathsf A_i^+$, then the other one belongs to $\mathsf A^+\cup T$, and its energies in the first and in the second bracket agree. So all these energies cancel. Hence $I_i$ is the logarithm of a quotient as in \cref{lem:influence}, with the vertices of $\mathsf A_i^+$ and of $\mathsf A^-$ that have a neighbour in $\mathsf F$ as the sets $P$ and $Q$. It is nonnegative by the lattice condition, and \eqref{eq:influence} gives \eqref{eq:Iismall}. Each of the two differences in \eqref{eq:Ii} is a change of the spins on $\mathsf A_i^+$. So the
argument of Step~1 shows that it changes by at most $CN_ie^{-c\rho K}$ if we pass to the window.

\step{The terms $a_i$} The templates $T_j$ with $j>i$ are not fixed here, and the graph of the free vertices is not thin. But now all fixed spins are equal to $1$. By \cref{lem:pins}\ref{pins:mon} and \ref{pins:field}
\[
  0\le\log a_i^{[\rho]}-\log a_i\le I_{\nu^+}(T_i,S_\rho(i))\le I_{\pip}(T_i,S_\rho(i)),
\]
where $I_\pi(U,V)=\log(\pi(U^+\cap V^+)/(\pi(U^+)\pi(V^+)))$; the last inequality holds because $\nu^+$ arises from the infinite-volume plus state by pinning the boundary. We divide $T_i$ into at most $N_i$ sets of diameter at most $w$ and use \cref{lem:pins}\ref{pins:sub} and \eqref{eq:pinsdecay}.

\step{The terms $r_A$} By \eqref{eq:rA} we have $1=r_A^{[0]}=\nu^+(A^+\mid\Sigma_{<A}^+\cap\partial D_A^+)/\mathsf d_A$. So in all cases $\log r_A^{[\rho]}-\log r_A$ is the interaction of $A$ with a set at distance at least $(\rho+5)\mathsf B-1$ in a model with positive pins, and we can argue as in Step~3.
\end{proof}

\begin{lemma}[What the local terms depend on]\label{lem:dependence}
Let $\abs i\le6n$, and let $1\le\rho\le n/10$ be an integer. The numbers $a_i^{[\rho]}$, $b_i^{(l),[\rho]}$, $I_i^{[\rho]}$ and $r_A^{[\rho]}$, $A\in\cN_i$, depend on the heights only through the differences $h_{j}-h_{j'}$ with $\abs{j-i},\abs{j'-i}\le\rho+6$; for the first three the condition $\abs{j-i},\abs{j'-i}\le\rho$ is sufficient. If $A$ is a failed near block in the column $i$ with number $k\le n$, then $\mathsf R_A$ depends only on the differences with $\abs{j-i},\abs{j'-i}\le6$. For all other failed blocks $\mathsf R_A$ does not depend on the heights.
\end{lemma}

\begin{proof}
For $b_i^{(l),[\rho]}$ and $I_i^{[\rho]}$ consider the free vertices in the window. By \cref{def:templates} they lie in $\mathsf Z$, and over the column $j$ they have heights between $v_j^--w$ and $v_j^++w$. So the partition functions in the window depend only on the relative position of the templates and the solid sets in the columns with $\abs{j-i}\le\rho$, and on the distance of these sets from the planes $\{z=\pm(N-3\mathsf D)\}$. The latter plays no role: near these planes all vertices over $\mathsf C_j$ belong to $\mathsf A^+\cup\mathsf A^-$, and their spins are fixed in $\Psi$, whether or not they belong to solid blocks. So no spin is free there, and the energies of the edges between these vertices cancel in the
differences. In $a_i^{[\rho]}$ we can replace $\Sigma$ by $\mathsf A^+\cup\mathsf A^-$, because a component $V$ as in the proof of \cref{lem:plusweight} is separated from $T_i$ by solid blocks. Since $T_\infty$ is pinned as well, only vertices in $\mathsf Z$ between the solid sets are not fixed, and the same argument applies. The number $r_A^{[\rho]}$ depends on the solid blocks that meet the box of all points at distance at most $(\rho+5)\mathsf B$ from $A$. This box lies over the columns with $\abs{j-i}\le\rho+6$; for $\rho=1$ it contains the points at distance at most $6\mathsf B$ from $A$. In the columns with $\abs j\le n$ these are near blocks, by \cref{def:confined}. For $\abs j>n$ the position of all blocks is fixed. The number $\mathsf R_A$ depends on the solid blocks that meet $D_A$ and on the spins on $\partial D_A$; these belong to templates and solid blocks in the columns with $\abs{j-i}\le6$. For the other failed blocks nothing in $D_A$ depends on the heights.
\end{proof}

\paragraph{Approximations of $P_i$}
Let
\begin{equation}\label{eq:mdef}
  m=\floor{n/100} .
\end{equation}
For $\abs i\le6n$ and $1\le j<m$ let
\begin{equation}\label{eq:Pij}
\begin{aligned}
  P_{i,0}&=a_i^{[2]}\exp\Bigl(\tfrac12\bigl(b_i^{(1),[2]}+b_i^{(2),[2]}+b_i^{(3),[2]}\bigr)\Bigr),\\
  P_{i,j}&=a_i^{[j+2]}\exp\Bigl(\tfrac12\bigl(b_i^{(1),[j+2]}+b_i^{(2),[j+2]}+b_i^{(3),[j+2]}-I_i^{[j+2]}\bigr)\Bigr)\prod_{A\in\cN_i}r_A^{[j]} .
\end{aligned}
\end{equation}
Since $\cN_i$ has at most $2s_i$ elements, \cref{prop:localfactors} implies with suitable absolute constants $c_6,C_6$
\begin{equation}\label{eq:Pijerror}
  \Bigl|\log\frac{P_{i,j}}{P_i}\Bigr|\le\tfrac12d_{i,j},\qquad d_{i,j}=C_6\,N_i\,e^{-c_6(j+1)K}\qquad(0\le j<m).
\end{equation}
By \cref{lem:dependence} $P_{i,j}$ depends on the heights only through their differences in the window of radius $j+8$, and $P_{i,0}$ only through the differences in the window of radius two.

\paragraph{The exterior}
For the index $\infty$ we need only one approximation, which does not depend on the heights at all.

\begin{lemma}[Exterior]\label{lem:exterior}
There is a number $P_{\infty,0}>0$ that is the same for all candidates $h$, such that $\abs{\log(P_{\infty,0}/P_\infty)}\le e^{-cn}$ if $N$ is large.
\end{lemma}

\begin{proof}
The set $T_\infty$ and the positions of all blocks in $\cN_\infty$ are the same for all candidates. Every quantity will be changed by an error of the form $N^Ce^{-cnK}$.

Let $\Sigma'$ be the union of all solid blocks except the near blocks in the columns with $\abs i\le n$. All these near blocks have a distance of at least $cn\mathsf B$ from $T_\infty$. So as in Step~3 of the proof of \cref{prop:localfactors} we can replace $a_\infty$ by $\nu^+(T_\infty^+\mid\Sigma'^+)$. For $A\in\cN_\infty$ we replace $r_A$ by $r_A^{[m]}$. This is possible as in \eqref{eq:rAlocal}, because $A$ has a distance of at least $\mathsf D$ from $\partial\Lambda_N$, and this is much larger than $(m+5)\mathsf B$. The box that belongs to $S_m(A)$ does not meet near blocks in the columns with $\abs i\le n$: if $A$ lies in a column with $\abs i>6n$, this follows from $m+6<5n$, and otherwise $A$ has a distance of at most $n\mathsf B$ from one of the planes $\{z=\pm(N-2\mathsf D)\}$.

Consider $b_\infty^{(l)}$ and the two differences in $I_\infty$. Here the spins in $T_\infty$ or in $\mathsf A_\infty^+$ change. The energies of the edges between fixed vertices change by an amount that does not depend on $h$, because near $T_\infty\cup\mathsf A_\infty^+$ nothing depends on $h$ (this includes the edges between $T_\infty$ and $\partial\Lambda_N$); in particular the vertices of $\mathsf Z$ over $\mathsf C_i$, $\abs i\le n$, that have a neighbour outside $\mathsf Z$ all belong to $\mathsf A^+\cup\mathsf A^-$. In the last term of \eqref{eq:direct} only the vertices of $T_\infty\cup\mathsf A_\infty^+$ with a neighbour in $\mathsf F$ contribute, and these lie over columns with
$\abs i\ge6n$. We fix all spins over the vertices outside the square of the columns with $\abs i\le3n$ that have a neighbour in this square, and give them the value $1$. By \cref{lem:influence} the change is at most $N^Ce^{-cnK}$. After this the quotient does not depend on the configuration over the columns with $\abs i\le3n$.
\end{proof}

%% file: sections/10-heights.tex
\section{The conditional law of the heights}
\label{sec:steps}

We now define the record and compute the conditional law of the heights, given the record. By \eqref{eq:mproduct} the weight of a candidate $h$ is a product of the local factors $\mathsf R_A$ of the failed blocks and of factors $P_i$, which are almost local. Since there are many factors, it is not enough that each of them is close to a local one. In \cref{sec:indices} we write each factor $P_i$ exactly as a sum of positive terms and choose one of them at random. All these terms are local, except for the last one, which is extremely small. So for every admissible record (\cref{def:record}) the conditional law is, up to a constant, a product of strictly local factors. In \cref{sec:commonstep} we show that for $\beta$ close to $\beta_c$ there is a number $t$, which is bounded uniformly in $\beta$, such that a shift of a given height by $\pm t$ hardly changes these factors, except with a small probability. This is an estimate for the joint law of the record and the heights, and it is not true for every single record. It does not apply to the places at which the record contains differences of neighbouring heights: there a single height cannot be shifted at all. \Cref{sec:sparse} contains the estimate
for the set of these places and of the places next to them, and the results are collected there in \cref{prop:hypotheses}. In \cref{sec:charges} we deduce from this proposition that the height $h_0$ is not concentrated on a few values.

\subsection{Random indices and the record}
\label{sec:indices}

\begin{lemma}[Positive expansion]\label{lem:expansion}
Let $P>0$ and $P_0,\dots,P_{m-1}>0$, and let $\abs{\log(P_j/P)}\le\frac12d_j$ with $d_j>0$. Put $P_m=P$, $d_m=0$, and
\begin{equation}\label{eq:expansion}
  \theta_j=d_j+2\sum_{l>j}d_l,\qquad\mathsf p_0=e^{-\theta_0}P_0,\qquad\mathsf p_j=e^{-\theta_j}P_j-e^{-\theta_{j-1}}P_{j-1}\quad(1\le j\le m).
\end{equation}
Then $\mathsf p_j>0$ and $\sum_{j=0}^m\mathsf p_j=P$. If $J$ is a random index with $\PP(J=j)=\mathsf p_j/P$, then $\PP(J\ge j)\le3\sum_{l\ge j-1}d_l$ for $1\le j\le m$.
\end{lemma}

\begin{proof}
Since $\theta_{j-1}-\theta_j=d_{j-1}+d_j$, we have
\[
  \log\frac{e^{-\theta_j}P_j}{e^{-\theta_{j-1}}P_{j-1}}\ge d_{j-1}+d_j-\tfrac12(d_{j-1}+d_j)>0 .
\]
The sum is $e^{-\theta_m}P_m=P$. Finally $\PP(J\ge j)=1-e^{-\theta_{j-1}}P_{j-1}/P\le\theta_{j-1}+\frac12d_{j-1}$.
\end{proof}

We apply the lemma to each factor $P_i$ with $\abs i\le6n$, with the approximations \eqref{eq:Pij} and the numbers $d_{i,j}$ from \eqref{eq:Pijerror}, and to $P_\infty$ with the single approximation $P_{\infty,0}$ of \cref{lem:exterior} and $d_{\infty,0}=2e^{-cn}$. So
\[
  P_i=\sum_{j=0}^m\mathsf p_{i,j},\qquad P_\infty=\mathsf p_{\infty,0}+\mathsf p_{\infty,1} .
\]
As in \cref{sec:weights} we assume that the shell record is safe and that the history is confined; otherwise the following indices are not defined. Given the shell record, the heights, the displacements, the history and the spins on $T$, let $J_i$, $i\in\mathbb J$, be independent random indices with $\PP(J_i=j)=\mathsf p_{i,j}/P_i$. The numbers $d_{i,j}$ depend only on the spans $s_l$, and these do not change if we pass to another candidate. By \cref{lem:plusweight} and \eqref{eq:mproduct} the joint probability of all these data is equal to
\begin{equation}\label{eq:jointweight}
  c_N'\,\mathsf K\ \prod_{A\textup{ failed}}\mathsf R_A\ \prod_{i\in\mathbb J}\mathsf p_{i,J_i} .
\end{equation}
Here the spins on $T_i$, $\abs i\le n$, are given in coordinates relative to $h_i$, and we only consider spins on $T$ that agree with the shell record. The number $c_N'$ depends only on $N$, $\beta$ and $K$; it contains the energies of the edges in $\partial\Lambda_N$, the partition function $Z^+$ and the probability of the offsets and displacements. The number $\mathsf K$ is determined by the shell record. So these two factors are the same for all candidates $h$, and the dependence on $h$ is contained in the two products.
If $J_i=m$ for some $\abs i\le6n$ or $J_\infty=1$, we say that there is a \emph{final index}. By \eqref{eq:mdef}, \eqref{eq:Pijerror} and \cref{lem:expansion} this has a superpolynomially small probability, because $s_l\le CN$.

\paragraph{The record}
Let $s_*$ be a large constant. An index $i$ with $\abs i\le6n$ is called \emph{exceptional} if there is $j$ with $\abs{j-i}\le10$, $\abs j\le6n$, such that $j$ is special or $s_j>s_*$. If $i$ is exceptional or $J_i\ge1$, the set
\[
  \mathsf W_i=\{j\in\mathbb I_{30n}:\abs{j-i}\le J_i+16\}
\]
is called a \emph{frozen window}.

\begin{definition}[Record]\label{def:record}
The \emph{record} $\mathfrak S$ consists of
\begin{itemize}
\item the shell record $\mathfrak S_0$, the displacements $g_i^\pm$ and the history $\mathfrak h$;
\item the spins on $T$; for $\abs i\le n$ the spins on $T_i$ are given in coordinates relative to $h_i$;
\item the indices $J_i$, $i\in\mathbb J$;
\item the differences $h_{j'}-h_j$ for all neighbours $j,j'$ with $\norm{j-j'}_1=1$ that belong to a common frozen window.
\end{itemize}
The record is called \emph{admissible} if the shell record is defined and safe, the history is confined, and there is no final index.
\end{definition}

The last item is the price for the exceptional indices and for the indices with $J_i\ge1$: there we do not try to control the factors, and we simply record all the differences on which they depend. In a frozen window the heights can only change by a common shift. So it is not possible to shift a single height in such a window.

\begin{proposition}[Conditional law of the heights]\label{prop:recordlaw}
Let $\mathfrak S$ be an admissible record. The conditional law of $(h_i)_{\abs i\le n}$, given $\mathfrak S$, is
\begin{equation}\label{eq:recordlaw}
  \PP(h\mid\mathfrak S)=\frac1{Z_{\mathfrak S}}\prod_{\{i,j\}}\iota_{ij}(h_j-h_i)\prod_{i\in\mathbb O}P_{i,0}(h) .
\end{equation}
Here $\mathbb O$ is the set of all $i$ with $\abs i\le6n$, $J_i=0$, that are not exceptional. The first product extends over all pairs with $\abs{i-j}=1$, $\abs i,\abs j\le30n$, and $\iota_{ij}$ is the indicator of \eqref{eq:candidate} for $(i,j)$ and $(j,i)$ and, if $h_j-h_i$ belongs to the record, of the recorded value. For $n<\abs i\le30n$ the heights $h_i$ are fixed. The factor $P_{i,0}$ is a positive function of the differences $h_j-h_{j'}$ with $\abs{j-i},\abs{j'-i}\le2$. For values of these differences that do not occur for any candidate we put $P_{i,0}=1$; this has no influence on \eqref{eq:recordlaw}, because then the first product is zero.
\end{proposition}

\begin{proof}
Let $h$ be the heights, and let $\tilde h$ be another candidate for which the recorded differences are the same. By \cref{lem:repeattrials} the history is also possible for $\tilde h$. So we have to compare the weights \eqref{eq:jointweight} for $h$ and $\tilde h$. All conditions that enter the definition of the record, in particular the sets of special and exceptional indices, are the same for $h$ and $\tilde h$.

If $J_i=j\ge1$, then $\mathsf p_{i,j}$ is determined by $P_{i,j}$ and $P_{i,j-1}$, since there is no final index. By \cref{lem:dependence} these numbers depend only on the differences in the window of radius $j+8$. This window is contained in $\mathsf W_i$. Since $\mathsf W_i$ is connected by nearest-neighbour edges, all differences in $\mathsf W_i$ are recorded. So $\mathsf p_{i,j}$ has the same positive value for $h$ and $\tilde h$. The same is true for $\mathsf p_{i,0}$ if $i$ is exceptional, and for $\mathsf p_{\infty,0}$ by \cref{lem:exterior}. Let $A$ be a failed block. If $\mathsf R_A$ depends on the heights, then by \cref{lem:dependence} $A$ is a near block with number at most $n$ in a column $i$ with $\abs i\le n+6$. This index is special,
and all differences on which $\mathsf R_A$ depends are recorded. For the remaining indices $i\in\mathbb O$ we have $\mathsf p_{i,0}=e^{-\theta_{i,0}}P_{i,0}$, and $\theta_{i,0}$ is determined by the record. So all weights are positive, and up to a common factor they are equal to the second product in \eqref{eq:recordlaw}.
\end{proof}

The factors in \eqref{eq:recordlaw} do not change if the same integer is added to all heights that occur in them, the fixed heights included. The corresponding sets of indices have a diameter of at most four. So the conditional law is a Gibbs measure for an integer-valued field of gradient type with a short range.

\subsection{A common step}
\label{sec:commonstep}

We consider a factor $P_{i,0}$ with $i\in\mathbb O$ and $\abs i\le n$. All columns $j$ with $\abs{j-i}\le10$ are regular, and $s_j\le s_*$. So the window of radius two has a bounded size in units of $\mathsf B$. It is convenient to put it on a periodic lattice. Let $\mathsf q$ be a large integer that depends only on $s_*$ and $D_3$, and let $\mathsf G_i$ be the graph whose vertices are the points of $\mathsf Q_2(i)\cup S_2(i)$ with the vertical coordinate taken modulo $\mathsf q\mathsf B$, with nearest-neighbour edges. Let $\pi$ be the Ising model on $\mathsf G_i$ with coupling $\beta$ and without field. For $a\in\{-1,1\}$ let $\Pi_a$ be the event that the spins are equal to $a$ on
$\mathsf A^+$, equal to $1$ on $\mathsf A^-$ and equal to $1$ on $S_2(i)$. Here $\mathsf A^+$ and $\mathsf A^-$ are cut off as follows. We fix one height $\hat z$ on the periodic lattice whose distance from all platforms and templates in the window is at least $5\mathsf B$; this is possible if $\mathsf q$ is large. We cut the periodic lattice \emph{between} the layers $\hat z$ and $\hat z+1$, where heights are taken modulo $\mathsf q\mathsf B$. Over each column of the window $\mathsf A^+$ extends from its lower face upwards to the layer $\hat z$, and $\mathsf A^-$ extends from its upper face downwards to the layer $\hat z+1$; these two layers are
included. So $\mathsf A^+$ and $\mathsf A^-$ are disjoint, and $\Pi_{-1}$, like $\Pi_1$, has a positive probability. If we compare two situations in which templates or faces are shifted by less than $w$, we use the same cut for both of them.

Let $U$ be a union of some of the templates in the window, and $\zeta\in\{-1,1\}^U$. The probabilities
\begin{equation}\label{eq:leadingq}
  \pi(\sr{U}=\zeta\mid\Pi_a)
\end{equation}
determine $P_{i,0}$. Indeed, in $a_i^{[2]}$ and $b_i^{(l),[2]}$ the vertices above and below the cuts play no role. The periodic lattice has additional edges between the layers $\hat z$ and $\hat z+1$. They join two fixed spins. So for given $a$ they contribute the same factor to the numerator and to the denominator of the conditional probability \eqref{eq:leadingq}, and they cancel. Hence
\[
  a_i^{[2]}=\frac{\pi(T_i^+\cap T_{<i}^+\mid\Pi_1)}{\pi(T_{<i}^+\mid\Pi_1)},\qquad e^{b_i^{(1),[2]}}=\frac{\pi(\sr{T}=[\eta,1]_i\mid\Pi_1)}{\pi(\sr{T}=[\eta,1]_{<i}\mid\Pi_1)},
\]
where only the templates in the window are meant, and similar formulas hold for the other two terms; for $b_i^{(3),[2]}$ one has to take $\Pi_{-1}$. So $P_{i,0}$ is a product of eight probabilities of the form \eqref{eq:leadingq} with exponents $\pm1$ and $\pm\frac12$.

If the height $h_j$ changes by $t$, then the template $T_j$ with the spins on it is shifted, and also the faces of $\mathsf A^\pm$ over $\mathsf C_j$. We first study the shift of the template. The probabilities \eqref{eq:leadingq} can be extremely small, and there is no reason why a shift by one lattice spacing should be harmless: on small scales the spins on $T_j$ may be in an unusual position with respect to its surroundings. We show that for every $\beta$ close to $\beta_c$ there is a \emph{fixed} $t$ that works in all cases. This is a consequence of a compactness argument.

\begin{lemma}[Common step]\label{lem:commonstep}
For every $\alpha>0$ and $K$ there is an integer $t_0$ such that for all $\beta>\beta_c$ sufficiently close to $\beta_c$ there is $t\in\{1,\dots,t_0\}$ with the following property. Consider a window and a template $T_j\subseteq U$ as above. Let $U'$ and $\zeta'$ arise from $U$ and $\zeta$ if $T_j$ and the spins on it are shifted vertically by $t$ or by $-t$. Then
\begin{equation}\label{eq:commonstep}
  \bigl|\log\pi(\sr{U'}=\zeta'\mid\Pi_a)-\log\pi(\sr{U}=\zeta\mid\Pi_a)\bigr|\le\alpha .
\end{equation}
This is also true if the displacements $g_l^\pm$ in the definition of $\mathsf A^\pm$ are replaced by arbitrary integers $\gamma_l^\pm$ with $w/20\le\gamma_l^\pm\le w/4$.
\end{lemma}

\begin{proof}
We write $\mathsf T_s$ for the shift by $s$ in the vertical direction. The law $\pi$ is invariant under $\mathsf T_s$.

\step{Two sections} After a shift of the whole configuration we may assume that $i=0$ and that the lower face of $T_j$ has a fixed height. Then there is only a bounded number of possibilities for the set $T_j$: the horizontal position relative to $i$, and the height, which is determined by $(v_j^+-v_j^-)/\mathsf B\in\{1,\dots,s_*\}$. Fix one of them, and let $\mathsf D_1$ and $\mathsf D_2$ be the inner boundaries of the boxes of all points with distance at most $w/100$ and $w/50$ from $T_j$. Let $\mathbb A$ be the set of all events that specify the spins on a set inside $\mathsf D_1$ which has distance at least $w/200$ from $\mathsf D_1$. Let
$\mathbb B$ be the set of all events that specify the spins on a set outside the box of $\mathsf D_2$ which has distance at least $w/200$ from $\mathsf D_2$. By \cref{lem:geometry}\ref{ge:regular} the event $\cA=\{\sr{T_j}=\zeta|_{T_j}\}$ belongs to $\mathbb A$, and the event $\cB=\{\sr{U\setminus T_j}=\zeta|_{U\setminus T_j}\}\cap\Pi_a$ belongs to $\mathbb B$. This remains true after shifts by at most $w/500$; see \cref{fig:sections}.

For $\cA\in\mathbb A$ and $\cB\in\mathbb B$ let
\begin{equation}\label{eq:kAB}
  \mathsf k(\cA,\cB)=\frac{\pi(\cA\cap\cB)}{\pi(\cA)\,\pi(\cB)} .
\end{equation}
Let $\pi_1,\pi_2$ be the laws of $\sr{\mathsf D_1}$ and $\sr{\mathsf D_2}$, and let
\[
  \mathsf a(x)=\frac{\pi(\cA\mid\sr{\mathsf D_1}=x)}{\pi(\cA)},\quad\mathsf b(y)=\frac{\pi(\cB\mid\sr{\mathsf D_2}=y)}{\pi(\cB)},\quad\mathsf t(x,y)=\frac{\pi(\sr{\mathsf D_1}=x,\sr{\mathsf D_2}=y)}{\pi_1(x)\,\pi_2(y)} .
\]
Given the spins on both sections, the events $\cA$ and $\cB$ are independent, and the conditional probability of each of them depends only on the nearer section. Hence
\begin{equation}\label{eq:sectionformula}
  \mathsf k(\cA,\cB)=\sum_{x,y}\pi_1(x)\,\pi_2(y)\,\mathsf a(x)\,\mathsf t(x,y)\,\mathsf b(y)=\langle\mathsf a,\mathsf t\,\mathsf b\rangle_{L^2(\pi_1)},
\end{equation}
where $\mathsf t$ also denotes the integral operator from $L^2(\pi_2)$ to $L^2(\pi_1)$ with this kernel. By \cref{cor:K1} the functions $\mathsf a$, $\mathsf b$ and $\mathsf t$ are bounded by a constant $C_2$, and $\mathsf k(\cA,\cB)\ge1/C_2$. Here we use that all sets inside $\mathsf D_2$ have a diameter of at most $C_KR$ and that all distances are at least $cR$. So $C_2$ depends on $K$ and $s_*$, but neither on $\beta$ nor on the events.

\step{Compactness} For $\cB,\cB'\in\mathbb B$ put
\[
  \varrho(\cB,\cB')=\sup_{\cA\in\mathbb A}\abs{\mathsf k(\cA,\cB)-\mathsf k(\cA,\cB')}\le C_2\norm{\mathsf t(\mathsf b-\mathsf b')}_{L^2(\pi_1)} .
\]
Let $\kappa>0$. We claim that $\mathbb B$ can be divided into at most $M=M(\kappa,C_2)$ classes in which any two elements have distance $\varrho(\cB,\cB')\le\kappa$. Indeed, the sum of the squares of the singular values of $\mathsf t$ is equal to the integral of $\mathsf t(x,y)^2$ with respect to $\pi_1\otimes\pi_2$ and hence at most $C_2^2$. So there is an operator of rank $l$ whose distance from $\mathsf t$ in the operator norm is at most $C_2/\sqrt l$, and it maps the ball of radius $C_2$ into a ball of radius $C_2^2$ in a space of dimension $l$. We choose $l$ large, depending on $\kappa$ and $C_2$, and divide the last ball into finitely many sets of small diameter.

In each class that contains an event of the form considered in the lemma we choose one such event. These representatives are denoted by $\cB_1,\dots,\cB_{M'}$; here we collect the representatives for all possible sets $T_j$. The number $M'$ may depend on $\beta$, but it is at most $\bar M$, where $\bar M$ is the product of $M$ and of a bound for the number of possible sets $T_j$. So $\bar M$ does not depend on $\beta$.

\step{Pigeonhole principle} For an integer $s\ge0$ consider the vector whose components are the classes of $\mathsf T_{-s}\cB_1,\dots,\mathsf T_{-s}\cB_{M'}$. The number of possible vectors is at most $M^{M'}\le t_0\coloneqq M^{\bar M}$. Let $\beta$ be so close to $\beta_c$ that $w\ge10^3(t_0+1)$. Then the vectors are defined for $0\le s\le t_0$, and there are two numbers $0\le s_1<s_2\le t_0$ with the same vector. Put $t=s_2-s_1$. By the invariance of $\pi$
\begin{align*}
  \mathsf k(\mathsf T_t\cA,\cB_l)-\mathsf k(\cA,\cB_l)&=\mathsf k(\mathsf T_{-s_1}\cA,\mathsf T_{-s_2}\cB_l)-\mathsf k(\mathsf T_{-s_1}\cA,\mathsf T_{-s_1}\cB_l),\\
  \mathsf k(\mathsf T_{-t}\cA,\cB_l)-\mathsf k(\cA,\cB_l)&=\mathsf k(\mathsf T_{-s_2}\cA,\mathsf T_{-s_1}\cB_l)-\mathsf k(\mathsf T_{-s_2}\cA,\mathsf T_{-s_2}\cB_l).
\end{align*}
Both right sides have modulus at most $\kappa$. Let $\cB$ be the event in the lemma and $\cB_l$ the representative of its class. If we replace $\cB$ by $\cB_l$, each term changes by at most $\kappa$. So
\[
  \abs{\mathsf k(\mathsf T_{\pm t}\cA,\cB)-\mathsf k(\cA,\cB)}\le3\kappa .
\]

\step{Conclusion} The quotient of the two probabilities in \eqref{eq:commonstep} is $\mathsf k(\mathsf T_{\pm t}\cA,\cB)/\mathsf k(\cA,\cB)$, because $\pi(\mathsf T_{\pm t}\cA)=\pi(\cA)$. Since $\mathsf k\ge1/C_2$, the claim follows if $\kappa$ is sufficiently small, depending on $\alpha$ and $C_2$.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-sections}
\caption{The proof of \cref{lem:commonstep}. \textup{(a)} The sections $\mathsf D_1$ and $\mathsf D_2$ separate the template $T_j$ from all other fixed spins. \textup{(b)} After a small shift of $T_j$ we can still use the same sections. The dependence between the inner and the outer event is described by a Hilbert--Schmidt operator whose norm is bounded uniformly in $\beta$.}
\label{fig:sections}
\end{figure}

\paragraph{Moving the faces of the solid sets}
Now we study the effect of moving the faces of $\mathsf A^+$ and $\mathsf A^-$, while the templates remain at their places. This is the reason for the random displacements $g_l^\pm$. Consider a window as above, but now only under the assumption that $v_l^+-v_l^-\le s_*\mathsf B$ for all $\abs{l-i}\le2$. We use the definition of $\mathsf A^\pm$ and of the templates as if all columns in the window were regular. For a vector $\gamma=(\gamma_l^+,\gamma_l^-)_{\abs{l-i}\le2}$ of integers let $\Pi_a(\gamma)$ be the event $\Pi_a$, if the solid sets in the column $l$ begin at the heights $v_l^++\gamma_l^+$ and $v_l^--\gamma_l^-$. Let
\[
  U_0=\bigcup_{\abs{l-i}\le2}\bigl\{x\in\mathsf C_l:\dist(x,\Z^2\setminus\mathsf C_l)\ge w/4\bigr\}\times\bigl([v_l^-+w/10,\ v_l^+-w/10]\cap\Z\bigr).
\]
This set contains all templates in the window, also after a shift by at most $t_0$.

\begin{lemma}[Moving the faces]\label{lem:faces}
Let $t_0$ be a positive integer, and let $w\ge10^3t_0$. For $g=(g_l^+,g_l^-)_{\abs{l-i}\le2}$ with components in $\{\ceil{w/16},\dots,\floor{w/8}\}$ let $\mathsf O_i(g)$ be the supremum of
\[
  \bigl|\log\pi(\sr{U}=\zeta\mid\Pi_a(\gamma))-\log\pi(\sr{U}=\zeta\mid\Pi_a(\gamma'))\bigr|
\]
over $a\in\{-1,1\}$, all sets $U\subseteq U_0$, all $\zeta\in\{-1,1\}^U$ and all $\gamma,\gamma'$ whose components differ from those of $g$ by at most $t_0$. If the components of $g$ are independent and uniformly distributed on $\{\ceil{w/16},\dots,\floor{w/8}\}$, then
\begin{equation}\label{eq:faces}
  \E\,\mathsf O_i(g)\le C_K\,\frac{t_0}{w} .
\end{equation}
\end{lemma}

\begin{proof}
Fix $a$. If a component of $\gamma$ is changed by one, then either pins with the value $1$ are added or removed, or pins with the value $-1$ are added or removed. We give a sign to each component such that an increase of the signed component adds pins with the value $1$ or removes pins with the value $-1$. An increase of $\gamma_l^+$ or $\gamma_l^-$ always removes pins. So the components $\gamma_l^-$ get the sign minus, and the components $\gamma_l^+$ get the sign minus if $a=1$ and the sign plus if $a=-1$. Let $\gamma\preceq\gamma'$ mean that no signed component of $\gamma'$ is smaller than that of $\gamma$.

Let $\gamma\preceq\gamma'$. The density of the law of $\sr{U_0}$ under $\pi(\,\cdot\mid\Pi_a(\gamma'))$ with respect to the law under $\pi(\,\cdot\mid\Pi_a(\gamma))$ is a nondecreasing function of $\sr{U_0}$. To see this, consider a single change. If a vertex $x$ with $\sigma_x=1$ is added, then the density is proportional to the conditional probability of $\{\sigma_x=1\}$ given $\sr{U_0}$ and the other pins, and this is nondecreasing by \ref{I-FKG}. If a vertex with $\sigma_x=-1$ is removed, then the density is proportional to the reciprocal of the conditional probability of $\{\sigma_x=-1\}$. So with
\[
  f_\pm(\gamma)=\log\pi(\sr{U_0}=\pm1\mid\Pi_a(\gamma))
\]
the logarithm of the density takes values between $f_-(\gamma')-f_-(\gamma)\le0$ and $f_+(\gamma')-f_+(\gamma)\ge0$. The quotient of the probabilities of $\{\sr{U}=\zeta\}$ is a mean value of the density. So its logarithm lies between the same bounds.

Let $g^{\min}$ and $g^{\max}$ be the smallest and the largest vector, with respect to $\preceq$, among those whose components differ from the components of $g$ by at most $t_0$. We compare $\gamma$ and $\gamma'$ with $g^{\min}$ and obtain
\[
  \mathsf O_i(g)\le\max_a\bigl(f_+(g^{\max})-f_+(g^{\min})+f_-(g^{\min})-f_-(g^{\max})\bigr) .
\]
By \cref{cor:K1} the probability $\pi(\sr{U_0}=\pm1\mid\Pi_a(\gamma))$ differs from $\pi(\sr{U_0}=\pm1)$ by a factor between $C_K^{-1}$ and $C_K$, for all $\gamma$ that occur. So the oscillation of $f_\pm$ is at most $C_K$. We write $f_\pm(g^{\max})-f_\pm(g^{\min})$ as a sum over the components: one component after the other is changed from its value in $g^{\min}$ to its value in $g^{\max}$. If $u$ is the corresponding component of $g$, these values are $u-t_0$ and $u+t_0$ if the sign of the component is plus, and $u+t_0$ and $u-t_0$ if it is minus. So each term has the modulus $\abs{f(u+t_0)-f(u-t_0)}$, where $f$ is $f_\pm$ as a function of this component. This function is monotone. It depends on the other components of $g$, and they are independent of $u$.

Let $f$ be a monotone function on an interval with $q$ elements, extended by $t_0$ elements on both sides. We write $f(u+t_0)-f(u-t_0)$ as a sum of $2t_0$ increments. Each increment of $f$ occurs for at most $2t_0$ values of $u$. So the mean of $\abs{f(u+t_0)-f(u-t_0)}$ over the uniform distribution on the interval is at most $2t_0/q$ times the oscillation of $f$. Hence each
component contributes at most $C_Kt_0/w$ to the mean. There are fifty components and two values of $a$.
\end{proof}

\subsection{Exceptional places and the result of the construction}
\label{sec:sparse}

Let $\mathsf E=\mathsf E(\mathfrak S)$ be the set of all $i$ with $\abs i\le n/2$ whose distance from a frozen window is at most one. This set is determined by the record. It contains all exceptional indices $i$ with $\abs i\le n/2$, but in general it is larger.

\begin{proposition}[Sparse exceptional set]\label{prop:sparse}
Let $s_*$ be a sufficiently large constant. If $K$ is large, there are an event $\cG_3\subseteq\cG_2$ and a list $\cL_3$ which is $cK$-sparse on $\cG_3$, such that $\PP(\cG_3^c)$ is negligible, and on $\cG_3$ the record is admissible and every element of $\mathsf E$ belongs to a square of the list $\cL_3$.
\end{proposition}

\begin{proof}
Let $\cG_3$ be the intersection of $\cG_2$ with the event that there is no final index. By \cref{prop:unsealed} and \eqref{eq:si}, on $\cG_2$
\begin{equation}\label{eq:spanbound}
  s_i\le C(1+e_i(\cL_2))\qquad(\abs i\le15n) .
\end{equation}
Let $s_*$ be larger than twice this constant. If $i$ is exceptional, then there is an index $j$ with $\abs{j-i}\le24$ and $e_j(\cL_2)\ge1$, by \eqref{eq:spanbound} or by \cref{prop:unsealed}\ref{us:unsealed}. So $i$ and all points at distance at most $20$ from $i$ belong to a square of a fixed multiple of $\cL_2$.

Consider the random indices. Let $C_6,c_6$ be the constants in \eqref{eq:Pijerror}. Given all other data, the indices $J_i$ are independent, and by \cref{lem:expansion}
\begin{equation}\label{eq:indextail}
  \PP(J_i\ge j\mid\text{other data})\le CN_i\,e^{-c_6jK}\qquad(j\ge1).
\end{equation}
Let $q_i=\frac2{c_6K}\log(CN_i)$ with this constant $C$, and let $\cL_J$ be the list of all pairs $(i,M_6J_i)$ with $\abs i\le6n$ and $J_i>q_i$, where $M_6$ is a large integer. For $j>q_i$ the right side of \eqref{eq:indextail} is at most $e^{-c_6jK/2}$. By the independence $\cL_J$ is $cK$-sparse on $\cG_2$. The frozen window $\mathsf W_i$ and its neighbourhood are covered by the square of $(i,M_6J_i)$.

Let $1\le J_i\le q_i$. Then $CN_i\ge e^{c_6K/2}$. By \eqref{eq:Ni} and \eqref{eq:spanbound} there is $j$ with $\abs{j-i}\le2$ and
\[
  CK^3\bigl(1+e_j(\cL_2)\bigr)\ge N_i\ge ce^{c_6K/2} .
\]
If $K$ is large, we get $e_j(\cL_2)\ge1$ and $J_i\le q_i\le C\bigl(1+\log(1+e_j(\cL_2))\bigr)\le Ce_j(\cL_2)$. So $\mathsf W_i$ and its neighbourhood are covered by a square of a fixed multiple of $\cL_2$. We take for $\cL_3$ the union of $\cL_J$ and a multiple of $\cL_2$.
\end{proof}

\paragraph{The result of the construction}
We collect what we need for the reconstruction theorem. By the definition of the record the conditional law of the heights refers to the original probability space. It is possible that the shell record is not defined or that the record is not admissible. In this case we give the record a default value $\dagger$, and if $h_i$ is not defined by \eqref{eq:hi}, we put $h_i=0$. So $\mathfrak S$ and $h$ are defined on the whole probability space. The list $\cL_3$ is useful only on the event $\cG_3$, which is not determined by the record. On this event the record is admissible. So we consider a pair $(\mathfrak S',\cL')$ with the conditional law of $(\mathfrak S,\cL_3)$ given $\cG_3$. Let $\PP'$ be its law. Given $(\mathfrak S',\cL')$, let $h'$ have the law $\PP(h\in\cdot\mid\mathfrak S)$ at $\mathfrak S=\mathfrak S'$. So we do not condition the heights on $\cG_3$, and $h'$ still has the product form \eqref{eq:recordlaw}. For every function $F\ge0$ of the record and the heights we have
\begin{equation}\label{eq:comparisonlaw}
  \E'F(\mathfrak S',h')=\E\Bigl[\frac{\PP(\cG_3\mid\mathfrak S)}{\PP(\cG_3)}\,\E\bigl[F(\mathfrak S,h)\bigm|\mathfrak S\bigr]\Bigr]\le\frac{\E F(\mathfrak S,h)}{\PP(\cG_3)} .
\end{equation}

\begin{proposition}[Result of the construction]\label{prop:hypotheses}
Let $\eps_1,\rho_1,q_1\in(0,1)$. There are $K$ and $\beta_1>\beta_c$ such that for every $\beta\in(\beta_c,\beta_1)$ there is an integer $t\ge1$ with the following properties for all sufficiently large $N$.
\begin{enumerate}[label=\textup{(\alph*)},ref=(\alph*)]
\item\label{hy:close} The total variation distance between the laws of $\mathfrak S'$ and $\mathfrak S$ is negligible.
\item\label{hy:product} Given $\mathfrak S'$, the law of $h'=(h'_i)_{\abs i\le n}$ has the form \eqref{eq:recordlaw}. So its probability mass is proportional to a product of nonnegative functions, each of which depends on the heights with indices in a set of diameter at most four and does not change if an integer is added to all these heights. Here the fixed heights $h_i$ with $n<\abs i\le30n$ are included: if such a height occurs in a function, it has to be shifted together with the other ones.
\item\label{hy:list} The set $\mathsf E(\mathfrak S')$ is covered by the squares of $\cL'$, and for all different pairs $(z_l,d_l)$
\[
  \PP'\bigl((z_l,d_l)\in\cL'\text{ for all }l\bigr)\le\rho_1^{\sum_ld_l} .
\]
\item\label{hy:shift} Let $\psi(h)=\PP(h\mid\mathfrak S')^{1/2}$, and let $\cE_i$ be the event that
\[
  \max_\pm\Bigl|\frac{\psi(h'\pm t\indic{\{i\}})}{\psi(h')}-1\Bigr|>\eps_1 .
\]
For every nonempty set $F\subset\mathbb I_{n/2}$ whose points have mutual distances larger than $20$
\[
  \PP'\bigl(i\notin\mathsf E(\mathfrak S')\text{ and }\cE_i\text{ occurs for all }i\in F\bigr)\le q_1^{\abs F} .
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Part \ref{hy:close} is clear, since $\PP(\cG_3^c)$ is negligible. Part \ref{hy:product} is \cref{prop:recordlaw}. By \cref{prop:sparse} the probability in \ref{hy:list} is at most $2\exp(-cK\sum_ld_l)$, and this is smaller than $\rho_1^{\sum_l d_l}$ if $K$ is large. Now $K$ is fixed.

For \ref{hy:shift} let $\alpha>0$ be so small that $e^{125\alpha}-1\le\eps_1$, and let $t_0$ and $t$ be the numbers of \cref{lem:commonstep}. Consider $i\notin\mathsf E(\mathfrak S')$ with $\abs i\le n/2$, and let $\tilde h=h'\pm t\indic{\{i\}}$. No recorded difference involves the index $i$. Suppose that $\tilde h$ satisfies \eqref{eq:candidate}. Then by \eqref{eq:recordlaw}
\[
  \log\frac{\PP(\tilde h\mid\mathfrak S')}{\PP(h'\mid\mathfrak S')}=\sum_{j\in\mathbb O,\,\abs{j-i}\le2}\bigl(\log P_{j,0}(\tilde h)-\log P_{j,0}(h')\bigr) .
\]
Each $P_{j,0}$ is a product of eight probabilities of the form \eqref{eq:leadingq}, and the sum of the moduli of the exponents is five. In the window with the centre $j$ we have to shift the faces of the solid sets and the template over $\mathsf C_i$ by $\pm t$. First we shift the faces. This means that $(g_i^+,g_i^-)$ is replaced by $(g_i^+\pm t,g_i^-\mp t)$, while the platforms remain at their places. By the definition of $\mathsf O_j(g)$ the logarithm of each probability changes by at most $\mathsf O_j(g)$. Then we shift the template, and by \cref{lem:commonstep} the change is at most $\alpha$. Since there are at most $25$ windows, the
last sum has modulus at most $125(\alpha+\max_j\mathsf O_j(g))$. If $\mathsf O_j(g)\le\alpha$ for all $j\in\mathbb O$ with $\abs{j-i}\le2$, then $\abs{\log(\psi(\tilde h)/\psi(h'))}\le125\alpha$, and the quotient for $\tilde h$ in the definition of $\cE_i$ differs from one at most by $\eps_1$.

In order to estimate the probability in \ref{hy:shift} we return to the original variables $(\sigma,\omega,\vartheta,g)$. We define two kinds of events on the whole original probability space; it is not assumed that the record is admissible.
\begin{itemize}
\item $\mathcal O_i$ is the event that there is $j$ with $\abs{j-i}\le2$ such that the platforms $v_l^\pm$ are defined and $v_l^+-v_l^-\le s_*\mathsf B$ for all $\abs{l-j}\le2$, and $\mathsf O_j(g)>\alpha$. Here $\mathsf O_j(g)$ is computed with these platforms and with a cut that is chosen as a function of them. If the platforms are not defined, $\mathcal O_i$ does not occur.
\item $\mathcal P_i$ is the event that there is $j$ with $\abs{j-i}=1$ such that the residue of $\vartheta_j-\vartheta_i$ modulo $\mathsf B$ belongs to $\{0,\dots,t\}\cup\{\mathsf B-t,\dots,\mathsf B-1\}$.
\end{itemize}
Suppose that the record $\mathfrak S$ is admissible, that $i\notin\mathsf E(\mathfrak S)$, and that $\cE_i$ occurs for $(\mathfrak S,h)$ in place of $(\mathfrak S',h')$. Then $\mathcal O_i$ or $\mathcal P_i$ occurs. To see this let $\tilde h=h\pm t\indic{\{i\}}$ be a configuration for which the quotient in the definition of $\cE_i$ differs from one by more than $\eps_1$. If $\tilde h$ does not satisfy \eqref{eq:candidate}, then for some $j$ with $\abs{j-i}=1$ one of the two numbers $\floor{(h_j-h_i)/\mathsf B}$ and $\floor{(h_i-h_j)/\mathsf B}$ changes if $h_i$ is replaced by $h_i\pm t$. Since
$h_i\equiv\vartheta_i$ and $h_j\equiv\vartheta_j$ modulo $\mathsf B$, this implies $\mathcal P_i$. If $\tilde h$ satisfies \eqref{eq:candidate}, then by the preceding calculation $\mathsf O_j(g)>\alpha$ for some $j\in\mathbb O$ with $\abs{j-i}\le2$. Since $j$ is not exceptional, $\mathcal O_i$ occurs.

We use \eqref{eq:comparisonlaw} for the indicator function of the event in \ref{hy:shift}, multiplied by the indicator function of $\{\mathfrak S\ne\dagger\}$; this factor changes nothing, because $\mathfrak S'\neq\dagger$. Since $\PP(\cG_3)\ge\frac12$, the probability in \ref{hy:shift} is at most
\[
  2\sum_{F'\subseteq F}\PP\bigl(\mathcal P_i\text{ for all }i\in F',\ \mathcal O_i\text{ for all }i\in F\setminus F'\bigr).
\]
Let $F'$ be given. We first take the conditional expectation given $(\sigma,\omega,\vartheta)$. Then the platforms and the events $\mathcal P_i$ are fixed, and the events $\mathcal O_i$ for different $i\in F$ are independent, because they depend on displacements in disjoint sets of columns. By \eqref{eq:faces} and Markov's inequality each of them has conditional probability at most $C_Kt_0/(\alpha w)$, whatever $(\sigma,\omega,\vartheta)$ is. After that we take the expectation over the offsets. The events $\mathcal P_i$ depend on disjoint sets of offsets, and each of them has probability at most $Ct_0/\mathsf B$. It is not
necessary that the two kinds of events are independent of each other. So the sum is at most
\[
  2\Bigl(\frac{Ct_0}{\mathsf B}+\frac{C_Kt_0}{\alpha w}\Bigr)^{\abs F} .
\]
If $\beta$ tends to $\beta_c$, then $R$, $\mathsf B$ and $w$ tend to infinity, whereas $t_0$, $\alpha$ and $K$ are fixed. This proves \ref{hy:shift}.
\end{proof}

This is the place where we use that $\beta$ is so close to $\beta_c$ that $R$ is much larger than $t_0$. Then the step $t\le t_0$ is small compared with $w=\floor{\delta R}$ and with $\mathsf B=KR$. So the faces of the solid sets can be moved by $t$ with a small effect (\cref{lem:faces}), and \eqref{eq:candidate} remains true if a given height is shifted by $\pm t$, in both cases except with a small probability. For the templates we do not claim that every small step has a small effect; there we only know that a suitable $t$ exists (\cref{lem:commonstep}).

The product form in \ref{hy:product} holds for every admissible record. But there are admissible records for which the conditional law of the heights does not satisfy the estimate in \ref{hy:shift}. So the average over the record cannot be omitted there. To see this, let $i$ and $j$ be neighbours with $\abs i,\abs j\le n$, and suppose that the shell record is defined. Since $h_i\equiv\vartheta_i$ and $h_j\equiv\vartheta_j$ modulo $\mathsf B$, the offsets of these two columns are equal if and only if $k_{ij}+k_{ji}=0$. Two offsets are equal with probability $1/\mathsf B$. This number does not depend on $N$, and $\PP(\cG_3^c)$ is negligible. So for large $N$ there are admissible records with this property. For such a record the difference $h_j-h_i$ is determined by \eqref{eq:candidate}, and it is not possible to shift only one of the two heights. If all offsets are equal, then the record even determines all heights. This is possible for an admissible record with $\mathsf E(\mathfrak S)=\emptyset$. Indeed, with a positive probability all offsets are equal to one, $\sigma=1$ on $\{z\le0\}$ and $\sigma=-1$ on $\{z\ge1\}$, all edges between equal spins are open, and $J_i=0$ for all $i\in\mathbb J$; note that $\mathsf p_{i,0}>0$. Then $h_i=1-3\mathsf B$ and $v_i^\pm=1\pm(9+D_4)\mathsf B$ for $\abs i\le30n$. Moreover, in the notation of \cref{sec:trialsdef}, $\tau=1$ on all boxes $D_A$, and no trial changes this. So all trials are successful with probability one, and all spans are equal to $2D_4+D_3+22$. We may assume that $s_*$ is larger than this number. So the record is admissible, and there are no frozen windows. Given this record no height can be shifted, and all events $\cE_i$ have probability one. We only claim that the record is admissible, and not that it has a positive probability under $\PP'$.

The restriction to $i\notin\mathsf E(\mathfrak S')$ cannot be omitted either. Let $\abs j\le n/2$ and $1\le l\le m$. We fix all data that are given in \cref{sec:indices} before the indices are chosen: the shell record, the heights, the displacements, the history and the spins on $T$. The shell record has to be safe and the history confined, but we do not condition on $\cG_3$. By \eqref{eq:expansion} and \eqref{eq:Pijerror} the conditional probability of $\{J_j\ge l\}$, given these data, is equal to
\[
  1-e^{-\theta_{j,l-1}}\,\frac{P_{j,l-1}}{P_j}\ge1-e^{-d_{j,l-1}/2}\ge e^{-c_6lK}
\]
if $K$ is large. The last inequality follows from $1-e^{-y}\ge\frac12\min(y,1)$ for $y\ge0$, because $N_j\ge C_5K^3$. The lower bound depends neither on the data nor on $\beta$. Now let $K$, $\beta$ and $l$ be fixed, and let $N$ be large. On $\cG_3$ the shell record is safe and the history is confined, and $\PP(\cG_3^c)$ is negligible. So for the record $\mathfrak S'$ the event $\{J_j\ge l\}$ has probability at least $e^{-c_6lK}-N^{-c}$.

If $J_j\ge l$, then the record determines all differences of the heights in the frozen window $\mathsf W_j$, and every index in $\mathsf W_j$ has a neighbour in $\mathsf W_j$. So none of these heights can be shifted alone, however large $R$ is: for $i\in\mathsf W_j$ with $\abs i\le n/2$ we have $\psi(h'\pm t\indic{\{i\}})=0$, and $\cE_i$ occurs. The case $l=1$ shows that, for fixed $K$, the probability that a given height cannot be shifted alone does not tend to zero as $\beta\downarrow\beta_c$. For general $l$ let $F$ be the set of all $i\in\mathbb I_{n/2}$ with $\abs{i-j}\le l$ and $i-j\in21\,\Z^2$. It does not depend on the configuration, and its points have mutual distances larger than $20$. Since $\abs j\le n/2$ and $l\le n/2$, one of the four squares with side length $l$ and corner $j$ is contained in $\mathbb I_{n/2}$. So $F$ has at least $(l/21)^2$ elements. If $J_j\ge l$, then $F\subset\mathsf W_j$. Hence with probability at least $e^{-c_6lK}-N^{-c}$ the events $\cE_i$ occur for all $i\in F$. We choose first $l$ such that $q_1^{(l/21)^2}<\frac12e^{-c_6lK}$, and then $N$ large. So without the restriction the estimate in \ref{hy:shift} would be false for $F$.

\begin{remark}[Order of the constants]\label{rem:constants}
The constants are chosen in the following order. First the absolute constants of \cref{sec:nearcritical} and of \cref{part:geometry} are fixed. The constants $\delta$, $D_1,\dots,D_4$, $s_*$ and the power of two $s_0$ of \cref{sec:failures} are also absolute, and so are the integers by which the squares of the lists are multiplied. The numbers $\eps_1,\rho_1,q_1$ will be determined by the reconstruction theorem. Then $K$ is chosen large, then $\alpha$ small, then $t_0$ is determined, and then $\beta_1$ is chosen close to $\beta_c$. The step $t$ depends on $\beta$. Finally $N$ is large, depending on $\beta$.
\end{remark}

\subsection{From heights to charges}
\label{sec:charges}

For every admissible record, the conditional law of the heights is a Gibbs measure on integer-valued functions with factors of short range. Let $\psi$ be the square root of its probability mass function. The estimate for shifts is a different kind of statement: it refers to the joint law of the record and the heights. Let $\mathsf E$ be the set of the places near a frozen window, as in \cref{sec:sparse}. By \cref{prop:hypotheses}\ref{hy:shift} it is unlikely under this law that a given place lies outside $\mathsf E$ and that $\psi$ changes by a factor far from one if the height at this place is shifted by $t$ or by $-t$. We want to conclude that the height $h_0$ is not concentrated on a few values, again on average over the record.

Such a statement is plausible. Suppose for a moment that the heights are real numbers, and let $h$ be the Gaussian field on the square $\{x\in\Z^2:\abs x\le n\}$ whose density is proportional to $\exp(-\frac{\kappa}2\sum_{x\sim y}(h_x-h_y)^2)$ with a small number $\kappa>0$. Here we put $h_x=0$ for $\abs x>n$, and the sum extends over all pairs of neighbours that meet the square. Then the variance of $h_0$ is of order $\kappa^{-1}\log n$. Let $\psi$ be the square root of the density, and let $\hat\psi$ be its Fourier transform. The function $\abs{\hat\psi}^2$ is, up to a factor, the density of another Gaussian field $Q$, and its covariance is proportional to the inverse covariance of $h$, that is, to the discrete Laplacian. If the characters are $e^{2\pi\mathrm ih\cdot q}$ as below, then for every function $f$ that vanishes for $\abs x>n$
\[
  \E\Bigl[\Bigl(\sum_xf(x)\,Q_x\Bigr)^2\Bigr]=\frac\kappa{16\pi^2}\sum_{x\sim y}\bigl(f(x)-f(y)\bigr)^2 .
\]
So $Q$ looks like a collection of random charges with mean zero that screen each other. For instance, the total charge in a large square has only a variance of the order of the length of the boundary. But we need the identity for more general functions. Let $f(0)=1$, and let $f$ decrease to zero on a logarithmic scale, as in \cref{sec:toymodel}. Then the right side is at most of order $\kappa/\log n$. This means that the charge $Q_0$ at the origin can be predicted from the charges in $\{0<\abs x\le n\}$, namely by $-\sum_{x\ne0}f(x)Q_x$, with an error of this order in mean square. By the uncertainty principle $h_0$ has a variance of order at least $\kappa^{-1}\log n$. The \emph{reconstruction theorem} below says that a fact of this kind is true in great generality. It concerns random variables $Q_x$ with values in the circle which have a symmetry property and are small except at a sparse set; for such variables one can predict $2Q_0$.

\paragraph{The reconstruction theorem}
Let $\mathbb T=\R/\Z$, and for $q\in\mathbb T$ let $\norm q$ be its distance from zero. We consider random variables $Q_x$, $x\in\Z^2$, with values in $\mathbb T$, and additional random data $\mathfrak D$; the latter may be an arbitrary random variable. For a function $f:\Z^2\to\Z$ with finite support let
\begin{equation}\label{eq:Qf}
  Q(f)=\sum_xf(x)\,Q_x\in\mathbb T .
\end{equation}
In this subsection let $B_s(x)=\{y\in\Z^2:\abs{x-y}\le s\}$. Let $\mathsf a\ge1$ be an integer. Functions $f_1,\dots,f_r:\Z^2\to\Z$ with finite support are called \emph{$\mathsf a$-separated} if for every square $B_{\mathsf a}(x)$, $x\in\Z^2$, at most one of them is not constant on this square. We consider the following two properties.

\begin{enumerate}[label=(Q\arabic*),ref=(Q\arabic*),leftmargin=3.2em]
\item\label{Q-sign} \emph{Changes of sign.} For all $\mathsf a$-separated functions $f_1,\dots,f_r$ and all $\epsilon_1,\dots,\epsilon_r\in\{-1,1\}$ the vectors $(Q(f_1),\dots,Q(f_r))$ and $(\epsilon_1Q(f_1),\dots,\epsilon_rQ(f_r))$ have the same law in $\mathbb T^r$. This is true conditionally on $\mathfrak D$.
\item\label{Q-sparse} \emph{Sparse defects.} The data $\mathfrak D$ determine a list $\cL$ of pairs $(z,d)$ with $z\in\Z^2$ and $d\in\{1,2,\dots\}$. Let $\mathsf E_{\cL}$ be the union of the squares $B_d(z)$ with $(z,d)\in\cL$. There are numbers $\kappa,\varrho>0$ such that for all different pairs $(z_1,d_1),(z_2,d_2),\dots$ and all points $x_1,\dots,x_j$ with mutual distances larger than $\mathsf a$
\begin{equation}\label{eq:Qsparse}
  \PP\bigl((z_i,d_i)\in\cL\text{ for all }i,\ x_l\notin\mathsf E_{\cL}\text{ and }\norm{Q_{x_l}}>\kappa\text{ for all }l\bigr)\le\varrho^{\,j+\sum_id_i} .
\end{equation}
Each of the two families may be empty.
\end{enumerate}

\begin{theorem}[Reconstruction {\cite[Theorem~8.4 and Remark~8.5, pp.~95--96 of version~2]{PercolationPaper}}]\label{thm:reconstruction}
For every integer $\mathsf a\ge1$ there are $\kappa_{\mathsf a},\varrho_{\mathsf a}>0$ and $C_{\mathsf a}$ with the following property. Suppose that \ref{Q-sign} and \ref{Q-sparse} hold with $\kappa=\kappa_{\mathsf a}$ and $\varrho=\varrho_{\mathsf a}$. Then for every $n\ge2$ there is a measurable function $g_n$ of the variables $Q_x$, $0<\abs x\le n$, with $\abs{g_n}=1$ and
\begin{equation}\label{eq:reconstruction}
  \E\bigl|g_n-e^{4\pi\mathrm iQ_0}\bigr|^2\le\frac{C_{\mathsf a}}{\log n} .
\end{equation}
It is sufficient that the variables $Q_x$ are defined for $\abs x\le n$, that \ref{Q-sign} holds for functions with support in $B_n(0)$, and that \eqref{eq:Qsparse} holds for points in $B_n(0)$ and for pairs $(z_i,d_i)$ whose squares meet $B_n(0)$.
\end{theorem}

The theorem does not refer to a particular model. It was proved in \cite{PercolationPaper} in order to treat the interface in percolation. There the separated functions and the properties \ref{Q-sign} and \ref{Q-sparse} are defined in the same way, and the estimate is stated for all $n\ge1$ with $\log(2+n)$ in place of $\log n$; this implies \eqref{eq:reconstruction}. The last statement, which is the content of \cite[Remark~8.5]{PercolationPaper}, is needed because in the application the variables are defined only in a finite set. It is not a special case of the first one: if $Q_x$ is replaced by zero for $\abs x>n$, the new variables need not satisfy \ref{Q-sign} in the whole plane.

The factor $4\pi$ in place of $2\pi$ is necessary. The assumptions allow that $Q_x$ takes the value $\frac12$ at single points, and this element of $\mathbb T$ is not changed if its sign is changed. For example, the variables $Q_x$ can be independent with values in $\{0,\frac12\}$, where the value $\frac12$ has a small probability; then $Q_0$ cannot be predicted from the other variables, whereas $2Q_0=0$. The proof in \cite[Section~9]{PercolationPaper} is a multiscale argument. The charges are represented by real numbers, and on larger and larger scales these numbers are corrected by elements of $\frac12\Z$ at rare places. After these corrections weighted sums of the numbers are small with high probability if the weights vary slowly. We have explained at the beginning of this subsection why the statement is plausible.

\paragraph{The charges of a height field}
We apply the theorem in the situation of \cref{prop:hypotheses}. It is convenient to formulate the result a bit more generally. Let $V\subset\Z^2$ be a finite set that contains $B_{n_0}(0)$ for some $n_0\ge2$, and let $\mathsf a\ge1$. Let $(\mathfrak S',\cL')$ be random with law $\PP'$, where $\cL'$ is a list of squares, and let $\mathsf E=\mathsf E(\mathfrak S')$ be a subset of $B_{n_0}(0)$ that is contained in the union of the squares of $\cL'$. Given $(\mathfrak S',\cL')$, let $h\in\Z^V$ have the probability mass function
\begin{equation}\label{eq:productlaw}
  \psi(h)^2=\frac1Z\prod_{\cC}w_{\cC}(h|_{\cC}),
\end{equation}
which depends only on $\mathfrak S'$. Here $\cC$ runs through a finite family of sets of diameter at most $\mathsf a$, and $w_{\cC}\ge0$ does not change if the same integer is added to all heights in $\cC$. The sets $\cC$ may contain points outside $V$. The heights at these points are fixed by $\mathfrak S'$, and in the last property they are shifted together with the other heights in $\cC$; otherwise all shifts of $h$ would have the same weight, and \eqref{eq:productlaw} could not be normalised. We assume that the support of $\psi$ is finite, and we put $\psi\ge0$.

\begin{proposition}[Heights and charges]\label{prop:spectral}
For every $\mathsf a$ there are $\eps_1,\rho_1,q_1\in(0,1)$ and $C$ such that the following holds. Let $t\ge1$ be an integer, and suppose that the list $\cL'$ satisfies the estimate in \cref{prop:hypotheses}\ref{hy:list}, and that the estimate in \cref{prop:hypotheses}\ref{hy:shift} holds for all nonempty sets $F\subset B_{n_0}(0)$ whose points have mutual distances larger than $\mathsf a$. Let $\mathsf p_l=\PP'(h_0=l\mid\mathfrak S')$. Then
\begin{equation}\label{eq:squareroots}
  \E'\sum_{l\in\Z}\bigl(\sqrt{\mathsf p_l}-\sqrt{\mathsf p_{l-2t}}\,\bigr)^2\le\frac{C}{\log n_0} .
\end{equation}
\end{proposition}

\begin{proof}
\step{The charges} Let
\[
  \hat\psi(\theta)=\sum_{h\in\Z^V}\psi(h)\,e^{2\pi\mathrm ih\cdot\theta},\qquad\theta\in\mathbb T^V,
\]
where $h\cdot\theta=\sum_xh_x\theta_x$. By Parseval's identity $\abs{\hat\psi}^2$ is a probability density with respect to the normalised Haar measure $d\theta$. Given $(\mathfrak S',\cL')$ let $\theta$ have this density, and put $Q_x=t\theta_x$ for $x\in V$. For $f:V\to\Z$
\begin{equation}\label{eq:spectraldensity}
  \E'\bigl[e^{2\pi\mathrm iQ(f)}\mid\mathfrak S',\cL'\bigr]=\int\abs{\hat\psi(\theta)}^2e^{2\pi\mathrm itf\cdot\theta}\,d\theta=\sum_h\psi(h)\,\psi(h+tf).
\end{equation}
We verify the assumptions of \cref{thm:reconstruction} for $n=n_0$ with the data $\mathfrak D=(\mathfrak S',\cL')$.

\step{Changes of sign} Let $f_1,\dots,f_r$ be $\mathsf a$-separated functions with supports in $B_{n_0}(0)$. The joint law of finitely many variables with values in $\mathbb T$ is determined by its Fourier coefficients. So we have to show that for all integers $m_1,\dots,m_r$ the conditional expectation of $\exp(2\pi\mathrm iQ(\sum_im_if_i))$ does not change if some of the numbers $m_i$ are replaced by $-m_i$. It is enough to do this for one index at a time. Let $f$ be the function $m_if_i$ for this index, and let $f'$ be the sum of the other functions $m_jf_j$. We claim that
\[
  \E'\bigl[e^{2\pi\mathrm iQ(f+f')}\mid\mathfrak S',\cL'\bigr]=\E'\bigl[e^{2\pi\mathrm iQ(f'-f)}\mid\mathfrak S',\cL'\bigr].
\]
In the formula \eqref{eq:spectraldensity} for the right side we replace $h$ by $h+tf$. So we have to compare
\[
  \sum_h\psi(h)\,\psi(h+tf+tf')\qquad\text{and}\qquad\sum_h\psi(h+tf)\,\psi(h+tf').
\]
Every set $\cC$ is contained in a square of radius $\mathsf a$, and at most one of the functions $f_1,\dots,f_r$ is not constant on this square. So at least one of the functions $f$, $f'$, extended by zero outside $V$, is constant on $\cC$. If $f$ is constant on $\cC$, then $w_{\cC}$ has the same values for $h$ and $h+tf$, and for $h+tf+tf'$ and $h+tf'$. If $f'$ is constant on $\cC$, it has the same values for $h$ and $h+tf'$, and for $h+tf+tf'$ and $h+tf$. In both cases the product of the two factors $w_{\cC}^{1/2}$ is the same in both sums. If $\cC$ contains a point outside $V$, the constant is zero, so this is also true for the fixed heights. Hence the two sums agree term by term, also where some of the weights are zero.

\step{Sparse defects} Let $F\subset B_{n_0}(0)$ be a set whose points have mutual distances larger than $\mathsf a$. Since $\abs{1-e^{2\pi\mathrm iu}}=2\abs{\sin\pi u}\ge4\norm u$, \eqref{eq:spectraldensity} gives
\begin{equation}\label{eq:manydifferences}
  \E'\Bigl[\prod_{x\in F}16\norm{Q_x}^2\Bigm|\mathfrak S',\cL'\Bigr]\le\E'\Bigl[\prod_{x\in F}\bigl|1-e^{2\pi\mathrm iQ_x}\bigr|^2\Bigm|\mathfrak S',\cL'\Bigr]=\Bigl\|\prod_{x\in F}(1-\mathsf T_x)\psi\Bigr\|^2,
\end{equation}
where $\mathsf T_x\psi(h)=\psi(h-t\indic{\{x\}})$ and the norm is that of $\ell^2(\Z^V)$. No set $\cC$ contains two points of $F$. So if the heights outside $F$ are fixed, $\psi$ is a constant times a product $\prod_{x\in F}v_x(h_x)$ of functions $v_x\ge0$. Since $\psi$ has a finite support, we can choose $v_x$ with a finite support, and $v_x=0$ if $\psi$ vanishes for all values of the heights in $F$. For a function $v\ge0$ on $\Z$ with finite support
\[
  \sum_m\abs{v(m)-v(m-t)}^2\le2\sum_{m:v(m)>0}v(m)^2\Bigl(\eps_1^2+\mathbf 1\Bigl\{\max_\pm\Bigl|\frac{v(m\pm t)}{v(m)}-1\Bigr|>\eps_1\Bigr\}\Bigr).
\]
To see this, assign each term on the left to the point $m$ or $m-t$ at which $v$ is larger. The term is at most the square of this larger value, and it is at most $\eps_1^2$ times this square if the event on the right does not occur there. Each point gets at most two terms. We multiply these inequalities over $x\in F$ and sum over the heights outside $F$. With the events $\cE_x$ of \cref{prop:hypotheses} it follows that
\[
  \Bigl\|\prod_{x\in F}(1-\mathsf T_x)\psi\Bigr\|^2\le2^{\abs F}\,\E'\Bigl[\prod_{x\in F}(\eps_1^2+\indic{\cE_x})\Bigm|\mathfrak S',\cL'\Bigr].
\]
We multiply by the indicator of $F\cap\mathsf E=\emptyset$, take expectations, expand the product and use the assumption for all subsets of $F$. Together with \eqref{eq:manydifferences}
\[
  \PP'\bigl(x\notin\mathsf E\text{ and }\norm{Q_x}>\kappa_{\mathsf a}\text{ for all }x\in F\bigr)\le\Bigl(\frac{2(\eps_1^2+q_1)}{16\,\kappa_{\mathsf a}^2}\Bigr)^{\abs F} .
\]
We may assume that $\varrho_{\mathsf a}<1$. We choose $\eps_1$ and $q_1$ such that the number in brackets is at most $\varrho_{\mathsf a}^2$, and $\rho_1=\varrho_{\mathsf a}^2$. The probability of the intersection of two events is at most the geometric mean of their probabilities. This gives \eqref{eq:Qsparse} with $\kappa=\kappa_{\mathsf a}$ and $\varrho=\varrho_{\mathsf a}$; here we use that a point outside all squares of the list $\cL'$ does not belong to $\mathsf E(\mathfrak S')$.

\step{Conclusion} Let $g$ be the function that \cref{thm:reconstruction} provides for $n=n_0$. We regard it as a function $G$ of the variables $\theta_x$ with $x\in V\setminus\{0\}$. Let $\hat\psi_l$ be the Fourier transform of the function $h\mapsto\psi(h)\ind{h_0=l}$ with respect to these variables. So
\[
  \hat\psi(\theta)=\sum_l\hat\psi_l(\theta')\,e^{2\pi\mathrm il\theta_0},\qquad\theta=(\theta_0,\theta'),
\]
and $\norm{\hat\psi_l}_2^2=\mathsf p_l$ by Parseval's identity. Since $e^{4\pi\mathrm iQ_0}=e^{4\pi\mathrm it\theta_0}$, the same identity for the variable $\theta_0$ gives
\[
  \E'\bigl[\abs{g-e^{4\pi\mathrm iQ_0}}^2\mid\mathfrak S',\cL'\bigr]=\int\Bigl|\sum_l\bigl(G\,\hat\psi_l-\hat\psi_{l-2t}\bigr)e^{2\pi\mathrm il\theta_0}\Bigr|^2d\theta=\sum_l\norm{G\,\hat\psi_l-\hat\psi_{l-2t}}_2^2 .
\]
Since $\abs G=1$, the norm of $G\hat\psi_l$ is $\sqrt{\mathsf p_l}$, and the reverse triangle inequality shows that the sum is at least $\sum_l(\sqrt{\mathsf p_l}-\sqrt{\mathsf p_{l-2t}})^2$. Now we take expectations and use \eqref{eq:reconstruction}.
\end{proof}

\paragraph{The spread of a height}
We return to the Ising model. From now on the numbers $K$ and $t$ are those of \cref{prop:hypotheses} for the numbers $\eps_1,\rho_1,q_1$ that \cref{prop:spectral} provides for $\mathsf a=20$. So $K$ is an absolute constant, and $t$ depends only on $\beta$. Let $\beta_1$ be the number provided by \cref{prop:hypotheses}, and let $h'_0$ be the height at the index $0$ under $\PP'$.

\begin{proposition}[Spread of a height]\label{prop:spread}
Let $\beta_c<\beta<\beta_1$. If $N$ is large, then the distribution function $G_N(j)=\PP'(h_0'\le j)$ satisfies
\begin{equation}\label{eq:spread}
  0\le\sqrt{G_N(j)}-\sqrt{G_N(j-2t)}\le\frac{C}{\sqrt{\log N}}\qquad(j\in\Z).
\end{equation}
The same is true for the distribution function of $-h'_0$.
\end{proposition}

\begin{proof}
By \cref{prop:hypotheses} the assumptions of \cref{prop:spectral} are satisfied for $V=\mathbb I_n$ and $n_0=\floor{n/2}$. The support of the law \eqref{eq:recordlaw} is finite by \eqref{eq:candidatedistance}. Consider the vectors $(\sqrt{\mathsf p_l})_{l\le j}$ and $(\sqrt{\mathsf p_{l-2t}})_{l\le j}$, which depend on $\mathfrak S'$. In the product of $L^2(\PP')$ and the space of square-summable sequences their norms are $\sqrt{G_N(j)}$ and $\sqrt{G_N(j-2t)}$. By the reverse triangle inequality and \eqref{eq:squareroots} the difference of the norms is at most $C/\sqrt{\log n_0}$, and $\log n_0\ge c\log N$ by \eqref{eq:Bn}. The sum in \eqref{eq:squareroots} does not change if $\mathsf p_l$ is replaced by $\mathsf p_{-l}$. This proves the last statement.
\end{proof}

So no set $\{j-2t+1,\dots,j\}$ of $2t$ successive integers contains more than a small part of the mass of $h_0'$: its probability is $G_N(j)-G_N(j-2t)\le2C/\sqrt{\log N}$. In \cref{sec:proofs} we shall transfer this estimate to the heights $b(0)$ and $t(0)$ of the interface above a single vertex. There we use that the distribution function of $b(0)$ is log-concave.

%% file: sections/11-upper.tex
\section{The upper bound}
\label{sec:upper}

In this section we show that the heights $b(0)$ and $t(0)$ in the cube $\Lambda_N$ are typically at most of order $\sqrt{\log N}$; the precise statement is \cref{thm:upper}. We begin in \cref{sec:phases} with the configuration above a single point of the base. These results are also used in the proofs of the other theorems. The proof of the upper bound has three parts.
\begin{itemize}
\item In a horizontally infinite slab the increments of the heights $\hcol_x$ satisfy $\E(\hcol_x-\hcol_y)^2\le C_\beta\log(2+\abs{x-y})$ for all $x,y\in\Z^2$. An estimate of this kind is true for every stationary field on $\Z^2$ with finite second moments which is invariant under sufficiently many reflections and reflection positive with respect to them (\cref{lem:logfield}). The constant depends only on the second moments of the gradients.
\item The bound for the increments says nothing about the height itself: in a horizontally infinite slab the whole interface can be shifted. So we have to compare a small box, in which the interface is pinned at the boundary, with the slab. For this we use a folding argument of van Beijeren \cite{vanBeijeren}, and we average over the height of the folding plane with random weights which are determined far away from the small box (\cref{sec:foldingweights,sec:deficit}).
\item This gives a bound for the first moment. By log-concavity it implies the estimates for the lower tail of $b(0)$ and for the upper tail of $t(0)$. For the other two tails we use in addition that it is unlikely that $b(0)$ is much larger than $t(0)$, and a reflection (\cref{sec:deficit}).
\end{itemize}

\paragraph{Conventions}
In this section and in \cref{sec:atoms,sec:fluctuations} $\beta\in(\beta_c,\beta_1)$ is fixed, and constants $C_\beta,c_\beta>0$ may depend on $\beta$; their values may change from line to line. We consider the box of \cref{sec:box} with $P\ge H\ge C_\beta$ and $L\in\{-H,1-H\}$, and we write $\mu$ for the law of the edges and $\PP$, $\E$ for probabilities and expectations in the Edwards--Sokal coupling. All estimates are uniform in $P$, $H$ and $L$. As before $X$ and $Y$ are the clusters of the vertices with the labels $\Bh$ and $\Th$. In particular $X$ contains all vertices $(x,z)$ with $z\le L$, and $Y$ contains all vertices with $z\ge H$.

\subsection{The column above a point}
\label{sec:phases}

Far from the interface and from the caps the spins behave as in the plus state below the interface and as in the minus state above it (\cref{lem:phases}). For fixed $\beta$ the scale on which the transition takes place is bounded in probability, uniformly in the size of the box. This relates the coarse heights of \cref{part:geometry} to the heights $b(x)$ and $t(x)$ and also to a function of the spins in a single column.

\paragraph{Coarse heights and barriers}
Let $x\in Q_P$, and suppose that the index $u$ with $x\in Q(u)$ belongs to the set $\cQ_0$ of \cref{sec:conestatement}. This is true for all $x$ with $\abs x\le P/2$, since $P\ge C_\beta$. For such $x$ let
\begin{equation}\label{eq:coarse}
  b'_x=WB_u,\qquad t'_x=WT_u .
\end{equation}
The heights in \cref{sec:cone} satisfy $b(x)\le b'_x+W/2$ and $t(x)\ge t'_x-W/2$ by definition.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-barrier}
\caption{The barrier of $Y$ at the point $x$. Given $Y$, the model in the open cone is homogeneous, except that all vertices with $z\le L$ are wired. Let $a$ be the distance of $(x,z)$ from the tip of the cone and $b=z-L$ its distance from the lower boundary. If both numbers are large, then, given $Y$, the point $(x,z)$ is joined to the lower boundary with probability close to $M$; see \cref{lem:phases}\ref{ph:mean}. It is not enough that $a$ is large: near the lower boundary this probability can be much larger than $M$. The boxes that are used to construct a path grow linearly with the distance from the tip of the cone.}
\label{fig:barrier}
\end{figure}

\begin{lemma}[Coarse heights]\label{lem:coarse}
For $\abs x\le P/3$ there is a random variable $D_x\ge1$ such that for all $y\in\Z^2$ with $\abs{x-y}\le P/8$
\begin{equation}\label{eq:coarsecone}
  \abs{b_x'-t_x'}\le D_x,\qquad\abs{b'_x-b'_y}+\abs{t'_x-t'_y}\le C\abs{x-y}+D_x .
\end{equation}
For $s\ge1$
\begin{equation}\label{eq:Dtail}
  \PP(D_x>s)\le C_\beta\,e^{-c_\beta s}+C_\beta\,\frac{\log^5H}H\,\ind{s\le C_\beta\log^5H},
\end{equation}
and in particular $\E D_x^q\le C_{\beta,q}$ for all $q\ge1$. Moreover, for $a\ge0$
\begin{equation}\label{eq:coarsecap}
  \PP\bigl(\max(\abs{b'_x},\abs{t'_x})\ge H-a\bigr)\le C_\beta\,\frac{1+a+\log^5H}H .
\end{equation}
\end{lemma}

\begin{proof}
Let $D_x=C_1W\ell_u$ with a large constant $C_1$. Then \eqref{eq:coarsecone} follows from \eqref{eq:cone}. Since $W$ and $r$ are constants that depend on $\beta$, the estimate \eqref{eq:Dtail} follows from \eqref{eq:envelopefixed} for $s\ge C_\beta\log^5H$, and from \eqref{eq:envelopefixed} and \eqref{eq:capmax} for smaller $s$. The last statement is \eqref{eq:capmax} with $n=0$, with $a$ in place of $l$ and with $D_*$ in place of $a$.
\end{proof}

Let $C_2\ge20$ be a constant that is larger than the constant in \eqref{eq:coarsecone}. We define the \emph{barriers}
\begin{equation}\label{eq:barriers}
\begin{aligned}
  \mathsf d_Y(x)&=\min\{d\ge1:z\ge t'_x-d-C_2\abs{v-x}\text{ for all }(v,z)\in Y\},\\
  \mathsf d_X(x)&=\min\{d\ge1:z\le b'_x+d+C_2\abs{v-x}\text{ for all }(v,z)\in X\},
\end{aligned}
\end{equation}
where $d$ runs through the integers. So $Y$ does not meet the open cone below the point $(x,t'_x-\mathsf d_Y(x))$, which is the \emph{tip} of this cone; see \cref{fig:barrier}. In the same way $X$ does not meet the open cone above its tip $(x,b'_x+\mathsf d_X(x))$. The number $\mathsf d_Y(x)$ is determined by $Y$ alone, and $\mathsf d_X(x)$ by $X$ alone. For $\abs x\le P/3$
\begin{equation}\label{eq:barrierbound}
  \mathsf d_X(x)+\mathsf d_Y(x)\le C\,D_x .
\end{equation}
Indeed, if $(v,z)\in Y$ and $\abs{v-x}\le P/8$, then $z\ge t'_v-W/2\ge t'_x-C\abs{v-x}-D_x-W/2$ by \eqref{eq:coarsecone}. If $\abs{v-x}>P/8$, then $C_2\abs{v-x}\ge\frac52P$, and the condition is satisfied, because $z\ge L\ge-H$ for $(v,z)\in Y$.

\begin{lemma}[Phases near the interface]\label{lem:phases}
There is $\alpha_0>0$ such that the following holds for $\abs x\le P/3$. Let $z<t'_x-\mathsf d_Y(x)$ with $z>L$, and put
\[
  a=t'_x-\mathsf d_Y(x)-z,\qquad b=z-L ,\qquad v=(x,z).
\]
For integers $1\le u\le\min(a,b)$
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{ph:mean} $\bigl|\E[\sigma_v\mid Y]-M\bigr|\le C_\beta e^{-c_\beta u}$;
\item\label{ph:indep} $\E\bigl[\,\bigl|\E[\sigma_v-M\mid Y,\cA_u]\bigr|\bigm|Y\bigr]\le C_\beta e^{-c_\beta u}$, where $\cA_u$ is generated by all spins at distance at least $u$ from $v$ and by a family of further random variables which, as a whole, is independent of the Edwards--Sokal coupling;
\item\label{ph:box} given $Y$, the law of the spins in $B(v,\alpha_0u)$ has total variation distance at most $C_\beta e^{-c_\beta u}$ from the law under $\pip$.
\end{enumerate}
The same is true above the interface, for $z>b'_x+\mathsf d_X(x)$ with $a=z-b'_x-\mathsf d_X(x)$ and $b=H-z$, if $Y$, $M$ and $\pip$ are replaced by $X$, $-M$ and $\pim$.
\end{lemma}

\begin{proof}
By symmetry it is enough to consider points below the interface. By \cref{lem:oneside} the edges outside $Y$ have, given $Y$, the law of a random-cluster model in which the vertices with the label $\Bh$ are wired. With the spins of the clusters this is the Edwards--Sokal coupling of an Ising model with the spin $1$ at the vertices with the label $\Bh$. Let
\[
  \cV=\{(v',z'):\abs{v'-x}\le P/8,\ z'<t'_x-\mathsf d_Y(x)-C_2\abs{v'-x}\}.
\]
This set does not meet $Y$. The model is homogeneous in $\cV$, except that all vertices with $z'\le L$ are wired. Since $z'$ is not bounded from below in the extended box, $\cV$ contains $B((x,z-s),c_0(a+s))$ for all $0\le s\le3H$, if $c_0$ is a small constant.

\step{An upper bound} The box $B=B(v,\floor{c_0u})$ is contained in $\cV$ and contains no vertex with a label. So given $Y$ and all spins outside $B$, the mean of $\sigma_v$ is at most the magnetisation at the centre of $B$ with plus boundary condition. By \eqref{eq:pinsdecay} with $P=\{0\}$ this is at most $M+C_\beta e^{-c_\beta u}$. In particular this is an upper bound for $\E[\sigma_v\mid Y,\cA_u]$ and for $\E[\sigma_v\mid Y]$.

\step{A lower bound} We claim that
\begin{equation}\label{eq:phaselower}
  \E[\sigma_{v'}\mid Y]\ge M-C_\beta e^{-c_\beta a}\qquad\text{for }v'\in B(v,c_0a/2).
\end{equation}
If the height of $v'$ is at most $L$, then $\sigma_{v'}=1$, and the claim is trivial. For the other points we give the proof for $v'=v$; the general case is the same with smaller constants. The left side is the probability of $v\in X$, given $Y$. It does not increase if we replace the graph by the lattice graph on a finite subset of $\cV$ with free boundary condition, and the event by the event that $v$ is joined to $\{z'\le L\}$ in this graph; here we use \ref{F-mon}. Let $\gamma$ be small compared with $c_0$, and put $s_k=\ceil{\gamma(a+t_k)}$, $t_0=0$, $t_{k+1}=t_k+s_k$ and $y_k=(x,z-t_k)$. We stop at the first index $q$ for which $B(y_q,4s_q)\subset\{z'\le L\}$. For $a\ge C_\beta$ the boxes $B(y_k,20s_k)$
with $0\le k\le q$ are contained in $\cV$, and we choose the finite subset such that it contains them. Consider the following events.
\begin{itemize}
\item $v$ is joined to $\partial B(v,s_0)$. In infinite volume, and hence also for the wired boundary condition on $B(v,3s_0)$, this event has probability at least $M$. So by \eqref{eq:mixing} its probability is at least $M-C_\beta e^{-c_\beta a}$.
\item For $0\le k\le q$ there is an open path in $B(y_k,4s_k)$ from $B(y_k,3s_k)$ to $\partial B(y_k,4s_k)$, and any two open paths in $B(y_k,6s_k)$ with diameter at least $s_k/2$ are joined by an open path in $B(y_k,20s_k)$. By \cref{prop:longpaths} this fails with probability at most $C_\beta e^{-c_\beta(a+t_k)}$.
\end{itemize}
Since $B(y_{k+1},4s_{k+1})\subset B(y_k,6s_k)$ for large $a$, the paths for successive indices are joined to each other. If all the events occur, $v$ is joined to a path in $\{z'\le L\}$. The sum of the exceptional probabilities is at most $C_\beta e^{-c_\beta a}$, because $t_k\ge k$.

\step{Conclusion} Steps~1 and 2 prove \ref{ph:mean}. Let $\mathsf z=\E[\sigma_v-M\mid Y,\cA_u]$. Its positive part is at most $C_\beta e^{-c_\beta u}$ by Step~1, and its conditional mean given $Y$ is at least $-C_\beta e^{-c_\beta u}$ by Step~2. So the conditional mean of $\abs{\mathsf z}=2\mathsf z^+-\mathsf z$ is at most $C_\beta e^{-c_\beta u}$. This is \ref{ph:indep}. For \ref{ph:box} let $\alpha_0=c_0/4$, and consider the Ising model in $B(v,2\alpha_0u)$ with plus boundary condition. It dominates both $\pip$ and the conditional law given $Y$. By Step~1, applied to all points $v'\in
B(v,\alpha_0u)$, its magnetisation at $v'$ is at most $M+C_\beta e^{-c_\beta u}$. The magnetisations of the two other laws are at least $M-C_\beta e^{-c_\beta u}$. So in monotone couplings the spins at $v'$ differ with probability at most $C_\beta e^{-c_\beta u}$. We sum over $v'$.
\end{proof}

\begin{proposition}[Heights above a vertex]\label{prop:fineheights}
For $\abs x\le P/3$ and $s\ge1$
\begin{equation}\label{eq:fineheights}
  \PP\bigl(\abs{b(x)-b'_x}+\abs{t(x)-t'_x}>s\bigr)\le C_\beta\,e^{-c_\beta s}+2\,\PP(D_x>c_\beta s) .
\end{equation}
\end{proposition}

\begin{proof}
Since $b(x)\le b'_x+W/2$ and $\abs{b'_x-t'_x}\le D_x$, it is enough to find an upper bound for the probability that $b(x)<t'_x-s$ and $\mathsf d_Y(x)\le s/8$. The estimate for $t(x)$ is then obtained by symmetry, and we use \eqref{eq:barrierbound}. If $t'_x-L\le s$, then $b(x)\ge L\ge t'_x-s$. Otherwise let $v=(x,z)$ with $z=t'_x-\ceil{3s/4}$, and let $I$ be the set of the points $(x,z')$ with $\abs{z'-z}\le\gamma s/10$, where $\gamma$ is the constant of the last proof. In Step~2 of that proof we replace the event that $v$ is joined to $\partial B(v,s_0)$ by the event that $I$ is joined to $\partial B(v,s_0)$.
In infinite volume the complement of this event has probability at most $\phi(I\nconn\infty)\le e^{-c_\beta s}$ by \eqref{eq:avoidinf}. By \eqref{eq:mixing} this remains true in $\cV$ with another constant. So $\PP(I\cap X=\emptyset\mid Y)\le C_\beta e^{-c_\beta s}$. If $I$ meets $X$, then $b(x)\ge t'_x-s$.
\end{proof}

\paragraph{A function of the spins in one column}
The heights $b(x)$ and $t(x)$ depend on the clusters and hence on the whole configuration. For the upper bound we need a height that depends only on the spins above $x$. For $x\in Q_P$ let
\begin{equation}\label{eq:hx}
  F_x(j)=\sum_{z=L}^j\sigma_{(x,z)}\quad(L-1\le j\le H),\qquad
  \hcol_x=\min\bigl\{j:F_x(j)=\max_{L-1\le i\le H}F_x(i)\bigr\}.
\end{equation}
So $\hcol_x$ is the best position for an interface in this column: the number of minus spins below $\hcol_x$ plus the number of plus spins above $\hcol_x$ is minimal. The superscript distinguishes $\hcol_x$ from the height $h_i$ of the shell in \eqref{eq:hi}, which does not occur in this section.

\begin{lemma}\label{lem:intervalsum}
Let $I\subset\Z^3$ consist of $l$ successive points on a vertical line. Then
\[
  \pip\Bigl(\sum_{v\in I}\sigma_v\le\frac{Ml}2\Bigr)\le C_\beta\,e^{-c_\beta l}.
\]
\end{lemma}

\begin{proof}
If $l<6R$, the statement is true if $C_\beta$ is large. So let $l\ge6R$. Divide $I$ into $3R$ classes such that the points in each class have mutual distances at least $3R$. Then each class contains at least $l/(6R)$ points. By \cref{lem:bands} with $m_0=\frac M2$, applied to the functions $\sigma_v-\frac M2$ of the spins in single layers, the sum of these functions over one class is positive with probability at least $1-e^{-c_\beta l}$. If this is true for all $3R$ classes, then the sum over $I$ is larger than $\frac{Ml}2$. The lemma was proved for boxes $\mathbb V\times\Z$ with plus spins outside. There the means of these functions are at least $\frac M2$, and we let $\mathbb V\uparrow\Z^2$.
\end{proof}

\begin{proposition}[The column observable]\label{prop:column}
For $\abs x\le P/3$ and $s\ge1$
\begin{equation}\label{eq:columntail}
  \PP\bigl(\abs{\hcol_x-b'_x}+\abs{\hcol_x-t'_x}>s\bigr)\le C_\beta\,e^{-c_\beta s}+2\,\PP(D_x>c_\beta s),
\end{equation}
so that in particular $\E\bigl[\abs{\hcol_x-b'_x}^2+\abs{\hcol_x-t'_x}^2\bigr]\le C_\beta$. Moreover, let $\zeta_x(z)=1$ for $z\le b'_x$ and $\zeta_x(z)=-1$ for $z>b'_x$. Then
\begin{equation}\label{eq:profile}
  \sum_{z=L}^H\bigl|\E\,\sigma_{(x,z)}-M\,\E\,\zeta_x(z)\bigr|\le C_\beta .
\end{equation}
\end{proposition}

\begin{proof}
\step{The first estimate} Let $\eps=M/100$, let $l\ge C_\beta$, and suppose that $\mathsf d_Y(x)\le\eps l/4$. Put $z_0=\min(H,t'_x)-1$. If $\hcol_x=z_0-l$, then $F_x(z_0)\le F_x(z_0-l)$, so the sum of the spins over the interval $(z_0-l,z_0]$ is at most zero. Remove $\ceil{\eps l}$ points at each end of the interval. For the remaining points the numbers $a$ and $b$ in \cref{lem:phases} are at least $\eps l/2$. We divide the remaining interval into at most $C_\beta$ intervals such that each of them is contained in a box $B(v,\alpha_0u)$ around its centre $v$ with $u=\floor{\eps l/2}$, and has a length of at least $c_\beta l$. By \cref{lem:phases}\ref{ph:box} and
\cref{lem:intervalsum}, given $Y$ the sum of the spins over each of these intervals is at least $M/2$ times its length, with probability at least $1-C_\beta e^{-c_\beta l}$. Then the sum over $(z_0-l,z_0]$ is at least $\frac M2(l-2\eps l-2)-2\eps l-2>0$, a contradiction. We sum over $l\ge s/2$ and find
\[
  \PP(\hcol_x<t'_x-s)\le C_\beta\,e^{-c_\beta s}+\PP(\mathsf d_Y(x)>c_\beta s).
\]
In the same way, if $z_1=\max(L-1,b'_x)$ and $\hcol_x=z_1+l$ with $l\ge1$, then the sum of the spins over $(z_1,z_1+l]$ is positive. We condition on $X$ and compare with $\pim$. So $\PP(\hcol_x>b'_x+s)$ has the same bound with $\mathsf d_X(x)$. Now \eqref{eq:columntail} follows from \eqref{eq:barrierbound} and \eqref{eq:coarsecone}. The bound for the second moments follows from \eqref{eq:Dtail}.

\step{The profile} The terms with $z=L$ and $z=H$ in \eqref{eq:profile} are at most $2$. For $L<z<H$ let $\cA_z=\{z<t'_x-\mathsf d_Y(x)\}$ and $\cA'_z=\{z>b'_x+\mathsf d_X(x)\}$. The first event is determined by $Y$, the second one by $X$. Write
\[
  \sigma_{(x,z)}-M\zeta_x(z)=(\sigma_{(x,z)}-M)\indic{\cA_z}+(\sigma_{(x,z)}+M)\indic{\cA'_z}+\mathsf r_z .
\]
If $\mathsf r_z\ne0$, then $z$ has distance at most $C\,D_x$ from $b'_x$: both or neither of the events occur, or $z$ lies between $b'_x$ and $t'_x$. So $\sum_z\E\abs{\mathsf r_z}\le C_\beta\E D_x\le C_\beta$. By \cref{lem:phases}\ref{ph:mean} the modulus of the mean of $(\sigma_{(x,z)}-M)\indic{\cA_z}$ is at most the mean of $C_\beta\exp(-c_\beta\min(a,b))\indic{\cA_z}$ with $a=t'_x-\mathsf d_Y(x)-z$ and $b=z-L$, and the sum of this over $z$ is bounded. The second term is treated in the same way.
\end{proof}

\subsection{Folding and the infinite slab}
\label{sec:folding}

Let $H\ge C_\beta$, and let $\mathsf B\subset\Z^2$ be a finite set. Consider the Ising model with coupling $\beta$ and variable spins in $\mathsf B\times\{2-H,\dots,H-1\}$. All other spins are fixed: they are $1$ at heights $z\le0$ and $-1$ at heights $z\ge1$ outside $\mathsf B$, and $1$ for $z\le1-H$ and $-1$ for $z\ge H$ over $\mathsf B$. So the boundary values are antisymmetric with respect to the plane $\{z=\frac12\}$: the reflection in this plane changes their sign. (For the random spins this means only that their law is invariant if we apply the reflection and change all signs.) We denote the law by $\nu_{\mathsf B,H}$. If $\mathsf B=\{x\in\Z^2:\abs x<P\}$ with $P\ge H$, this is the spin model of \cref{sec:box} with $L=1-H$, and if $\mathsf B$ is a translate of this set, it is a translate of that model.

For $x\in\Z^2$ and $j\ge0$ let
\begin{equation}\label{eq:st}
  \mathsf s_{x,j}=\tfrac12\bigl(\sigma_{(x,-j)}+\sigma_{(x,1+j)}\bigr),\qquad \mathsf t_{x,j}=\tfrac12\bigl(\sigma_{(x,-j)}-\sigma_{(x,1+j)}\bigr).
\end{equation}
The points $(x,-j)$ and $(x,1+j)$ are mirror images of each other. For each pair exactly one of the two variables is different from zero, and it is $\pm1$. We say that $(x,j)$ has the \emph{type} $\mathsf t$ or $\mathsf s$. Let $\mathsf T$ be the random set of all points of type $\mathsf t$. We identify the point $(x,-j)$ below the plane with the index $(x,j)$. Then for an edge $\{v,w\}$ below the plane and its mirror image $\{v',w'\}$
\[
  \sigma_v\sigma_w+\sigma_{v'}\sigma_{w'}=2(\mathsf s_v\mathsf s_w+\mathsf t_v\mathsf t_w),
\]
and for an edge across the plane $\sigma_{(x,0)}\sigma_{(x,1)}=1-2\,\ind{(x,0)\in\mathsf T}$. All fixed pairs have the type $\mathsf t$ with $\mathsf t=1$. Let $\mathsf V=\mathsf B\times\{0,\dots,H-2\}$ be the set of the variable points in the folded half-space. So for $A\subseteq\mathsf V$
\begin{equation}\label{eq:typeweight}
  \nu_{\mathsf B,H}(\mathsf T\cap\mathsf V=A)=\frac1Z\,e^{-2\beta\abs{A\cap\{j=0\}}}\,\mathsf Z_{\mathsf t}(A)\,\mathsf Z_{\mathsf s}(\mathsf V\setminus A),
\end{equation}
where $\mathsf Z_{\mathsf t}(A)$ is the partition function of the Ising model with coupling $2\beta$ on the graph induced by $A$ with a nonnegative field, which comes from the fixed neighbours with $\mathsf t=1$, and $\mathsf Z_{\mathsf s}(\mathsf V\setminus A)$ is the partition function of the model with coupling $2\beta$ on $\mathsf V\setminus A$ without field. Given $\mathsf T$, the variables $\mathsf t$ and $\mathsf s$ are independent and distributed according to these two models.

\begin{lemma}[Order of the types]\label{lem:typeorder}
The law of $\mathsf T\cap\mathsf V$ satisfies the lattice condition. If the nonnegative field in $\mathsf Z_{\mathsf t}$ is increased, the law increases stochastically. If $\mathsf B_1\subseteq\mathsf B_2$, and $\mathsf T_1,\mathsf T_2$ denote the corresponding sets, then $\mathsf T_1$ dominates $\mathsf T_2$ stochastically.
\end{lemma}

\begin{proof}
The first statement follows from \cref{lem:inducedZ}, applied to both partition functions. The derivative of $\log\mathsf Z_{\mathsf t}(A)$ with respect to the field at $v$ is the mean of $\mathsf t_v$ in the model on $A$, which is zero for $v\notin A$. By \ref{I-GKS} it is a nondecreasing function of $A$. So the density of the new law with respect to the old one is nondecreasing, and the second statement follows from the lattice condition. For the third one consider the law for $\mathsf B_2$, and condition on the event that all points of $\mathsf V_2\setminus\mathsf V_1$ belong to $\mathsf T_2$ and have $\mathsf t=1$. This gives the law for $\mathsf B_1$. The first part of the condition is an increasing event, and the
second part is the limit of large fields.
\end{proof}

\begin{lemma}[Infinite slab]\label{lem:infiniteslab}
Let $H$ be fixed. If $\mathsf B_1\subseteq\mathsf B_2\subseteq\dots$ is a sequence of finite sets with union $\Z^2$, then the laws $\nu_{\mathsf B_n,H}$ converge to a law $\nu_{\infty,H}$, which does not depend on the sequence. So $\nu_{\infty,H}$ is invariant under all symmetries of $\Z^2$. It is reflection positive with respect to all planes $\{x\cdot e=q\}$ with $e\in\{e_1,e_2\}$, $2q\in\Z$, and with $e\in\{e_1+e_2,e_1-e_2\}$, $q\in\Z$: if $\theta$ is the reflection in such a plane and $\Phi$ is a bounded function of the spins on one side of the plane and on the plane, then $\E[\Phi\,\overline{\theta\Phi}]\ge0$.
\end{lemma}

\begin{proof}
By \cref{lem:typeorder} there is a coupling with $\mathsf T_1\supseteq\mathsf T_2\supseteq\dots$. Let $F\subset\Z^2\times\{0,1,2,\dots\}$ be a finite set, and let $A\subseteq F$, $I\subseteq A$ and $J\subseteq F\setminus A$. Consider the function
\[
  \ind{\mathsf T_n\cap F=A}\,\prod_{v\in I}\mathsf t_v\prod_{w\in J}\mathsf s_w .
\]
Given $\mathsf T_n$, its mean is $\ind{\mathsf T_n\cap F=A}$ times the product of two means. In the coupling the indicator is constant for large $n$. If it is equal to one, the mean of the product of the $\mathsf t_v$ is nonincreasing in $n$ by \ref{I-GKS}, because the set $\mathsf T_n$ decreases and fewer spins are pinned. The mean of the product of the $\mathsf s_w$ is nondecreasing, because the complements of $\mathsf T_n$ increase. So both means converge, and by bounded convergence the expectation of the function converges. Every function of the spins at the points $(x,-j)$ and $(x,1+j)$ with $(x,j)\in F$ is a linear combination of functions of this kind, since the types in $F$ and the values of $\mathsf t$ and $\mathsf s$ determine these spins.
Hence the laws converge. Two sequences have a common refinement, in which their elements alternate after passing to subsequences; so the limits are equal.

For the reflection positivity we use a sequence of sets $\mathsf B_n$ that are invariant under $\theta$. First let $\Phi$ depend on finitely many spins. We show the inequality for $\nu_{\mathsf B_n,H}$; then it also holds for the limit. If the plane contains lattice points, then no edge joins its two open sides. Given the spins on the plane, the spins on both sides are independent, and $\theta$ exchanges the conditional laws, because the boundary condition depends only on the height. So $\E[\Phi\overline{\theta\Phi}]$ is the mean of the square of the modulus of a conditional expectation. If $e=e_i$ and $q\notin\Z$, then the edges that cross the plane join $v$ and $\theta v$, and we expand $e^{\beta\sigma_v\sigma_{\theta v}}=\cosh\beta+\sigma_v\sigma_{\theta v}\sinh\beta$. Both coefficients are positive, and for each term the expectation with respect to the remaining product measure is a square. Finally let $\Phi$ be an arbitrary bounded function of the spins on one side and on the plane. It is the limit in $L^2(\nu_{\infty,H})$ of its conditional expectations given the spins in finite sets, and $\theta$ preserves $\nu_{\infty,H}$. So the inequality holds for $\Phi$, too.
\end{proof}

\begin{lemma}[Stationary fields with logarithmic variance]\label{lem:logfield}
Let $(f_x)_{x\in\Z^2}$ be a stationary real field with finite second moments whose law is invariant under the reflections of \cref{lem:infiniteslab} and which is reflection positive with respect to all these planes. Let $\mathsf A=\E(f_{e_1}-f_0)^2+\E(f_{e_2}-f_0)^2$. Then
\begin{equation}\label{eq:logfield}
  \E(f_x-f_0)^2\le C\,\mathsf A\,\log(2+\abs x)\qquad(x\in\Z^2)
\end{equation}
with an absolute constant $C$.
\end{lemma}

\begin{proof}
Let $\varrho$ be the spectral measure, that is, the finite measure on $(-\pi,\pi]^2$ with $\E[f_xf_0]=\int e^{\mathrm ik\cdot x}\varrho(dk)$. Its total mass is $\E f_0^2$. If this number is zero, there is nothing to show. We have
\begin{equation}\label{eq:spectralA}
  \mathsf A=\int(4-2\cos k_1-2\cos k_2)\,\varrho(dk),\qquad\E(f_x-f_0)^2=\int\abs{e^{\mathrm ik\cdot x}-1}^2\varrho(dk).
\end{equation}

\step{Slices} Let $(v,v')$ be one of the pairs $(e_1,e_2)$, $(e_2,e_1)$, $(e_1+e_2,e_1-e_2)$ and $(e_1-e_2,e_1+e_2)$, and let $\varrho'$ be the image of $\varrho$ under the map $k\mapsto k\cdot v'$ modulo $2\pi$. The image of $\varrho$ under the map $k\mapsto(k\cdot v,k\cdot v')=(r,\tau)$ modulo $2\pi$, with $r,\tau\in(-\pi,\pi]$, can be written as $\varrho_\tau(dr)\,\varrho'(d\tau)$ with probability measures $\varrho_\tau$. Let $u_m(\tau)=\int\cos(mr)\,\varrho_\tau(dr)$. By the invariance under the reflection $r\mapsto-r$ the measure $\varrho_\tau$ is symmetric for $\varrho'$-almost every $\tau$. Let $\mathsf p$ be a trigonometric polynomial $\sum_lp_le^{\mathrm il\tau}$, and let $c_0,\dots,c_q$ be complex numbers. We apply the reflection positivity for the plane $\{x\cdot v=0\}$ to
\[
  \Phi=\sum_{m=0}^qc_m\sum_lp_l\,f_{mv+lv'} ,
\]
which is a limit of bounded functions. The result is
\[
  \int\abs{\mathsf p(\tau)}^2\sum_{m,m'}c_m\bar c_{m'}\,u_{m+m'}(\tau)\,\varrho'(d\tau)\ge0 .
\]
Since $\mathsf p$ is arbitrary, for $\varrho'$-almost every $\tau$ we have $\sum c_m\bar c_{m'}u_{m+m'}(\tau)\ge0$ for all $(c_m)$; first for a countable dense set and then, by continuity, for all sequences. If we use instead the plane that contains $\frac12v$, then the reflection maps $mv$ to $(1-m)v$. With sums over $1\le m\le q+1$ we obtain $\sum_{m,m'\ge1}c_m\bar c_{m'}u_{m+m'-1}(\tau)\ge0$; if we write $m+1$ and $m'+1$ in place of $m$ and $m'$, this says $\sum_{m,m'\ge0}c_{m+1}\bar c_{m'+1}u_{m+m'+1}(\tau)\ge0$. By \cref{lem:hankel} $u_m(\tau)=\int\lambda^m\eta_\tau(d\lambda)$ with a probability measure $\eta_\tau$ on $[0,1]$. Since the Fourier coefficients determine a measure on the circle,
\begin{equation}\label{eq:poisson}
  \varrho_\tau(dr)=\eta_\tau(\{1\})\,\delta_0(dr)+\int_{[0,1)}\frac{1-\lambda^2}{1-2\lambda\cos r+\lambda^2}\,\eta_\tau(d\lambda)\,\frac{dr}{2\pi} .
\end{equation}
So on $\{r\ne0\}$ the measure $\varrho_\tau$ has a density $\mathsf q_\tau(r)$ with respect to $dr$, and this density is nonincreasing in $\abs r$. Moreover $(1-\cos r)\mathsf q_\tau(r)$ is nondecreasing in $\abs r$, because the derivative of $(1-c)/(1+\lambda^2-2\lambda c)$ with respect to $c$ is $-(1-\lambda)^2/(1+\lambda^2-2\lambda c)^2\le0$.

\step{Annuli} Let $0<a\le\frac18$. We claim that
\begin{equation}\label{eq:annuli}
  \varrho\bigl(\{k:a/2<\abs k\le a\}\bigr)\le C\,\mathsf A .
\end{equation}
For $k$ in this set we have $\max(\abs{k_1+k_2},\abs{k_1-k_2})=\abs{k_1}+\abs{k_2}>a/2$, and both numbers are at most $2a$. So for one of the two diagonal pairs $(v,v')$ we have $a/2<\abs r\le2a$ and $\abs\tau\le2a$. Let $(v,v')$ be one of these pairs. By the second monotonicity, for $a/2\le\abs r\le2a$ and $\frac32\le\abs{r'}\le2$
\[
  \mathsf q_\tau(r)\le\frac{1-\cos r'}{1-\cos r}\,\mathsf q_\tau(r')\le\frac C{a^2}\,\mathsf q_\tau(r') .
\]
We take the mean over $r'$ and integrate over $r$. This gives $\varrho_\tau(a/2<\abs r\le2a)\le\frac Ca\varrho_\tau(\frac32\le\abs r\le2)$, and after integration over $\abs\tau\le2a$ with respect to $\varrho'$
\begin{equation}\label{eq:strip}
  \varrho(a/2<\abs r\le2a,\ \abs\tau\le2a)\le\frac Ca\,\varrho(\mathsf S),\qquad\mathsf S=\{k:\tfrac32\le\abs r\le2,\ \abs\tau\le2a\}.
\end{equation}
For $k\in\mathsf S$ the numbers $k_1$ and $k_2$ are equal to $\pm\frac12(r\pm\tau)$ modulo $2\pi$, up to a common shift by $\pi$. So $\abs{k_1},\abs{k_2}\ge\frac14$. For fixed $k_2$ the set of all $k_1$ with $k\in\mathsf S$ is contained in a set of length at most $8a$. Now consider the pair $(e_1,e_2)$. For this pair $\varrho_\tau$ with $\tau=k_2$ is a probability measure for $k_1$, and its density with respect to $dk_1$ on $\{k_1\ne0\}$ is nonincreasing in $\abs{k_1}$. So for $\abs{k_1}\ge\frac14$ this density is at most two. Hence
\[
  \varrho(\mathsf S)\le16\,a\,\varrho(\abs{k_2}\ge\tfrac14)\le Ca\,\mathsf A
\]
by \eqref{eq:spectralA}. Together with \eqref{eq:strip} this proves \eqref{eq:annuli}.

\step{Conclusion} The measure $\varrho$ may have an atom at $k=0$. It does not contribute to the integrals in \eqref{eq:spectralA}, because both integrands vanish there. By \eqref{eq:spectralA} the set $\{\abs k>\frac18\}$ has measure at most $C\mathsf A$. We divide the set $\{0<\abs k\le\frac18\}$ into the sets in \eqref{eq:annuli} with $a=2^{-l}$, $l\ge3$, and use $\abs{e^{\mathrm ik\cdot x}-1}^2\le\min(4,4a^2\abs x^2)$. The sum over $l$ of $C\mathsf A\min(1,a^2\abs x^2)$ is at most $C\mathsf A\log(2+\abs x)$.
\end{proof}

In our application the field is bounded. The lemma remains true if only the gradients have finite second moments: one applies it to the field $\max(-m,\min(f_x,m))$, which has all the other properties and for which $\mathsf A$ is not larger, and lets $m\to\infty$ with Fatou's lemma. We do not need this.

\begin{corollary}[Increments of the height]\label{cor:increments}
Let $L=1-H$. For all $x,y\in\Z^2$
\begin{equation}\label{eq:increments}
  \limsup_{P\to\infty}\E\bigl[\abs{b'_x-b'_y}^2+\abs{t'_x-t'_y}^2\bigr]\le C_\beta\,\log(2+\abs{x-y}).
\end{equation}
\end{corollary}

\begin{proof}
The number $\hcol_x$ in \eqref{eq:hx} is a bounded function of the spins above $x$, and it is the same function for all $x$. So under $\nu_{\infty,H}$ the field $(\hcol_x)$ satisfies the assumptions of \cref{lem:logfield}. By \cref{prop:column} and \cref{lem:coarse} the numbers $\E(\hcol_{e_i}-\hcol_0)^2$ are bounded by a constant $C_\beta$ in every box with $P\ge H$, and hence also for $\nu_{\infty,H}$. This gives a bound for $\E(\hcol_x-\hcol_y)^2$ under $\nu_{\infty,H}$, which is the limit of the corresponding quantities for $P\to\infty$. Now we use \cref{prop:column} again.
\end{proof}

\subsection{Weights from a distant column}
\label{sec:foldingweights}

From now on let $N$ be large, $H=N^2$, $P\ge10H$ and $L=1-H$. This box will be called the \emph{large box}; expectations without index refer to it. Let $o=0$ and $y=(3N,0)$. The \emph{small box} is the box with $\{x\in\Z^2:\abs x<N\}$ as set $\mathsf B$ and $N$ in place of $H$. On $D_N$ this is the model $Q_N$ of \cref{sec:results}. By $\E_{Q_N}$ we denote the expectation in the Edwards--Sokal coupling whose spins have the law $Q_N$; so we can also use it for functions of the edges. We put
\begin{equation}\label{eq:mj}
  \mathsf m_j=\E_{Q_N}[\sigma_{(o,-j)}]=\tfrac12\E_{Q_N}\bigl[\sigma_{(o,-j)}-\sigma_{(o,1+j)}\bigr],\qquad0\le j<N .
\end{equation}
If the interface in the small box were flat at height zero, we would have $\mathsf m_j\approx M$ for all $j$ that are close neither to $0$ nor to $N$. We want to show that the sum of the deficits $M-\mathsf m_j$ is at most of order $\sqrt{\log N}$. The idea is to compare the small box with the large box. In the large box the interface near $o$ need not be at height zero. Therefore we would like to fold the large box at the plane where the interface is. Since this plane is random, we sum over all planes with certain weights $\mathsf w_k$. They are determined by the configuration near the column of $y$ and by auxiliary random variables, and they are concentrated near the height of the interface above $y$, in the sense of \cref{lem:weights}. Consider the difference between this height and the height above $o$. By \cref{cor:increments} its second moment is at most of order $\log N$, for fixed $N$ and in the limit superior as $P\to\infty$.

\paragraph{Folding at the height $k$}
Let $\mathsf K=\{-H+3N,\dots,H-3N\}$. For $k\in\mathsf K$ we fold the large box at the plane $\{z=k+\frac12\}$: for $x\in\Z^2$ and $j\ge0$ let
\begin{equation}\label{eq:stk}
  \mathsf t^{(k)}_{x,j}=\tfrac12\bigl(\sigma_{(x,k-j)}-\sigma_{(x,k+1+j)}\bigr),\qquad\mathsf s^{(k)}_{x,j}=\tfrac12\bigl(\sigma_{(x,k-j)}+\sigma_{(x,k+1+j)}\bigr).
\end{equation}
Here we extend the configuration by $1$ below the large box and by $-1$ above it. As before each point $(x,j)$ has a type, and the two systems have the coupling $2\beta$. We say that a variable is \emph{pinned} if it is determined by the boundary condition, given the type. All pinned variables $\mathsf t^{(k)}$ are equal to $1$, since below a fixed spin $1$ all spins are fixed and equal to $1$, and above a fixed spin $-1$ all spins are fixed and equal to $-1$. Let $k>0$. If two mirror points are both fixed and have the same spin, then this spin is $-1$: they are over a point outside the base, and both are at positive height. If only one of them is fixed, it is the upper one, and its spin is $-1$. So all pinned variables $\mathsf s^{(k)}$ are equal to $-1$. For
$k<0$ they are equal to $1$, and for $k=0$ there are none. If we change the sign of all variables $\mathsf s^{(k)}$ in the first case, then in both systems all pinned variables are equal to $1$.

Now we choose auxiliary edges. For this we use new random variables: for each $k\in\mathsf K$ and each pair of neighbouring points $v,w$ in the half-space $\{(x,j):x\in\Z^2,\,j\ge0\}$ we take a random variable with the uniform distribution on $[0,1]$. All these variables are independent of each other, and as a family they are independent of the spins $\sigma$ and the edges $\omega$ of the Edwards--Sokal coupling. The points $v$ and $w$ are joined by an \emph{auxiliary open edge} if both of them have the type $\mathsf t$, if $\mathsf t^{(k)}_v=\mathsf t_w^{(k)}$, and if the random variable is smaller than $1-e^{-4\beta}$. So given $\sigma$, the auxiliary edges are independent of each other, and also of $\omega$, $X$ and $Y$. Whenever we condition on types and auxiliary edges, the number $k$ is fixed, and only the types and the auxiliary edges for this $k$ are given. The types for other values of $k$ contain further information about the signs. Let $l=\floor{N/5}$, and let $\mathsf w_k$ be the indicator of the event that there is a path of auxiliary open edges in the half-box $\{(x,j):\abs{x-y}\le l,\ 0\le j\le l\}$ from $(y,0)$ to the set of its points with $\max(\abs{x-y},j)=l$. See \cref{fig:folding}.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-folding}
\caption{The large box is folded at the plane $\{z=k+\frac12\}$. The weight $\mathsf w_k\in\{0,1\}$ is determined by the types and the auxiliary edges near $(y,k)$. If $k$ is far away from the interface above $y$, then $\mathsf w_k=1$ is possible, but unlikely; see \eqref{eq:weights} and \eqref{eq:weightsdecay}. Given the types of all points outside the small box around $(o,k)$ and the auxiliary edges between them, but not the signs of the clusters, the mean of $\mathsf t^{(k)}_{o,j}$, $0\le j<N$, is at most its mean $\mathsf m_j$ in the small box with the antisymmetric boundary condition.}
\label{fig:folding}
\end{figure}

\begin{lemma}[Comparison with the small box]\label{lem:smallbox}
For $k\in\mathsf K$ and $0\le j<N$ we have $\E\bigl[\mathsf w_k\,\mathsf t^{(k)}_{o,j}\bigr]\le\mathsf m_j\,\E\,\mathsf w_k$.
\end{lemma}

\begin{proof}
For $j=N-1$ we have $\mathsf m_j=1$. Let $j\le N-2$, and let $\mathsf V=\{(x,i):\abs x<N,\ 0\le i\le N-2\}$. Given the types of all points outside $\mathsf V$ and the auxiliary edges between points outside $\mathsf V$, the value of $\mathsf w_k$ is known, since the half-box in its definition does not meet $\mathsf V$. We show that the conditional mean of $\mathsf t^{(k)}_{o,j}$ is at most $\mathsf m_j$. The lemma follows by integration.

\step{The conditional law} The factor $e^{2\beta\mathsf t_v\mathsf t_w}$ of an edge between two points of type $\mathsf t$ is the sum of $e^{2\beta}(1-e^{-4\beta})\ind{\mathsf t_v=\mathsf t_w}$ for an open and $e^{-2\beta}$ for a closed auxiliary edge. So given the auxiliary edges outside $\mathsf V$, the points of type $\mathsf t$ outside $\mathsf V$ form clusters with constant sign, which do not interact directly with each other. The sign of a cluster that contains a pinned point is $1$. No point of $\mathsf V$ is pinned. Hence the conditional probability that the set of points of type $\mathsf t$ in $\mathsf V$ is equal to $A$ is proportional to
\[
  e^{-2\beta\abs{A\cap\{i=0\}}}\,\mathsf Z'_{\mathsf t}(A)\,\mathsf Z'_{\mathsf s}(\mathsf V\setminus A).
\]
Here $\mathsf Z'_{\mathsf t}(A)$ is the partition function of the Ising model on the graph whose vertices are the points of $A$ and the clusters outside $\mathsf V$, and $\mathsf Z'_{\mathsf s}(\mathsf V\setminus A)$ is the partition function for the variables $\mathsf s$ at the points of $\mathsf V\setminus A$ and at the points of type $\mathsf s$ outside $\mathsf V$. In both models some vertices are pinned with the value $1$. Given $A$, the mean of $\mathsf t^{(k)}_{o,j}$ is the mean in the first model if $(o,j)\in A$, and zero otherwise. By \ref{I-GKS} it is a nondecreasing function of $A$.

\step{Comparison} Let $\mathsf Z_{\mathsf t}(A)$ and $\mathsf Z_{\mathsf s}(\mathsf V\setminus A)$ be the partition functions in \eqref{eq:typeweight} for the small box. So in the first model all neighbours of $\mathsf V$ outside $\mathsf V$ are pinned with $\mathsf t=1$, and in the second one there is no interaction with the outside. We pass from $\mathsf Z'_{\mathsf t}$, $\mathsf Z'_{\mathsf s}$ to $\mathsf Z_{\mathsf t}$, $\mathsf Z_{\mathsf s}$ in three steps.
\begin{itemize}
\item All clusters of type $\mathsf t$ outside $\mathsf V$ are pinned with the value $1$. This is the limit of adding positive fields.
\item The couplings between the variables $\mathsf s$ in $\mathsf V\setminus A$ and outside $\mathsf V$ are reduced to zero. The derivative of $\log\mathsf Z'_{\mathsf s}(\mathsf V\setminus A)$ with respect to such a coupling is the mean of the product of the two variables, and by \ref{I-GKS} it is a nondecreasing function of $\mathsf V\setminus A$. So if the coupling is reduced, the density of the new law of $A$ with respect to the old one is nondecreasing in $A$.
\item For each edge between a point $v\in\mathsf V$ and a point of type $\mathsf s$ outside $\mathsf V$ we add the field $2\beta$ at $v$ for the variable $\mathsf t_v$. It acts only if $v$ has the type $\mathsf t$, and if $v$ has several neighbours of this kind, the fields are added. This is the field of neighbours that are pinned with $\mathsf t=1$, and again it is positive.
\end{itemize}
In all three cases the law of $A$ increases stochastically; here we use the lattice condition, which follows from \cref{lem:inducedZ}, as in the proof of \cref{lem:typeorder}. Moreover the mean of $\mathsf t^{(k)}_{o,j}$ given $A$ does not decrease. So the conditional mean of $\mathsf t^{(k)}_{o,j}$ is at most its mean in the small box, which is $\mathsf m_j$.
\end{proof}

It is important for this proof that we observe only the types and the auxiliary edges, but not the signs outside $\mathsf V$.

\begin{lemma}[The weights]\label{lem:weights}
Let $\mathsf w_*=\sum_{k\in\mathsf K}\mathsf w_k$. If $N$ is large, then
\begin{equation}\label{eq:weights}
  \E\,\mathsf w_*\ge\frac M2,\qquad\E\,\mathsf w_*^2+\E\sum_{k\in\mathsf K}\mathsf w_k\bigl(1+\abs{k-t'_y}+\abs{k-b'_y}\bigr)\le C_\beta .
\end{equation}
\end{lemma}

\begin{proof}
\step{The lower bound} Fix $k\in\mathsf K$, and condition only on the types and the auxiliary edges for this $k$. Then the clusters of points of type $\mathsf t$ that contain no pinned point have independent fair signs. There is no pinned point in the half-box of $\mathsf w_k$. So the mean of $\mathsf t^{(k)}_{y,0}$ is at most $\E\mathsf w_k$. We sum over $k$ and obtain
\[
  \E\,\mathsf w_*\ge\tfrac12\sum_{k\in\mathsf K}\E\bigl[\sigma_{(y,k)}-\sigma_{(y,k+1)}\bigr]=\tfrac12\,\E\bigl[\sigma_{(y,-H+3N)}-\sigma_{(y,H-3N+1)}\bigr].
\]
By \eqref{eq:coarsecap}, \eqref{eq:Dtail} and \cref{lem:phases}\ref{ph:mean} with $u=N$ the right side converges to $M$ for $N\to\infty$, since $H=N^2$.

\step{Arms in the plus state} Consider the state $\pip$, fold it at the plane $\{z=k+\frac12\}$ and define auxiliary edges as above. We claim: the probability that $(y,0)$ is joined by auxiliary edges to a point at distance $q$ is at most $C_\beta e^{-c_\beta q}$. To see this, consider first a finite box that is symmetric with respect to the plane, with plus boundary condition. Then all fixed points have the type $\mathsf s$, so given the types and the auxiliary edges all clusters of type $\mathsf t$ have fair signs. Hence the probability that $v$ and $w$ are joined is equal to the mean of $\mathsf t_v^{(k)}\mathsf t_w^{(k)}$. The probability that they are joined in a given finite set is at most this number. We let the box tend
to $\Z^3$. The mean of $\mathsf t^{(k)}_v\mathsf t_w^{(k)}$ under $\pip$ is a combination of four two-point functions, in which the constant $M^2$ cancels. So it is at most the sum of the truncated two-point functions at distances at least $\abs{v-w}$, and it remains to use \cref{prop:expdecay}\ref{ed:T} and to sum over the points $w$ at distance $q$. The same is true for $\pim$.

\step{The upper bound} Let $k\in\mathsf K$ with $k<t'_y-\mathsf d_Y(y)$, and put $a=t_y'-\mathsf d_Y(y)-k$. By \cref{lem:phases}\ref{ph:box} the law of the spins near $(y,k)$ on the scale $u=\min(a,N)$ is close to $\pip$, given $Y$. The event $\{\mathsf w_k=1\}$ implies that $(y,0)$ is joined by auxiliary edges to a point at distance $\floor{\alpha_0u/10}$. So Step~2 gives
\begin{equation}\label{eq:weightsdecay}
  \PP(\mathsf w_k=1\mid Y)\le C_\beta\,e^{-c_\beta\min(a,N)} .
\end{equation}
Let $\mathsf w_-$ be the sum of these $\mathsf w_k$. The numbers $a$ for different $k$ are different. So
\[
  \E\sum_{k<t'_y-\mathsf d_Y(y)}\mathsf w_k(1+a)\le C_\beta\sum_{a=1}^{3H}(1+a)\,e^{-c_\beta\min(a,N)}\le C_\beta ,
\]
because $H=N^2$. If $q$ of these weights are equal to one, the sum of the corresponding numbers $a$ is at least $q^2/2$. Hence $\E\mathsf w_-^2\le C_\beta$. In the same way we treat all $k\in\mathsf K$ with $k>b'_y+\mathsf d_X(y)$, by conditioning on $X$. The number of the remaining $k$ is at most $C D_y$ by \eqref{eq:barrierbound} and \eqref{eq:coarsecone}. So $\E\mathsf w_*^2\le C_\beta$. Finally $\abs{k-t'_y}+\abs{k-b'_y}$ is at most $2a+C D_y$ or, for the remaining $k$, at most $C D_y$, and $\E[D_y\mathsf w_*]\le C_\beta$ by the inequality of Cauchy and Schwarz.
\end{proof}

\subsection{Deficits, moments and tails}
\label{sec:deficit}

\begin{proposition}[Deficits]\label{prop:deficit}
For large $N$
\begin{equation}\label{eq:deficit}
  \sum_{j=0}^{N-1}(M-\mathsf m_j)\le C_\beta\,\sqrt{\log N} .
\end{equation}
\end{proposition}

\begin{proof}
\step{An estimate in the large box} Let $\norm\cdot_2$ denote the norm of $L^2(\PP)$. We show
\begin{equation}\label{eq:deficitlarge}
  \sum_{j=0}^{N-1}\sum_{k\in\mathsf K}\E\bigl[\mathsf w_k\,(M-\mathsf t^{(k)}_{o,j})\bigr]\le C_\beta\bigl(1+\norm{t'_o-t'_y}_2+\norm{b'_o-b'_y}_2\bigr).
\end{equation}
We have $M-\mathsf t^{(k)}_{o,j}=\frac12(M-\sigma_{(o,k-j)})+\frac12(M+\sigma_{(o,k+1+j)})$. Consider the first term, and put
\[
  a=t'_o-\mathsf d_Y(o)-k+j,\qquad d=\abs{k-t'_y} .
\]
These numbers are determined by $Y$. First let $a\ge d+1$. The distance of the point $(o,k-j)$ from the lower boundary of the large box is at least $N$. The weight $\mathsf w_k$ depends on spins whose distance from this point is at least $2N$, and on the auxiliary random variables. So \cref{lem:phases}\ref{ph:indep} gives
\[
  \bigl|\E[\mathsf w_k\,(M-\sigma_{(o,k-j)})\mid Y]\bigr|\le C_\beta\,e^{-c_\beta\min(a,N)} .
\]
For given $k$ the numbers $a$ for different $j$ are different, so the sum over these $j$ is at most $C_\beta e^{-c_\beta d}+C_\beta Ne^{-c_\beta N}$. In the sum over $k\in\mathsf K$ each value of $d$ occurs at most twice. Since $\mathsf K$ has at most $2N^2$ elements, the total contribution is at most $C_\beta$.

The number of the $j\ge0$ with $a\le d$ is at most $1+2d+\abs{t'_o-t'_y}+\mathsf d_Y(o)$. For these we use that $\abs{M-\sigma}\le2$. By \cref{lem:weights} and the inequality of Cauchy and Schwarz their contribution is at most
\[
  2\,\E\sum_{k\in\mathsf K}\mathsf w_k\bigl(1+2\abs{k-t'_y}+\abs{t'_o-t'_y}+\mathsf d_Y(o)\bigr)\le C_\beta\bigl(1+\norm{t'_o-t'_y}_2\bigr).
\]
The second term $M+\sigma_{(o,k+1+j)}$ is treated in the same way, with $X$ in place of $Y$ and $b'$ in place of $t'$. This proves \eqref{eq:deficitlarge}.

\step{Conclusion} By \cref{lem:smallbox} the left side of \eqref{eq:deficitlarge} is at least $\E\mathsf w_*\sum_j(M-\mathsf m_j)$. We may assume that the last sum is positive. By \cref{lem:weights}
\[
  \sum_{j=0}^{N-1}(M-\mathsf m_j)\le C_\beta\bigl(1+\norm{t'_o-t'_y}_2+\norm{b'_o-b'_y}_2\bigr).
\]
The left side does not depend on $P$. We let $P\to\infty$ and use \eqref{eq:increments} with $\abs{o-y}=3N$.
\end{proof}

\paragraph{Moments and tails}
Now we return to the cube $\Lambda_N$, that is, to the box with $P=H=N$ and $L=-N$.

\begin{theorem}[Upper bound]\label{thm:upper}
Let $\beta\in(\beta_c,\beta_1)$. For $N\ge2$ and $u\ge0$
\begin{equation}\label{eq:uppertail}
  \mu_N\bigl(\max(\abs{b(0)},\abs{t(0)})\ge u\sqrt{\log N}\bigr)\le C_\beta\,e^{-c_\beta u} .
\end{equation}
\end{theorem}

\begin{proof}
It is enough to consider large $N$, since $\abs{b(0)},\abs{t(0)}\le N$.

\step{The first moment in the small box} Consider the small box with the law $Q_N$ as a box of \cref{sec:box} with $P=H=N$ and $L=1-N$. Recall that $\E_{Q_N}$ refers to the Edwards--Sokal coupling; the number $b'_0$ below is a function of its edges. For an integer $q$ and $\zeta(z)=2\ind{z\le q}-1$ we have
\[
  \sum_{j=0}^{N-1}\Bigl(1-\tfrac12\bigl(\zeta(-j)-\zeta(1+j)\bigr)\Bigr)=\min(\abs q,N),
\]
because the bracket is $1$ for $j<\abs q$ and $0$ for $j\ge\abs q$. With $q=b'_0$ and \eqref{eq:profile} it follows that
\[
  \sum_{j=0}^{N-1}(M-\mathsf m_j)\ge M\,\E_{Q_N}\min(\abs{b'_0},N)-C_\beta .
\]
Since $\abs{b'_0}\le N+W$, \cref{prop:deficit} gives $\E_{Q_N}\abs{b'_0}\le C_\beta\sqrt{\log N}$, and by \cref{prop:column} $\E_{Q_N}\abs{\hcol_0}\le C_\beta\sqrt{\log N}$.

\step{The cube} Let $\nu=\nu_N$ be the law of the spins in the cube $\Lambda_N$ with the same type of boundary condition. We extend all configurations by $1$ below and by $-1$ above the boxes. The law $Q_N$ arises from $\nu$ by conditioning on the event that all spins at height $1-N$ are $1$. So it dominates $\nu$. If we shift the small box by one downwards, we obtain a law that arises from $\nu$ by conditioning on the event that all spins at height $N-1$ are $-1$ and by changing the boundary spins at height zero into $-1$. So this law is dominated by $\nu$. The number $\hcol_0$ is a nondecreasing function of the spins above the point $0$: if one spin is changed from $-1$ to $1$, then
$F_0(j)$ increases by two for all $j$ that are at least the height of this spin, and the first maximum cannot move downwards. The extension of the configurations does not change $\hcol_0$, and the shift by one changes it by one. Therefore
\[
  \E_\nu\abs{\hcol_0}\le\E_{Q_N}\bigl[(\hcol_0)^+\bigr]+\E_{Q_N}\bigl[(1-\hcol_0)^+\bigr]\le\E_{Q_N}\abs{\hcol_0}+1 .
\]
By \cref{prop:column}, \cref{prop:fineheights} and \eqref{eq:Dtail}, now applied to the cube,
\begin{equation}\label{eq:firstmoment}
  \E_{\mu_N}\bigl[\abs{b(0)}+\abs{t(0)}\bigr]\le C_\beta\sqrt{\log N} .
\end{equation}

\step{Two tails} By \eqref{eq:firstmoment} there is an integer $l$ with $1\le l\le C_\beta\sqrt{\log N}$ such that $\mu_N(\abs{b(0)}>l)\le\frac14$ and $\mu_N(\abs{t(0)}>l)\le\frac14$. By \cref{lem:heightlaw} the function $F(j)=\mu_N(b(0)\le j)$ is log-concave. We have $F(l)\ge\frac34$ and $F(-l-1)\le\frac14$. So $F$ decreases at least by the factor $3$ if $j$ decreases by $2l+1$, for all $j\le-l-1$. Hence $\mu_N(b(0)\le-s)\le C\exp(-cs/l)$ for $s\ge0$. By the same lemma $j\mapsto\mu_N(t(0)\ge j)$ is log-concave, and we obtain the same bound for $\mu_N(t(0)\ge s)$.

\step{The other two tails} Let $1\le s\le N$. We claim that
\begin{equation}\label{eq:btdistance}
  \mu_N\bigl(b(0)\ge s,\ t(0)\le s/2\bigr)\le C_\beta\,e^{-c_\beta s} .
\end{equation}
This event is empty for $s>N$. Let $u$ be the index with $0\in Q(u)$. Since $b(0)\le WB_u+W/2$ and $t(0)\ge WT_u-W/2$, the event implies $B_u-T_u\ge s/(2W)-1$. We may assume that $s$ is large. Then there is a defect \ref{D-over} at $u$ of size $B_u-T_u$, and $\ell_u\ge B_u-T_u\ge s/(4W)$. If $W\abs{B_u}\le N-2000WD_*$, we can use the second estimate in \eqref{eq:envelopefixed}. Otherwise $WB_u>N-2000WD_*$, because $WB_u\ge s-W/2>0$, whereas $WT_u\le s/2+W/2\le N/2+W/2$. So for large $N$ we have $\ell_u\ge N/(4W)\ge D_*$, and the first estimate in \eqref{eq:envelopefixed} shows that this has probability at most $C_\beta e^{-c_\beta N}$.

So $\mu_N(b(0)\ge s)\le\mu_N(t(0)>s/2)+C_\beta e^{-c_\beta s}\le C_\beta\exp(-c_\beta s/\sqrt{\log N})$. For the lower tail of $t(0)$ we do not need a further argument: by the second inequality in \eqref{eq:btorder}
\[
  \mu_N\bigl(t(0)\le-s\bigr)=\mu_N\bigl(1-t(0)>s\bigr)\le\mu_N\bigl(b(0)\ge s\bigr)\qquad(s\in\Z).
\]
With $s=\floor{u\sqrt{\log N}}$ we obtain \eqref{eq:uppertail}.
\end{proof}

%% file: sections/12-proofs.tex
\section{Proofs of the main results}
\label{sec:proofs}

In \cref{sec:atoms,sec:fluctuations} we prove \cref{thm:fluctuations,thm:spins,thm:edges,thm:differences}, and in \cref{sec:rigidproof} we deduce \cref{thm:rigid}\ref{ri:edges} from the theorem of Gielis and Grimmett. In the first two of these subsections $\beta\in(\beta_c,\beta_1)$ is fixed, and $C_\beta,c_\beta$ denote constants as in \cref{sec:upper}. We consider the cube $\Lambda_N$, that is, the box of \cref{sec:box} with $P=H=N$ and $L=-N$. The law of its edges is $\mu_N$, and the law of the spins is $\nu_N$. Both are marginals of the Edwards--Sokal coupling, for which we write $\PP$; as in \cref{sec:shell} the offsets and the other auxiliary random variables of \cref{part:lower} are also defined on this probability space. We may assume that $N$ is large, depending on $\beta$.

\subsection{Single values and local limits}
\label{sec:atoms}

In this subsection $\hsh_0=h_0$ denotes the height of the shell over the square $\mathsf C_0$, which is defined in \eqref{eq:hi}, and $h'^{\,\mathrm{sh}}_0=h'_0$ the corresponding height under the law $\PP'$ of \cref{prop:hypotheses,prop:spread}. So the variables are those of \cref{part:lower}, and only the notation is new. The height $\hsh_0$ must not be confused with the height $\hcol_0$ of \cref{sec:phases}, which is determined by the spins above the origin. For example, suppose that all spins are $1$ at the heights $z\le0$ and $-1$ at the heights $z\ge1$, that all edges between equal spins are open, and that all offsets are equal to one. Then $\hcol_0=b(0)=0$ and $t(0)=1$. But $\hsh_0=1-3\mathsf B$ with the number $\mathsf B=KR$ of \eqref{eq:Bn}, since over $\mathsf C_0$ the set $\cS$ consists of the cells $(0,1+k\mathsf B)$ with $-3\le k\le2$. Below we compare $\hsh_0$ with $b(0)$ and $t(0)$, by means of \cref{prop:shell,prop:fineheights}, and never with $\hcol_0$.

\Cref{prop:spread} implies that $h'^{\,\mathrm{sh}}_0$ takes a single value, and even a value in a set of $2t$ successive integers, with a probability of at most order $(\log N)^{-1/2}$. This variable is not defined on the same probability space as $b(0)$. But by the definition of $\PP'$ and by \cref{prop:hypotheses}\ref{hy:close} its law is close to the law of $\hsh_0$, which is defined together with $b(0)$. For fixed $\beta$ the difference $\hsh_0-b(0)$ is bounded in probability, uniformly in $N$: for $u\ge0$ its modulus is larger than $u$ with probability at most $C_\beta e^{-c_\beta u}+N^{-c}$. We use nothing else about the joint law of $\hsh_0$ and $b(0)$. This is sufficient to see that $b(0)$ takes single values with a small probability: if $b(0)=j$, then $\abs{\hsh_0-j}\le u$ or $\abs{\hsh_0-b(0)}>u$. But if $u$ is chosen such that the resulting bound is as small as possible, then $u$ is of order $\log\log N$, and we lose a factor of this order. To obtain for $b(0)$ the same bound of order $(\log N)^{-1/2}$ we use in addition that its distribution function is log-concave.

\begin{lemma}[Transfer]\label{lem:transferheights}
Let $\mathsf L\ge2$ and $v=\ceil{\sqrt{\mathsf L}\,}$, and let $F$ and $G$ be distribution functions of integer-valued random variables. Suppose that $F$ is log-concave on $\Z$, and that with an integer $d\ge1$ and a number $A\ge1$ for all $j\in\Z$
\begin{equation}\label{eq:transferhyp}
  \sqrt{G(j)}-\sqrt{G(j-d)}\le\frac A{\mathsf L},\qquad F(j)\le G(j+v)+\frac A{\mathsf L},\qquad G(j)\le F(j+v)+\frac A{\mathsf L} .
\end{equation}
Then $F(j)-F(j-1)\le C_A/\mathsf L$ for all $j$.
\end{lemma}

\begin{proof}
Since $G$ is nondecreasing, $\sqrt{G(j)}-\sqrt{G(j-1)}\le A/\mathsf L$. We add $3v$ of these inequalities and use the two other ones at $j$ and $j-2v$:
\begin{equation}\label{eq:rootF}
  \sqrt{F(j)}-\sqrt{F(j-v)}\le\sqrt{G(j+v)}-\sqrt{G(j-2v)}+2\sqrt{\frac A{\mathsf L}}\le\frac{C_A}{\sqrt{\mathsf L}} .
\end{equation}
We may assume $F(j)>0$. If $F(j-v)<\frac14F(j)$, the left side is at least $\frac12\sqrt{F(j)}$. So $F(j)\le C_A/\mathsf L$, and we are done. Let $F(j-v)\ge\frac14F(j)$. Since $F$ is log-concave, $1-F(i-1)/F(i)$ is nonincreasing in $i$ for $j-v<i\le j$. Hence
\begin{align*}
  F(j)-F(j-1)&\le\frac{F(j)}v\sum_{i=j-v+1}^j\frac{F(i)-F(i-1)}{F(i)}\\
  &\le\frac4v\bigl(F(j)-F(j-v)\bigr)\le\frac8v\bigl(\sqrt{F(j)}-\sqrt{F(j-v)}\bigr) .
\end{align*}
By \eqref{eq:rootF} and the choice of $v$ this is at most $C_A/\mathsf L$.
\end{proof}

\begin{proposition}[Single values]\label{prop:atoms}
For $N\ge2$
\begin{equation}\label{eq:atoms}
  \sup_{j\in\Z}\mu_N\bigl(b(0)=j\bigr)+\sup_{j\in\Z}\mu_N\bigl(t(0)=j\bigr)\le\frac{C_\beta}{\sqrt{\log N}} .
\end{equation}
\end{proposition}

\begin{proof}
Let $\mathsf L=\sqrt{\log N}$ and $v=\ceil{\sqrt{\mathsf L}\,}$, and let $N$ be large. Let $F(j)=\mu_N(b(0)\le j)$ and $G(j)=\PP'(h'^{\,\mathrm{sh}}_0\le j)$. By \cref{lem:heightlaw} $F$ is log-concave. The first condition in \eqref{eq:transferhyp} holds with $d=2t$ by \cref{prop:spread}.

On the event $\cG_1$ of \cref{prop:shell} we have $\abs{\hsh_0-b_0^*}\le C\mathsf B(1+e_0(\cL_1))$, and $b_0^*=b'_0$ in the notation of \eqref{eq:coarse}. For $s\ge1$ the event $\{e_0(\cL_1)\ge s\}$ means that a pair $(z,d')$ with $\abs z\le d'$ and $d'\ge s$ belongs to the list. Since the list is $cK$-sparse on $\cG_1$, the probability that this event and $\cG_1$ both occur is at most $\sum_{d'\ge s}(2d'+1)^2e^{-cKd'}\le Ce^{-cs}$. Together with \cref{prop:fineheights} and \eqref{eq:Dtail}
\[
  \PP\bigl(\abs{\hsh_0-b(0)}>v\bigr)\le C_\beta\,e^{-c_\beta v}+N^{-c}\le\frac{C_\beta}{\mathsf L} ,
\]
because $v\ge\sqrt{\mathsf L}$. Here $\hsh_0=0$ if the height is not defined by \eqref{eq:hi}; this does not happen on $\cG_1$. Given the record, $\hsh_0$ and $h'^{\,\mathrm{sh}}_0$ have the same conditional law, and by \cref{prop:hypotheses}\ref{hy:close} the laws of the records have a total variation distance of at most $N^{-c}$. So the second and the third condition in \eqref{eq:transferhyp} hold with a number $A$ that depends only on $\beta$, and \cref{lem:transferheights} gives the estimate for $b(0)$.

For $t(0)$ we take $F(j)=\mu_N(-t(0)\le j)$ and $G(j)=\PP'(-h'^{\,\mathrm{sh}}_0\le j)$. The function $F$ is log-concave by \cref{lem:heightlaw}, and the rest of the argument is the same. By changing the constant we obtain \eqref{eq:atoms} for all $N\ge2$.
\end{proof}

\paragraph{The local limit of the spins}
Recall that $B(m)$ is the cube of all points with max-norm at most $m$. The following statement contains the part of \cref{thm:spins} that concerns $\nu_N$.

\begin{proposition}[Local limit]\label{prop:locallimit}
For $1\le m<N$ let
\[
  \eps_{N,m}=C_\beta\,\frac{1+m+\log\log(3+N)}{\sqrt{\log N}} .
\]
The total variation distance between the law of $\sr{B(m)}=(\sigma_x)_{x\in B(m)}$ under $\nu_N$ and its law under $\frac12(\pip+\pim)$ is at most $\eps_{N,m}$.
\end{proposition}

\begin{proof}
\step{Two alternatives} Let $u=\ceil{A_\beta(1+m+\log\log(3+N))}$ with a large constant $A_\beta$. We may assume that $20u\le\sqrt{\log N}$, since otherwise the statement is trivial. Consider the events
\[
  \cA_+=\{t'_0-\mathsf d_Y(0)>u\},\qquad\cA_-=\{b'_0+\mathsf d_X(0)<-u\} .
\]
The first one is determined by $Y$, and the second one by $X$. If $\cA_+$ occurs, the origin lies more than $u$ below the tip of the cone of \cref{fig:barrier} for $x=0$, and this cone does not meet $Y$. If $\cA_-$ occurs, it lies more than $u$ above the tip of the corresponding cone, which does not meet $X$. Let $\cE$ be the event that $\abs{b(0)-b_0'}$, $\abs{b'_0-t'_0}$, $\mathsf d_X(0)$ and $\mathsf d_Y(0)$ are at most $u$. By \cref{prop:fineheights}, \eqref{eq:coarsecone}, \eqref{eq:barrierbound} and \eqref{eq:Dtail} the probability of its complement is at most $C_\beta e^{-c_\beta u}+N^{-c}$. On $\cE$ the events $\cA_+$ and $\cA_-$ cannot both occur, because then $t_0'-b'_0>2u$. If $\cE$ occurs and $b(0)>4u$, then $t'_0-\mathsf d_Y(0)>u$; if $b(0)<-4u$, then $b_0'+\mathsf d_X(0)<-u$. So by \eqref{eq:atoms}
\begin{equation}\label{eq:alternatives}
  \PP(\cA_+\cap\cA_-)+\PP\bigl((\cA_+\cup\cA_-)^c\bigr)\le C_\beta\,\frac{u}{\sqrt{\log N}}+C_\beta\,e^{-c_\beta u}+N^{-c} .
\end{equation}
If $A_\beta$ is large, then $e^{-c_\beta u}\le1/\log N$, and the right side is at most $\eps_{N,m}$. If also $A_\beta\ge1+C_2$ with the constant $C_2$ of \eqref{eq:barriers}, then $Y$ does not meet $B(m)$ on $\cA_+$, and $X$ does not meet $B(m)$ on $\cA_-$. So the probability that both clusters meet $B(m)$ is at most $\eps_{N,m}$.

\step{The mixture} Let $\cF$ be an event that depends on the spins in $B(m)$. We apply \cref{lem:phases}\ref{ph:box} with $x=0$ and $z=0$. On $\cA_+$ the number $a$ in this lemma is larger than $u$, and $b=N$. If $A_\beta\ge1/\alpha_0$, then $B(m)\subset B(0,\alpha_0u)$, so
\[
  \bigl|\PP(\cF\mid Y)-\pip(\cF)\bigr|\le C_\beta\,e^{-c_\beta u}\qquad\text{on }\cA_+ .
\]
Similarly $\PP(\cF\mid X)$ is close to $\pim(\cF)$ on $\cA_-$. With $\lambda=\PP(\cA_+)$ and \eqref{eq:alternatives} it follows that
\begin{equation}\label{eq:mixturelambda}
  \bigl|\nu_N(\cF)-\lambda\,\pip(\cF)-(1-\lambda)\,\pim(\cF)\bigr|\le\eps_{N,m} .
\end{equation}

\step{The weights are almost equal} Let $\nu'$ be the image of $\nu_N$ under the reflection $z\mapsto1-z$ and a change of all signs. It is the law of the Ising model with the boundary condition that corresponds to the label $\alpha'$ in \eqref{eq:reflected}. By \eqref{eq:reflected} and \ref{I-FKG} $\nu'$ dominates $\nu_N$, and it is dominated by the image of $\nu_N$ under the shift by one upwards. So, if $\E_N$ denotes the expectation with respect to $\nu_N$,
\begin{equation}\label{eq:threemeans}
  \E_N\sigma_0\le-\E_N\sigma_{e_3}\le\E_N\sigma_{-e_3} .
\end{equation}
By \eqref{eq:mixturelambda}, applied to the events $\{\sigma_x=1\}$, the three expectations $\E_N\sigma_0$, $\E_N\sigma_{e_3}$ and $\E_N\sigma_{-e_3}$ differ from $(2\lambda-1)M$ by at most $2\eps_{N,m}$. So \eqref{eq:threemeans} gives $2(2\lambda-1)M\le4\eps_{N,m}$ and $-2(2\lambda-1)M\le4\eps_{N,m}$. Since $M>0$, we get $\abs{\lambda-\frac12}\le C_\beta\eps_{N,m}$. We insert this into \eqref{eq:mixturelambda}.
\end{proof}

\begin{proof}[Proof of \cref{thm:spins}]
For fixed $m$ the bound \eqref{eq:mainrate} tends to zero as $N\to\infty$. So it is enough to prove this bound. For $\nu_N$ it is contained in \cref{prop:locallimit}. Let $Q_N$ be the law for the box $D_N$, which contains $B(m)$ for $m<N$. If $m=N-1$, the bound is trivial for large $C_\beta$. So let $m\le N-2$, and put $S=B(m)$. By Step~2 of the proof of \cref{thm:upper} $Q_N$ arises from $\nu_N$ by conditioning on the event $\cA$ that all spins at the height $1-N$ are $1$, and $Q_N$ is dominated by the image $\nu_N^{[1]}$ of $\nu_N$ under the shift by one upwards. Under $\nu_N$ no spin in $S$ is fixed. So the law of $\sr S$ under $Q_N$ has, with respect to its law under $\nu_N$, the density
\[
  \eta\mapsto\frac{\nu_N(\cA\mid\sr S=\eta)}{\nu_N(\cA)}\qquad(\eta\in\{-1,1\}^S).
\]
Since $\cA$ is an increasing event, the density is nondecreasing by the Markov property and \ref{I-FKG}. Hence the event $\cD$ that the density at $\sr S$ is at least one is increasing, too. The total variation distance of the two laws of $\sr S$ is equal to
\[
  Q_N(\cD)-\nu_N(\cD)\le\nu_N^{[1]}(\cD)-\nu_N(\cD)\le\eps_{N,m+1}+\eps_{N,m} .
\]
For the last inequality we apply \cref{prop:locallimit} to $B(m+1)$, which contains $S-e_3$, and to $B(m)$; note that $m+1<N$, and that $\frac12(\pip+\pim)$ is invariant under translations. So the laws of $\sr S$ under $Q_N$ and under $\frac12(\pip+\pim)$ have a total variation distance of at most $\eps_{N,m+1}+2\eps_{N,m}\le4\eps_{N,m}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:edges}]
Let $S$ be a finite set of vertices and $E$ a finite set of edges. Let $S'$ be the union of $S$ and the set of all endpoints of edges in $E$. In the Edwards--Sokal coupling the conditional law of the edges in $E$ given all spins is the same in all cases: the edges are independent, an edge whose endpoints have different spins is closed, and an edge whose endpoints have the same spin is open with probability $p=1-e^{-2\beta}$. This is true for the finite boxes and for the couplings $\PP_\beta^\pm$ in infinite volume. So the joint law of the spins in $S$ and the edges in $E$ is the image of the law of the spins in $S'$ under a fixed transition kernel. By \cref{thm:spins} it
converges to the corresponding law under $\frac12(\PP_\beta^++\PP_\beta^-)$. If $S=B(m)$ with $1\le m<N$, and $E$ is the set of all edges with both endpoints in $B(m)$, then $S'=S$. A transition kernel does not increase the total variation distance. So in this case the distance of the two joint laws is at most \eqref{eq:mainrate}. The law of the edges is the same under $\PP^+_\beta$ and $\PP^-_\beta$, and by \cref{lem:fkinfinite} it is $\phi_{p,2}$. So the law of the edges converges to $\phi_{p,2}$. The map $\beta\mapsto1-e^{-2\beta}$ is increasing and maps $\beta_c$ to $p_c(2)$.
\end{proof}

\subsection{Fluctuations and differences of heights}
\label{sec:fluctuations}

\begin{proof}[Proof of \cref{thm:fluctuations}]
Inequality \eqref{eq:maintail} is \cref{thm:upper}, and by integration it gives the upper bounds for the variances. Let $Z=b(0)$ or $Z=t(0)$. For $a>0$ the interval of all numbers with distance at most $a\sqrt{\log N}$ from the mean of $Z$ contains at most $2a\sqrt{\log N}+1$ integers. By \eqref{eq:atoms} its probability is at most $C_\beta(2a+1/\sqrt{\log N})$. If $a$ is small and $N$ is large, this is at most $\frac12$, and the variance of $Z$ is at least $\frac12a^2\log N$.

The upper bound in \eqref{eq:mainatoms} is \eqref{eq:atoms}. For the lower bound let again $Z=b(0)$ or $Z=t(0)$, and choose $u=u_\beta$ such that the right side of \eqref{eq:maintail} is at most $\frac12$. Then $Z$ belongs to a set of at most $2u\sqrt{\log N}+1$ integers with probability at least $\frac12$, and one of them has at least the probability $(4u\sqrt{\log N}+2)^{-1}$.

It remains to consider finitely many values $N\ge2$. Here it is enough that the variances are positive, and this is true, because $b(0)$ and $t(0)$ take more than one value with positive probability: if all edges are closed, then $b(0)=-N$ and $t(0)=N$; if only the edge between $(0,-N)$ and $(0,1-N)$ is open, then $b(0)=1-N$; and if only the edge between $(0,N)$ and $(0,N-1)$ is open, then $t(0)=N-1$.
\end{proof}

\paragraph{Differences of heights}
For the proof of \cref{thm:differences} we use the variables of \cref{part:lower} once more, but now the heights outside a square $\mathbb I_\ell$ are regarded as a part of the record. We write $h_i$ and $h'_i$ as in \cref{part:lower}. So $h_0$ and $h'_0$ are the variables that were denoted by $\hsh_0$ and $h'^{\,\mathrm{sh}}_0$ in \cref{sec:atoms}.

\begin{lemma}[Heights outside a square]\label{lem:localspread}
Let $N$ be large, and let $\ell$ be an integer with $2\le\ell\le n/2$. Let $\mathfrak S'_\ell$ consist of $\mathfrak S'$ and of the heights $h'_i$ with $\ell<\abs i\le n$. Then
\begin{equation}\label{eq:localspread}
  \E'\,\sup_{k\in\Z}\PP'\bigl(h'_0=k\mid\mathfrak S'_\ell\bigr)\le\frac C{\sqrt{\log\ell}} .
\end{equation}
\end{lemma}

\begin{proof}
We apply \cref{prop:spectral} with $V=\mathbb I_\ell$, $n_0=\ell$ and $\mathsf a=20$, with $\mathfrak S'_\ell$ in place of $\mathfrak S'$ and with the set $\mathsf E(\mathfrak S')\cap\mathbb I_\ell$. Given $(\mathfrak S'_\ell,\cL')$, we obtain the probability mass function of $(h'_i)_{\abs i\le\ell}$ if we fix the heights with $\abs i>\ell$ in the function of \cref{prop:hypotheses}\ref{hy:product} and normalise it again. So it has the form \eqref{eq:productlaw}, its support is finite, and it depends only on $\mathfrak S'_\ell$. The estimate in \cref{prop:hypotheses}\ref{hy:list} does not change. If $\abs i\le\ell$, then a shift of $h'_i$ does not change the new normalising factor. So the quotients in the definition of $\cE_i$ and the event $\cE_i$ are the same as before, and the estimate in \cref{prop:hypotheses}\ref{hy:shift} holds for all sets $F\subset\mathbb I_\ell$ in question.

Let $\mathsf p_k=\PP'(h'_0=k\mid\mathfrak S'_\ell)$. For every $j\in\Z$ the Cauchy--Schwarz inequality gives
\[
  \mathsf p_j\le\sum_{k\le j}(\mathsf p_k-\mathsf p_{k-2t})\le\sum_k\bigl|\sqrt{\mathsf p_k}-\sqrt{\mathsf p_{k-2t}}\,\bigr|\bigl(\sqrt{\mathsf p_k}+\sqrt{\mathsf p_{k-2t}}\,\bigr)\le2\Bigl(\sum_k\bigl(\sqrt{\mathsf p_k}-\sqrt{\mathsf p_{k-2t}}\,\bigr)^2\Bigr)^{1/2},
\]
because the first sum is equal to $\sum_{j-2t<k\le j}\mathsf p_k$. The right side does not depend on $j$. We take the supremum over $j$ and then the expectation, and use \eqref{eq:squareroots}.
\end{proof}

\begin{proof}[Proof of \cref{thm:differences}]
First we consider $b$. Let $\Delta=b(0)-b(x)$.

\step{The height above $x$ and the record} Let $\abs x\ge C_\beta$. Then $N\ge3\abs x$ is large, too. Let $j$ be the index with $x\in\mathsf C_j$, and put $\ell=\min(\floor{n/2},\abs j-1)$. If the record $\mathfrak S$ is admissible, let
\[
  \zeta=h_j\quad\text{for }\abs j\le30n,\qquad\zeta=\hcol_x\quad\text{for }\abs j>30n ;
\]
otherwise let $\zeta=0$. Then $\zeta$ is a function of $\mathfrak S$ and of the heights $h_i$ with $\ell<\abs i\le n$. This is clear for $\abs j\le n$, because $\abs j>\ell$. For $n<\abs j\le30n$ the height $h_j$ is determined by the shell record. Let $\abs j>30n$. All blocks $A$ and their boxes $D_A$ lie over columns with indices of modulus at most $20n+6$. So the trials do not change the spins above $x$, and by \cref{def:templates} the points $(x,z)$ with $\abs z<N$ belong to $T_\infty$. Hence the spins at these points are contained in the record, and the spins at $(x,\pm N)$ are fixed. Together they determine $\hcol_x$.

We claim that for $s\ge1$
\begin{equation}\label{eq:twoheights}
  \PP\bigl(\abs{h_0-b(0)}+\abs{\zeta-b(x)}>s\bigr)\le C_\beta\,e^{-c_\beta s}+N^{-c} .
\end{equation}
For the first difference this was shown in the proof of \cref{prop:atoms}. If $\abs j\le30n$, the same argument applies to $h_j-b'_{\mathsf Bj}$, because \cref{prop:shell}\ref{sh:close} holds for all these indices. By \eqref{eq:coarsecone} $\abs{b'_{\mathsf Bj}-b'_x}\le C\mathsf B+D_x$, and the difference of $b'_x$ and $b(x)$ is estimated in \cref{prop:fineheights}. If $\abs j>30n$, we use \cref{prop:column,prop:fineheights}. In all cases \eqref{eq:Dtail} gives the bound for $D_x$.

\step{Large distances} Let $a\in\R$ and $w\ge0$. An interval of length $2w$ contains at most $2w+1$ integers. So by \eqref{eq:localspread} we have $\PP'(\abs{h'_0-\zeta'-a}\le w)\le C(1+w)/\sqrt{\log\ell}$ for every random variable $\zeta'$ that is a function of $\mathfrak S'_\ell$. Given the record, $(h'_i)_{\abs i\le n}$ and $(h_i)_{\abs i\le n}$ have the same conditional law, and the laws of the records have a total variation distance of at most $N^{-c}$ by \cref{prop:hypotheses}\ref{hy:close}. So
\[
  \PP\bigl(\abs{h_0-\zeta-a}\le w\bigr)\le C\,\frac{1+w}{\sqrt{\log\ell}}+N^{-c}.
\]
If $\abs{\Delta-a}\le w$, then $\abs{h_0-\zeta-a}\le w+s$, or the event in \eqref{eq:twoheights} occurs. Hence
\[
  \mu_N\bigl(\abs{\Delta-a}\le w\bigr)\le C\,\frac{1+w+s}{\sqrt{\log\ell}}+C_\beta\,e^{-c_\beta s}+N^{-c}\qquad(s\ge1).
\]
Since $\abs j\ge\abs x/\mathsf B-1$ and $n\ge c\abs x^{1/10}$, we have $\log\ell\ge c\log(1+\abs x)$ for $\abs x\ge C_\beta$. We choose first $s$ so large that the second term is at most $\frac18$, and then $w=a_\beta\sqrt{\log(1+\abs x)}$ with a small constant $a_\beta>0$. For $\abs x\ge C_\beta$ the right side is at most $\frac12$, for all $a$. With $a=\E_{\mu_N}\Delta$ we see that the variance of $\Delta$ is at least $\frac12w^2$.

\step{Bounded distances} It remains to show that the variance of $\Delta$ is at least $c_\beta$ if $1\le\abs x\le C_\beta$. We have $b(0)\le N-1$. Let $\omega$ be a configuration in which no open path joins the two halves of the boundary, and suppose that $b(0)\le N-2$ and $\Delta=d$. Then $v=(0,b(0)+1)$ is a point of $\Lambda_N\setminus\partial\Lambda_N$ that does not belong to $X$. We close all edges at $v$ except for the one that leads to $(0,b(0))$, and we open this edge. Since $v\notin X$, the open paths from the lower half of the boundary to the points of $X$ do not visit $v$. So $X$ is replaced by $X\cup\{v\}$. Still no open path joins the two halves, $b(0)$ has increased by one, and $b(x)$ is the same as before. By \eqref{eq:fkN} the weight of the configuration has changed at most by a factor $C_\beta$. The new configuration determines $v$, and then the old one is known up to the states of six edges. Therefore
\[
  \mu_N(\Delta=d+1)\ge c_\beta\bigl(\mu_N(\Delta=d)-\mu_N(b(0)=N-1)\bigr)\qquad(d\in\Z).
\]
By \eqref{eq:maintail} the last probability tends to zero as $N\to\infty$. So for large $N$ every number $\mu_N(\Delta=d)$ is at most $1-c_\beta$. If $\Delta'$ is an independent copy of $\Delta$, then $2\Var_{\mu_N}\Delta=\E(\Delta-\Delta')^2\ge\PP(\Delta\ne\Delta')\ge1-\sup_d\mu_N(\Delta=d)\ge c_\beta$. Only finitely many pairs $(N,x)$ are left. For them the variance is positive: if all edges are closed, then $\Delta=0$, and if only the edge between $(0,-N)$ and $(0,1-N)$ is open, then $\Delta=1$.

\step{The heights $t(x)$} The same proof applies to $t$. By \eqref{eq:coarsecone} and \cref{prop:fineheights} the estimate \eqref{eq:twoheights} is also true with $t(0)$ and $t(x)$ in place of $b(0)$ and $b(x)$. In Step~3 we use the point $(0,t(0)-1)$ and the edge that leads from it to $(0,t(0))$, if $t(0)\ge2-N$, and for the finitely many remaining pairs the edge between $(0,N)$ and $(0,N-1)$.
\end{proof}

\subsection{The rigid phase in the infinite cylinder}
\label{sec:rigidproof}

In this subsection we deduce \cref{thm:rigid}\ref{ri:edges} from the theorem of Gielis and Grimmett \cite[Theorem~3]{GielisGrimmett}. It is not used in the rest of the paper. We have to compare the boundary conditions, we have to show that the heights $b(x)$ and $t(x)$ are well defined in an infinite cylinder, and we have to find the square above the point $(x,b(x))$ and the square below the point $(x,t(x))$ in the interface of \cite{GielisGrimmett}.

Let $N\ge2$ be fixed. Let $\mathsf S=[-N,N]^2\cap\Z^2$ and $\mathsf S^\circ=[1-N,N-1]^2\cap\Z^2$. For $K\ge2$ let
\[
  V_K=\mathsf S\times\{-K,\dots,K\},\qquad V_K^\circ=V_K\setminus\partial V_K=\mathsf S^\circ\times\{1-K,\dots,K-1\},
\]
where $\partial V_K$ and its two halves are defined as in \eqref{eq:halves}. Let $\mu_{N,K}$ be the law of the edges that is defined as in \eqref{eq:dobrushinlaw}--\eqref{eq:fkconditioned} with $V_K$ in place of $\Lambda_N$.

\paragraph{The boundary conditions}
We call an edge of $V_K$ \emph{interior} if at least one of its endpoints belongs to $V_K^\circ$; the other edges join two points of $\partial V_K$ and are called \emph{boundary edges}. Under $\mu_{N,K}$ the boundary edges are independent of each other and of the interior edges. Such an edge is open with probability $p$ if its endpoints belong to the same half of the boundary, and otherwise it is closed. The boundary edges have no influence on the sets $X$ and $Y$. Indeed, if we follow an open path that starts at a point of $V_K^\circ$ until it reaches $\partial V_K$ for the first time, we only use interior edges. By
\eqref{eq:fkN} and \eqref{eq:fkconditioned} the law of the interior edges assigns to a configuration in which the two halves of the boundary are not joined a probability proportional to
\begin{equation}\label{eq:interiorlaw}
  p^{\,\#\{\text{open interior edges}\}}\,(1-p)^{\#\{\text{closed interior edges}\}}\;2^{k(\omega)},
\end{equation}
where $k(\omega)$ is the number of clusters that do not meet $\partial V_K$.

Gielis and Grimmett consider boxes $[-L,L]^2\times[-M',M']$; here $L$ is not the height of a cap. For $L=N-1$ and $M'=K-1$ the set of points of the box is $V_K^\circ$. Their random edges are the edges with at least one endpoint in this box, and these are our interior edges. All other edges of $\Z^3$ are fixed: the vertical edges between the heights $0$ and $1$ are closed, and the remaining ones are open. So the points outside the box form two connected sets, which contain the neighbours of the box with height at most $0$ and with height at least $1$, respectively. The random-cluster measure with cluster weight two is conditioned on the event that these two sets are not joined. On this event the number of
clusters that meet the box or its neighbours is $k(\omega)+2$. So this law is equal to \eqref{eq:interiorlaw}.

By \cite[Lemma~8]{GielisGrimmett} the law of the interior edges converges locally as $K\to\infty$. Since the boundary edges are independent of the interior ones, $\mu_{N,K}$ converges locally to a law $\mu_{N,\infty}$ for the edges of the cylinder $\mathsf S\times\Z$. Its interior edges are the edges with at least one endpoint in $\mathsf S^\circ\times\Z$. The two halves of its boundary are the sets of all $(x,z)$ with $x\in\mathsf S\setminus\mathsf S^\circ$ and $z\le0$ or $z\ge1$. Almost surely they are not joined by an open path, because every finite path that joins them is open with probability zero. Let $X$ and $Y$ be the sets of all points that are joined to the
lower and to the upper half by open paths in the cylinder, and let $b(x)$ and $t(x)$ be defined by \eqref{eq:bt}.

\begin{lemma}[The heights are well defined]\label{lem:rigidheights}
Almost surely under $\mu_{N,\infty}$ the following is true. For every $x\in\mathsf S$ the set $\{z:(x,z)\in X\}$ is nonempty and bounded above, and $\{z:(x,z)\in Y\}$ is nonempty and bounded below. So $b(x)$ and $t(x)$ are integers. If $x\in\mathsf S\setminus\mathsf S^\circ$, then $b(x)=0$ and $t(x)=1$.
\end{lemma}

\begin{proof}
The statements for $x\in\mathsf S\setminus\mathsf S^\circ$ are clear. Consider the law $\mu_{N,K}$ and an interior edge $e$, and suppose that the states of all other edges are given. If $e$ is closed, no connection is created, and the number $k(\omega)$ is not smaller than for the open edge. If $e$ is opened, $k(\omega)$ decreases at most by one. So by \eqref{eq:interiorlaw} $e$ is closed with conditional probability at least $1-p$, and it is open with conditional probability at least $p/(2-p)$ if this does not join the two halves of the boundary.

For $j\ge1$ let $\cA_j$ be the event that all edges between $(x,j)$ and $(x,j+1)$ with $x\in\mathsf S^\circ$ are closed. Given all other edges, the conditional probability of $\cA_j$ is at least $\delta=(1-p)^{\abs{\mathsf S^\circ}}$. So for $K>J$ the probability under $\mu_{N,K}$ that none of the events $\cA_1,\dots,\cA_J$ occurs is at most $(1-\delta)^J$. This event depends on finitely many edges, so the same bound holds for $\mu_{N,\infty}$. If we let $J$ tend to infinity, we see that almost surely at least one of the events $\cA_j$ occurs. In this case $X$ contains no point $(x,z)$ with $x\in\mathsf S^\circ$ and $z>j$.
Indeed, follow an open path from such a point to the lower half of the boundary until it reaches the boundary for the first time. This happens at a point of the lower half, because the two halves are not joined. The points before this time lie in $\mathsf S^\circ\times\Z$. The last one of them is a horizontal neighbour of a boundary point, so its height is at most $0$. Hence the path would use one of the edges that are closed on $\cA_j$.

For $j\le-1$ let $\cB_j$ be the event that all edges between $(x,j)$ and $(x,j\pm1)$ with $x\in\mathsf S^\circ$ are closed and that all interior edges in the layer $\mathsf S\times\{j\}$ are open. Given all other edges, $\cB_j$ has a conditional probability which is at least a number $\delta'>0$ that depends only on $N$ and $p$. To see this, we first close the vertical edges. After this the layer is connected with the rest of the cylinder only through its boundary points, which belong to the lower half of the boundary. So the two halves are not joined if we then open the edges of the layer one after the other. On $\cB_j$ all points of the layer belong to $X$. The events $\cB_{-1},\cB_{-3},\cB_{-5},\dots$
depend on disjoint sets of edges. So as above almost surely one of them occurs, and $\{z:(x,z)\in X\}$ is not empty. The argument for $Y$ is the same.
\end{proof}

\paragraph{The interface}
Assign to every edge of $\Z^3$ its \emph{dual square}: the closed unit square that is perpendicular to the edge and bisects it. Let $\omega'$ be the configuration on all edges of $\Z^3$ that is equal to $\omega$ on the interior edges of the cylinder and in which the vertical edges between $(x,0)$ and $(x,1)$ with $x\notin\mathsf S^\circ$ are closed and all other edges that are not interior are open. The \emph{interface} $\Delta$ is the maximal set of dual squares of closed edges of $\omega'$ that is connected through common sides and contains the dual squares of the edges between $(x,0)$ and $(x,1)$ for all $x\in\Z^2\setminus\mathsf S^\circ$. The \emph{displacement}
$\mathsf D(x,\Delta)$ is the supremum of $\abs{d-\frac12}$ over all heights $d$ at which the vertical line above $x$ meets $\Delta$. By \cite[Theorem~3]{GielisGrimmett} there are $p_0<1$ and a positive function $\alpha$ on $(p_0,1)$ such that for $p>p_0$, $N\ge2$, $x\in\Z^2$ and $d\ge1$
\begin{equation}\label{eq:GGtheorem}
  \mu_{N,\infty}\bigl(\mathsf D(x,\Delta)\ge d\bigr)\le e^{-\alpha(p)d} .
\end{equation}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-rigid}
\caption{The proof of \cref{lem:displacement}. \textup{(a)} A vertical section. The set $A$ consists of $X\cup O_-$ (dark) and of the holes that are enclosed by this set (hatched). Everything on the upper side of the thick line belongs to $W$, also $Y$ and the region below the overhang. The thick line is the set $\Delta'$ of the dual squares of the edges between $A$ and $W$. The vertical line above $x$ leaves $A$ for the last time at the height $b(x)+\frac12$. \textup{(b)} Two edges in the same unit square which join $A$ (full points) and $W$ (open points). Their dual squares, seen from the side, have a common side; it passes through the centre of the unit square.}
\label{fig:rigid}
\end{figure}

\begin{lemma}[Displacement]\label{lem:displacement}
Almost surely $\mathsf D(x,\Delta)\ge\max\bigl(\abs{b(x)},\abs{t(x)-1}\bigr)$ for all $x\in\mathsf S$.
\end{lemma}

\begin{proof}
Let $O_-$ and $O_+$ be the sets of all $(x,z)$ with $x\in\Z^2\setminus\mathsf S^\circ$ and $z\le0$ or $z\ge1$. Both sets are connected. The cluster of $O_-$ in $\omega'$ is $A_0=X\cup O_-$, and it does not meet $O_+$. Let $W$ be the connected component of the graph $\Z^3\setminus A_0$ that contains $O_+$, and let $A=\Z^3\setminus W$. The set $W$ is connected by definition. The set $A$ is connected as well, see \cref{fig:rigid}(a): it consists of the connected set $A_0$ and of the other components of $\Z^3\setminus A_0$, and each of them has a neighbour in $A_0$.

Let $\{a,w\}$ be an edge with $a\in A$ and $w\in W$. Then $a\in A_0$, because otherwise $a$ and $w$ would belong to the same component of $\Z^3\setminus A_0$. Since $w$ does not belong to the cluster $A_0$, the edge is closed in $\omega'$. Now we apply \cref{lem:cuts} to the graph $\Z^3$ and the family of the unit squares; the lemma does not require that the sets are finite. So the set of all edges between $A$ and $W$ is connected, if two edges are called adjacent when they belong to a common unit square. The dual squares of such edges have a common side; see \cref{fig:rigid}(b). So the set $\Delta'$ of the dual squares of all edges between $A$ and $W$ is connected through common sides. It contains the dual squares of
the edges between $(x,0)\in O_-$ and $(x,1)\in O_+$ for $x\in\Z^2\setminus\mathsf S^\circ$. Hence $\Delta'\subseteq\Delta$.

Let $x\in\mathsf S$ and $b=b(x)$. By \cref{lem:rigidheights} the heights of the points in $A_0$ are bounded above. So a layer $\Z^2\times\{z_1\}$ with a large number $z_1$ does not meet $A_0$. It is connected and meets $O_+$, and therefore it is contained in $W$. The half-line $\{(x,z):z>b\}$ does not meet $A_0$ either, and it contains the point $(x,z_1)$. So it is also contained in $W$. Since $(x,b)\in A_0$, the edge between $(x,b)$ and $(x,b+1)$ joins $A$ and $W$. Its dual square has the height $b+\frac12$ and belongs to $\Delta$. This shows $\mathsf D(x,\Delta)\ge\abs b$. This argument is the same for positive and for negative $b$.

For $t=t(x)$ we exchange the two sides: we start with the cluster $Y\cup O_+$ and consider the component of its complement that contains $O_-$. Then we find that the dual square of the edge between $(x,t-1)$ and $(x,t)$, which has the height $t-\frac12$, belongs to $\Delta$. So $\mathsf D(x,\Delta)\ge\abs{t-1}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rigid}\ref{ri:edges}]
Let $\beta_2$ be so large that $1-e^{-2\beta_2}\ge p_0$. For $\beta>\beta_2$ and $c_\beta=\alpha(1-e^{-2\beta})$ the statement follows from \cref{lem:displacement} and \eqref{eq:GGtheorem}.
\end{proof}